\ifdefined\pdfoutput
\pdfoutput=1
\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.05in,headheight=14pt]{geometry}
\usepackage{fancyhdr,enumitem}
\setlist[enumerate]{leftmargin=2.4em,itemsep=.22em,topsep=.4em}
\setlist[itemize]{leftmargin=2em,itemsep=.22em,topsep=.4em}
\ifdefined\pdfinfoomitdate
\pdftrailerid{}
\fi
\usepackage[T1]{fontenc}
\usepackage{booktabs,lmodern,mathtools,amssymb,amsthm,needspace,tikz}
\usepackage{microtype}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{183650}
\definecolor{sea}{HTML}{006D67}
\definecolor{rust}{HTML}{A63E1F}

\usepackage{caption}
\newenvironment{plate}{\par\medskip\noindent\begin{minipage}{\linewidth}\captionsetup{type=figure}\centering}{\end{minipage}\par\medskip}
\newcommand{\figcap}[2]{\caption{#2}\label{fig:#1}}
\newcommand{\figref}[1]{Figure~\ref{fig:#1}}
\definecolor{paperlink}{RGB}{0,0,114}
\usepackage[colorlinks=true,linktoc=all,linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
 pdftitle={Localised one-dimensional interior or boundary controls for the incompressible Navier--Stokes system},pdfauthor={}]{hyperref}
\usepackage{bookmark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\ot}{\otimes}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\step}[1]{\par\Needspace{3.1\baselineskip}\medskip\noindent\emph{#1.}\enspace}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\curl}{curl}

\newtheorem{theorem}{Theorem}[section]
\newtheorem*{mainthm}{Main theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\title{Localised one-dimensional interior or boundary controls for the incompressible Navier--Stokes system}
\author{}
\date{}
\newcommand{\disclosure}{\textit{Use of artificial intelligence.}
This manuscript was generated in a
dialogue with ChatGPT Astra~6.3. Various AI generated documents that address related problems have circulated since at least October 2026.  The present AI generated manuscript starts from the 2D interior control result contained in \cite{An}, posted on Anonymath by the second contributor M. Rissel. We consider here mainly the case of smoothly bounded simply connected domains with Lions slip, particular emphasis being placed on boundary controllability. The two-dimensional setting has been chosen for maintaining a focused scope, while highlighting the interplay between fluid dynamics and geometry.}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\hypersetup{bookmarksnumbered=true,bookmarksopen=false,bookmarksdepth=3}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\colorlet{water}{sea}\colorlet{coral}{rust}
\newcommand{\co}{C_c^\infty}
\definecolor{fresh}{HTML}{D9E9F4}
\colorlet{warm}{rust}
\newcommand{\cV}{\mathcal V}
\newcommand{\cA}{\mathcal A}
\newcommand{\cM}{\mathcal M}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\oo}{\partial\Omega}
\newcommand{\intb}{\int_{\partial\Omega}}
\newcommand{\e}{\varepsilon}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\dD}{\Delta_{\!D}^{-1}}
\newcommand{\be}{\begin{equation}}
\newcommand{\ee}{\end{equation}}

\makeatletter
\renewcommand{\@maketitle}{\begin{center}\LARGE\bfseries\@title\par\end{center}}
\providecommand{\partmark}[1]{}
\renewcommand{\part}{\@startsection{part}{0}{\z@}
 {-2.1ex plus -.5ex minus -.2ex}{4.3ex}
 {\normalfont\Large\bfseries\color{ink}}}

\newcommand{\prooftopic}[2]{%
  \par\Needspace{5\baselineskip}\medskip\phantomsection\label{#1}%
  \bookmark[level=4,dest=\@currentHref]{#2}%
  \noindent{\normalfont\bfseries #2}\par\nobreak}
\newlength{\tocsectionindent}
\renewcommand{\tableofcontents}{%
  \centerline{\large\bfseries Contents}\bigskip
  \noindent\hspace*{\leftmargini}%
  \begin{minipage}{\dimexpr\linewidth-2\leftmargini\relax}
    \def\l@part##1##2{\@dottedtocline{0}{0pt}{1.8em}{\bfseries ##1}{##2}}%
    \def\l@section##1##2{\addvspace{1pt}\@dottedtocline{1}{\tocsectionindent}{1.8em}{##1}{##2}}%
    \def\l@subsection##1##2{{\small\@dottedtocline{2}{1.95em}{2.4em}{##1}{##2}}}%
    \def\@pnumwidth{1.85em}\def\@tocrmarg{2em}%
    \@starttoc{toc}%
    \setcounter{tocdepth}{2}%
  \end{minipage}\par}
\makeatother

\theoremstyle{plain}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\lefthyphenmin=2\relax\righthyphenmin=3\relax
\hyphenation{Agra-chev Sa-ry-chev Na-vier Stokes sol-e-noi-dal}

\maketitle
\begin{abstract}
We prove global approximate controllability of the planar Navier--Stokes
equations by a single smooth scalar function of time. In a smooth bounded
simply connected domain, this function multiplies either a fixed solenoidal
field supported in an arbitrary nonempty open set or a fixed pair of
boundary data, normal velocity and vorticity, supported on an arbitrary
open arc. On the uncontrolled wall we impose the homogeneous Lions
conditions of zero normal velocity and zero vorticity. The fixed profiles
are independent of the viscosity $\nu>0$, the time $T>0$, the approximation tolerance and the data.
For any square-integrable force and any admissible initial velocity of
finite energy, we can approximate any admissible target in $H^1$ and
match exactly the values of finitely many $C^1$ functionals with
independent differentials at the target. We also provide interior and boundary saturation theories that yield generic choices for the fixed one-dimensional control spaces. The same interior profile also gives $H^r$ approximation
on the flat torus at the prescribed mean for any integer $r\ge 0$ and
sufficiently regular forcing.
\end{abstract}
\medskip
\tableofcontents
\vfill
\noindent\rule{.26\linewidth}{.3pt}\par
{\footnotesize\noindent\disclosure\par}
\clearpage

\section{Introduction}\label{sec:opening}
Suppose that we are given an arbitrarily small disk in a planar fluid, or an arbitrarily short arc of its boundary. The objective of this work is to show that we can choose an explicitly constructed time-independent profile supported in that disk or on that
arc such that it
suffices to vary a single amplitude~$\alpha(t)$ to steer the fluid
arbitrarily close to any admissible target. This choice of a profile is made independently of the viscosity parameter, the time, the approximation tolerance, or the data.

Let
$\Omega\subset\R^2$ be a smooth bounded simply connected domain and fix $\omega\subset\Omega$ and $\Gamma\subset\oo$ as nonempty
open sets in the respective topologies. We consider on $(0,T) \times \Omega$ the Navier--Stokes equations
\be\label{eq:ns}
 \partial_tu-\nu\Delta u+(u\cdot\nabla)u+\nabla p=F+\mathbf1_{\omega}\eta,\quad
 \Div u=0,\quad u(0)=u_0,
\ee
with boundary conditions
\be\label{eq:wall}
 (u\cdot n,\vartheta)=(b_{\mathrm{nor}},b_{\mathrm{curl}})\quad\text{on }\Gamma,\quad (u\cdot n,\vartheta)=(0,0)\quad\text{on }\oo\setminus\Gamma,\quad
 \vartheta=\curl u=\partial_1 u_2-\partial_2 u_1,
\ee
where $u$ is the velocity, $p$ the pressure, $\nu>0$ the viscosity,
$F$ a prescribed force and $n$ the outward unit normal. Moreover, $\eta$ is an interior control and $(b_{\mathrm{nor}},b_{\mathrm{curl}})$ a boundary control that can be chosen to steer the system. We consider here the two settings illustrated in \figref{choices}
\be\label{eq:control-laws}
 \boxed{\;\begin{alignedat}{3}
  &\text{Interior control} &\qquad \eta&=\alpha(t)W(x),
    &\qquad (b_{\mathrm{nor}},b_{\mathrm{curl}})&=(0,0),\\
  &\text{Boundary control} &\qquad \eta&=0,
    &\qquad (b_{\mathrm{nor}},b_{\mathrm{curl}})&=\alpha(t)(g(x)-f(x),f(x)),
 \end{alignedat}\;}
\ee
where $\alpha\colon [0,T]\longrightarrow\mathbb{R}$ is the actual control, while $W$ and $f, g$ are explicit universal functions fixed as follows. Take $W$ as the smooth divergence-free field from \eqref{eq:explicit}, which is supported in~$\omega$. Further, choose open arcs $I,O \subset \Gamma$ with disjoint closures contained
in $\Gamma$ and nonnegative
$f,g\in C^\infty(\Gamma)$ satisfying
\begin{equation}\label{eq:densities_fg}
\{f>0\}=I,\quad \{g>0\}=O,\quad
 \int_I f\dd s=\int_O g\dd s=1,
\end{equation}
where $s$ denotes arclength. Both $W$ and $f,g$ are independent of $\nu, T, F$ and $u_0$.

To state our main result, let $H$ be the space of divergence-free
$L^2$ velocities tangent to $\oo$ in the weak sense and set
$V=H\cap H^1(\Omega;\R^2)$.

\begin{mainthm}
Let $\nu,T,\e>0$, $k \geq 1$, $F\in L^2((0,T)\times\Omega;\R^2)$,
$u_0\in H$ and $v\in V$. Let $G \in C^1(\mathcal{N}_v; \mathbb{R}^k)$ for a neighborhood $\mathcal{N}_v$ of
$v$ in $V$ such that $DG(v)\colon V\to\R^k$ is onto. For each of the two control laws in~\eqref{eq:control-laws},
there exists $\alpha\in\co(0,T)$ such that the solution
of~\eqref{eq:ns}--\eqref{eq:wall} satisfies $u(T) \in \mathcal{N}_v$ and
\[
 \|u(T)-v\|_{H^1}<\e,\quad G(u(T))=G(v).
\]
\end{mainthm}

\begin{plate}
\begin{tikzpicture}[scale=1.34,x=1cm,y=1cm,font=\small,>=Stealth]
\def\basin{(-2.55,-.08) .. controls (-2.50,1.30) and (-.75,.93) .. (.08,.83)
.. controls (1.11,.70) and (2.41,1.23) .. (2.57,.24)
.. controls (2.78,-.94) and (1.35,-.82) .. (.45,-.69)
.. controls (-.52,-.57) and (-2.59,-1.53) .. (-2.55,-.08) -- cycle}
\def\panelshift{5.30}
\foreach \a in {0,\panelshift}{
\begin{scope}[shift={(\a,0)},xscale=.919]
\path[draw=ink,fill=ink!3,line width=.6pt] \basin;
\node[ink] at (1.93,.16) {$\Omega$};
\end{scope}}
\begin{scope}[shift={(-.81,.02)}]
\path[draw=sea,fill=sea!10,thin,densely dashed] (0,0) circle(.66);
\draw[sea,thick,-{Stealth[length=1.4mm]}] (8:.51) arc (8:201:.51);
\draw[sea,thick,-{Stealth[length=1.4mm]}] (212:.51) arc (212:352:.51);
\draw[sea,thin] (0,0) circle(.41);
\fill[ink] (0,0) circle(.022);
\draw[rust,thick,-{Stealth[length=1.15mm]}] (.325,0) arc (0:298:.10);
\fill[rust] (.1125,.195) circle (.038);
\draw[sea,thin] (.55,.365)--(.90,.55) node[right,sea] {$B\subset\omega$};
\end{scope}
\node[ink] at (0,-1.33) {One interior profile};
\begin{scope}[shift={(\panelshift,0)},xscale=.919]
\draw[sea,line width=2.2pt,line cap=round] (-1.87,.856) .. controls (-1.57,.959) and (-1.18,.963) .. (-.86,.939);
\draw[rust,line width=2.2pt,line cap=round] (-.46,.9) .. controls (-.05,.845) and (.27,.793) .. (.59,.81);
\foreach \x/\y in {-1.7/.902,-1.38/.944,-1.06/.949}{
\draw[sea,->,line width=.7pt] (\x,\y+.28)--(\x,\y-.42);}
\foreach \x/\y in {-.3/.87,.05/.835,.4/.80}{
\draw[rust,->,line width=.7pt] (\x,\y-.4)--(\x,\y+.30);}
\node[sea] at (-1.36,.06) {Inlet $I$};
\node[rust] at (.26,.06) {Outlet $O$};
\node[ink] at (0,-1.33) {One boundary profile};
\end{scope}
\end{tikzpicture}
\figcap{choices}{The force $W$ is supported in a disk $B\subset\omega$.
On the right, $I,O\subset\Gamma$. The arrows indicate inflow on $I$
and outflow on $O$ for $\alpha>0$. For $\alpha<0$ the inlet and outlet exchange roles.}
\end{plate}

\begin{remark}
In the above theorem, one can replace $G$ by any continuous linear map $L\colon V\to\R^k$. Various physically relevant quantities and finite combinations thereof, e.g., the kinetic energy, enstrophy, and mean velocity measured in any proper subset of the domain, can be exactly prescribed in this way, given that $DG(v)\colon V\to\R^k$ is onto.
\end{remark}

\begin{remark}
Agrachev~\cite[Problem~VII]{Ag} asks about approximate control
and exact matching of finite-dimensional orthogonal projections
on the torus in dimensions two and three, with finitely many
localised solenoidal profiles independent of viscosity. The problem has been answered in the manuscript \cite{An} using the smallest possible dimension of the control space. In Theorem~\ref{th:periodic}, we re-obtain this result for the illustrative case of the planar torus $\T^2=\R^2/(2\pi\Z^2)$ and connect with the saturation theory developed here.
\end{remark}

\Needspace{12\baselineskip}
\begin{remark}
The choices of fixed profiles $W$ and $f,g$ are generic in several ways. In the construction of $W$ in~\eqref{eq:explicit}, there appear three vortices of different size which we can give any fixed nonzero weights (Remark~\ref{rem:weights}). In the boundary law $(g-f,f)$, every pair of functions $(f,g)$ satisfying the assumptions in \eqref{eq:densities_fg} works. Moreover, we can replace the vorticity profile $f$ by a smooth
function $\varphi$ supported on $\overline I$, supposing that
$\varphi f'\not\equiv0$. In that case, the only obstruction to
approximate controllability is by Theorem~\ref{main} a reflection preserving $\Omega$ and
$g-f$ and reversing the sign of $\varphi$. In particular, any outlet
function asymmetric about the midpoint of $O$ suffices. Such functions
form a relatively open dense set in the smooth topology
(Subsection~\ref{sec:moment}). For a suitable sign-changing $\varphi$
on a disk, slightly moving the outlet alone restores controllability, although
the linearised terminal response at rest is unchanged
(Proposition~\ref{prop:linear-functionals}).
By Corollary~\ref{cor:moment}, an open dense set of inlet data works for
every outlet. See also Section~\ref{gen:jets}.
\end{remark}

\subsection{The idea common to both proofs}\label{sec:overview}
How can we act selectively in space by varying a single amplitude
in time? In the spirit of Coron's return method~\cite{Return,Co},
we move fluid particles and then reverse the dominant part of the
flow. What remains after the return?

In the interior, a single amplitude acts simultaneously on all three vortices encoded in the choice of $W$ in~\eqref{eq:explicit}. How can we move just the smallest vortex?
The largest vortex carries the other two around its centre
in an auxiliary Euler flow. By timing impulses during the
return, we can effectively produce rotated copies of~$W$.
We choose the rotation so that the middle vortex of the
rotated copy covers the smallest vortex of the original
profile. Subtracting the two profiles cancels the largest
vortex. The rigidly rotating core of the middle vortex can
now carry the smallest one around its centre while the
other vortices remain fixed. A second subtraction isolates
the difference of two copies of the smallest~vortex~(\figref{second-turn}).

\begin{plate}
\begin{tikzpicture}[x=1.16cm,y=1.16cm,font=\small,text=ink,>=Stealth,
  guide/.style={draw=ink!54,densely dashed,line width=.45pt},
  turn/.style={sea,very thick,-{Stealth[length=1.8mm]}},
  callout/.style={ink!72,thin,line join=round}]
\def\negdisk#1{%
  \filldraw[draw=rust,fill=rust] (#1,0) circle (.195);
  \draw[white,line width=1pt] (#1,0) ++(-.105,0)--++(.21,0);}
\foreach \x in {0,4.27}{
  \begin{scope}[shift={(\x,0)}]
    \draw[sea!85,fill=sea!11,line width=.75pt] (0,0) circle (1.07);
    \draw[guide] (0,0) circle (.59);
    \fill[ink] (0,0) circle (1.5pt);
  \end{scope}}
\negdisk{.59}
\draw[callout] (-.73,.78)--(-1.23,.78) node[left,text=sea]{Rigid core};
\draw[callout] (.434,-.117)--(-.39,-.735)--(-1.23,-.735)
  node[left,text=ink]{Smallest vortex};
\node at (0,-1.39) {Before the turn};
\node[font=\LARGE] at (2.135,0) {$-$};
\begin{scope}[shift={(4.27,0)}]
  \draw[guide,fill=sea!11] (.59,0) circle (.195);
  \draw[turn] (23:.59) arc (23:155:.59);
  \negdisk{-.59}
  \node at (0,-1.39) {After a half-turn};
\end{scope}
\node[font=\LARGE] at (6.405,0) {$=$};
\begin{scope}[shift={(8.54,0)}]
  \draw[guide] (0,0) circle (.59);
  \negdisk{.59}
  \filldraw[draw=rust,fill=white,line width=.9pt] (-.59,0) circle (.195);
  \draw[rust,line width=1pt] (-.695,0)--(-.485,0) (-.59,-.105)--(-.59,.105);
  \node at (0,-1.39) {Difference};
\end{scope}
\end{tikzpicture}
\figcap{second-turn}{The second rotation (schematic close-up).
The smallest vortex enters with a minus sign when we subtract
$W$ from its rotated copy. The dashed circle shows its orbit
in the rigid core of the rotated middle vortex. The common
background cancels in the difference.}
\end{plate}

At the boundary, we draw fluid in through an arc and expel the
same volume through it by using a potential flow. The potential flow alone would return
particles that stay inside to their starting points. Vorticity
supplied at the wall induces a small net displacement. By
repeating the cycle, we can carry one patch of vorticity farther
into the domain than another. A later outward flow can then sweep
out the patch closer to the wall while retaining the other (\figref{patch-outflow}).

\begin{plate}
\captionsetup{skip=4pt}
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,
  pathmark/.style={densely dashed,ink!62,line width=.55pt},
  motion/.style={line width=.9pt,-{Stealth[length=1.7mm]}},
  stage/.style={ink!85,line width=.65pt,-{Stealth[length=1.9mm]}}]
\def\deep#1{%
  \filldraw[draw=sea,fill=sea!24,line width=.7pt]
    (#1,1.06) ellipse (.23 and .21);
  \fill[sea] (#1,1.06) ellipse (.145 and .125);}
\def\shallow{%
  \filldraw[draw=rust,fill=rust!16,line width=.8pt]
    (.52,.36) ellipse (.23 and .21);
  \draw[rust,line width=.65pt] (.52,.36) ellipse (.125 and .11);}
\foreach \x in {0,6,12}{
  \begin{scope}[shift={(\x,0)}]
    \fill[ink!4] (0,0) rectangle (3.18,1.42);
    \draw[ink,line width=1.05pt] (0,0)--(0,1.42);
  \end{scope}}
\node[left] at (0,.71) {$I$};
\deep{.52}\shallow
\draw[ink!70,thin] (.78,1.06)--(1.11,.71)--(.78,.36);
\node[right] at (1.08,.71) {Two patches};
\draw[stage] (3.54,.65)--(5.64,.65) node[midway,above=2pt]{Repeated cycles};
\begin{scope}[shift={(6,0)}]
  \fill[rust!14] (.02,0) rectangle (1.22,1.42);
  \draw[rust,densely dashed,line width=.6pt] (1.22,0)--(1.22,1.42);
  \draw[pathmark] (.52,1.06) ellipse (.23 and .21);
  \draw[sea,motion] (.82,1.06)--(2.23,1.06);
  \deep{2.54}\shallow
\end{scope}
\draw[stage] (9.49,.65)--(11.51,.65) node[midway,above=2pt]{Outflow};
\begin{scope}[shift={(12,0)}]
  \draw[pathmark] (2.54,1.06) ellipse (.23 and .21)
                  (.52,.36) ellipse (.23 and .21);
  \deep{1.32}
  \draw[sea,motion] (2.26,1.06)--(1.63,1.06);
  \draw[rust,motion] (.52,.36)--(-.70,.36);
\end{scope}
\end{tikzpicture}
\figcap{patch-outflow}{Boundary control (schematic). Dashed ovals mark earlier positions. The outflow through $I$
moves both patches towards the wall, but only the patch in the shaded strip leaves the domain.}
\end{plate}

\subsection{Earlier work}\label{pr:relatedplanar}
For the interior problem the aim is to localise the force
while keeping the number of fixed profiles small.
Agrachev and Sarychev~\cite{AS} proved approximate controllability and solid
controllability in finite-dimensional projections for planar
flows forced in finitely many Fourier modes. Shirikyan~\cite{Sh}
extended their method to three dimensions. See also~\cite{N}
for nonlinear parabolic equations.

For the Lions boundary conditions, control by finitely many modes on
rectangles was studied in dimension two by Rodrigues~\cite{Ro}
(see the survey by Agrachev and Sarychev~\cite{Survey}) and in
dimension three by Phan and Rodrigues~\cite{PR}.

On $\T^2$, Nersesyan and Rissel~\cite{NR}
use four free scalar controls in a region containing two cuts
whose complement in the torus is simply connected. Some profiles
depend on time through a rescaling chosen from the data.
For the Boussinesq system on $\T^2$,
Rissel~\cite{Ri} obtains simultaneous approximation
of velocity and temperature with controls in fixed finite-dimensional
spaces localised in any nonempty open set.

Concerning the case of one-dimensional localized forcing on $\T^2$, we start from the Anonymath
manuscript~\cite{An}. The latter reference provides the first complete resolution for Agrachev's problem~\cite[Problem~VII]{Ag} in that it shows both approximate controllability and controllability in finite-dimensional projections by divergence-free localised finite-dimensional forcing. The key addition is that we consider here primarily the case of smoothly bounded domains, for simplicity of the presentation in $2$D under Lions slip boundary conditions, and most notably in that we address a boundary control version of Agrachev's problem with the smallest possible dimension for the control space. 

Buffe, Duca and Parada~\cite{BDP}
obtain $H^1$ approximation on
$\T^2$ and $\T^3$. Their control spaces are spanned by eight and twenty-four
displayed profiles, respectively.

When the vorticity vanishes on the uncontrolled part of the wall,
Coron~\cite{Co} obtains global
$L^2$ approximation. With control on the entire boundary he also
obtains $H^1$ approximation. His controls depend on time and position.
Chapouly~\cite{Ch} proves global null controllability in a
rectangle by prescribing the normal velocity and vorticity on the
vertical sides, with homogeneous Lions conditions on the horizontal
sides. See also Coron, Marbach and Sueur~\cite{CMS} for Navier
friction. In dimensions two and three, Liao, L\"u, Wang and
Zhang~\cite{LLWZ} obtain exact control to free
trajectories with a normal control $g(t,x)n$ and no slip
elsewhere. 

\section{Main results}\label{sec:intro}
We first specify the velocity spaces in the main theorem.
For the bounded domain $\Omega$ of the introduction, set
\[
 H=(\nabla H^1(\Omega))^\perp\ \text{in }L^2(\Omega;\R^2),
 \quad V=H\cap H^1(\Omega;\R^2).
\]
The condition $\int_\Omega u\cdot\nabla p\dd x=0$ for every
$p\in H^1(\Omega)$ expresses both incompressibility and
tangency to the wall. Testing first with compactly supported
$p$ gives $\Div u=0$, and then varying the boundary trace of
$p$ gives $u\cdot n=0$ in the weak sense. We equip $H$ with
the $L^2$ norm and $V$ with the $H^1$ norm.

In the next three theorems, $G=(G_1,\ldots,G_k)$, $k\ge1$, denotes
a family of real-valued $C^1$ functionals on a neighbourhood of the
target $v$ in the terminal velocity space. In a bounded domain
we require $DG(v)V=\R^k$. On the torus the terminal space is $V^r$
and we require $DG(v)V^r_0=\R^k$, where $V^r_0$ is the space of
mean-zero variations in $V^r$ defined in Subsection~\ref{sec:periodic}.
We treat arbitrary continuous linear functionals after
Theorem~\ref{th:periodic}.

\subsection{One interior profile}\label{sec:problems}
Let $\omega\subset\Omega$ be nonempty and open. Choose
the origin in $\omega$ and $a>0$ so small that
$\overline B(0,3a)\subset\omega$. We construct the profile
from circular velocity fields with prescribed angular speed.
With $J(x_1,x_2)=(-x_2,x_1)$ and $R_\theta$ the rotation
through $\theta$ about the origin, write
\[
 Z_z[h](x)=h(|x-z|)J(x-z),\quad
 \Lambda(s)=\begin{cases}e^{-1/s},&s>0,\\0,&s\le0.\end{cases}
\]
Thus $Z_z[h]$ rotates each circle of radius $s$ about $z$
at angular speed $h(s)$. Two of the fields will rotate a
whole disk rigidly and vanish outside a larger
disk. For $0<b<B$ and $r>0$, set
\[
 \chi_{b,B}(s)=\frac{\Lambda(B-s)}{\Lambda(B-s)+\Lambda(s-b)},
 \quad h_r(s)=\Lambda(1-s^2/r^2).
\]
The function $\chi_{b,B}$ equals one up to radius $b$
and vanishes from radius $B$ onwards. We use $h_r$ for
the smallest vortex, which requires no rigidly rotating
core. With $c=(a,0)$, the force is $\eta(t,x)=\alpha(t)W(x)$,
where
\be\label{eq:explicit}
 \boxed{\displaystyle W= Z_0[\chi_{2a,5a/2}]+Z_c[\chi_{a/20,a/10}]
                  +Z_{R_{\pi/3}c}[h_{a/1000}].}
\ee

\begin{theorem}[Interior control]\label{cor:one}
Fix the profile $W$ of~\eqref{eq:explicit} in $\omega$.
Given $\nu,T,\e>0$, data
\be\label{eq:data}
 u_0\in H,\quad F\in L^2((0,T)\times\Omega;\R^2),\quad
 v\in V,
\ee
and any family $G$ of functionals as above, there exists $\alpha\in C_c^\infty(0,T)$ such that the
solution of~\eqref{eq:ns}--\eqref{eq:wall} with $\eta=\alpha W$
and $b_{\mathrm{nor}}=b_{\mathrm{curl}}=0$ has $u(T)$ in the domain of $G$ and satisfies
\be\label{eq:goal}
             \|u(T)-v\|_{H^1}<\e,\quad G(u(T))=G(v) .
\ee
\end{theorem}

The separation of scales in \figref{three-vortices}
allows two different rotations. The largest vortex carries the
two smaller ones around the origin together. By comparing
rotated copies of $W$ we can then use the rigid core of a
rotated copy of the middle vortex to move the smallest one alone. The three summands
in~\eqref{eq:explicit} may even be multiplied by arbitrary
fixed nonzero constants (Remark~\ref{rem:weights}). They
still share a single time-dependent coefficient.

\begin{plate}
\begin{tikzpicture}[scale=1.19,font=\small,>=Stealth]
\begin{scope}
 \draw[ink!60,densely dashed] (0,0) circle (1.68);
 \filldraw[ink!75,fill=ink!5] (0,0) circle (1.40);
 \filldraw[sea!85!black,fill=sea!8] (0,0) circle (1.12);
 \draw[ink!65,dashed] (0,0) circle (.56);
 \draw[ink!80] (.56,0)--(0,0)--(60:.56);
 \draw[sea,->,line width=.78pt] (98:.92) arc (98:218:.92);
 \fill[ink] (0,0) circle(1.2pt) node[below left,inner sep=1.6pt] {$0$};
 \fill[ink] (.56,0) circle(.056) node[below right,inner sep=2pt,yshift=-3pt] {$c$};
 \fill[rust] (60:.56) circle(1.65pt) node[above,inner sep=2.7pt] {$p$};
 \draw[ink!75,thin] (.26,0) arc(0:60:.26);
 \draw[ink!75,thin] (30:.26)--(30:1.82)--(2.14,.91) node[right,ink] {$\pi/3$};
 \draw[ink!70] (143:1.68)--(-1.98,1.14) node[left,ink] {$B(0,3a)$};
 \draw[ink!75] (-153:1.40)--(-1.98,-.85) node[left,ink] {$5a/2$};
 \draw[sea!85!black] (176:1.12)--(-1.98,.12) node[left] {$2a$};
 \draw[ink!65] (-67:.56)--(-35:1.94) node[right,ink] {$a$};
 \draw[ink!45,densely dotted] (.56,.08)--(5.1,1.02)
                            (.56,-.08)--(5.1,-1.02);
\end{scope}
\begin{scope}[shift={(5.1,0)}]
 \filldraw[ink!75,fill=ink!5] (0,0) circle (1.02);
 \filldraw[sea!85!black,fill=sea!9] (0,0) circle (.51);
 \draw[sea,->,line width=.75pt] (66:.355) arc(66:264:.355);
 \fill[ink] (0,0) circle(1.3pt) node[right,inner sep=1.6pt] {$c$};
 \draw[ink!75] (-35:1.02)--(1.37,-.77) node[right,ink] {$a/10$};
 \draw[sea!85!black] (45:.51)--(1.37,.67) node[right] {$a/20$};
\end{scope}
\end{tikzpicture}
\smallskip
\figcap{three-vortices}{The profile~\eqref{eq:explicit}, with $p=R_{\pi/3}c$.
The dot at $p$ marks the centre of the vortex of radius $a/1000$.
The vortex at $c$ is enlarged on the right.}
\end{plate}

The centres form an equilateral triangle of side $a$. With radii
$5a/2$, $a/10$ and $a/1000$, all three supports lie in $B(0,3a)$.
The smaller disks are disjoint and lie in $B(0,2a)$, where the
largest vortex equals $Jx$. Each field is solenoidal
since $\mathrm{tr}\,J=0$ and the gradient of the radial factor is
orthogonal to $J(x-z)$. At the centres, smoothness follows from
local constancy of the first two factors and dependence on the
squared distance for the third.

In each small disk, $W-Jx$ isolates the local vortex. The vortex at $c$ has a rigid core.
In the disk about $p$ the angular speed decreases strictly with radius.

\subsection{One boundary profile}\label{sec:onewall}
Let $\Gamma$ be any nonempty relatively open subset of $\oo$.
Choose two open arcs $I,O$ whose closures are disjoint and
contained in $\Gamma$, and nonnegative $f,g\in C^\infty(\oo)$
positive precisely on $I,O$, respectively. Normalise by
$\int_I f\dd s=\int_O g\dd s=1$. For the fixed profile
$P=(q,\varphi)$ let $q=g-f$ and $\varphi=f$. The actual traces
$(b_{\mathrm{nor}},b_{\mathrm{curl}})=\alpha P$ give
\be\label{eq:standardP}
   \boxed{P=(g-f,f)},\qquad
 \int_I u(t)\cdot n\dd s=-\alpha(t),\quad
 \int_O u(t)\cdot n\dd s=\alpha(t).
\ee
For $\alpha(t)>0$ the fluid enters through $I$ and leaves through $O$.
The densities $f,g$ distribute the unit flux on the respective arcs.
Both fluxes reverse with $\alpha$ and always sum to zero.
The prescribed vorticity $\alpha(t)f$ vanishes off $I$ for either sign.

On an arc $A$ of length $\ell_A$, measure signed arclength $s$ from its midpoint and set
\[
 b_A(s)=C_A\exp\left(-\frac{4}{1-4s^2/\ell_A^2}\right),
 \quad |s|<\ell_A/2,
\]
with $b_A=0$ off $A$ and $C_A$ chosen so that $\int_A b_A\dd s=1$.
We call $b_A$ the \emph{standard bump} on $A$.
The choice $f=b_I$, $g=b_O$ gives the two traces shown in
\figref{traces}.

\begin{theorem}[One boundary profile]\label{th:single}
Fix $P$ as in~\eqref{eq:standardP}.
Given $\nu,T,\e,\zeta>0$, data
\[
 u_0\in H,\quad F\in L^2((0,T)\times\Omega;\R^2),\quad
 v\in V,
\]
and any family $G$ of functionals as specified above, there exists $\alpha\in C_c^\infty(0,T)$ such that the solution
of~\eqref{eq:ns}--\eqref{eq:wall} with $\eta=0$ and
$(b_{\mathrm{nor}},b_{\mathrm{curl}})=\alpha P$ has $u(T)$ in the domain of $G$ and satisfies
\[
             \|u(T)-v\|_{H^1}<\e,\quad G(u(T))=G(v) .
\]
One may also require
\be\label{eq:smallprimitive}
 \int_0^T\alpha(t)\dd t=0,\quad
 \sup_{0\le t\le T}\left|\int_0^t\alpha(s)\dd s\right|<\zeta .
\ee
\end{theorem}

To see why Theorem~\ref{main} applies here, observe that
$ff'=(f^2/2)'\not\equiv0$ and a reflection cannot change a
nonnegative, nonzero $f$ into $-f$. The proof via
Corollary~\ref{cor:moment} concludes in Subsection~\ref{sec:target-vorticity}.

The two conditions in~\eqref{eq:smallprimitive} make the net volume
through each arc zero at $T$ and small at every intermediate time.
They place no pointwise bound on the flux.

\begin{plate}
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,inner sep=2pt,line join=round]
\def\arcbump{%
  (-1.000000,0.000000)(-0.983871,0.000000)(-0.967742,0.000000)(-0.951613,0.000000)(-0.935484,0.000000)
  (-0.919355,0.000000)(-0.903226,0.000000)(-0.887097,0.000000)(-0.870968,0.000003)(-0.854839,0.000019)
  (-0.838710,0.000076)(-0.822581,0.000232)(-0.806452,0.000587)(-0.790323,0.001287)(-0.774194,0.002518)
  (-0.759836,0.004236)(-0.758065,0.004497)(-0.741935,0.007460)(-0.725806,0.011644)(-0.709677,0.017271)
  (-0.693548,0.024544)(-0.677419,0.033631)(-0.661290,0.044661)(-0.645161,0.057726)(-0.629032,0.072874)
  (-0.612903,0.090115)(-0.596774,0.109424)(-0.580645,0.130741)(-0.564516,0.153978)(-0.548387,0.179024)
  (-0.532258,0.205743)(-0.516129,0.233989)(-0.500000,0.263597)(-0.483871,0.294397)(-0.467742,0.326210)
  (-0.451613,0.358855)(-0.435484,0.392148)(-0.419355,0.425907)(-0.403226,0.459949)(-0.387097,0.494100)
  (-0.370968,0.528184)(-0.354839,0.562035)(-0.338710,0.595493)(-0.322581,0.628401)(-0.306452,0.660614)
  (-0.290323,0.691991)(-0.274194,0.722400)(-0.258065,0.751717)(-0.241935,0.779824)(-0.225806,0.806612)
  (-0.209677,0.831981)(-0.193548,0.855837)(-0.177419,0.878093)(-0.161290,0.898672)(-0.145161,0.917501)
  (-0.129032,0.934518)(-0.112903,0.949664)(-0.096774,0.962891)(-0.080645,0.974155)(-0.064516,0.983420)
  (-0.048387,0.990657)(-0.032258,0.995842)(-0.016129,0.998960)(0.000000,1.000000)(0.016129,0.998960)
  (0.032258,0.995842)(0.048387,0.990657)(0.064516,0.983420)(0.080645,0.974155)(0.096774,0.962891)
  (0.112903,0.949664)(0.129032,0.934518)(0.145161,0.917501)(0.161290,0.898672)(0.177419,0.878093)
  (0.193548,0.855837)(0.209677,0.831981)(0.225806,0.806612)(0.241935,0.779824)(0.258065,0.751717)
  (0.274194,0.722400)(0.290323,0.691991)(0.306452,0.660614)(0.322581,0.628401)(0.338710,0.595493)
  (0.354839,0.562035)(0.370968,0.528184)(0.387097,0.494100)(0.403226,0.459949)(0.419355,0.425907)
  (0.435484,0.392148)(0.451613,0.358855)(0.467742,0.326210)(0.483871,0.294397)(0.500000,0.263597)
  (0.516129,0.233989)(0.532258,0.205743)(0.548387,0.179024)(0.564516,0.153978)(0.580645,0.130741)
  (0.596774,0.109424)(0.612903,0.090115)(0.629032,0.072874)(0.645161,0.057726)(0.661290,0.044661)
  (0.677419,0.033631)(0.693548,0.024544)(0.709677,0.017271)(0.725806,0.011644)(0.741935,0.007460)
  (0.758065,0.004497)(0.759836,0.004236)(0.774194,0.002518)(0.790323,0.001287)(0.806452,0.000587)
  (0.822581,0.000232)(0.838710,0.000076)(0.854839,0.000019)(0.870968,0.000003)(0.887097,0.000000)
  (0.903226,0.000000)(0.919355,0.000000)(0.935484,0.000000)(0.951613,0.000000)(0.967742,0.000000)
  (0.983871,0.000000)(1.000000,0.000000)}
\node[align=right,anchor=east] at (-.12,0) {Normal\\velocity $b_{\mathrm{nor}}$};
\node[align=right,anchor=east] at (-.12,-1.82) {Vorticity\\$b_{\mathrm{curl}}$};
\foreach \shiftx/\sgn/\headtext/\leftq/\rightq/\leftv in {
 0/1/{\alpha(t)=1}/{-f}/{g}/{f},
 7.08/-1/{\alpha(t)=-1}/{f}/{-g}/{-f}}{
 \begin{scope}[xshift=\shiftx cm]
  \node[font=\small\bfseries] at (3.29,1.85) {$\headtext$};
  \foreach \a/\b/\c/\name/\tone in {.38/3.68/2.03/I/sea,4.06/6.26/5.16/O/rust}{
    \fill[\tone!5] (\a,-2.57) rectangle (\b,1.02);
    \draw[\tone!65,semithick] (\a,1.02)--(\a,1.14)--(\b,1.14)--(\b,1.02);
    \node[\tone,above] at (\c,1.14) {$\name$};}
  \foreach \y in {0,-1.82}{
    \draw[ink!52] (.06,\y)--(6.58,\y);
    \draw[ink!75,thick] (.06,\y)--(.38,\y) (3.68,\y)--(4.06,\y) (6.26,\y)--(6.58,\y);}
  \foreach \x/\y/\rx/\ry/\tone in {2.03/0/1.65/{-.60*\sgn}/sea,5.16/0/1.10/{.90*\sgn}/rust,2.03/-1.82/1.65/{.60*\sgn}/sea}{
   \begin{scope}[shift={(\x,\y)},xscale=\rx,yscale=\ry]
    \fill[\tone!18] plot coordinates {\arcbump}--cycle;
    \draw[\tone,line width=.95pt] plot coordinates {\arcbump};
   \end{scope}}
  \draw[rust,line width=.95pt] (4.06,-1.82)--(6.26,-1.82);
  \node[sea] at (.98,-.51*\sgn) {$\leftq$};
  \node[rust] at (5.96,.54*\sgn) {$\rightq$};
  \node[sea] at (.98,-1.82+.51*\sgn) {$\leftv$};
  \node[rust] at (5.16,-1.47) {$0$};
 \end{scope}}
\draw[ink!24] (6.83,-2.57)--(6.83,1.71);
\end{tikzpicture}
\figcap{traces}{Boundary traces for the standard bumps with
$\ell_I/\ell_O=3/2$. The narrower bump is taller by a factor of $3/2$,
so the signed areas in each top panel cancel. On $I$ the prescribed
vorticity equals $-b_{\mathrm{nor}}$ even when $I$ becomes the outflow arc.
On $O$ it remains zero.}
\end{plate}

\subsection{Interior control on the torus}\label{sec:periodic}
The interior construction works in a flat chart of $\T^2$.
Given any nonempty open set $\omega\subset\T^2$, take
$\overline B(0,3a)\subset\omega$ in such a chart and
define $W$ by~\eqref{eq:explicit}. Localisation now imposes
a restriction. Every solenoidal field $U$ supported in this
disk has zero mean, since $U_i=\Div(x_iU)$ in the chart and
$x_iU$ extends by zero to the torus. Integration therefore
gives $\int_{\T^2}U_i\dd x=0$ for $i=1,2$.
For a periodic velocity $u$, write
$\bar u=(2\pi)^{-2}\int_{\T^2}u\dd x$.
On $\T^2$, for integers $r\ge0$, put
\[
 V^r=\{u\in H^r(\T^2;\R^2):\Div u=0\},\quad
 V^r_0=\{u\in V^r:\bar u=0\}.
\]
Integrating~\eqref{eq:ns} over a period cell eliminates
$\Delta u$, $\nabla p$ and $(u\cdot\nabla)u=\Div(u\ot u)$
by periodicity. Since $\bar W=0$ as well,
$\frac{\dd}{\dd t}\bar u(t)=\bar F(t)$. Thus $\bar u(t)=M(t)$
and the target mean is prescribed by
\be\label{p:mean}
           M(t)=\bar u_0+\int_0^t\bar F(s)\dd s,\quad \bar v=M(T).
\ee

\begin{theorem}[Periodic control]\label{th:periodic}
Fix $W$ as in~\eqref{eq:explicit} in the flat chart above.
For each integer $r\ge0$, put $m=\max\{1,r\}$.
Given $\nu,T,\e>0$, data
\[
 u_0\in V^0,\quad F\in L^2(0,T;H^{m-1}(\T^2;\R^2)),\quad
 v\in V^r,\quad \bar v=M(T),
\]
and any family $G$ of functionals as above, there exists $\alpha\in C_c^\infty(0,T)$ such that the solution
of~\eqref{eq:ns} with $\eta=\alpha W$ has $u(T)$ in the domain
of $G$ and satisfies
\be\label{eq:torusgoal}
             \|u(T)-v\|_{H^r}<\e,\quad G(u(T))=G(v) .
\ee
\end{theorem}

\step{Linear functionals of the terminal velocity}
In each theorem we may replace~$G(u(T))=G(v)$ by~$Lu(T)=Lv$
for \emph{any} continuous linear map~$L$ from the terminal velocity
space to~$\R^k$. Put~$Y=V$ in a bounded domain and~$Y=V^r_0$ on
the torus. Since~$u(T)-v\in Y$, only the range~$E=L(Y)$ matters.
If~$E\ne\{0\}$, identify it with~$\R^{\dim E}$ and take
\[
 G_L(v+y)=Ly,\qquad y\in Y.
\]
On the torus extend this map to $V^r$ by
$G_L(w)=L\big((w-v)-\overline{w-v}\big)$.
Then~$DG_L(v)Y=E$ and~$G_L(u(T))=G_L(v)$ is equivalent
to~$Lu(T)=Lv$. If~$E=\{0\}$, equality is automatic and we
obtain approximation by applying the theorem to a continuous
linear functional nonzero on~$Y$. All support and flux
conclusions remain unchanged.

In \figref{torus-mean}, $\widehat W(\ell)$ denotes the Fourier
coefficient at $\ell\in\Z^2$. One scalar $\alpha(t)$ multiplies
the entire array. The nonlinear term couples the modes but has
zero mean. Theorem~\ref{th:periodic} gives approximation throughout
$M(T)+V^r_0$. To match finitely many Fourier coefficients of $v$
exactly, take $L$ to record their real and imaginary parts.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,inner sep=1.4pt,>=Stealth]
\begin{scope}
\node at (0,2.12) {Equal fluxes};
\fill[ink!5] (-1.29,-1.54) rectangle (.19,1.54);
\draw[ink!60] (-1.54,-1.54) rectangle (1.54,1.54);
\filldraw[sea!10,draw=sea!65] (.19,0) circle (1.08);
\draw[rust,densely dashed,line width=.82pt] (-1.29,-1.54)--(-1.29,1.54);
\draw[ink,line width=.76pt] (.19,-1.54)--(.19,1.54);
\foreach \y in {-1.54,1.54}
  \draw[ink,->] (-.79,\y)--(-.28,\y);
\foreach \r/\h in {.25/.25,.51/.43,.77/.31}{
 \draw[sea,thick,->] (.19+\h,\r)--(.19-\h,\r);
 \draw[sea,thick,->] (.19-\h,-\r)--(.19+\h,-\r);}
\node at (.87,.07) {$W$};
\node[rust] at (-1.29,1.76) {$0$};
\node at (.19,1.76) {$0$};
\node at (0,-1.98) {$\bar W=0$};
\end{scope}
\begin{scope}[shift={(5.03,0)}]
\node at (0,2.12) {One scalar input};
\begin{scope}[x=.447cm,y=.447cm]
\draw[ink!14,very thin,step=.447cm] (-3,-3) grid (3,3);
\draw[ink!50,->] (-3.64,0)--(3.84,0) node[right,text=ink] {$\ell_1$};
\draw[ink!50,->] (0,-3.64)--(0,3.83) node[right,text=ink] {$\ell_2$};
\fill[sea] (-3,-3) circle[radius=1.53230pt]; 
\fill[sea] (-3,-2) circle[radius=0.98456pt]; 
\fill[sea] (-3,-1) circle[radius=1.98667pt]; 
\fill[sea] (-3,0) circle[radius=2.12195pt]; 
\fill[sea] (-3,1) circle[radius=1.98667pt]; 
\fill[sea] (-3,2) circle[radius=0.98456pt]; 
\fill[sea] (-3,3) circle[radius=1.53230pt]; 
\fill[sea] (-2,-3) circle[radius=0.98452pt]; 
\fill[sea] (-2,-2) circle[radius=2.13003pt]; 
\fill[sea] (-2,-1) circle[radius=0.81812pt]; 
\fill[sea] (-2,0) circle[radius=2.16874pt]; 
\fill[sea] (-2,1) circle[radius=0.81812pt]; 
\fill[sea] (-2,2) circle[radius=2.13003pt]; 
\fill[sea] (-2,3) circle[radius=0.98452pt]; 
\fill[sea] (-1,-3) circle[radius=1.98663pt]; 
\fill[sea] (-1,-2) circle[radius=0.81817pt]; 
\fill[sea] (-1,-1) circle[radius=3.85903pt]; 
\fill[sea] (-1,0) circle[radius=4.20000pt]; 
\fill[sea] (-1,1) circle[radius=3.85903pt]; 
\fill[sea] (-1,2) circle[radius=0.81817pt]; 
\fill[sea] (-1,3) circle[radius=1.98663pt]; 
\fill[sea] (0,-3) circle[radius=2.12190pt]; 
\fill[sea] (0,-2) circle[radius=2.16876pt]; 
\fill[sea] (0,-1) circle[radius=4.20000pt]; 
\fill[sea] (0,1) circle[radius=4.20000pt]; 
\fill[sea] (0,2) circle[radius=2.16876pt]; 
\fill[sea] (0,3) circle[radius=2.12190pt]; 
\fill[sea] (1,-3) circle[radius=1.98663pt]; 
\fill[sea] (1,-2) circle[radius=0.81817pt]; 
\fill[sea] (1,-1) circle[radius=3.85903pt]; 
\fill[sea] (1,0) circle[radius=4.20000pt]; 
\fill[sea] (1,1) circle[radius=3.85903pt]; 
\fill[sea] (1,2) circle[radius=0.81817pt]; 
\fill[sea] (1,3) circle[radius=1.98663pt]; 
\fill[sea] (2,-3) circle[radius=0.98452pt]; 
\fill[sea] (2,-2) circle[radius=2.13003pt]; 
\fill[sea] (2,-1) circle[radius=0.81812pt]; 
\fill[sea] (2,0) circle[radius=2.16874pt]; 
\fill[sea] (2,1) circle[radius=0.81812pt]; 
\fill[sea] (2,2) circle[radius=2.13003pt]; 
\fill[sea] (2,3) circle[radius=0.98452pt]; 
\fill[sea] (3,-3) circle[radius=1.53230pt]; 
\fill[sea] (3,-2) circle[radius=0.98456pt]; 
\fill[sea] (3,-1) circle[radius=1.98667pt]; 
\fill[sea] (3,0) circle[radius=2.12195pt]; 
\fill[sea] (3,1) circle[radius=1.98667pt]; 
\fill[sea] (3,2) circle[radius=0.98456pt]; 
\fill[sea] (3,3) circle[radius=1.53230pt]; 
\draw[rust,line width=.85pt,fill=white] (0,0) circle[radius=3.25pt];
\end{scope}
\node at (0,-1.98) {$\widehat\eta(t,\ell)=\alpha(t)\widehat W(\ell)$};
\end{scope}
\begin{scope}[shift={(10.53,0)}]
\node at (0,2.12) {At time $T$};
\draw[ink!65,->] (-1.92,-1.29)--(-1.92,1.54) node[above,text=ink] {Mean};
\draw[ink!65,->] (-1.92,-1.29)--(2.26,-1.29);
\draw[ink!42,densely dashed] (-1.92,1.04)--(2.16,1.04)
                         (-1.92,-.73)--(2.16,-.73);
\draw[sea,line width=1pt] (-1.92,.16)--(2.16,.16);
\node[sea,above=3pt] at (-.89,.16) {$M(T)+V^r_0$};
\fill[ink] (.42,.16) circle (1.85pt) node[below=3pt] {$u(T)$};
\fill[sea] (.98,.16) circle (1.85pt) node[above=2pt] {$v$};
\draw[rust,thick] (.89,.95)--(1.07,1.13) (.89,1.13)--(1.07,.95);
\node[rust,above=2pt] at (.98,1.16) {Excluded};
\node at (.14,-1.98) {Mean-free variations};
\end{scope}
\end{tikzpicture}
\figcap{torus-mean}{By incompressibility, parallel cuts have equal flux.
A cut outside the support gives zero, in either direction.
In the middle, dot areas are proportional to $|\widehat W(\ell)|$
for $a=1$ and $|\ell_1|,|\ell_2|\le3$ (numerical quadrature).
The open circle marks $\widehat W(0)=0$, so only $\bar F$ can change
the mean. The outer panels are schematic. The vertical axis on the right
shows one component of the mean.}
\end{figure}

For $F=0$, $r=1$ and an $L^2$-orthonormal basis $e_1,\ldots,e_k$
of the prescribed subspace of $V^1$, take the linear functionals
$L_i(w)=(w,e_i)_{L^2}$, $1\le i\le k$. Thus Theorem~\ref{th:periodic}
treats the two-dimensional case of~\cite[Problem~VII]{Ag} at the
prescribed mean. See Subsection~\ref{pr:relatedplanar} for the
comparison with~\cite{An,BDP}.

\step{Solutions}
On $\T^2$ we use the solution in
$C([0,T];V^0)\cap L^2(0,T;V^1)$. In $\Omega$, the controls
vanish near the initial time. We can therefore start with
the weak velocity equation~\eqref{eq:weak}, testing against
divergence-free fields tangent to the wall. By the time the
control acts the vorticity is square integrable. We then
evolve it with the prescribed boundary value and recover the
velocity from its curl and normal component, as detailed
in~\eqref{eq:reconstruct} and~\eqref{eq:vort}. More precisely,
$u\in C([0,T];L^2)\cap L^2(0,T;H^1)$ and
$\vartheta\in C([b,T];L^2)\cap L^2(b,T;H^1)$ for every $0<b<T$,
with the prescribed traces almost everywhere in time.
In~\eqref{eq:reconstruct} the gradient of a harmonic potential
accounts for the entire normal trace, so $u(t)\in H$ precisely
when $b_{\mathrm{nor}}(t)=0$. Existence, uniqueness and regularity are
proved in Subsection~\ref{sec:well}.

\step{Controls supported near the terminal time}
In all three theorems we may prescribe any final interval
of positive length for the support of the control. Indeed,
with the control set to zero, the evolution under $F$ alone
gives an admissible initial velocity at the start of that
interval (Lemma~\ref{lem:free}\textup{(i), (ii)}). Apply the
result there with the restricted force and extend the control
by zero. This extension is smooth since the control vanishes
near the ends of the interval.

\subsection{The two proofs}\label{sec:graphs}
Both constructions in \figref{finish} give continuous families
of approximations in the terminal norm. For interior control,
Section~\ref{sec:domain} gives~$L^2$ approximation at~$b<T$.
Proposition~\ref{prop:write} uses free evolution on~$[b,T]$ to
recover the required regularity. For boundary control,
Proposition~\ref{open:full} already includes a final free interval
and gives approximation in~$V$ at~$T$. Once the data are fixed,
the same Brouwer argument at the end of Proposition~\ref{prop:write}
gives exact matching of the functional values in both cases.

\step{Interior control}
Sections~\ref{sec:interior} and~\ref{sec:examples} use rotations,
translations and interactions of vortices to generate velocity
increments in one disk. Section~\ref{sec:domain} extends the
construction by transport and identifies the possible obstruction
from angular momentum on a disk. Viscous evolution supplies the
missing direction when it occurs. Subsections~\ref{sec:scales}
and~\ref{sec:fourier} treat other profiles.

\step{Boundary control}
Sections~\ref{sec:start}--\ref{pc:rigid} determine when we can
reproduce the effect of independent vorticity inputs on a subarc.
Sections~\ref{sec:mixsigned} and~\ref{sec:mixclose} use these inputs
first to dissipate the old vorticity and then to supply the new one.
At each averaging step we approximate the velocity in $L^2$. Free
evolution then restores $L^2$ accuracy for the vorticity.

Appendix~\ref{app:technical} gives the evolution estimates in
Subsection~\ref{sec:well}, the response to boundary data in
Subsections~\ref{sec:theory} and~\ref{diag:section}, and the
short-pulse estimates for Part~\ref{part:single} in
Subsections~\ref{sec:cell}--\ref{sec:localizer}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=-1cm,
 cell/.style={align=center,font=\small,inner sep=3pt,text=ink,
 text width=6.64cm,minimum height=1.23cm,draw=ink!55,fill=ink!2},
 joint/.style={cell,text width=11.2cm,draw=sea!73,fill=sea!4},
 arr/.style={draw=ink!85,line width=.6pt,-{Stealth[length=1.9mm]}}]
\node[font=\small\bfseries,text=ink] at (-3.67,0) {One interior profile};
\node[font=\small\bfseries,text=ink] at (3.67,0) {One boundary profile};
\node[cell] (a) at (-3.67,.99) {Rotations give differences\\between translates.\\[-1pt]{\small Proposition~\ref{prop:return}, Theorem~\ref{cor:disks}}};
\node[cell] (b) at (3.67,.99) {Pulses, reversals and cuts give\\signed inputs on a subarc.\\[-1pt]{\small \S\S\,\ref{sec:start}--\ref{pc:rigid} and \S\S\,\ref{sec:cell}--\ref{sec:localizer}}};
\node[cell] (c) at (-3.67,2.77) {Local interactions leave at most\\four vorticity moments.\\[-1pt]{\small Lemmas~\ref{lem:mixed-translates} and~\ref{lem:mom}}};
\node[cell] (d) at (3.67,2.77) {Averaging and diffusion remove\\the incoming vorticity.\\[-1pt]{\small Lemmas~\ref{hamlemma}, \ref{averaging} and~\ref{reset}}};
\node[cell] (g) at (-3.67,4.55) {Transport propagates the bound.\\Viscosity adjusts angular momentum.\\[-1pt]{\small Subsections~\ref{sec:quotient} and~\ref{sec:disk-moment}}};
\node[cell] (h) at (3.67,4.55) {Pulses of different ages supply\\the target coordinates.\\[-1pt]{\small Proposition~\ref{open:full}}};
\node[cell] (i) at (-3.67,6.33) {$L^2$ approximation at $b<T$ in \S\ref{sec:domain}.\\Free evolution from $b$ to $T$\\in Proposition~\ref{prop:write}.};
\node[cell] (j) at (3.67,6.33) {$V$ approximation at $T$ includes\\the free interval. Extend to compact\\target families in \S\ref{sec:target-vorticity}.};
\node[joint,minimum height=1.16cm] (e) at (0,8.10) {\textbf{Continuous approximation in the terminal norm}\\For fixed data, Brouwer's theorem gives $G(u(T))=G(v)$.};
\draw[arr] (a)--(c);\draw[arr] (b)--(d);
\draw[arr] (c)--(g);\draw[arr] (d)--(h);
\draw[arr] (g)--(i);\draw[arr] (h)--(j);
\draw[arr] (i)--(i |- e.north);\draw[arr] (j)--(j |- e.north);
\end{tikzpicture}\par\medskip
\figcap{finish}{The proofs of Theorems~\ref{cor:one},
\ref{th:single} and~\ref{th:periodic}. Both routes use the last step of
Proposition~\ref{prop:write} to match the prescribed functional values exactly.}
\end{figure}

\step{Localising the boundary input}
For the general boundary criterion (Theorem~\ref{main}), take a
smooth vorticity profile~$\varphi$ supported on~$\overline I$
with~$\varphi f'\not\equiv0$. The fixed profile is now
$P=(g-f,\varphi)$ and the traces in~\eqref{eq:wall} are
$(b_{\mathrm{nor}},b_{\mathrm{curl}})=\alpha P$.

At a positive regular value~$\sigma$ of~$f$, all
points~$a_1,\ldots,a_m$ with $f(a_j)=\sigma$ have the same normal
velocity~$-\alpha(t)\sigma$. As~$\sigma$ varies in a small interval,
each point traces a separate arc, called a branch. An oscillation in
the variable~$f$ occupies a shorter arc where~$|f'|$ is larger. We
therefore compare the branches in coordinates given by~$f$ and
inward distance scaled by~$|f'|$. On the scale of one oscillation
the leading velocity fields then have a common form multiplied by
\[
          w_j=(\varphi f'|f'|)(a_j).
\]
One scale factor comes from differentiating the stream function, the
other from expressing the velocity in the new coordinates. The sign
of~$f'$ records the orientation.

We exploit the differences between these factors to move
a small region of fluid near one branch farther into the
domain. A brief outward flow through $I$, which we call a
\emph{cut}, can then remove vorticity still close to the wall
while retaining vorticity carried farther inside.
\begin{enumerate}
\item If one nonzero $w_j$ differs from all the others,
as in~\eqref{weights}, a single cut suffices. Indeed, by
composing small motions and their inverses we approximate
the flows of Lie brackets of the corresponding velocity
fields. In the rescaled model a bracket of
length $\ell$ introduces a factor $w_j^\ell$, so polynomial
interpolation selects the desired branch using lengths
from two to at most $m+1$. For $f=b_I$ and $\varphi=f$,
the two points of $I$ where $f=\sigma$ are symmetric
about the midpoint in arclength. The slopes, and hence the
weights, are opposite. Their squares agree and their cubes
have opposite signs, so lengths two and three suffice.
Here the preliminary cut and the additional tests described
below are unnecessary, as is Section~\ref{pc:rigid}.
We still need to check that the fluid we wish to retain
stays inside the domain and to adjust the amount of
vorticity retained (Subsection~\ref{sec:calibration}).
\item Even for $\varphi=f$, several branches can have the same
nonzero weight. We may then need two cuts and further tests
of how the fluid moves near each branch
(Lemma~\ref{pc:packet}). If $\varphi$ has one sign, equality
of nonzero weights forces the slopes to have the same sign.
In this case the maximum principle rules out branches that
remain indistinguishable under all the tests. We need
Section~\ref{pc:rigid} only up to this argument in
Lemma~\ref{rigidity:arcs}.
\item For sign-changing~$\varphi$, even branches with opposite
orientations can have equal weights. If local saturation fails,
Section~\ref{pc:rigid} uses a minimal family of branches that remain
indistinguishable to obtain a reflection of the domain
preserving~$g-f$ and reversing~$\varphi$.
\end{enumerate}
Once independent vorticity inputs on a subarc are available
in the sense described above, the steering argument in
Sections~\ref{sec:mixsigned} and~\ref{sec:mixclose} is the same
in all three cases.

\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}

\section{Exact control of functionals}\label{sec:prelim}

Write $S_{t,s}$ for the evolution from $s$ to $t$ with force
$F$ and zero controls. In the bounded domain the two free
intervals in \figref{intervals} serve different purposes.
During the first, $[0,a]$, the initial velocity acquires
square-integrable curl. During the last, $[b,T]$, we can turn
an approximation in $L^2$ into one in $H^1$. Indeed, if the
control vanishes from $b$ onwards, then
\[
 \|u(T)-v\|_{H^1}
 \le \|S_{T,b}u(b)-S_{T,b}v\|_{H^1}+\|S_{T,b}v-v\|_{H^1}.
\]
We first make the second term small by taking $b$ close to $T$. Once $b$
is fixed, continuity of $S_{T,b}\colon H\to V$ makes the
first term small provided $u(b)$ is close enough to $v$ in
$L^2$. The required accuracy can depend on $b$. To prescribe
the values of finitely many functionals exactly, we shall
carry out this approximation simultaneously for a family of
targets near $v$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,inner sep=2pt]
 \draw[sea,line width=1.1pt] (0,0)--(3.45,0) (9.35,0)--(14,0);
 \draw[rust,line width=1.1pt] (3.45,0)--(9.35,0);
 \foreach \x/\t in {0/0,3.45/a,9.35/b,14/T}{
   \fill[ink] (\x,0) circle(1.65pt) node[above=2pt] {$\t$};}
 \node[sea] at (1.72,-.36) {Initial smoothing};
 \node[rust] at (6.40,-.36) {Control to $L^2$ accuracy $\gamma$};
 \node[sea] at (11.68,-.36) {Final smoothing};
 \draw[ink!45,densely dashed] (3.45,.47)--(3.45,1.23) (9.35,.47)--(9.35,1.23);
 \node[ink] at (1.72,.92) {Order of choices};
 \node[sea] (when) at (11.68,.92) {First fix $b$ near $T$};
 \node[rust] (how) at (6.40,.92) {Then choose $\gamma$};
 \draw[ink,thick,->] ([xshift=-3pt]when.west)--([xshift=3pt]how.east);
\end{tikzpicture}
\figcap{intervals}{Time runs to the right. The first free interval gives
$\vartheta(a)\in L^2$. To obtain the required accuracy in $H^1$ or $H^r$
at $T$, work backwards. The tolerance $\gamma$ at $b$ depends on the
positive smoothing time $T-b$. Interval lengths are schematic.}
\end{figure}

\subsection{Velocity and vorticity}\label{sec:reconstruct}

We shall often prescribe a change in vorticity and need to
know the resulting change in velocity. First keep the normal
component fixed. For $w\in L^2(\Omega)$ put $Kw=J\nabla\dD w$,
where $\Delta\dD w=w$ with zero Dirichlet data. Then
$\curl Kw=w$ and $Kw\cdot n=-\partial_\tau\dD w=0$,
where $\tau=Jn$.
To prescribe a normal component $b_{\mathrm{nor}}$ of integral zero without
changing the curl, we add the potential flow
\be\label{eq:harmonic}
 X(b_{\mathrm{nor}})=\nabla H_{b_{\mathrm{nor}}},\quad
 \Delta H_{b_{\mathrm{nor}}}=0,\quad \partial_n H_{b_{\mathrm{nor}}}=b_{\mathrm{nor}},\quad \int_\Omega H_{b_{\mathrm{nor}}}\dd x=0 .
\ee
On $\T^2$, the vorticity determines the velocity up to a constant
vector, its spatial mean. For controls of zero mean, this vector
is $M(t)$ given by~\eqref{p:mean}. We put $K=J\nabla\Delta^{-1}$
on the torus, with $\Delta^{-1}$ zero on constants, and denote
by $L^2_0$ the space of functions of integral zero.

\begin{lemma}[Reconstruction of the velocity]\label{lem:reconstruction}
For a solenoidal $H^1$ field with the prescribed normal component
or mean, we have
\be\label{eq:reconstruct}
 u=\begin{cases}
 K\vartheta &\text{for interior control in }\Omega,\\
 X(b_{\mathrm{nor}})+K\vartheta &\text{for boundary control in }\Omega,\\
 M(t)+K\vartheta &\text{for interior control on }\T^2 .
 \end{cases}
\ee
In $\Omega$, $K\colon L^2(\Omega)\to V$ is an isomorphism with
inverse $\curl$, and $K\co(\Omega)$ is dense in $V$.
On $\T^2$, $K\colon L^2_0(\T^2)\to V^1_0$ is an isomorphism
with the same inverse.
\end{lemma}

For the proof see Subsection~\ref{sec:well}. The distinction
between localising vorticity and localising velocity matters
here. Solving the Dirichlet problem involves the whole domain,
so even for $w\in\co(\Omega)$ the velocity $Kw$ may be
nonzero up to the wall.

We write $(\cdot,\cdot)$ for the $L^2$ scalar product and
$\|\cdot\|_p$ for the $L^p$ norm.

\subsection{Solutions and regularisation}\label{sec:free}

To eliminate the pressure in~\eqref{eq:ns}, take the curl and use
\be\label{eq:convective}
       (u\cdot\nabla)u-\nabla(|u|^2/2)=(\partial_1u_2-\partial_2u_1)(-u_2,u_1)=\vartheta Ju .
\ee
Since $\curl(\vartheta Ju)=\Div(\vartheta u)$, it follows that
\be\label{eq:vort}
 \partial_t\vartheta+u\cdot\nabla\vartheta-\nu\Delta\vartheta
            =\curl(F+\eta),\quad \vartheta|_{\oo}=b_{\mathrm{curl}} .
\ee
Together with~\eqref{eq:reconstruct} this gives an equation
for the vorticity alone. In $\Omega$ the Dirichlet condition
holds on the entire wall, including the outflow. On $\T^2$
we omit it. We interpret the transport term as $\Div(\vartheta u)$
in distributions. The identity~\eqref{eq:convective} extends
to $u\in H^1$ by local mollification. Indeed, both the
mollified velocity and its first derivatives converge locally
in $L^2$ to their respective limits, so the products converge
locally in $L^1$ by Cauchy--Schwarz.

For $u_0\in H$ the initial curl need not be square integrable.
We therefore solve the weak velocity equation~\eqref{eq:weak}
up to a time $s>0$ before the controls act and
start~\eqref{eq:vort} with $\vartheta(s)=\curl S_{s,0}u_0\in L^2$.
Uniqueness on the common free interval makes the solution
independent of $s$ (\S\,\ref{app:bounded}). We collect the
continuity properties we shall need, distinguishing smoothing
over a fixed positive time from continuity as the time
interval shrinks.

\begin{lemma}[Regularisation and continuity]\label{lem:reduction}
Let the data be as in Section~\ref{sec:intro}.
\begin{enumerate}
\item[\textup{(i)}] For $t>s$, $S_{t,s}$ is continuous from $H$
to $V$ in $\Omega$ and from $V^0$ to $V^m$ on $\T^2$,
where $m=\max\{1,r\}$.
\item[\textup{(ii)}] The map $(t,s,z)\mapsto S_{t,s}z$ is continuous
up to $t=s$ in $H$ and in $V$ and, on the torus, in
$V^0,V^1$ and $V^r$. Thus $S_{T,b}z\to z$ as $b\to T$, uniformly
on compact subsets of these spaces.
\item[\textup{(iii)}] For smooth controls supported in a fixed
interval $[a,b]\subset(0,T)$, $u(b)$ depends continuously in
$L^2$ on the controls in $C^\infty$.
\end{enumerate}
\end{lemma}
These assertions follow from Lemmas~\ref{lem:free}
and~\ref{lem:controlled} in Subsection~\ref{sec:well}.
For \textup{(iii)}, the initial velocity for the controlled
evolution is the same for all the controls, namely $S_{a,0}u_0$,
and its curl is square integrable by \textup{(i)}.

\step{Why a positive delay matters for circulation}
On the unit disk let $v(x)=Jx$ and $v_n(x)=\chi_n(|x|)Jx$,
where $0\le\chi_n\le1$ is smooth, equal to one for $r\le1-2/n$
and zero for $r\ge1-1/n$, $n\ge3$. Both velocities are
solenoidal. They differ only in the outer annulus, where
$|v_n-v|\le1$. On the boundary $v_n$ vanishes whereas
$v$ is the unit tangent. Stokes' theorem and the area of
the annulus therefore give
\[
 \int_\Omega\curl v_n=0,\quad \int_\Omega\curl v=2\pi,\quad
 \|v_n-v\|_2^2\le\pi\big(1-(1-2/n)^2\big)\longrightarrow0 .
\]
Circulation, though a continuous linear functional on $V$,
is thus uncontrolled by the $L^2$ error. Now choose $b<T$
so close to $T$ that $S_{T,b}v$ is close to $v$ in $V$.
For this \emph{fixed} $b$, Lemma~\ref{lem:reduction} gives
$S_{T,b}v_n\to S_{T,b}v$ in $V$. Consequently the circulations
at time $T$ converge as well.

\subsection{A common endpoint argument}\label{sec:joint}
Convergence of the values of a functional still leaves open
the possibility that they all approach the prescribed value
from the same side. For a single linear functional $0\ne L\in V'$
we avoid this difficulty by approximating a segment crossing
the hyperplane $LU=Lv$ (\figref{project}). Take a unit normal
$e\perp\ker L$ with $Le=\|L\|_{V'}$ and put $\rho=\e/2$.
Suppose we can choose attainable terminal velocities $U(y)$
continuously in $y$ so as to approximate $v+ye$ within
$\rho$ in $V$ for $|y|\le\rho$. The normalised error then
satisfies
\[
 \Phi(y)=\frac{LU(y)-Lv}{Le},\quad
 |\Phi(y)-y|\le\|U(y)-v-ye\|_{H^1}<\rho .
\]
In particular $\Phi(-\rho)<0<\Phi(\rho)$. At a zero $y_*$
of $\Phi$ we have $LU(y_*)=Lv$ and, by the triangle inequality,
$\|U(y_*)-v\|_{H^1}<\rho+|y_*|\le2\rho=\e$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,inner sep=2pt]
 \node[font=\small\bfseries] at (0,2.34) {Endpoint error balls};
 \node[font=\small\bfseries] at (7.75,2.34) {A continuous choice};
 \begin{scope}[scale=1.48]
    \fill[rust!10] (-1,0) circle(1);
    \fill[sea!12] (1,0) circle(1);
    \draw[rust,densely dashed] (-1,0) circle(1);
    \draw[sea,densely dashed] (1,0) circle(1);
    \draw[ink!70] (-2.18,0)--(2.18,0);
    \draw[ink,thick] (0,-1.1)--(0,1.02) node[above] {$LU=Lv$};
    \fill[ink] (0,0) circle(1.45pt) node[below right,inner sep=3pt] {$v$};
    \foreach \i in {-1,1}{
     \fill[ink] (\i,0) circle(1.4pt);
     \draw[ink!80,->] (\i,0)--(\i*1.6,\i*.8) node[midway,above left] {$\rho$};}
    \node at (-1,.25) {$v-\rho e$};
    \node at (1,-.25) {$v+\rho e$};
    \fill[rust] (-.80,-.36) circle(1.9pt) node[below] {$U(-\rho)$};
    \fill[sea] (.80,.32) circle(1.9pt) node[above left,inner sep=1.6pt] {$U(\rho)$};
    \node[rust] at (-1.08,-1.24) {$\Phi(-\rho)<0$};
    \node[sea] at (1.08,-1.24) {$\Phi(\rho)>0$};
 \end{scope}
 \begin{scope}[shift={(7.75,0)},scale=.92]
    \fill[ink!4] (0,0) circle(2);
    \draw[ink!55,densely dashed] (0,0) circle(2);
    \draw[ink!70] (-2.6,0)--(2.6,0);
    \draw[ink,thick] (0,-2.17)--(0,2.17); \draw[ink!60] (0,1.52)--(.62,1.52)--(1.02,1.93);
    \node[anchor=west] at (1.05,1.93) {$LU=Lv$};
    \draw[ink,->] (0,0)--(-42:2) node[midway,below left] {$\e$};
    \fill[ink] (0,0) circle(1.45pt) node[below left] {$v$};
    \draw[ink,very thick] (-.8,-.36) .. controls (-.54,.04) and (-.26,.53) .. (0,.53)
        .. controls (.26,.53) and (.55,.23) .. (.80,.32);
    \fill[rust] (-.8,-.36) circle(1.9pt) node[below,inner sep=3pt] {$U(-\rho)$};
    \fill[sea] (.8,.32) circle(1.9pt) node[right] {$U(\rho)$};
    \fill[ink] (0,.53) circle(1.9pt) node[above right=1pt] {$U(y_*)$};
 \end{scope}
\end{tikzpicture}
\figcap{project}{A plane through $v$ containing the direction $e$,
shown at two scales. The open balls of radius $\rho$ about
$v\pm\rho e$ lie on opposite sides of $LU=Lv$ and are tangent to it
at $v$. Thus the endpoints have opposite signs of $\Phi$. The
illustrated path crosses the hyperplane inside the ball of radius
$\e=2\rho$.}
\end{figure}

For several functionals we replace the segment by a
finite-dimensional ball of targets and the intermediate
value theorem by Brouwer's fixed point theorem. The ball
must consist of admissible targets. Write $Y=V$ and $M=0$
in the bounded domain, and $Y=V^r_0$ on the torus, with
$M$ as in~\eqref{p:mean}. In either case the admissible
targets form the affine space $M(T)+Y$, equipped with the
$H^1$ or $H^r$ norm, respectively.

Fix $\nu,T,u_0,F$ and, where applicable, $r$. The argument
works for any fixed finite family of smooth profiles entering
linearly through their time coefficients, provided each boundary
profile has zero flux and each periodic force profile has zero
mean. By test vorticities we mean functions in $\co(\Omega)$
or smooth mean-zero functions on the torus. In the next
proposition $u_w$ denotes the solution for the controls
chosen for the test vorticity $w$.

\begin{prop}[Continuous families of endpoints]\label{prop:write}
Suppose there is a sequence $(b_n)$ in $(0,T)$ increasing to $T$
such that for each $b=b_n$, every $\gamma>0$ and every
compact subset $\mathcal K$ of a finite-dimensional space of
smooth test vorticities one can choose $0<a<b$ and smooth
control coefficients supported in $[a,b]$, depending continuously
on $w\in\mathcal K$ in $C^\infty([0,T])$, such that
\be\label{eq:strongH}
          \sup_{w\in\mathcal K}\|u_w(b)-M(b)-Kw\|_2<\gamma .
\ee
Then every compact family of admissible terminal targets
can be approximated uniformly in the terminal norm by controls
depending continuously on the target, with common compact
support in $(0,T)$. For each individual target $v$, each
integer $k\ge1$ and each family $G=(G_1,\ldots,G_k)$ of $C^1$ functionals
on a neighbourhood of $v$ in the terminal velocity space with
$DG(v)Y=\R^k$, one can also require that $u(T)$ lie in the domain
of $G$ and that $G(u(T))=G(v)$. The range reduction following
Theorem~\ref{th:periodic} covers every finite family of continuous
linear functionals.
\end{prop}
\begin{proof}
\step{A finite family of smooth directions}
Let~$v_y$ range continuously over a compact set in~$M(T)+Y$ and
fix~$\e>0$. The fields~$Kw$ with test vorticity~$w$ are dense
in~$Y$, by Lemma~\ref{lem:reconstruction} in~$\Omega$ and Fourier
truncation on the torus. Choose a finite~$\e/6$-net of the
differences~$v_y-M(T)$ and approximate each point of the net
within~$\e/6$ by such a field. Let~$P$ be the orthogonal projection
in~$Y$ onto the span of these approximating fields. Set
\begin{equation*}
 w_y=\curl P(v_y-M(T)),\qquad z_y(t)=M(t)+Kw_y\,.
\end{equation*}
Reconstruction and best approximation give~$\|z_y(T)-v_y\|_Y<\e/3$.
Taking the curl \emph{after} projection makes~$w_y$ a continuous
family in a finite-dimensional space of test vorticities even
when~$r=0$.

\step{Fixing the delay before the accuracy}
Choose~$b=b_n$ so close to~$T$
that~$\sup_y\|S_{T,b}z_y(b)-z_y(T)\|_Y<\e/3$. Indeed, the comparison
states~$z_y(b)$ for~$T/2\le b\le T$ form a compact family,
and~$z_y(b)-z_y(T)=M(b)-M(T)$ tends uniformly to zero. Thus
Lemma~\ref{lem:reduction}\textup{(ii)} applies, using continuity
in~$V^1$ if~$r=0$. On the torus both velocities compared at~$T$ have
mean~$M(T)$.

With $b$ fixed, part~\textup{(i)} gives a single $\gamma>0$
such that for every $y$ and every $z\in H$ in the bounded
domain, or $z\in V^0$ with $\bar z=M(b)$ on the torus,
\[
 \|z-z_y(b)\|_2<\gamma
 \quad\Longrightarrow\quad
 \|S_{T,b}z-S_{T,b}z_y(b)\|_Y<\e/3.
\]
Otherwise there would be pairs with initial difference tending
to zero and terminal difference at least $\e/3$. Compactness
of the comparison family gives a subsequence along which both
initial velocities converge to the same limit in $L^2$,
contradicting continuity.

Apply~\eqref{eq:strongH} with this $\gamma$ and take
$z=u_{w_y}(b)$. The coefficients vanish at $b$, so $b_{\mathrm{nor}}(b)=0$
and $z\in H$ in $\Omega$. On the torus $\bar z=M(b)$.
Adding the three errors gives
$\|S_{T,b}u_{w_y}(b)-v_y\|_Y<\e$. The controls depend
continuously on the target through $w_y$, and the terminal
velocities depend continuously on it by
parts~\textup{(iii)} and~\textup{(i)} of the lemma.

\step{Exact interpolation}
Fix~$v$ and~$G$. We vary the target so that, to first order,
the functional values change by~$y\in\R^k$. Since~$DG(v)Y=\R^k$,
lifting a basis gives a linear right inverse~$A\colon\R^k\to Y$
of~$DG(v)|_Y$. Then~$DG(v)A=I$ and~$v+Ay$ is admissible.
Thus for some~$r_*>0$ and every~$y\in K_*=\overline B_{\R^k}(0,r_*)$,
the targets lie in the domain of~$G$ and satisfy
\[
 \|Ay\|_Y<\e/2,\quad
 |G(v+Ay)-G(v)-y|\le r_*/3 .
\]
Apply the first part of the proof to this compact family
with accuracy small enough that the attainable endpoints
$U(y)$ lie in the domain of $G$ and satisfy
\[
 \|U(y)-v-Ay\|_Y<\e/2,\quad
 |G(U(y))-G(v+Ay)|<r_*/3 .
\]
One accuracy works throughout the ball. Otherwise, along
a subsequence the comparison targets and their approximants
would converge to the same point of the open domain of $G$,
contrary to continuity there. The continuous map
\[
 y\longmapsto y-G(U(y))+G(v)
\]
has norm at most $2r_*/3$ by the two preceding bounds.
It maps $K_*$ into itself. At a fixed
point given by Brouwer's theorem we have $G(U(y))=G(v)$,
and the two velocity errors add up to less than $\e$,
cf.~\cite[Proposition~1.1]{ShProj}.
\end{proof}

\addtocontents{toc}{\protect\setlength{\tocsectionindent}{1.8em}\protect\addvspace{7pt}}
\part{One interior profile}\label{part:interior}

\section{Euler returns in energy}\label{sec:interior}
An intense force applied for a short time can add a multiple of
its spatial profile to the velocity, with arbitrarily small error
in the energy norm. How can we add a field outside the span of
the profiles? We shall first drive the fluid rapidly along an
Euler trajectory and back. In the limit the initial velocity is
restored, but an extra impulse applied during the return is
transported by only part of the trajectory. Its effect depends
on the time at which we apply it.

We formulate this operation as a closure property of a space
of velocity increments. Constant Euler trajectories will allow
us to form the bilinear terms in the convective acceleration,
and periodic ones to rotate part of a profile. We combine the
two operations on a disk in Section~\ref{sec:examples} and
determine their consequences for the entire domain in
Section~\ref{sec:domain}. The resulting spaces are independent
of the viscosity.
\subsection{The return property}\label{sec:sat}
Put $H_0=H$, $H_1=V$ in a bounded domain and $H_j=V^j_0$,
$j=0,1$, on the torus. Increments in $H_0$ thus have zero
mean on the torus even for an incoming flow of nonzero mean.
We allow a finite family of profiles,
\be\label{eq:body}
 \eta=\sum_{i=1}^l\alpha_i(t)W_i,\quad
 \cH=\spn_{\R}\{W_1,\ldots,W_l\}.
\ee
The $W_i$ are smooth and solenoidal, compactly supported in
$\omega$ in a bounded domain and of mean zero on the torus.
Throughout this part we impose homogeneous Lions conditions on the wall.
Let $P$ be the Leray projection onto $H$ or $V^0$, respectively.
The gradient removed by $P$ has zero curl. By reconstruction,
in a bounded domain we therefore have
\be\label{eq:Pcurl}
              PG=K\curl G\quad\text{for smooth }G .
\ee
On the torus, the same identity holds at mean zero. Set
\be\label{eq:cV}
 \cV=K\co(\Omega)=
 \{u\in C^\infty(\overline\Omega;\R^2)\cap H:
                         \supp\curl u\Subset\Omega\}
\ee
in the bounded case, and let $\cV$ consist of the smooth fields
in $H_1$ on the torus. For smooth solenoidal fields put
\[
 B(u)=P\Div(u\otimes u),\quad
 L_uv=P\Div(u\otimes v+v\otimes u).
\]
Thus $L_uv=B(u+v)-B(u)-B(v)$ is the interaction of $u$ and $v$,
or equivalently the derivative of $B$ at $u$ in the direction
$v$. We call $u$ steady if $B(u)=0$. Taking curls in
\eqref{eq:convective} and polarising gives
\be\label{int:linearised}
 \curl B(u)=u\cdot\nabla\curl u,\quad
 \curl L_uv=u\cdot\nabla\curl v+v\cdot\nabla\curl u.
\ee
These operations preserve $\cV$, since in a bounded domain
each product contains a derivative of a compactly supported
curl.

An infinitesimal perturbation $z$ of an Euler trajectory $Y$
with the force held fixed satisfies $z'+L_Yz=0$. For a smooth
path $Y:[0,S]\to\cV$, let $U_Y(t,s)$ carry the value of $z$
at time $s$ to its value at $t$. In a bounded domain we require
all $\curl Y(t)$ to be supported in a common compact subset
of $\Omega$. For the curl $w$ of a perturbation $z=Kw$ the
corresponding operator is
\[
 \cL_Y w=Y\cdot\nabla w+(Kw)\cdot\nabla\curl Y .
\]
\S\,\ref{app:linear} gives, for $w'+\cL_Yw=g$ and
every integer $m\ge0$,
\be\label{r:linear-bound}
 \|w(t)\|_{H^m}\le C_{m,Y,S}
   \left(\|w(s)\|_{H^m}+\int_s^t\|g(r)\|_{H^m}\dd r\right),
 \quad 0\le s\le t\le S .
\ee
For the velocity propagator there is also the bound in energy
\[
 \|U_Y(t,s)z\|_2\le
 \exp\left(\int_{\min(s,t)}^{\max(s,t)}\|\nabla Y\|_\infty\dd r\right)
 \|z\|_2 .
\]
Indeed, $(Y\cdot\nabla)z$ drops out on testing against $z$,
and the remaining term is bounded by $\|\nabla Y\|_\infty\|z\|_2^2$.
Applying the estimate to differences and approximating the
initial velocity by smooth fields gives strong continuity in
energy. On the torus $L_Y$ is a projected divergence, so the
mean $c$ of the incoming perturbation is conserved. Writing
$z=c+Kw$ shows that the vorticity equation then acquires the
smooth source $-c\cdot\nabla\curl Y$.

Suppose we can add any increment in a subspace $E$.
To follow $Y$ on the return journey we must be able to
produce its forcing and to enter and leave the path by
changes of velocity at the endpoints. The implication below
expresses the further requirement that an increment inserted
at time $s$ should still belong to $E$ after the remaining
linearised evolution.

\begin{definition}[Euler return property]\label{def:local}
A closed linear space $E\subset H_j$ has the return property if
for every such $Y$ and every $S>0$ we have
\be\label{eq:return}
 \left.
 \begin{gathered}
 Y(0),Y(S)\in E,\\
 D(t):=Y'(t)+B(Y(t))\in E
 \end{gathered}
 \ \right\}\quad\Longrightarrow\quad
 U_Y(S,s)E\subset E\quad(0\le s\le S).
\ee
The force condition is imposed at every time.
Denote the smallest such space containing $\cH$ by $\cS_j$.
Use $\cS_j^{\,c}$ for the version where one tests only paths with
constant $D$. A space $E$ is locally saturating if on some disk
$D_0$ compactly contained in the domain,
\be\label{eq:local}
 B(u)\in E\quad
 \text{for all solenoidal }u\in\co(D_0;\R^2).
\ee
All local disks on the torus are in flat charts.
When applied to a \emph{family of profiles} $\cH$, the phrase
locally saturating means that its generated space $\cS_1^{\,c}$
satisfies \eqref{eq:local}.
\end{definition}

The whole space has the return property, and intersections
preserve it, so the smallest spaces exist. Identifying~$H_1$
with its image in~$H_0$, we have
\begin{equation*}
 \cS_1^{\,c}\subset\cS_1\subset\cS_0,\qquad
 \cS_1^{\,c}\subset\cS_0^{\,c}\subset\cS_0\,.
\end{equation*}
Indeed, the unrestricted return property includes all tests
with constant force, so minimality gives~$\cS_j^{\,c}\subset\cS_j$
for~$j=0,1$. Both~$\cS_0\cap H_1$ and~$\cS_0^{\,c}\cap H_1$ are
closed in~$H_1$, contain~$\cH$ and inherit the respective return
properties by consistency of the propagators on~$H_0$ and~$H_1$.
Minimality in~$H_1$ gives the other two inclusions.

The distinction between a constant force and a constant path matters here.
Even for a constant force, the definition imposes no condition
of membership in $E$ at intermediate times. For a constant path $Y(t)=X\in\cV$, on the other
hand, the required force is simply $B(X)$. Both versions then
give the interaction rule
\be\label{eq:mix}
 X,B(X)\in E\quad\Longrightarrow\quad
 U_X(t,0)E=E,\quad L_Xv\in E\quad(v\in E\cap\cV).
\ee
Indeed, the path at $-X$ has the same force and generates the
inverse evolution, since $L_{-X}=-L_X$. For smooth $v$ the
difference quotients of $U_X(t,0)v$ at zero belong to $E$
and tend to $-L_Xv$ in $H_j$, which gives the last inclusion
by closedness.

\subsection{The generated space}
Local saturation only prescribes interactions in one disk.
To describe the resulting space of increments on the entire
domain we need two functionals. The first, proportional to
angular momentum, is continuous in energy and arises when the
domain itself is a disk. The second, circulation, enters when
we take the closure in $H^1$.
On a disk $\Omega=B(x_0,R_0)$ put
\be\label{d:moment}
 m(u)=-2\int_\Omega J(x-x_0)\cdot u\dd x,\quad
 q(x)=|x-x_0|^2-R_0^2 .
\ee
Since $q$ vanishes on the boundary and $J\nabla q=2J(x-x_0)$,
integration by parts gives $m(u)=\int q\curl u$ for $u\in H_1$.
In any bounded domain we write $C(u)=\int_\Omega\curl u$ for
the circulation of $u\in H_1$.

\Needspace{15\baselineskip}
\begin{theorem}[Local and global saturation]\label{th:control}
Fix the profiles $W_1,\ldots,W_l$ of~\eqref{eq:body} and
take any one of $\cS_j,\cS_j^{\,c}$, $j=0,1$, as $E$.
Then $E$ is locally saturating if and only if it is the space
indicated below.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Geometry and profiles & $j=0$ & $j=1$\\
\midrule
Torus & $H_0$ & $H_1$\\
Bounded, other than the case below & $H_0$ & $\ker C$\\
Disk, $m(W_i)=0$ for all $i$ & $\ker m$ & $\ker C\cap\ker m$\\
\bottomrule
\end{tabular}
\end{center}
Kernels are taken in $H_j$ for the indicated $j$.
If the chosen space $E$ satisfies~\eqref{eq:local}, then for every
$\nu,T,\e>0$ and all
data, families $G$ of functionals and orders as in Theorem~\ref{cor:one}
or~\ref{th:periodic} in the respective domain, there exist
$\alpha_1,\ldots,\alpha_l\in C_c^\infty(0,T)$ such that
the solution with control~\eqref{eq:body} has $u(T)$ in the domain
of $G$ and satisfies~\eqref{eq:goal} or~\eqref{eq:torusgoal}, respectively.
\end{theorem}

To see why each listed space is locally saturating, take a
solenoidal test $u$ in an interior disk. The curl of $B(u)$
integrates to zero by~\eqref{int:linearised}. On a disk its
angular momentum also vanishes, since the symmetric tensor
$u\otimes u$ contracts to zero against the skew gradient of
$J(x-x_0)$. Here one may omit $P$ in the pairing because the
rigid rotation is solenoidal and tangent to the disk.
The converse raises a different question. How can fields
generated in one disk determine the space of increments far
from it? We address this in Section~\ref{sec:domain}, where
we also show how viscosity recovers the missing moment.
First we prove that the return property does describe
increments attainable in the Navier--Stokes system.

\subsection{Translations in energy}\label{sec:passages}
The increment must work for a whole set of incoming velocities.
Indeed, after one pulse we know the velocity only up to an error,
yet we must already be able to choose the next pulse. Write~$\mathbb
H$ for the full energy space, $H$ or~$V^0$. Fix~$T>0$,
$0<\nu_-\le\nu_+$ and~$R_*>0$. We require uniformity
over~$\nu\in[\nu_-,\nu_+]$ and~$\|F\|_{L^2_{t,x}}\le R_*$. Even on
the torus only the energy theory is needed at this stage.

We call $Z\in H_0$ available if we can approximate the
translation $v\mapsto v+\alpha Z$ uniformly in energy on
short intervals. Precisely, given $\varepsilon>0$, a compact
$K_*\subset\mathbb H$ and $M>0$, we require $h_0>0$ such that
on every $I=[a,b]\subset[0,T]$ with $0<b-a<h_0$ we can achieve
\[
 \sup_{v\in K_*,\,|\alpha|\le M,\,\nu,\,F}
        \|u(b)-v-\alpha Z\|_2<\varepsilon,\quad u(a)=v ,
\]
over the parameter range above. For fixed $I$, the control
must be the same for all $v,\nu,F$ at a given $\alpha$,
continuous in $\alpha$ in the $C^\infty$ topology and supported
in a common compact subset of the interior of $I$. A linear
right inverse in~\eqref{eq:body} recovers the scalar coefficients.
Denote the available directions by $\cA_0$.

\step{Energy comparison across velocity jumps}
We first allow instantaneous changes of velocity, to be
approximated later by smooth pulses. Between the prescribed
jumps let $u$ solve the Navier--Stokes system and compare it
with a piecewise smooth solenoidal velocity $w$ satisfying
the homogeneous wall conditions or periodicity. Write
$[e]_t=e(t+)-e(t-)$ for the jump of the error $e=u-w$,
allowing the two velocities to have different increments.
With $R=P(F+\eta)-w_t+\nu\Delta w-B(w)$, the error between
jumps satisfies
\[
 e_t-\nu\Delta e+P\big((u\cdot\nabla)e+(e\cdot\nabla)w\big)=R .
\]
Testing against $e$ gives
\[
 \tfrac12(\|e\|_2^2)' +\nu\|\curl e\|_2^2
 \le \|\nabla w\|_\infty\|e\|_2^2+\|R\|_2\|e\|_2 .
\]
Indeed, the term $(u\cdot\nabla)e$ pairs to zero with $e$
by incompressibility and tangency, as in~\eqref{eq:weak} and
the energy identity of Subsection~\ref{sec:well}. For
$E_\kappa=(\|e\|_2^2+\kappa^2)^{1/2}$ the inequality yields
$E_\kappa'\le\|\nabla w\|_\infty E_\kappa+\|R\|_2$.
Applying the integrating factor and letting $\kappa\downarrow0$
bounds $\|e\|_2$ up to the next jump. As
$\|e(t+)\|_2\le\|e(t-)\|_2+\|[e]_t\|_2$, iteration gives
\be\label{energy}
 \sup_I\|e\|_2\le e^{\int_I\|\nabla w\|_\infty}
 \left(\|e_{\rm in}\|_2+\int_I\|R\|_2+
                 \sum_{t\in I}\|[e]_t\|_2\right).
\ee
At the endpoints we use the incoming value before any initial
jump and the outgoing value after any final jump.

In particular, the free evolution tends uniformly to the
identity on compact energy sets as $|I|\to0$. Indeed, given
a compact set $K_*$ of initial velocities $v$, approximate a
finite net in $K_*$ by elements of $\cV$, adding constants on
the torus. Orthogonal projection onto their span gives smooth
$v^m$ with $\sup_{v\in K_*}\|v-v^m\|_2$ arbitrarily small.
For $w(t)=v^m$ and $\eta=0$ the spatial derivatives of $w$
are bounded at fixed $m$. Thus the exponent in~\eqref{energy}
is $O_m(|I|)$ and the integral of the residual is at most
$C_m|I|+R_*\sqrt{|I|}$ by Cauchy--Schwarz. We first choose
the projection and then shorten $I$.

\step{Adding a multiple of a prescribed profile}
For $W\in\cH$ take $\gamma\in\co(0,1)$ of integral one and put
$G(s)=\int_0^s\gamma$, $h=|I|$, $s=(t-\inf I)/h$.
To cancel the large force $\eta=\alpha h^{-1}\gamma(s)W$ by
the time derivative, take $w=v^m+\alpha G(s)W$, where $v^m$
is the preceding projection of $v$. At fixed $m$ the exponent
in~\eqref{energy} is $O_m(h)$ and the integrated residual
$O_m(h)+R_*\sqrt h$. Choosing the projection first and then
$h$ gives $\cH\subset\cA_0$.

\step{Replacing instantaneous changes of velocity by pulses}
Let $v$ evolve freely except for finitely many velocity jumps $\alpha_i Z_i$
at distinct times $t_i$, with $Z_i\in\cA_0$. For amplitudes
continuous on a compact parameter set and incoming velocities
in a compact energy set, we shall approximate the final velocity
uniformly as above. In the actual evolution $u$ reserve a pulse
interval $[l_i,r_i]$ about $t_i$, one-sided at an endpoint
of $I$. We choose these intervals so that at least half of
each positive interval of free evolution remains, including
the initial one. This leaves time for regularisation before
we apply the next pulse.

In \figref{pulsegaps} the vertical coordinate represents a
single component of the velocity. We compare the motions at
the ends of the shaded intervals.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.14,x=1cm,y=1cm,>=Stealth,font=\small,text=ink,
  head/.style={font=\small\bfseries,text=ink}, guide/.style={densely dashed,ink!60},
  axis/.style={draw=ink!80,-{Stealth[length=1.6mm]}},
  forcearr/.style={line width=1pt,-{Stealth[length=2mm]}}]
\foreach \l/\m/\r/\j in {1.45/2.1/2.75/i,8.54/9.19/9.84/{i+1}}{
  \fill[rust!8] (\l,.39) rectangle (\r,3.89);
  \foreach \x in {\l,\r}{\draw[guide] (\x,.24)--(\x,3.96);}
  \draw[guide] (\m,.37)--(\m,3.69);
  \node[below] at (\l-.13,.26) {$l_{\j}$};
  \node[below] at (\m,.26) {$t_{\j}$};
  \node[below] at (\r+.13,.26) {$r_{\j}$};}
\draw[axis] (-.2,.37)--(12.55,.37) node[right] {$t$};
\draw[ink,very thick] (0,1.41) .. controls (.9,1.34) and (1.5,1.02)..(2.1,1.05)
 (2.1,3.57)..controls (4,3.5) and (5,1.78)..(9.19,2.08)
 (9.19,3.18)..controls (10.1,3.2) and (11.1,2.57)..(12.48,2.54);
\foreach \x/\y/\z in {2.1/1.05/3.57,9.19/2.08/3.18}{
 \draw[ink,forcearr] (\x,\y)--(\x,\z);
 \fill[ink] (\x,\y) circle(1.55pt);
 \fill[ink] (\x,\z) circle(1.55pt);}
\draw[sea,line width=1pt,densely dashed] (0,1.41)
 ..controls (.78,1.39) and (1.23,1.12)..(1.45,1.13)
 ..controls (2.49,1.07) and (1.55,3.75)..(2.75,3.63)
 ..controls (4.35,3.46) and (5.44,2.04)..(8.54,2.2)
 ..controls (9.43,2.3) and (8.94,3.44)..(9.84,3.27)
 ..controls (11.02,2.94) and (11.49,2.72)..(12.48,2.68);
\draw[sea,<->,thick] (2.8,1.21)--(8.49,1.21)
 node[midway,below] {$\displaystyle{}\ge (t_{i+1}-t_i)/2$};
\node[head] at (2.1,4.24) {Pulse $i$};
\node[head] at (9.19,4.24) {Pulse $i+1$};
\node[ink] at (5.76,3.99) {ideal $v$};
\draw[ink] (5.02,4.0)--(4.18,4.0);
\node[sea] at (5.76,3.52) {actual $u$};
\draw[sea,dashed,thick] (5.02,3.52)--(4.18,3.52);
\end{tikzpicture}
\figcap{pulsegaps}{One velocity component, schematically.
Each shaded pulse replaces a jump and two short pieces of free evolution.
At least half the gap between jump times remains available for free
evolution. This provides compactness of the velocities entering the next pulse.}
\end{figure}

In fact, availability requires compact sets of incoming
velocities. For the ideal motion the values $v(l_i-)$ and
$v(t_i+)$ form relatively compact sets in energy. To see this,
start with the prescribed compact set and note that each
jump adds an increment from a compact set. Across each
positive free interval, comparison with the unforced zero solution
in~\eqref{well:delay} gives a uniform $H^1$ bound. The compact
embedding into $L^2$ then gives the assertion for the next
input. On the torus the mean also stays bounded.

At the first pulse the actual and ideal inputs agree. At
each later pulse the inputs $u(l_i)$ are relatively compact
provided all preceding pulse-end errors are at most one.
The previous pulse then ends in a fixed bounded ball and
the remaining free interval gives the same regularisation. On the
closure of this input set, a translation error below $\eta_0$
therefore gives
\[
 \|u(r_i)-v(r_i+)\|_2
 \le \|u(l_i)-v(l_i-)\|_2+\eta_0+o(1).
\]
The pulse replaces both the velocity jump and the free motions
from $l_i$ to $t_i$ and from $t_i$ to $r_i$. Each free motion
costs $o(1)$ uniformly on the compact sets above as the widths
shrink. The one-sided values include the jump even if one
of the two intervals has length zero.

On the intervening free intervals,~\eqref{well:diff} amplifies
the error by at most a common factor $C\ge1$ as long as the
preceding errors are at most one. Choose the pulse widths so
small that each $o(1)$ above is at most $\eta_0$. Starting
with zero error, we then have after the $i$th pulse an error
at most $2\eta_0(1+C+\cdots+C^{i-1})$. For $N$ pulses it
suffices to choose $\eta_0$ first so that this bound at $i=N$
is below one and, even after multiplication by $C$, below the
desired final tolerance. This justifies the bound on all
preceding errors by induction. The widths work for all
parameters. Each control depends continuously in $C^\infty$
on its amplitude alone and vanishes near both ends of its
interval. Extending by zero and adding gives a continuous
family with common compact support in the interior of $I$.

\step{Adding increments and approximating an auxiliary force}
We can now prove that $\cA_0$ is a closed linear space.
Indeed, if $Z$ lies in its closure, we may replace $Z$ by an
available direction at distance less than
$\varepsilon/(2(1+M))$. This costs at most half the tolerance
for $|\alpha|\le M$, leaving the other half for realisation.
Scalars are absorbed in $\alpha$. For addition, prescribe a
velocity increment at each end of $I$. The intervening free
map tends uniformly to the identity on the compact set of
first translates. Fix $I$ to make this error small and then
realise the two jumps to any further accuracy.

For a finite sum with independently varying amplitudes,
use distinct times. The ideal partial sums lie in finitely
many compact sets, so we can apply the short-time estimate
successively, propagating the errors by~\eqref{well:diff}.
For a compact family in $\cA_0$, project onto the span of
a finite net and use the coordinates as amplitudes. This
gives the same assertion with a continuously varying increment
in place of $\alpha Z$. We can now realise a fixed list of
such jumps, adding simultaneous increments first.

We also need to simulate a smooth auxiliary force $D(t)$
with values in $\cA_0\cap\cV$. Choose a mesh containing all
the existing jump times. On $[t_i,t_{i+1}]$ replace the action
of $D$ by a single velocity increment $\int_{t_i}^{t_{i+1}}D$
at the right endpoint. To compare the resulting motion with
a path $w$ computed with $D$, use $w-J_i$ on this interval,
where $J_i(t)=\int_{t_i}^t D$. Resetting $J_i$ to zero at
the next node adds precisely the prescribed increment
(\figref{reset}). Between nodes, differentiating $-J_i$
cancels the removal of $D$ from the force. Since
$B(w-J_i)=B(w)-L_wJ_i+B(J_i)$, the residual changes by
\[
                  -\nu\Delta J_i+L_wJ_i-B(J_i).
\]
Here $P$ is contractive in $L^2$ and each term of $L_wJ_i$
contains either $J_i$ or a first derivative of $J_i$. The
$L^2$ norm of the change is consequently at most
$C(\nu_++\|w\|_{C^1}+\|J_i\|_{C^1})\|J_i\|_{C^2}$.
For mesh size $\delta$ we have
$\|J_i\|_{C^2}\le\delta\sup_t\|D(t)\|_{C^2}$. Hence both the
integral of this bound and the change in the exponent
of~\eqref{energy} tend to zero uniformly for bounded piecewise
$C^2$ spatial norms of $D,w$. Each increment is an integral
of vectors in the closed linear space $\cA_0$, so once the
mesh is fixed we can realise all the increments by the
preceding construction.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.16,x=1cm,y=1cm,font=\small,>=Stealth]
 \draw[ink!65,->](0,0)--(10.72,0)node[right]{$t$};
 \draw[ink!45,densely dashed](0,-.85)--(10,-.85);
 \node[ink,left] at (-.07,0) {$0$};
 \node[ink,left] at (-.07,-.85) {$-\delta$};
 \foreach \x in {0,2,4,6,8}{
    \draw[sea,line width=1pt] (\x,0)--(\x+2,-.85);
    \draw[rust,->,line width=.85pt] (\x+2,-.85)--(\x+2,-.015);
    \fill[sea] (\x,0)circle(1.25pt);}
 \draw[ink!85,<->] (2,.25)--(4,.25)node[midway,above]{$\delta$};
 \node[sea] at(6.98,.36) {slope $-1$};
 \fill[sea] (10,0)circle(1.25pt);
\end{tikzpicture}
\figcap{reset}{For constant $D$, the coefficient of $D$ in the velocity correction $-J_i$ for
equal time steps $\delta$. Each upward jump adds $\delta D$ to
the velocity.}
\end{figure}

\begin{prop}[Reversal]\label{prop:return}
$\cA_0$ has the return property. In particular every element
of each of the four spaces in Theorem~\ref{th:control} is available.
\end{prop}
\begin{proof}
Fix~$Y$ as in~\eqref{eq:return}, with endpoints and
force~$D=Y'+B(Y)$ in~$\cA_0$. Our aim is to add~$\alpha U_Y(S,s_*)Z$
for~$Z\in\cA_0$ and~$0\le s_*\le S$. Traversing~$Y$ would transport
the incoming velocity as well as the inserted increment. We begin
with a backward passage to cancel the former effect. The
cancellation must include the viscous correction, which is of the
same order as the increment.

More precisely, on a physical time interval $I$ set
$h=|I|/(2S)$. Each passage lasts $hS$ and has its own
time variable $s\in[0,S]$, with $\dd t=h\,\dd s$.
Let $\widehat Y$ be the concatenation of $-Y(S-s)$ and
$Y(s)$. To traverse the same path in the shorter time,
we multiply the Euler velocity by $h^{-1}$. The term of
order one in the comparison velocity then has to account
for viscosity. Accordingly, we set
\[
        w=h^{-1}\widehat Y+z,\quad
        z'+L_{\widehat Y}z=\nu\Delta\widehat Y .
\]
Here the prime denotes differentiation in $s$. The time
derivative and the convection of $h^{-1}\widehat Y$ both
scale as $h^{-2}$. Since $B$ is even, the corresponding
auxiliary forces are $h^{-2}D(S-s)$ and $h^{-2}D(s)$.
The changes of the leading velocity at entry, at the turn
and at exit require the respective increments
\[
         -h^{-1}Y(S),\quad 2h^{-1}Y(0),\quad -h^{-1}Y(S).
\]
Start $z$ at the smooth projection $v^m$ of the incoming
velocity and keep it continuous at the turn. On the first
passage the linear operator and the viscous source are both
the negatives of their values at the corresponding time on
the second. Thus, by uniqueness, the second passage retraces
the first and $z$ returns to $v^m$. In particular, the
cancellation of the viscous contribution requires no choice
of force depending on $\nu$. In the bounded case
$\Delta Y=J\nabla\curl Y$ is solenoidal and vanishes near
the wall, so the source respects the tangency condition.

Now insert the increment $\alpha Z$, $Z\in\cA_0$, at time
$s_*$ of the second passage. In the comparison use the smooth
approximation $\alpha Z^m$, $Z^m\in\cV$, as the increment
of $z$ there.
For $s_*=0$ or $S$ combine the increments at the turn or at
exit, respectively.
This costs $|\alpha|\,\|Z^m-Z\|_2$ in the sum in~\eqref{energy}.
With and without the insertion the affine source is the same,
so the difference evolves by the homogeneous equation for
the rest of the passage. The comparison therefore ends at
\[
                    v^m+\alpha U_Y(S,s_*)Z^m .
\]
In \figref{return}, $v$ denotes $v^m$ and $aZ$ stands for
the inserted increment $\alpha Z^m$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round]
  \foreach \xx/\tag in {3/{-Y(S-\cdot)},9/{Y}}{
    \draw[ink!55,thin] (\xx-3,1.59)--(\xx-3,1.78)
       --(\xx+3,1.78)--(\xx+3,1.59);
    \node[fill=white,inner xsep=6pt] at (\xx,1.78) {$\tag$};}
  \draw[ink,very thick,->] (0,0)--(5.94,0);
  \draw[ink,very thick,->] (6,0)--(8.53,0);
  \draw[ink,thick,dashed,->] (8.6,0)--(12,0)
    node[midway,above=2pt] {No jump};
  \draw[rust,very thick,->] (8.6,0)--(8.6,1.04)
    node[midway,left=1pt] {$+aZ$};
  \draw[sea,very thick,->] (8.6,1.04)--(12,1.04);
  \node[sea,right=2pt] at (12,1.04) {$v+aU_Y(S,s_*)Z$};
  \node[ink,right=2pt] at (12,0) {$v$};
  \foreach \xx in {0,6,8.6} \fill[ink] (\xx,0) circle(1.5pt);
  \node[below=3pt] at (0,0) {$v$};
  \node[below=3pt] at (6,0) {$\mathcal F^{-1}v$};
  \node[below=3pt] at (8.6,0) {$s_*$};
  \node[below=3pt] at (12,0) {$S$};
\end{tikzpicture}
\figcap{return}{The two evolutions of $z$ agree up to $s_*$ on the forward
passage. Without a jump the forward affine map $\mathcal F$ undoes
$\mathcal F^{-1}$, including the viscous correction. After the jump the
two evolutions have the same source, so their difference is transported
by $U_Y(S,s_*)$ alone. The vertical separation is schematic.}
\end{figure}

On the torus, $z$ retains the mean of $v^m$. Transport of
$\widehat Y$ by this mean is included in $L_{\widehat Y}z$,
while the change of mean due to $F$ enters the residual.
For fixed $m$, estimate~\eqref{r:linear-bound} and elliptic
regularity bound $z$ in $C^2$ in space, uniformly for the
allowed data and amplitudes. This follows by applying the
estimate on each smooth segment, with the smooth jump added
to the initial data for the next segment. In a bounded
domain the curl of $z$ stays away from the wall by
\S\,\ref{app:linear}. On each segment we have
\[
 w_t+B(w)-\nu\Delta w
 =h^{-2}(\widehat Y'+B(\widehat Y))
 +h^{-1}(z'+L_{\widehat Y}z-\nu\Delta\widehat Y)
 +B(z)-\nu\Delta z .
\]
The auxiliary forcing cancels the first term and the
equation for $z$ cancels the second, leaving
\[
 R=PF+\nu\Delta z-B(z),\quad
 \int_I\|\nabla w\|_\infty\le
             2\int_0^S\|\nabla Y\|_\infty\dd s+O_m(h).
\]
The large velocity therefore contributes only a bounded
factor in~\eqref{energy}, while $\nu\Delta z-B(z)$ contributes
$O_m(h)$ after integration. Only the auxiliary forces and
the prescribed velocity increments enter the control. In
particular it uses neither $z$ nor the incoming velocity nor
the viscosity. Combining~\eqref{energy} with the energy
bound on $U_Y$ to replace $Z^m$ by $Z$, we obtain the
following upper bound for the translation error,
\[
 C_Y\left(\sup_{K_*}\|v-v^m\|_2+M\|Z-Z^m\|_2+
                   R_*\sqrt{|I|}+O_m(h)\right)
\]
up to an arbitrarily small error in realising the auxiliary
forces and the velocity jumps. First choose $m$ to control
both projection errors and then take $h$ small. At this fixed
scale the auxiliary forces are smooth on each passage and
bounded in $C^2$ in space. We may thus refine the mesh and
finally realise the finite list of increments. The order of
these choices matters, since the auxiliary force has size
$O(h^{-2})$.

This proves that $U_Y(S,s_*)Z$ is available. Since $\cA_0$
contains $\cH$, minimality gives $\cS_0\subset\cA_0$.
The inclusions after Definition~\ref{def:local} give the
claim for all four spaces.
\end{proof}

\subsection{Transport of Euler phases}
Let~$E$ have either return property and let~$Y$ satisfy the
corresponding hypotheses in~\eqref{eq:return}. At an intermediate
time~$s$ we have no reason yet to expect~$Y(s)\in E$. We can,
however, locate its image at time~$S$ under the linearised flow.

Write~$U(S,s)=U_Y(S,s)$ and take congruences modulo~$E$.
Differentiating the Euler equation and using the quadratic
homogeneity of~$B$ gives
\begin{equation*}
 (\partial_t+L_Y)Y'=D',\qquad (\partial_t+L_Y)Y=2D-Y'\,.
\end{equation*}
By closedness~$D'\in E$. In Duhamel's formula every contribution
from~$D$ or~$D'$ therefore vanishes modulo~$E$ by~\eqref{eq:return}.
Applying the formula first to~$Y'$ and then to~$Y$ gives
\begin{align*}
 U(S,s)Y'(s)&\equiv Y'(S)\,,\\
 U(S,s)Y(s)&\equiv Y(S)+\int_s^S U(S,t)Y'(t)\dd t
             \equiv (S-s)Y'(S)\,.
\end{align*}
At~$s=0$ the left side of the second line belongs to~$E$.
Thus~$Y'(S)\in E$ and~$U(S,s)Y(s)\in E$ for every~$s$. Periodicity
will let us recover the phase itself.

\begin{lemma}[Periodic return]\label{lem:orbit}
Suppose $Y$ is a smooth $S$-periodic path as in \eqref{eq:return}
with $Y(0)\in E$ and constant force $D\in E$. If
$B(Y(t-\sigma)-Y(t))\in E$ for every $t$ and every $\sigma$
in some nonempty open interval in $(0,S)$, then $Y(t)\in E$
for all $t$.
\end{lemma}
\begin{proof}
Fix an allowed $\sigma$ and put $d(t)=Y(t-\sigma)-Y(t)$.
The forcing is constant and cancels on subtraction. Expanding
$B(Y+d)$ then gives
\[
 d'+L_Yd=-B(d),\quad d(\sigma)=Y(0)-Y(\sigma).
\]
At time $S$ the homogeneous contribution to $d(S)$ is
$U_Y(S,\sigma)Y(0)-U_Y(S,\sigma)Y(\sigma)$. The first term
lies in $E$ by the return property and the second by the
preceding calculation. Since $B(d(t))\in E$ by hypothesis, the
integral term in Duhamel's formula also lies in $E$. Thus
$d(S)\in E$, and periodicity gives $Y(-\sigma)=Y(0)+d(S)\in E$.
We can restart at this new phase because the hypothesis on
$B(d(t))$ holds for every $t$. If the shifts range over
$(a,b)$, their $n$-fold sums fill $(na,nb)$, which for large
$n$ contains representatives of every phase modulo $S$.
\end{proof}

\figref{phases} illustrates how successive restarts cover the period.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round]
  \foreach \xx/\n/\titletext/\interval in {
    0/1/{One shift}/{(-3S/4,-S/4)},
    5.2/2/{Two shifts}/{(-3S/2,-S/2)},
    10.4/3/{Three shifts}/{(-9S/4,-3S/4)}}{
    \begin{scope}[shift={(\xx,0)}]
      \node[font=\small\bfseries] at (0,1.97) {\titletext};
      \draw[ink!38,dashed,semithick] (0,0) circle(1.17);
      \node[above=1pt] at (0,1.17) {$0$};
      \node[below=1pt] at (0,-1.17) {$S/2$};
      \ifnum\n=1
        \draw[sea,line width=2.1pt] (180:1.17) arc(180:360:1.17);
        \node[left=1pt] at (-1.17,0) {$S/4$};
        \node[right=1pt] at (1.17,0) {$3S/4$};
        \foreach \aa in {0,180}
          \filldraw[fill=white,draw=rust,thick] (\aa:1.17) circle(2.6pt);
      \else
        \draw[sea,line width=2.1pt] (0,0) circle(1.17);
        \ifnum\n=2
          \filldraw[fill=white,draw=rust,thick] (0,-1.17) circle(2.6pt);
        \fi
      \fi
      \node at (0,-2.02) {$\interval$};
    \end{scope}}
\end{tikzpicture}
\figcap{phases}{Restarting the periodic path, illustrated with $S/4<\sigma<3S/4$.
Starting from $Y(0)$, each restart subtracts an allowed shift from the
phase. The intervals below give the resulting times. The heavy arcs
show their images modulo $S$, with open circles at omitted endpoints.
With exactly two shifts only $S/2$ is missed. Three suffice for every phase.}
\end{figure}

We apply the lemma to an Euler flow which rotates a steady
field supported inside a region of rigid rotation. The
period here is the time needed for one full turn.

\begin{cor}[Local rotation]\label{prop:rules}
Suppose $u,v\in\cV$, $u=\mu J(x-c)$ on a disk about $c$,
$\mu\ne0$, and $v$ is steady with support compact in that disk.
Write $v_\theta$ for its rigid rotation as a vector field about
$c$. If some rotated copy is disjoint from $v$, then
\[
             u+v,\ B(u)\in E\quad\Longrightarrow\quad
                     u+v_\theta\in E\quad(\theta\in\R).
\]
\end{cor}
\begin{proof}
Let $R_\theta$ be the rotation matrix of angle $\theta$.
For $v_\theta(x)=R_\theta v(c+R_{-\theta}(x-c))$ on the disk,
extend by zero outside. Each copy is smooth and solenoidal.
On the torus it has zero mean, as follows by integrating
$\Div(x_i v_\theta)$ in the local chart.

Write $\vartheta_\theta=\curl v_\theta$. The scalar
$\vartheta_{\mu t}$ rotates with the velocity $u$, so
$\partial_t\vartheta_{\mu t}+u\cdot\nabla\vartheta_{\mu t}=0$.
Also $v_{\mu t}\cdot\nabla\curl u=0$ since $\curl u=2\mu$
throughout the disk, and
$v_{\mu t}\cdot\nabla\vartheta_{\mu t}=0$ by steadiness and
rotation invariance. It follows from~\eqref{int:linearised}
that the curl of $Y'+B(Y)$ for $Y(t)=u+v_{\mu t}$ is exactly
$\curl B(u)$. Reconstruction gives $Y'+B(Y)=B(u)$,
using again the vanishing mean of periodic divergences.
By compactness, disjointness of the two supports persists
on an open interval of relative angles. For the corresponding
time shifts the difference of the two copies is steady,
since all mixed products vanish before projection.
The periodic return lemma therefore gives every rotation.
\end{proof}
The use of the linearised evolution is related to the linear test of~\cite{NL}.
The reverse passage and the use of periodic translates follow
the approach in~\cite{An}. The energy estimate works unchanged
for time-dependent auxiliary forces and both geometries.

\section{A single saturating force}\label{sec:examples}

Write the profile in~\eqref{eq:explicit} as $W=A+U$,
where $A$ is the largest vortex and $U=M_c+C$ is the sum
of the middle and smallest vortices. One scalar amplitude
multiplies all three. We begin by producing an increment in
which the largest vortex is absent.

For each circular field $Z_z[h]$, with $r=|x-z|$, the
convective acceleration $-h(r)^2(x-z)$ is a gradient. Thus
each vortex is steady and so is $U$, since its summands
have disjoint supports. Moreover $A=Jx$ on $B(0,2a)$,
and a half-turn about the origin moves the support of $U$
off itself. Corollary~\ref{prop:rules} gives
$W_\pi=A+U_\pi\in\cS_1^c(\R W)$, where $U_\pi$ denotes the
rotated pair. Subtracting $W$ as in \figref{rotate} leaves
$U_\pi-U$. This field is nonzero and independent of $W$,
since it vanishes on $3a/2<|x|<2a$, where $W=Jx$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.12,x=1cm,y=1cm,>=Stealth,font=\small]
\foreach \d in {0,5.1}{
 \begin{scope}[xshift=\d cm]
 \filldraw[fill=water!5,draw=water!72,line width=.55pt] (0,0) circle (1.1);
 \draw[water!55,dashed,thin] (0,-1.1)--(0,1.1);
 \foreach \a in {22,202}
   \draw[water,line width=.75pt,->] (\a:.93) arc(\a:\a+127:.93);
 \fill[ink] (0,0) circle (.026);
 \node[below left,inner sep=1.5pt,ink] at (0,0) {$0$};
 \end{scope}
}
\draw[ink!45,dashed] (10.2,0) circle (1.1);
\fill[ink] (10.2,0) circle (.026);
\foreach \d/\a/\c/\turn in {0/0/rust/259,5.1/180/rust/259,10.2/180/rust/259,10.2/0/ink/-259}{
 \begin{scope}[xshift=\d cm,rotate=\a]
 \filldraw[draw=\c,fill=\c!12,line width=.5pt] (.57,0) circle (.17);
 \filldraw[draw=\c,fill=\c!12,line width=.5pt] (60:.57) circle (.096);
 \draw[\c,thick,-{Stealth[length=1.2mm]}] (.79,0)
   arc (0:\turn:.22);
 \end{scope}}
\draw[ink,->,semithick] (1.31,0)--(3.79,0)
 node[midway,above=2pt] {Half-turn};
\draw[ink,->,semithick] (6.41,0)--(8.89,0)
 node[midway,above=2pt] {Subtract $W$};
\node[ink] at (0,-1.47) {$W=A+U$};
\node[ink] at (5.1,-1.47) {$W_\pi=A+U_\pi$};
\node[rust] at (9.79,.47) {$+U_\pi$};
\node[ink] at (10.64,-.49) {$-U$};
\node[ink] at (10.2,-1.47) {$W_\pi-W=U_\pi-U$};
\end{tikzpicture}
\figcap{rotate}{The radii are schematic. A half-turn leaves the large vortex fixed. The two smaller
vortices move together. Subtracting $W$ gives the steady
field $U_\pi-U$, with the sign of $U$ reversed.}
\end{figure}

A rotated copy of~$M_c$ will move~$C$ alone, again giving only a
difference. We first explain why differences suffice.

\subsection{Interactions of translates}\label{sec:translate}
There are two restrictions to overcome. The vortices have fixed
shapes, and so far we have obtained only differences of translates.
We deal with the first restriction by varying each centre
independently and with the second by moving the reference copy out
of the overlap.

In a flat chart write $\psi_y=\psi(\cdot-y)$ and
$U_f=J\nabla f$. Let $E\subset H_j$ be a closed linear space.

\begin{lemma}[Interactions of translates]\label{lem:mixed-translates}
Let $B(p,4\rho)$ lie in the chart and let
$\psi,\chi\in\co(B(0,r))$ be nonzero, with $0<r<\rho$.
If
\[
   L_{U_{\psi_y}}U_{\chi_z}\in E
       \quad(y,z\in B(p,3\rho)),
\]
then $L_uv\in E$ for all solenoidal tests $u,v$ in
$B(p,\rho-r)$. In particular \eqref{eq:local} holds there.
\end{lemma}
\begin{proof}
Take a continuous linear functional $\ell$ on $H_j$
annihilating $E$ and put $b(f,g)=\ell(L_{U_f}U_g)$.
Although $P$ is nonlocal, the symmetric bilinear form $b$
vanishes for disjoint supports, since the products vanish
before projection. For fixed $g$ compactly supported in
the chart, continuity on test functions therefore makes
$T=b(\cdot,g)$ a distribution supported in $\supp g$.
Extend it to the plane by multiplying tests by a cut-off
in the chart equal to one near $\supp g$. Then
\[
                 b(\psi_y,g)=(T*\check\psi)(y),
                 \quad \check\psi(x)=\psi(-x),
\]
whenever $\psi_y$ is supported in the chart. If this
convolution vanishes on the plane, then
$\widehat T\,\widehat{\check\psi}=0$. Since $\psi$ is
compactly supported and nonzero, $\widehat{\check\psi}$ is
real analytic and nonzero on a dense open set. By continuity
$\widehat T$ vanishes everywhere, so $T=0$.

Fix $g=\chi_z$ with $|z-p|<\rho$. By hypothesis the
convolution vanishes for $y\in B(p,3\rho)$. For a nonzero
pairing the two supports must meet, so $|y-z|\le 2r$.
Thus the convolution vanishes everywhere, since
$\rho+2r<3\rho$ (\figref{lens}, left). We obtain
$b(f,\chi_z)=0$ for every test $f$ in the chart.

We are now free to choose $f$ supported in $B(p,\rho-r)$.
Repeating the argument in the second variable with $\chi$,
we know that the convolution vanishes on $B(p,\rho)$.
This time its support is contained in the $r$-neighbourhood
of $\supp f$, hence in the same ball. Consequently
$b(f,g)=0$ for all local tests $g$. Every solenoidal test on
a disk has a stream function constant near the rim, which
we normalise to zero there. Thus $\ell(L_uv)=0$ for every
pair in the assertion. Hahn--Banach gives $L_uv\in E$, and
putting $u=v$ gives $2B(u)\in E$.
\end{proof}

\begin{cor}[Differences of translates]\label{lem:from-translates}
Suppose $E$ satisfies \eqref{eq:mix}. Let $C$ be a nonzero
smooth steady solenoidal field supported in $B(p,r)$, and
write $C_y(x)=C(x+p-y)$. If $C_y-C\in E$ for $y\in B(z_0,3\rho)$,
where $r<\rho$ and $B(z_0,4\rho)$ lies in the same chart,
then all interactions in $B(z_0,\rho-r)$ belong to $E$.
\end{cor}
\begin{proof}
All translates are steady by~\eqref{int:linearised} and
reconstruction, since a periodic divergence has mean zero.
For $y,z\in B(z_0,3\rho)$ we want $L_{C_y}C_z\in E$,
although we only know that the differences $C_y-C$ and
$C_z-C$ lie in $E$. The common copy at $p$ might interact
with either of the two translates. Instead we can subtract
a third translate $C_a$ whose support misses both.
Choose a unit vector $n$ with $n\cdot(y-z_0),n\cdot(z-z_0)\le0$,
using a common closed half-plane for the two vectors.
For $a=z_0+(5\rho/2)n$ we have
$n\cdot(a-y),n\cdot(a-z)\ge5\rho/2>2r$, and $a$ lies in the
allowed disk (\figref{lens}, right). Subtracting $C_a-C$
from the two given differences produces the steady fields
$C_y-C_a,C_z-C_a\in E$. The interaction rule~\eqref{eq:mix}
therefore gives
\[
 L_{C_y}C_z=L_{C_y-C_a}(C_z-C_a)\in E
\]
by disjointness and $B(C_a)=0$. Apply
Lemma~\ref{lem:mixed-translates} with both stream functions
equal to that of $C$, recentred at the origin.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.29,font=\small,>=Stealth,text=ink]
\begin{scope}[x=.54cm,y=.54cm]
  \fill[ink!2] (0,0) circle(1.62cm);
  \draw[ink!68] (0,0) circle(1.62cm);
  \coordinate (z) at (.83,.20);
  \coordinate (y) at (1.87,.66);
  \fill[sea!5] (z) circle(.8424cm);
  \draw[densely dashed,ink!80] (0,0) circle(.54cm);
  \draw[sea,dashed] (z) circle(.8424cm);
  \filldraw[sea,fill=sea!16] (z) circle(.4212cm);
  \filldraw[rust,fill=rust!13] (y) circle(.4212cm);
  \begin{scope}
    \clip (z) circle(.4212cm);
    \fill[ink!79] (y) circle(.4212cm);
  \end{scope}
  \draw[sea] (z) circle(.4212cm);
  \fill[ink] (0,0) circle(1.2pt) node[below left,inner sep=1pt] {$p$};
  \fill[sea] (z) circle(1.25pt) node[below,inner sep=3.4pt] {$z$};
  \fill[rust] (y) circle(1.25pt) node[above,inner sep=3.4pt] {$y$};
  \draw[<-,sea!80!ink] (.83,-1.36)--(.83,-2.21)--(2.39,-2.21)
    node[right,inner sep=1pt] {$2r$};
  \draw[<-,ink!78] (-.87,.49)--(-1.8,1.01)--(-3.07,1.01)
    node[left,inner sep=1.2pt] {$\rho$};
  \draw[<-,ink!78] (-2.40,-1.80)--(-3.2,-2.4) node[left,inner sep=1pt] {$3\rho$};
  \node at (0,-3.71) {Possible overlap};
\end{scope}
\begin{scope}[xshift=6.42cm,x=.54cm,y=.54cm]
 \fill[ink!3] (0,3) arc (90:270:1.62cm)--cycle;
 \draw[ink!65] (0,0) circle(1.62cm);
 \draw[ink!45,dashed] (0,3)--(0,-3);
 \coordinate (yy) at (-1.71,.51);
 \coordinate (zz) at (-.75,-.32);
 \filldraw[rust,fill=rust!13] (yy) circle(.4212cm);
 \filldraw[sea,fill=sea!16] (zz) circle(.4212cm);
 \begin{scope}
   \clip (yy) circle(.4212cm);
   \fill[ink!79] (zz) circle(.4212cm);
 \end{scope}
 \draw[rust] (yy) circle(.4212cm);
 \fill[rust] (yy) circle(1.25pt) node[above,inner sep=3.4pt] {$y$};
 \fill[sea] (zz) circle(1.25pt) node[below,inner sep=3.4pt] {$z$};
 \draw[ink!78,fill=ink!9] (2.5,0) circle(.4212cm);
 \draw[ink!60,thin] (0,0)--(2.5,0);
 \draw[ink,->] (0,0)--(1,0) node[midway,above,inner sep=1.5pt] {$n$};
 \fill[ink] (0,0) circle(1.2pt) node[below right,inner sep=3pt] {$z_0$}
       (2.5,0) circle(1.3pt) node[below,inner sep=3.4pt] {$a$};
 \draw[ink!60] (0,-1.20)--(0,-1.79) (2.5,-1.20)--(2.5,-1.79);
 \draw[ink!70,<->] (0,-1.52)--(2.5,-1.52) node[midway,below,inner sep=1pt] {$5\rho/2$};
 \node at (0,-3.71) {A disjoint third copy};
\end{scope}
\end{tikzpicture}
\figcap{lens}{On the left, only the dark lens can contribute
before projection. The possible centres $y$ lie within $2r$ of
$z$, hence inside $B(p,3\rho)$. On the right, $a$ lies opposite
the half-plane containing $y,z$. The third copy meets neither
of the other two.}
\end{figure}

\step{The stress in the overlap}
For the radial profile of~\eqref{eq:explicit} one can also see the
elementary stresses of Lemma~\ref{lem:mom} directly, as
in~\cite[\S4, p.~17]{An}. The following calculation explains the geometry
of \figref{lens}. The general translate argument above does not
require radial symmetry.
In Corollary~\ref{lem:from-translates} take $C=Z_p[h_s]$
with $s<r$. Place the two centres at $y\pm tn$, where
$y\in D=B(z_0,\rho-r)$, $|n|=1$ and $0<t<s$. With $e=Jn$
the mixed tensor at $y+x$ is
\[
 T_t(x)=2w_t(x)(Jx\ot Jx-t^2e\ot e),\quad
 w_t(x)=h_s(|x-tn|)h_s(|x+tn|).
\]
The overlap lies in~$|x|\le\delta_t=(s^2-t^2)^{1/2}$, by adding the
bounds~$|x\pm tn|^2\le s^2$. Since~$w_t(0)>0$, we can average
against~$w_t/\int w_t$. For~$\chi\in\co(D)$ the translation estimate
in~$H^2$ for the zero extension of~$\chi$ and the
bound~$|Jx|^2\le\delta_t^2$ give, as~$t\uparrow s$,
\[
 \left\|-\frac{T_t*\chi}{2t^2\int w_t}-\chi\,e\ot e\right\|_{H^2}
 \le \delta_t\|\nabla\chi\|_{H^2}
       +\frac{\delta_t^2}{t^2}\|\chi\|_{H^2}\longrightarrow0 .
\]
Riemann sums in the midpoint variable converge in~$H^2$
to~$T_t*\chi$. Applying~$P\Div$ gives sums of interactions in~$E$,
since both centres are in~$B(z_0,3\rho)$. By~\eqref{eq:Pcurl},
$P\Div=K\curl\Div$ on these tensors and is continuous from~$H^2$
to~$H^1$. Thus~$P\Div(\chi\,e\ot e)\in E$ by closedness. Varying~$e$
gives every symmetric stress by linearity.

\subsection{The two rotating disks}\label{sec:explicit-saturation}

By Corollary~\ref{lem:from-translates} it suffices to generate
$C_y-C$ as the centre~$y$ ranges over a disk large enough
relative to the support of~$C$. The two rotations in
the proof of Theorem~\ref{cor:disks} play different roles. Rotating the pair
$M_c,C$ about the origin places the centre of a copy of
$M_c$ at a point of our choice on a circle. The rigid core
of this copy will then rotate $C$ about that point. Two
opposite rotations of $C$ about different centres $q,d$
restore its orientation and translate it. The issue is
whether the admissible centres allow translations in two
independent directions.

\Needspace{13\baselineskip}
\begin{theorem}[Two-disk criterion]\label{cor:disks}
Let $A,M_c,C$ be smooth steady solenoidal fields compactly
supported in $\omega$, and let $D_0=B(0,L)\Subset\omega$.
Suppose that two disjoint closed disks $\overline B(c,b)$ and
$\overline B(p,b)$ lie in the same open half of $D_0$ and that
$|c|=|p|$. On the torus, we assume that $\overline D_0$ and
the three supports lie in one flat chart.
Suppose that for some $0<R\le b$ and $\lambda,\mu\in\R\setminus\{0\}$ we have
\be\label{eq:shape}
 \begin{gathered}
 A(x)=\lambda Jx\ \text{on }D_0,\quad
 M_c(x)=\mu J(x-c)\ \text{on }B(c,R),\\
 \supp M_c\subset\overline B(c,b),\quad
 0\ne C,\quad \supp C\subset B(p,R/4).
 \end{gathered}
\ee
Then the profile $W=A+M_c+C$ is locally saturating, that is,
the space $\cS_1^{\,c}(\R W)$ satisfies~\eqref{eq:local}.
In particular, the conclusions of
Theorems~\ref{cor:one} and~\ref{th:periodic} hold for this
profile in the respective domains.
\end{theorem}

\begin{remark}\label{rem:weights}
Every $s_1A+s_2M_c+s_3C$ with $s_1s_2s_3\ne0$ works as well.
Only the angular velocities change to $s_1\lambda,s_2\mu$.
Such triples form an open dense set of full measure in $\R^3$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{cor:disks}]
Set~$E=\cS_1^{\,c}(\R W)$. By the inclusions after
Definition~\ref{def:local}, proving~\eqref{eq:local} for~$E$
also proves it for the other three spaces generated by~$\R W$.
We first vary
the centre of rotation on a circular arc. We then compose rotations
of opposite angles to cancel the change of orientation of~$C$. The
final point is to obtain a whole disk of translation parameters
large enough to apply Corollary~\ref{lem:from-translates}.

Reflect coordinates if necessary so that $p=R_\alpha c$ with
$0<\alpha<\pi$. This is permissible since either sign of
each angular velocity is allowed. For $d=R_\theta c$,
$\alpha\le\theta\le\pi$, denote rotations of fields about
the origin by superscripts. The sum
$M_c+C$ is steady by disjointness and has support disjoint
from its half-turn. Applying Corollary~\ref{prop:rules}
with $u=A$ and subtracting $W$ gives
\be\label{eq:positions}
            Y_d-C\in E,\quad Y_d=M_c^\theta+C^\theta-M_c.
\ee
The field $Y_d$ would allow us to rotate $-C$ about $d$
if $Y_d$ were steady and agreed with $\mu J(x-d)$ on
$B(d,R)$. This is enough even though $Y_d$ itself need
not belong to $E$, since Corollary~\ref{prop:rules} only
requires $Y_d-C$ and $B(Y_d)$ in $E$.

To check these properties, it suffices to show that the
three terms of $Y_d$ have disjoint supports. The rotated
pair remains disjoint. For the distances from $c$ we have
$|d-c|\ge|p-c|>2b$ and
\[
 |R_\theta p-c|=|p-R_{-\theta}c|
       \ge\min\{|p-c|,|p+c|\}>2b .
\]
The point $R_{-\theta}c$ lies on the semicircle from $c$ to
$-c$ opposite $p$, where the minimum distance to $p$ is
attained at an endpoint. Projecting the two centres onto the
inward normal to the diameter of the common half-disk gives
$|p+c|>2b$. Since the rotated pair stays disjoint, $Y_d$ is
steady and equals $\mu J(x-d)$ on $B(d,R)$. The common
half-disk is shaded in \figref{profile}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.32,font=\small,>=Stealth]
\begin{scope}
 \fill[sea!6] (-60:1.93) arc(-60:120:1.93)--cycle;
 \draw[ink!85] (0,0) circle(1.93);
 \draw[ink!55,dashed] (120:1.93)--(-60:1.93);
 \draw[ink!45,densely dotted] (0,0) circle(1.29);
 \draw[sea!72,densely dashed] (60:1.29)--(30:1.11717)--(0:1.29);
 \draw[sea,thick,->] (0,0)--(30:1.64);
 \fill[sea] (30:1.11717) circle(1.3pt);
 \draw[ink!45] (0:1.29)--(0,0)--(60:1.29);
 \fill[ink] (0,0) circle(1.35pt) node[below left,inner sep=2pt] {$0$};
 \draw[sea,fill=sea!14,thick] (0:1.29) circle(.344);
 \draw[sea,fill=sea!32] (0:1.29) circle(.232);
 \draw[sea,->] (1.47,0) arc(0:243:.18);
 \draw[ink!55,dashed] (60:1.29) circle(.344);
 \fill[rust] (60:1.29) circle(.042);
 \node[right] at (.995,1.14) {$p$};
 \node[below] at (1.29,-.36) {$c$};
 \node[ink] at (-1.37,.61) {$D_0$};
 \node[sea,fill=white,inner sep=1pt] at (-.51,-1.26) {$A=\lambda Jx$};
 \node[ink] at (0,-2.28) {The two disks};
\end{scope}
\begin{scope}[xshift=6.13cm]
 \draw[ink!35] (-2.03,0)--(2.03,0);
 \draw[ink!42,densely dashed] (0,0) circle(1.65);
 \draw[sea!85,line width=1pt,->] (60:1.65) arc(60:179:1.65);
 \draw[ink!42] (0,0)--(95:1.65) (0,0)--(60:1.65);
 \draw[ink,->] (.74,0) arc(0:95:.74);
 \node[ink] at (37:.46) {$\theta$};
 \fill[ink] (0,0) circle(1.35pt) node[below,inner sep=3pt] {$0$};
 \draw[ink,fill=ink!10,thick] (0:1.65) circle(.44);
 \draw[sea,fill=sea!14,thick] (95:1.65) circle(.44);
 \draw[sea,fill=sea!32] (95:1.65) circle(.297);
 \fill[ink] (0:1.65) circle(1.3pt) (180:1.65) circle(1.3pt);
 \fill[sea] (95:1.65) circle(1.3pt);
 \filldraw[draw=rust,fill=white] (60:1.65) circle(.055);
 \fill[rust] (155:1.65) circle(.055);
 \node[below right,fill=white,inner sep=1pt,xshift=1.5pt,yshift=-2pt] at (60:1.65) {$p$};
 \node[below] at (1.65,-.48) {$c$};
 \node[below left,inner sep=3pt] at (-1.65,0) {$-c$};
 \node[sea,right] at (.34,1.84) {$d=R_\theta c$};
 \node[rust,above left,inner sep=2pt] at (155:1.65) {$R_\theta p$};
 \node[ink] at (0,-2.28) {The three centres in $Y_d$};
\end{scope}
\end{tikzpicture}
\figcap{profile}{The shaded half of $D_0$ contains both disks of radius
$b$. Both centres project more than $b$ along the inward normal
to the diameter, so $|p+c|>2b$. The darker disk is the rigid core of $M_c$. On the right,
$d$ runs along the arc from $p$ to $-c$. The three fields in
$Y_d$ of~\eqref{eq:positions} are centred at $d$, $R_\theta p$
and $c$. The open dot marks the original position of $C$.}
\end{figure}

Choose $r<\rho<R/4$ with $\supp C\subset B(p,r)$. Suppose
at some stage we have a rigid copy $C'$ centred at $y$ with
$C'-C\in E$, as holds initially for $C'=C$. Subtracting
this difference in~\eqref{eq:positions} gives $Y_d-C'\in E$.
We can use $d$ as a centre of rotation whenever
\be\label{range}
                     \rho<|y-d|<R-\rho\,.
\ee
Indeed, the upper bound keeps the support of $C'$ inside
the rotating core $B(d,R)$ and the lower bound separates
it from its half-turn about $d$. Corollary~\ref{prop:rules}
applied to $Y_d,-C'$ now gives $Y_d-C''\in E$ for any
rotation $C''$ of $C'$ about $d$. Subtracting this from
$Y_d-C$ in~\eqref{eq:positions} recovers $C''-C\in E$, so we may repeat the operation.

For each $y\in B(p,3\rho)$, a relatively open arc of centres
$d$ satisfies \eqref{range}. Indeed, at $d=p$ the distance
is less than $R-\rho$, while at $d=-c$ it is at least
$|p+c|-3\rho>\rho$. By continuity the distance takes values
strictly between the two bounds. Choose three distinct centres
$d_1,d_2,d_3$ on this open arc. A rotation through $t$ about
$d_i$ followed by one through $-t$ about $d_1$, for $i=2,3$,
restores the orientation. Writing $w_i=d_1-d_i$, we obtain
a translation by
\[
           v_i(t)=(\mathrm{Id}-R_{-t})w_i,\quad
           v_i'(0)=Jw_i .
\]
The derivatives are independent since no three distinct
points of a circle are collinear (\figref{turns}). At zero
angles all intermediate positions coincide with $y$, and
the inequalities in~\eqref{range} are strict for all three
centres. Hence the four successive rotations remain admissible
for independently chosen small $t_2,t_3$. The map
$(t_2,t_3)\mapsto y+v_2(t_2)+v_3(t_3)$ has invertible
derivative at zero, so its image contains a neighbourhood
of $y$ by the inverse function theorem.

Each move can be reversed because rotation preserves the
distance to its centre. Consequently the relation of being
joined by a finite sequence of admissible rotations with
zero net angle is an equivalence relation on $B(p,3\rho)$.
Each class is open by the preceding argument, and the ball
is connected. Starting at $p$ we therefore obtain
$C_y-C\in E$ throughout this ball, with each $C_y$ a pure
translate. Since $B(p,4\rho)\subset B(p,R)\subset D_0$,
Corollary~\ref{lem:from-translates} gives local saturation.
The control conclusion follows from Theorem~\ref{th:control},
whose proof we complete in Section~\ref{sec:domain}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.23,text=ink,font=\small,>=Stealth]
\begin{scope}
 \draw[ink,line width=.8pt] (0,.39) arc(90:118:5.84761cm) (0,.39) arc(90:62:5.84761cm);
 \coordinate (d1) at (0,.39);
 \coordinate (d2) at (2,.037346);
 \coordinate (d3) at (-2,.037346);
 \draw[ink!55,dashed] (d3)--(d2);
 \draw[sea,thick,->,shorten >=2pt] (d2)--(d1) node[midway,below=6pt] {$w_2$};
 \draw[rust,thick,->,shorten >=2pt] (d3)--(d1) node[midway,below=6pt] {$w_3$};
 \fill[ink] (d1) circle(1.65pt) node[above] {$d_1$};
 \fill[sea] (d2) circle(1.65pt) node[above=3pt] {$d_2$};
 \fill[rust] (d3) circle(1.65pt) node[above=3pt] {$d_3$};
 \node at (0,-1.91) {Three centres on the arc};
\end{scope}
\begin{scope}[shift={(6.62,-.21)}]
 \foreach \s/\i/\pig in {-1/2/sea,1/3/rust}{
  \draw[\pig!66,densely dashed] (\s*1.06,.18691) circle(1.07636);
  \draw[\pig!68] (0,0)--(\s*1.06,.18691);
  \fill[\pig] (\s*1.06,.18691) circle(1.35pt)
    node[above] {$w_{\i}$};}
 \draw[sea,very thick,->] (0,0) arc(-10:-57:1.07636);
 \draw[rust,very thick,->] (0,0) arc(190:143:1.07636);
 \draw[sea,thick,->] (0,0)--(-.18691,-1.06) node[right,inner sep=1.3pt] {$Jw_2$};
 \draw[rust,thick,->] (0,0)--(-.18691,1.06) node[above left,fill=white,inner sep=2pt] {$Jw_3$};
 \fill[ink] (0,0) circle(1.4pt) node[below right,inner sep=1pt] {$0$};
 \node at (0,-1.70) {Translation vectors};
\end{scope}
\end{tikzpicture}
\figcap{turns}{The displacement $v_i(t)$ starts at zero on a
circle centred at $w_i=d_1-d_i$. The two tangents at zero span the
plane. Only short arcs of the circles are needed.}
\end{figure}

\step{Verification for the explicit profile}
For~\eqref{eq:explicit} take $L=2a$, $b=a/10$, $R=a/20$.
The centres $c$ and $p=R_{\pi/3}c$ lie at distance $a$
from the origin and from one another. Both project onto
the bisector at distance $a\cos(\pi/6)>b$ from the origin,
so the two closed disks lie in the same open half of $D_0$.
The support radius $a/1000$ of $C$ is less than $R/4$.
Each circular field $Z_z[k]$ has radial curl $2k(r)+rk'(r)$
and hence is steady. Theorem~\ref{cor:disks} and
Remark~\ref{rem:weights} therefore apply for all nonzero
weights.

The unweighted sum $W$ in~\eqref{eq:explicit} is itself
unsteady. Indeed, the Euler trajectory $Y(t)=A+M_c^t+C^t$
satisfies $M_c^t(c)=J(c-R_tc)$ and $C^t(c)=0$ for small
$t$. Since $\frac{\dd}{\dd t}R_tc|_{t=0}=Jc$, we obtain
$B(W)(c)=-Y'(0)(c)=-c$.

\subsection{A rank test for other profiles}\label{sec:scales}
The argument with the third translate suggests another test
for local saturation. We seek corrections to $u$ and $v$
that make the two fields steady and put them in $E$. To leave
$L_uv$ unchanged, we arrange that the corrections miss both
small supports and one another. We shall construct them on
larger annuli under a finite rank condition in the quotient
by $E$.

Take nonzero radial $\phi_n\in\co(\{r_n<|x|<R_n\})$ with
$0<r_n<R_n$ and $R_n\to0$. Write $\phi_{n,y}(x)=\phi_n(x-y)$
when $n$ is large enough for the translated ball to lie in a
chart, and $[u]$ for the class of $u$ in $H_j/E$.
\begin{cor}[A sequence of scales]\label{cor:rank}
For any of the spaces $E$ in Theorem~\ref{th:control},
local saturation is equivalent to each of the following.
\begin{enumerate}
\item[\textup{(i)}] The map $f\mapsto[U_f]$ on $\co(D_0)$
has finite rank for some interior disk $D_0$.
\item[\textup{(ii)}] For a nonmeagre set of centres $y$, the classes
$[U_{\phi_{n,y}}]$ span a finite-dimensional space, with $n$
starting large enough that the translates are defined at $y$.
The dimension may depend on $y$.
\end{enumerate}
\end{cor}
\begin{proof}
Deleting finitely many terms in \textup{(ii)} does not affect
finiteness of the rank. For the necessity we use the classification in
Theorem~\ref{th:control}, proved independently in
Section~\ref{sec:domain}. It gives rank at most one on
every chart disk. Indeed, circulation contributes nothing, since
$C(U_f)=\int\Delta f=0$ in a bounded domain. On a disk the
remaining moment is $m(U_f)=\int q\Delta f=4\int f$. This
gives \textup{(i)}, which implies \textup{(ii)} at every
$y\in D_0$ because all sufficiently small annuli about that
point lie in the disk.

Conversely, suppose \textup{(ii)} holds. Since $R_n\to0$ we
can select a subsequence with separated annuli, relabelled
so that $R_{n+1}<r_n$. Condition \textup{(ii)} still holds
along this subsequence. To vary the two centres of an
interaction independently we first need a common tail and
rank bound throughout a ball.

Cover the domain by countably many interior balls so small
that on each we can choose $N$ with all translated tests of
index $n\ge N$ in a common chart. For fixed $N,k$, the centres
where the tail has rank at most $k$ form a relatively closed
set in the ball. Indeed, the translates depend continuously
on their centres in $H_j$ after applying $J\nabla$, and
the rank condition is the vanishing of all Gram determinants
of order $k+1$ in the Hilbert space $H_j/E$. The countably
many sets so obtained cover the nonmeagre set in
\textup{(ii)}. If none contained a ball, all would be
nowhere dense, a contradiction.

Split this common tail into even and odd indices, reserving
one list for each factor in the interaction. At a centre
where the sum of the two ranks is maximal, select from
each list a basis of its span in the quotient. On a smaller
ball both sets of classes remain independent by continuity.
Neither rank can increase there, since the other cannot
decrease and the sum was maximal. Thus the same two lists
of indices provide bases throughout this ball.

The finitely many closed radial intervals $[r_i,R_i]$ used
for these bases are pairwise disjoint and avoid zero. Choose
$B(p,4\rho)$ in the smaller ball with diameter less than
every separation between these intervals and every inner radius,
ignoring empty lists.

Fix an even $n$ and an odd $l$ beyond both lists with
$\max(R_n,R_l)<r<\rho$. For $y,z\in B(p,3\rho)$
correct $u=U_{\phi_{n,y}}$, $v=U_{\phi_{l,z}}$ by combinations
$a_y,b_z$ of their respective basis fields so that
$u-a_y,v-b_z\in E$. Each corrected field is still circular
about its own centre and hence steady. Every point of either
small support is at distance less than $6\rho+r<8\rho$ from
either centre, so both corrections miss these supports.
The corrections also miss each other, since the distance
between $y$ and $z$ is less than the distance between any two
of the selected radial intervals. Only the interaction of
the small tests survives (\figref{rings}), so~\eqref{eq:mix} gives
\[
              L_uv=L_{u-a_y}(v-b_z)\in E .
\]
We may therefore apply Lemma~\ref{lem:mixed-translates}
with $\psi=\phi_n$ and $\chi=\phi_l$ to obtain local
saturation on $B(p,\rho-r)$.
\end{proof}

In Corollary~\ref{cor:rank} we may replace radiality of
$\phi_n$ by steadiness of $U_{\phi_n}$. By~\eqref{int:linearised} and reconstruction its
translates are steady, and disjointness within each corrected
sum preserves this property. The two stream functions in
the interaction may differ in shape and have zero integral.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line join=round]
\begin{scope}[x=.0125cm,y=.0125cm]
  \path[even odd rule,draw=sea,fill=sea!17,semithick]
    (-4,0) circle(192) (-4,0) circle(170);
  \path[even odd rule,draw=rust,fill=rust!18,semithick]
    (4,0) circle(104) (4,0) circle(76);
\end{scope}
\node[sea] (a) at (-2.12,2.14) {$a_y$};
\draw[sea,->] (a.south east)--(-1.62,1.62);
\node[rust] (b) at (-1.31,1.34) {$b_z$};
\draw[rust,->] (b.south east)--(-.74,.79);
\draw[ink!65,densely dashed] (34:.18125)--($(7.25,0)+(145:2.61)$)
  (-34:.18125)--($(7.25,0)+(-145:2.61)$);
\foreach \origin/\unit/\pen in {0/.0125cm/.2pt,7.25/.18cm/.65pt}{
  \begin{scope}[xshift=\origin cm,x=\unit,y=\unit]
    \draw[ink!70,densely dashed] (0,0) circle (14.5);
    \path[even odd rule,fill=sea!19] (-4,0) circle (7.2) (-4,0) circle (5.5);
    \path[even odd rule,fill=rust!19] (4,0) circle (4.6) (4,0) circle (3.2);
    \begin{scope}[even odd rule]
      \clip (-4,0) circle (7.2) (-4,0) circle (5.5);
      \path[even odd rule,fill=ink!88] (4,0) circle (4.6) (4,0) circle (3.2);
    \end{scope}
    \draw[sea,line width=\pen] (-4,0) circle (7.2) (-4,0) circle (5.5);
    \draw[rust,line width=\pen] (4,0) circle (4.6) (4,0) circle (3.2);
  \end{scope}}
\begin{scope}[xshift=7.25cm]
  \fill[ink] (-.72,0) circle(1.35pt) node[left,inner sep=3pt] {$y$}
         (.72,0) circle(1.35pt) node[right,inner sep=3pt] {$z$};
  \node[sea] (u) at (-1.41,1.78) {$u$};
  \draw[sea,->] (u.south east)--(-1.11,1.08);
  \node[rust] (v) at (1.48,1.39) {$v$};
  \draw[rust,->] (v.south west)--(1.03,.58);
\end{scope}
\node at (0,-3.00) {Separated corrections};
\node at (7.25,-3.00) {Enlarged test annuli};
\end{tikzpicture}
\figcap{rings}{One annulus from each list, for illustration.
The correction $a_y$ is concentric with $u$, and $b_z$ with $v$.
The shift from $y$ to $z$ is smaller than the gap between the
correction bands. Only the two dark regions in the enlargement
can contribute to the interaction before projection.}
\end{figure}

\section{From local to global saturation}\label{sec:domain}

The local hypothesis concerns accelerations produced by velocities
supported in one disk. To leave the disk, we will instead use fields
whose \emph{vorticity} is supported there. Their velocities can move
particles throughout the domain.

The local stresses leave at most four independent vorticity moments
undetermined. We first construct flows that carry this dimension
bound to the whole domain. We then identify the surviving moments by
the geometry of the wall.

Until we use minimality for the upper bounds, $E$ may be any
closed linear subspace of $H_j$ satisfying the interaction
rule~\eqref{eq:mix} and the local condition~\eqref{eq:local}.

\subsection{Local stresses and finite rank}\label{sec:fourmom}
Shrink the disk in~\eqref{eq:local} to $D$ with closure in the
interior. On the torus, centre the chart there, with axes parallel
to the lattice axes and radius less than $\pi/2$. Put
\[
 \cM=\{w\in L^2:Kw\in E\},\quad
 \pi:L^2\longrightarrow L^2/\cM,\quad
 \cQ=\spn\{1,x_1,x_2,|x|^2\}.
\]
Thus $\pi$ is the quotient map and two vorticities have
the same class precisely when their induced velocities
differ by an element of $E$. On the torus we extend $K$
by zero on constants, so $\cM$ includes them. For $j=1$
we have $\cM=\curl E$ in $\Omega$ and
$\cM=\R\oplus\curl E$ on the torus, identifying $\R$ with
the constants. In both topologies $\cM$ is closed in $L^2$
by continuity of $K$.

The four moments in question are the integrals against
$1,x_1,x_2,|x|^2$. For any chart disk $D'$ let
$\cD(D')=\{w\in\co(D'):w\perp\cQ\}$, with zero extension.
To see why these particular moments occur, we first replace
the special tensor $u\otimes u$ in $B(u)$ by an arbitrary
symmetric tensor. For a function in $\cM^\perp$ this lets us
test the mixed second derivative and the difference of the two
pure second derivatives separately.

\begin{lemma}[Local stresses]\label{lem:mom}
For any closed linear space $E\subset H_j$ the following
conditions on a disk $D'$ are equivalent.
\begin{enumerate}
\item[\textup{(i)}] $B(u)\in E$ for all solenoidal $u\in\co(D';\R^2)$.
\item[\textup{(ii)}] $P\Div S\in E$ for every smooth symmetric
tensor $S$ compactly supported in $D'$.
\item[\textup{(iii)}] Every $p\in\cM^\perp$ agrees on $D'$ with
a polynomial in $\cQ$, or equivalently $\cD(D')\subset\cM$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $a\in\R^2$, $\theta=a\cdot x$ and $h\in\co(D')$, write
$u^{\otimes 2}=u\otimes u$. To obtain a stress in the
direction $Ja$, use the two stream functions $h\cos\theta$
and $h\sin\theta$. Their velocities are
$(\cos\theta)U_h-h(\sin\theta)Ja$ and
$(\sin\theta)U_h+h(\cos\theta)Ja$. The mixed terms cancel
on adding the tensor squares, giving
\[
 U_{h\cos\theta}^{\otimes 2}+U_{h\sin\theta}^{\otimes 2}
       -U_h^{\otimes 2}=h^2(Ja)^{\otimes 2}.
\]
For any test function $f$, choose a cut-off $\chi\in\co(D')$
equal to one on its support. Then
$4f=(\chi+f)^2-(\chi-f)^2$. As the matrices $(Ja)^{\otimes 2}$
span the symmetric matrices, applying $P\Div$ to the preceding
identity and taking linear combinations gives \textup{(ii)}
from \textup{(i)}. Taking $S=u^{\otimes 2}$ gives the converse.

To pass to vorticities, use~\eqref{eq:Pcurl} to write
$P\Div S=K\curl\Div S$. Hence \textup{(ii)} is equivalent
to the orthogonality of $\curl\Div S$ to every
$p\in\cM^\perp$. Since
\[
 \curl\Div S=(\partial_1^2-\partial_2^2)S_{12}
                +\partial_1\partial_2(S_{22}-S_{11}),
\]
this says that each such $p$ has distributional Hessian
$\lambda\,{\rm Id}$ on $D'$. Indeed
the off-diagonal entry tests the difference of the pure
second derivatives and a diagonal entry tests the mixed
derivative. Thus $\lambda$ is constant, since
$\partial_1\lambda=\partial_2\partial_{12}p$ and
$\partial_2\lambda=\partial_1\partial_{12}p$ both vanish.
Hence $p\in\cQ$ there, and conversely these polynomials
satisfy both derivative identities. This proves the first
form of \textup{(iii)}. For the second, note that
$\cD(D')$ is the kernel of the map taking a test to its
four moments. Every distribution vanishing on this kernel
factors through the range of that map and is therefore a
linear combination of the four moment functionals. Since
$\cM$ is closed, the two formulations are equivalent.
\end{proof}

In particular, the class $\pi w$ of a test $w\in\co(D)$
depends only on its four moments. Thus $F_D=\pi\co(D)$
has dimension at most four. The same calculation of the
annihilator within $L^2(D)$ shows that the closed span of
the local interaction curls is precisely $\cQ^\perp$ there.
Indeed polarisation includes all the diagonal terms, and
the tensor identity gives all the stresses.

To extend the dimension bound beyond $D$, we need velocities
in $E$ which move particles outside $D$. By the lemma we
may take
\[
             X=K\zeta,\quad \zeta\in\cD(D) .
\]

\step{How vorticity confined to a disk moves the fluid outside it}
In the unit disk take $D=B(0,0.54)$ and
$h(r)=r^2\Lambda(1-r^2/0.48^2)$ with $\Lambda$ as in
Subsection~\ref{sec:problems}. In polar coordinates put
$\zeta=-h(r)\sin(2\theta)$. This is smooth since
$r^2\sin(2\theta)=2x_1x_2$, and the angular factor has zero
integral against $1,\cos\theta,\sin\theta$, so all four
moments vanish. To see why the velocity crosses the circle
$\partial D$ (\figref{quadrupole}), write the stream function as
$\dD\zeta=r^2g(r)\sin(2\theta)$. Then $(r^5g')'=-r^3h$ and
$g(1)=0$. Regularity at zero gives
$r^5g'(r)=-\int_0^r s^3h(s)\dd s<0$, so $g$ decreases to
zero. Since the radial component of the velocity is
$-r^{-1}\partial_\theta\dD\zeta$, on the positive vertical
axis it equals $2rg(r)>0$ all the way from the centre to
the wall, for $0<r<1$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.17,x=2.59cm,y=2.59cm,>=Stealth,font=\small]
\foreach \dx in {0,2.58}{
 \begin{scope}[shift={(\dx,0)}]
  \fill[ink!2] (0,0) circle[radius=2.59cm];
  \draw[ink,line width=.7pt] (0,0) circle[radius=2.59cm];
 \end{scope}}
\foreach \turn/\pigment in {0/rust,90/sea,180/rust,270/sea}{
 \begin{scope}[rotate=\turn]

\path[fill=\pigment!17,draw=none](0.315172,0.315172) .. controls (0.379224,0.251120) and (0.414454,0.175251) .. (0.427666,0.110160) .. controls (0.434710,0.075460) and (0.435656,0.042271) .. (0.428796,0.024555)
 .. controls (0.422664,0.008718) and (0.410854,0.004681) .. (0.383291,0.002877) .. controls (0.369627,0.001983) and (0.349484,0.001511) .. (0.314160,0.001278)
 .. controls (0.286816,0.001097) and (0.253963,0.001089) .. (0.232606,0.001109) .. controls (0.127471,0.001208) and (0.093489,0.002070) .. (0.081881,0.002388)
 .. controls (0.036238,0.003637) and (0.021450,0.006122) .. (0.013786,0.013786) .. controls (0.006122,0.021450) and (0.003637,0.036238) .. (0.002388,0.081881)
 .. controls (0.002070,0.093489) and (0.001208,0.127471) .. (0.001109,0.232606) .. controls (0.001089,0.253963) and (0.001097,0.286816) .. (0.001278,0.314160)
 .. controls (0.001511,0.349484) and (0.001983,0.369627) .. (0.002877,0.383291) .. controls (0.004681,0.410854) and (0.008718,0.422664) .. (0.024555,0.428796)
 .. controls (0.042271,0.435656) and (0.075460,0.434710) .. (0.110160,0.427666) .. controls (0.175251,0.414454) and (0.251120,0.379224) .. (0.315172,0.315172) -- cycle;
\path[fill=\pigment!30,draw=\pigment!30,line width=.27pt](0.3016,0.3016) .. controls (0.3391,0.2641) and (0.3690,0.2188) .. (0.3870,0.1689) .. controls (0.3995,0.1342) and (0.4090,0.0962) .. (0.3994,0.0606)
 .. controls (0.3945,0.0424) and (0.3795,0.0279) .. (0.3615,0.0222) .. controls (0.2916,-0.0003) and (0.2153,0.0098) .. (0.1422,0.0166)
 .. controls (0.1083,0.0197) and (0.0707,0.0226) .. (0.0466,0.0466) .. controls (0.0226,0.0707) and (0.0197,0.1083) .. (0.0166,0.1422)
 .. controls (0.0098,0.2153) and (-0.0003,0.2916) .. (0.0222,0.3615) .. controls (0.0279,0.3795) and (0.0424,0.3945) .. (0.0606,0.3994)
 .. controls (0.0962,0.4090) and (0.1342,0.3995) .. (0.1689,0.3870) .. controls (0.2188,0.3690) and (0.2641,0.3391) .. (0.3016,0.3016) -- cycle;
\path[fill=\pigment!45,draw=\pigment!45,line width=.27pt](0.2885,0.2885) .. controls (0.3215,0.2555) and (0.3480,0.2155) .. (0.3626,0.1711) .. controls (0.3720,0.1426) and (0.3779,0.1109) .. (0.3672,0.0829)
 .. controls (0.3598,0.0639) and (0.3418,0.0508) .. (0.3223,0.0448) .. controls (0.2742,0.0300) and (0.2221,0.0338) .. (0.1724,0.0419)
 .. controls (0.1391,0.0473) and (0.1048,0.0571) .. (0.0809,0.0809) .. controls (0.0571,0.1048) and (0.0473,0.1391) .. (0.0419,0.1724)
 .. controls (0.0338,0.2221) and (0.0300,0.2742) .. (0.0448,0.3223) .. controls (0.0508,0.3418) and (0.0639,0.3598) .. (0.0829,0.3672)
 .. controls (0.1109,0.3779) and (0.1426,0.3720) .. (0.1711,0.3626) .. controls (0.2155,0.3480) and (0.2555,0.3215) .. (0.2885,0.2885) -- cycle;
\path[fill=\pigment!59,draw=\pigment!59,line width=.27pt](0.2751,0.2751) .. controls (0.3020,0.2482) and (0.3239,0.2157) .. (0.3353,0.1794) .. controls (0.3425,0.1565) and (0.3460,0.1309) .. (0.3367,0.1088)
 .. controls (0.3295,0.0918) and (0.3133,0.0799) .. (0.2958,0.0742) .. controls (0.2628,0.0633) and (0.2266,0.0654) .. (0.1925,0.0725)
 .. controls (0.1629,0.0787) and (0.1337,0.0909) .. (0.1123,0.1123) .. controls (0.0909,0.1337) and (0.0787,0.1629) .. (0.0725,0.1925)
 .. controls (0.0654,0.2266) and (0.0633,0.2628) .. (0.0742,0.2958) .. controls (0.0799,0.3133) and (0.0918,0.3295) .. (0.1088,0.3367)
 .. controls (0.1309,0.3460) and (0.1565,0.3425) .. (0.1794,0.3353) .. controls (0.2157,0.3239) and (0.2482,0.3020) .. (0.2751,0.2751) -- cycle;
\path[fill=\pigment!72,draw=\pigment!72,line width=.27pt](0.2614,0.2614) .. controls (0.2819,0.2409) and (0.2988,0.2162) .. (0.3072,0.1885) .. controls (0.3127,0.1708) and (0.3147,0.1512) .. (0.3074,0.1342)
 .. controls (0.3015,0.1206) and (0.2889,0.1106) .. (0.2748,0.1057) .. controls (0.2523,0.0978) and (0.2274,0.0991) .. (0.2042,0.1047)
 .. controls (0.1801,0.1104) and (0.1571,0.1220) .. (0.1396,0.1396) .. controls (0.1220,0.1571) and (0.1104,0.1801) .. (0.1047,0.2042)
 .. controls (0.0991,0.2274) and (0.0978,0.2523) .. (0.1057,0.2748) .. controls (0.1106,0.2889) and (0.1206,0.3015) .. (0.1342,0.3074)
 .. controls (0.1512,0.3147) and (0.1708,0.3127) .. (0.1885,0.3072) .. controls (0.2162,0.2988) and (0.2409,0.2819) .. (0.2614,0.2614) -- cycle;
\path[fill=\pigment!86,draw=\pigment!86,line width=.27pt](0.2464,0.2464) .. controls (0.2602,0.2326) and (0.2716,0.2159) .. (0.2772,0.1971) .. controls (0.2809,0.1849) and (0.2820,0.1714) .. (0.2770,0.1596)
 .. controls (0.2729,0.1501) and (0.2643,0.1428) .. (0.2546,0.1392) .. controls (0.2405,0.1339) and (0.2248,0.1347) .. (0.2102,0.1385)
 .. controls (0.1931,0.1430) and (0.1771,0.1521) .. (0.1646,0.1646) .. controls (0.1521,0.1771) and (0.1430,0.1931) .. (0.1385,0.2102)
 .. controls (0.1347,0.2248) and (0.1339,0.2405) .. (0.1392,0.2546) .. controls (0.1428,0.2643) and (0.1501,0.2729) .. (0.1596,0.2770)
 .. controls (0.1714,0.2820) and (0.1849,0.2809) .. (0.1971,0.2772) .. controls (0.2159,0.2716) and (0.2326,0.2602) .. (0.2464,0.2464) -- cycle;
\path[fill=\pigment!97,draw=\pigment!97,line width=.27pt](0.2287,0.2287) .. controls (0.2354,0.2220) and (0.2409,0.2138) .. (0.2436,0.2047) .. controls (0.2454,0.1985) and (0.2459,0.1917) .. (0.2434,0.1858)
 .. controls (0.2414,0.1810) and (0.2373,0.1772) .. (0.2324,0.1753) .. controls (0.2259,0.1727) and (0.2186,0.1731) .. (0.2119,0.1750)
 .. controls (0.2031,0.1774) and (0.1952,0.1823) .. (0.1888,0.1888) .. controls (0.1823,0.1952) and (0.1774,0.2031) .. (0.1750,0.2119)
 .. controls (0.1731,0.2186) and (0.1727,0.2259) .. (0.1753,0.2324) .. controls (0.1772,0.2373) and (0.1810,0.2414) .. (0.1858,0.2434)
 .. controls (0.1917,0.2459) and (0.1985,0.2454) .. (0.2047,0.2436) .. controls (0.2138,0.2409) and (0.2220,0.2354) .. (0.2287,0.2287) -- cycle;

 \node[text=white,font=\bfseries\small,inner sep=0pt] at (45:.296)
   {\ifnum\turn=0 $-$\else\ifnum\turn=180 $-$\else $+$\fi\fi};
 \end{scope}}
\draw[ink!72,dash pattern=on 2pt off 1.8pt,line width=.55pt] (0,0) circle[radius=1.3986cm];
\node[text=ink] at (68:.64) {$D$};
\draw[ink!52,->,line width=.62pt] (1.064,0) -- (1.516,0);
\begin{scope}[shift={(2.58,0)}]
\foreach \turn/\way in {0/1,90/-1,180/1,270/-1}{
 \begin{scope}[rotate=\turn]

\path[fill=sea!4,draw=sea!57!ink,line width=.42pt](0.6620,0.6620) .. controls (0.7098,0.6143) and (0.7511,0.5600) .. (0.7836,0.5008) .. controls (0.8118,0.4496) and (0.8336,0.3945) .. (0.8442,0.3370)
 .. controls (0.8520,0.2952) and (0.8540,0.2518) .. (0.8444,0.2104) .. controls (0.8371,0.1791) and (0.8225,0.1493) .. (0.8009,0.1254)
 .. controls (0.7755,0.0973) and (0.7418,0.0777) .. (0.7067,0.0635) .. controls (0.6382,0.0358) and (0.5642,0.0247) .. (0.4908,0.0166)
 .. controls (0.3610,0.0023) and (0.2298,-0.0009) .. (0.0994,0.0078) .. controls (0.0740,0.0095) and (0.0450,0.0090) .. (0.0270,0.0270)
 .. controls (0.0090,0.0450) and (0.0095,0.0740) .. (0.0078,0.0994) .. controls (-0.0009,0.2298) and (0.0023,0.3610) .. (0.0166,0.4908)
 .. controls (0.0247,0.5642) and (0.0358,0.6382) .. (0.0635,0.7067) .. controls (0.0777,0.7418) and (0.0973,0.7755) .. (0.1254,0.8009)
 .. controls (0.1493,0.8225) and (0.1791,0.8371) .. (0.2104,0.8444) .. controls (0.2518,0.8540) and (0.2952,0.8520) .. (0.3370,0.8442)
 .. controls (0.3945,0.8336) and (0.4496,0.8118) .. (0.5008,0.7836) .. controls (0.5600,0.7511) and (0.6143,0.7098) .. (0.6620,0.6620);
\path[fill=sea!7,draw=sea!61!ink,line width=.42pt](0.6071,0.6071) .. controls (0.6463,0.5679) and (0.6796,0.5228) .. (0.7043,0.4732) .. controls (0.7257,0.4304) and (0.7407,0.3842) .. (0.7455,0.3366)
 .. controls (0.7493,0.2985) and (0.7462,0.2594) .. (0.7337,0.2231) .. controls (0.7222,0.1898) and (0.7026,0.1594) .. (0.6775,0.1347)
 .. controls (0.6459,0.1036) and (0.6068,0.0812) .. (0.5658,0.0643) .. controls (0.5047,0.0392) and (0.4395,0.0245) .. (0.3738,0.0173)
 .. controls (0.2861,0.0078) and (0.1970,0.0058) .. (0.1095,0.0169) .. controls (0.0852,0.0200) and (0.0590,0.0243) .. (0.0416,0.0416)
 .. controls (0.0243,0.0590) and (0.0200,0.0852) .. (0.0169,0.1095) .. controls (0.0058,0.1970) and (0.0078,0.2861) .. (0.0173,0.3738)
 .. controls (0.0245,0.4395) and (0.0392,0.5047) .. (0.0643,0.5658) .. controls (0.0812,0.6068) and (0.1036,0.6459) .. (0.1347,0.6775)
 .. controls (0.1594,0.7026) and (0.1898,0.7222) .. (0.2231,0.7337) .. controls (0.2594,0.7462) and (0.2985,0.7493) .. (0.3366,0.7455)
 .. controls (0.3842,0.7407) and (0.4304,0.7257) .. (0.4732,0.7043) .. controls (0.5228,0.6796) and (0.5679,0.6463) .. (0.6071,0.6071);
\path[fill=sea!10,draw=sea!65!ink,line width=.42pt](0.5398,0.5398) .. controls (0.5708,0.5088) and (0.5966,0.4725) .. (0.6149,0.4327) .. controls (0.6313,0.3968) and (0.6417,0.3580) .. (0.6434,0.3187)
 .. controls (0.6449,0.2838) and (0.6395,0.2485) .. (0.6265,0.2160) .. controls (0.6134,0.1833) and (0.5927,0.1538) .. (0.5673,0.1293)
 .. controls (0.5362,0.0991) and (0.4984,0.0764) .. (0.4586,0.0592) .. controls (0.4129,0.0394) and (0.3638,0.0280) .. (0.3142,0.0237)
 .. controls (0.2497,0.0182) and (0.1842,0.0168) .. (0.1206,0.0287) .. controls (0.0974,0.0331) and (0.0736,0.0403) .. (0.0569,0.0569)
 .. controls (0.0403,0.0736) and (0.0331,0.0974) .. (0.0287,0.1206) .. controls (0.0168,0.1842) and (0.0182,0.2497) .. (0.0237,0.3142)
 .. controls (0.0280,0.3638) and (0.0394,0.4129) .. (0.0592,0.4586) .. controls (0.0764,0.4984) and (0.0991,0.5362) .. (0.1293,0.5673)
 .. controls (0.1538,0.5927) and (0.1833,0.6134) .. (0.2160,0.6265) .. controls (0.2485,0.6395) and (0.2838,0.6449) .. (0.3187,0.6434)
 .. controls (0.3580,0.6417) and (0.3968,0.6313) .. (0.4327,0.6149) .. controls (0.4725,0.5966) and (0.5088,0.5708) .. (0.5398,0.5398);
\path[fill=sea!13,draw=sea!69!ink,line width=.42pt](0.4741,0.4741) .. controls (0.4990,0.4492) and (0.5194,0.4197) .. (0.5334,0.3874) .. controls (0.5466,0.3571) and (0.5541,0.3242) .. (0.5546,0.2911)
 .. controls (0.5551,0.2598) and (0.5491,0.2283) .. (0.5370,0.1994) .. controls (0.5243,0.1691) and (0.5050,0.1418) .. (0.4817,0.1188)
 .. controls (0.4560,0.0935) and (0.4258,0.0726) .. (0.3927,0.0583) .. controls (0.3559,0.0424) and (0.3156,0.0362) .. (0.2755,0.0337)
 .. controls (0.2273,0.0307) and (0.1783,0.0311) .. (0.1314,0.0425) .. controls (0.1097,0.0478) and (0.0881,0.0565) .. (0.0723,0.0723)
 .. controls (0.0565,0.0881) and (0.0478,0.1097) .. (0.0425,0.1314) .. controls (0.0311,0.1783) and (0.0307,0.2273) .. (0.0337,0.2755)
 .. controls (0.0362,0.3156) and (0.0424,0.3559) .. (0.0583,0.3927) .. controls (0.0726,0.4258) and (0.0935,0.4560) .. (0.1188,0.4817)
 .. controls (0.1418,0.5050) and (0.1691,0.5243) .. (0.1994,0.5370) .. controls (0.2283,0.5491) and (0.2598,0.5551) .. (0.2911,0.5546)
 .. controls (0.3242,0.5541) and (0.3571,0.5466) .. (0.3874,0.5334) .. controls (0.4197,0.5194) and (0.4492,0.4990) .. (0.4741,0.4741);
\path[fill=sea!16,draw=sea!73!ink,line width=.42pt](0.4120,0.4120) .. controls (0.4322,0.3918) and (0.4485,0.3678) .. (0.4597,0.3415) .. controls (0.4705,0.3160) and (0.4763,0.2884) .. (0.4765,0.2607)
 .. controls (0.4767,0.2333) and (0.4713,0.2059) .. (0.4609,0.1806) .. controls (0.4500,0.1541) and (0.4338,0.1299) .. (0.4138,0.1094)
 .. controls (0.3959,0.0911) and (0.3742,0.0764) .. (0.3504,0.0670) .. controls (0.3189,0.0545) and (0.2847,0.0498) .. (0.2508,0.0485)
 .. controls (0.2147,0.0472) and (0.1781,0.0492) .. (0.1434,0.0595) .. controls (0.1235,0.0654) and (0.1042,0.0748) .. (0.0895,0.0895)
 .. controls (0.0748,0.1042) and (0.0654,0.1235) .. (0.0595,0.1434) .. controls (0.0492,0.1781) and (0.0472,0.2147) .. (0.0485,0.2508)
 .. controls (0.0498,0.2847) and (0.0545,0.3189) .. (0.0670,0.3504) .. controls (0.0764,0.3742) and (0.0911,0.3959) .. (0.1094,0.4138)
 .. controls (0.1299,0.4338) and (0.1541,0.4500) .. (0.1806,0.4609) .. controls (0.2059,0.4713) and (0.2333,0.4767) .. (0.2607,0.4765)
 .. controls (0.2884,0.4763) and (0.3160,0.4705) .. (0.3415,0.4597) .. controls (0.3678,0.4485) and (0.3918,0.4322) .. (0.4120,0.4120);
\path[fill=sea!19,draw=sea!77!ink,line width=.42pt](0.3556,0.3556) .. controls (0.3719,0.3393) and (0.3851,0.3199) .. (0.3942,0.2987) .. controls (0.4032,0.2777) and (0.4081,0.2549) .. (0.4086,0.2320)
 .. controls (0.4090,0.2092) and (0.4051,0.1863) .. (0.3970,0.1649) .. controls (0.3899,0.1461) and (0.3793,0.1285) .. (0.3650,0.1144)
 .. controls (0.3510,0.1004) and (0.3335,0.0901) .. (0.3149,0.0833) .. controls (0.2898,0.0741) and (0.2629,0.0705) .. (0.2362,0.0702)
 .. controls (0.2096,0.0699) and (0.1827,0.0729) .. (0.1575,0.0816) .. controls (0.1399,0.0877) and (0.1233,0.0970) .. (0.1101,0.1101)
 .. controls (0.0970,0.1233) and (0.0877,0.1399) .. (0.0816,0.1575) .. controls (0.0729,0.1827) and (0.0699,0.2096) .. (0.0702,0.2362)
 .. controls (0.0705,0.2629) and (0.0741,0.2898) .. (0.0833,0.3149) .. controls (0.0901,0.3335) and (0.1004,0.3510) .. (0.1144,0.3650)
 .. controls (0.1285,0.3793) and (0.1461,0.3899) .. (0.1649,0.3970) .. controls (0.1863,0.4051) and (0.2092,0.4090) .. (0.2320,0.4086)
 .. controls (0.2549,0.4081) and (0.2777,0.4032) .. (0.2987,0.3942) .. controls (0.3199,0.3851) and (0.3393,0.3719) .. (0.3556,0.3556);
\path[fill=sea!22,draw=sea!81!ink,line width=.42pt](0.3129,0.3129) .. controls (0.3262,0.2997) and (0.3371,0.2840) .. (0.3447,0.2669) .. controls (0.3522,0.2502) and (0.3567,0.2321) .. (0.3576,0.2139)
 .. controls (0.3584,0.1976) and (0.3563,0.1811) .. (0.3505,0.1658) .. controls (0.3455,0.1523) and (0.3374,0.1399) .. (0.3270,0.1300)
 .. controls (0.3157,0.1192) and (0.3018,0.1113) .. (0.2871,0.1061) .. controls (0.2687,0.0995) and (0.2489,0.0968) .. (0.2294,0.0970)
 .. controls (0.2099,0.0973) and (0.1903,0.1004) .. (0.1722,0.1074) .. controls (0.1575,0.1130) and (0.1437,0.1214) .. (0.1326,0.1326)
 .. controls (0.1214,0.1437) and (0.1130,0.1575) .. (0.1074,0.1722) .. controls (0.1004,0.1903) and (0.0973,0.2099) .. (0.0970,0.2294)
 .. controls (0.0968,0.2489) and (0.0995,0.2687) .. (0.1061,0.2871) .. controls (0.1113,0.3018) and (0.1192,0.3157) .. (0.1300,0.3270)
 .. controls (0.1399,0.3374) and (0.1523,0.3455) .. (0.1658,0.3505) .. controls (0.1811,0.3563) and (0.1976,0.3584) .. (0.2139,0.3576)
 .. controls (0.2321,0.3567) and (0.2502,0.3522) .. (0.2669,0.3447) .. controls (0.2840,0.3371) and (0.2997,0.3262) .. (0.3129,0.3129);
\path[fill=sea!25,draw=sea!85!ink,line width=.42pt](0.2824,0.2824) .. controls (0.2924,0.2724) and (0.3007,0.2606) .. (0.3066,0.2478) .. controls (0.3121,0.2360) and (0.3156,0.2232) .. (0.3163,0.2101)
 .. controls (0.3169,0.1988) and (0.3155,0.1873) .. (0.3114,0.1767) .. controls (0.3077,0.1670) and (0.3018,0.1580) .. (0.2942,0.1508)
 .. controls (0.2860,0.1430) and (0.2759,0.1372) .. (0.2652,0.1334) .. controls (0.2526,0.1289) and (0.2392,0.1270) .. (0.2258,0.1274)
 .. controls (0.2123,0.1277) and (0.1987,0.1304) .. (0.1862,0.1356) .. controls (0.1748,0.1402) and (0.1644,0.1470) .. (0.1557,0.1557)
 .. controls (0.1470,0.1644) and (0.1402,0.1748) .. (0.1356,0.1862) .. controls (0.1304,0.1987) and (0.1277,0.2123) .. (0.1274,0.2258)
 .. controls (0.1270,0.2392) and (0.1289,0.2526) .. (0.1334,0.2652) .. controls (0.1372,0.2759) and (0.1430,0.2860) .. (0.1508,0.2942)
 .. controls (0.1580,0.3018) and (0.1670,0.3077) .. (0.1767,0.3114) .. controls (0.1873,0.3155) and (0.1988,0.3169) .. (0.2101,0.3163)
 .. controls (0.2232,0.3156) and (0.2360,0.3121) .. (0.2478,0.3066) .. controls (0.2606,0.3007) and (0.2724,0.2924) .. (0.2824,0.2824);
\path[fill=sea!28,draw=sea!89!ink,line width=.42pt](0.2564,0.2564) .. controls (0.2625,0.2502) and (0.2677,0.2429) .. (0.2714,0.2350) .. controls (0.2747,0.2278) and (0.2769,0.2200) .. (0.2773,0.2120)
 .. controls (0.2777,0.2050) and (0.2768,0.1980) .. (0.2743,0.1914) .. controls (0.2719,0.1853) and (0.2682,0.1797) .. (0.2635,0.1751)
 .. controls (0.2585,0.1703) and (0.2524,0.1666) .. (0.2459,0.1643) .. controls (0.2385,0.1616) and (0.2307,0.1605) .. (0.2229,0.1608)
 .. controls (0.2148,0.1611) and (0.2067,0.1629) .. (0.1992,0.1661) .. controls (0.1919,0.1693) and (0.1851,0.1739) .. (0.1795,0.1795)
 .. controls (0.1739,0.1851) and (0.1693,0.1919) .. (0.1661,0.1992) .. controls (0.1629,0.2067) and (0.1611,0.2148) .. (0.1608,0.2229)
 .. controls (0.1605,0.2307) and (0.1616,0.2385) .. (0.1643,0.2459) .. controls (0.1666,0.2524) and (0.1703,0.2585) .. (0.1751,0.2635)
 .. controls (0.1797,0.2682) and (0.1853,0.2719) .. (0.1914,0.2743) .. controls (0.1980,0.2768) and (0.2050,0.2777) .. (0.2120,0.2773)
 .. controls (0.2200,0.2769) and (0.2278,0.2747) .. (0.2350,0.2714) .. controls (0.2429,0.2677) and (0.2502,0.2625) .. (0.2564,0.2564);

 \draw[ink!54,line width=.32pt] (0,0)--(1,0);
 \draw[ink,line width=.50pt,-{Stealth[length=1.5mm]}] ({.79+.05*\way},0)--({.79-.05*\way},0);
 \begin{scope}[rotate=45]
\draw[sea!50!black,line width=.52pt,-{Stealth[length=1.28mm,width=1.08mm]}] (0.9362,{.023*\way})--(0.9362,{-.029*\way});
\draw[sea!50!black,line width=.52pt,-{Stealth[length=1.28mm,width=1.08mm]}] (0.7634,{.023*\way})--(0.7634,{-.029*\way});
\draw[sea!50!black,line width=.52pt,-{Stealth[length=1.28mm,width=1.08mm]}] (0.5827,{.023*\way})--(0.5827,{-.029*\way});
\draw[sea!50!black,line width=.52pt,-{Stealth[length=1.28mm,width=1.08mm]}] (0.4426,{.023*\way})--(0.4426,{-.029*\way});
 \end{scope}
 \end{scope}}
\draw[ink!78,dash pattern=on 2pt off 1.8pt,line width=.55pt] (0,0) circle[radius=1.3986cm];
\end{scope}
\node[ink] at (0,-1.145) {Vorticity};
\node[ink] at (2.58,-1.145) {Streamlines of the velocity};
\end{tikzpicture}
\figcap{quadrupole}{The contours illustrate the disk example. The vorticity vanishes outside the dashed
disk $D$. Its velocity carries particles across $\partial D$
along the vertical diameter.}
\end{figure}

\step{Prescribing interior velocities and approximating wall traces}
In the example a single $X=K\zeta$ moves fluid along a
diameter. To transport vorticity through the entire domain
we shall need two independent velocities at each point.
In a bounded domain we shall also use the freedom to vary
the tangential velocity $g_X=X\cdot\tau$ on the wall.
These traces satisfy a restriction. For every affine
function $a$ on the plane, Green's identity gives
\[
 \intb a\,g_X\dd s=\intb a\,\partial_n\dD\zeta\dd s
     =\int_\Omega a\zeta\dd x=0 ,
\]
since $a$ is harmonic and $\zeta\in\cD(D)$.

We claim that there are no further restrictions in the
following sense. Fix distinct interior points $x_1,\ldots,x_N$.
As $\zeta$ varies over $\cD(D)$ the vectors
$(X(x_1),\ldots,X(x_N),g_X)$ are dense in
$(\R^2)^N$ times the orthogonal complement in $L^2(\oo)$
of the affine traces. On the torus we omit the last factor.
In particular the point values can be prescribed exactly,
since their range is a linear subspace of a finite-dimensional
space.

To prove the claim by duality, take $a_i\in\R^2$ and, in
the bounded case, $h\in L^2(\oo)$. Choose a smaller disk
$D'\Subset D$ avoiding all $x_i$ and suppose that
\[
   T(w)=\sum_i a_i\cdot Kw(x_i)+\intb h\, (Kw\cdot\tau)\dd s
\]
annihilates $\cD(D')$, omitting the wall term on the torus.
By elliptic regularity $T$ is a distribution on interior
tests. For $\varphi$ compactly supported in the interior,
$K\Delta\varphi=J\nabla\varphi$, so
$T(\Delta\varphi)=\sum_i a_i\cdot J\nabla\varphi(x_i)$.
Thus $T$ is harmonic off the specified points. On $D'$ it
factors through the four moments as in Lemma~\ref{lem:mom}
and hence belongs to $\cQ$. Harmonicity rules out the
quadratic term. By unique continuation the same affine
function represents $T$ throughout the punctured domain.
On the torus we apply this argument on the connected plane
with all periodic copies of the points removed.

There could still be a distribution supported at the points.
To determine $a_i$, take $\varphi$ supported in a small chart
about $x_i$, disjoint from the other points, and affine
near $x_i$. Since $\Delta\varphi$ vanishes near all the
points, we can pair it with the affine representative of
$T$, obtaining zero by integration by parts. Hence
$a_i\cdot J\nabla\varphi(x_i)=0$ for arbitrary gradient
and $a_i=0$. This proves the assertion on the torus.

In the bounded domain $T$ is now harmonic everywhere and bounded
on $L^2$ by the trace estimate. The same affine function
therefore represents it on all of $L^2$. Testing with
$\Delta v$ for smooth $v$ vanishing on the wall and using
Green's identity, we see that $h$ and the affine trace
agree against every such normal derivative. These include
all smooth functions, by extending along the normal,
multiplying by signed distance and cutting off in a boundary strip.
This proves joint density.

\subsection{Two admissible fields}
To use a field $X=K\zeta$ in a constant Euler trajectory,
the interaction rule~\eqref{eq:mix} requires both the velocity
and the force maintaining it to lie in $E$. We shall prove
\be\label{d:allfields}
                 X,B(X)\in E\quad(\zeta\in\cD(D)).
\ee
The first inclusion follows from Lemma~\ref{lem:mom}. For
the second we know that $\curl B(X)=X\cdot\nabla\zeta$ is
supported in $D$, but its four moments need not vanish.
Call $X=K\zeta$ with $\zeta\in\cD(D)$ \emph{admissible} if
$X\cdot\nabla\zeta\in\cD(D)$ as well. For such a field both
inclusions follow from the lemma. It will suffice to write
$X$ as the average of two admissible fields, since
\eqref{eq:mix} then supplies the cross term in $B(X)$.

\step{The torus}
Split $\zeta$ into its even and odd parts under reflection
$R(x_1,x_2)=(x_1,-x_2)$ in a lattice axis through the centre
of $D$. Since reflection preserves $D$ and $\cQ$, both parts
belong to $\cD(D)$. Consider either part, still denoted by
$\zeta$, and write $\zeta(Rx)=\sigma\zeta(x)$ with
$\sigma=\pm1$. The stream function has the same parity, so
$X(Rx)=-\sigma RX(x)$ whereas
$\nabla\zeta(Rx)=\sigma R\nabla\zeta(x)$. It follows that
$X\cdot\nabla\zeta$ is odd and its constant and quadratic
moments vanish. Its first moments vanish as well, since
\[
 \int_D x_i X\cdot\nabla\zeta\dd x
   =-\int_{\T^2} X_i\zeta\dd x=0,\quad i=1,2 ,
\]
by compact support of $\zeta$ in $D$ and skew-adjointness
of each component of $K$ on the torus.

Doubling the two fields obtained from this decomposition
gives an admissible pair with average equal to the original
$X$. As $X$ varies, such fields span the plane at each point
by the point-value argument above. Lemma~\ref{lem:mom}
gives the self-interactions in $E$ and \eqref{eq:mix}
gives the cross term, proving~\eqref{d:allfields}.

\step{A bounded domain}
In a general bounded domain the stream function need not
inherit the symmetry of a vorticity supported in the disk.
We shall instead express the moments of $X\cdot\nabla\zeta$
in terms of the tangential velocity on the wall and use
the density of the wall traces to cancel these moments.
The construction allows us to keep the values of finitely
many linear functionals fixed.

\begin{lemma}[Two fields agreeing on finitely many linear functionals]\label{lem:twofields}
In a bounded domain, let $X\in K\cD(D)$ and fix a finite,
possibly empty list of linear functionals on $K\cD(D)$.
Then $X$ is the average of two admissible fields, each of which
agrees with $X$ on all the listed functionals. In particular,
one may prescribe their common values at any finite list of distinct
interior points by first prescribing those of $X$.
\end{lemma}

\begin{proof}
The four moments pair $\curl B(X)$ with the functions
$p\in\cQ$. The associated vector fields $\xi=J\nabla p$
are infinitesimal rigid motions, since the Hessian of $p$
is a scalar multiple of the identity. We have
\be\label{wall}
 (p,\curl B(X))=-\int_\Omega\zeta JX\cdot\xi\dd x
                   =\tfrac12\intb g_X^2\,\xi\cdot n\dd s .
\ee
Indeed, $\curl B(X)=X\cdot\nabla\zeta$ is supported in $D$.
Integration by parts gives the first equality, since
$X\cdot\nabla p=JX\cdot\xi$. In
$\zeta JX=(X\cdot\nabla)X-\nabla |X|^2/2$ the convection
pairs to zero with $\xi$ by tangency of $X$ and skew
symmetry of $\nabla\xi$. The gradient contributes just the
displayed wall integral because $\Div\xi=0$ and
$|X|^2=g_X^2$ on the wall. For a related identity with rigid
motions in three dimensions, see~\cite[(12.4)]{LLWZ}.

Let $b_1,\ldots,b_d$ be a basis of the normal components
$\xi\cdot n$ obtained as $p$ runs over $\cQ$. Write
$\mathbf b=(b_1,\ldots,b_d)$ and
\[
             Q(H)=\intb\mathbf b\,g_H^2\dd s,\quad H\in K\cD(D).
\]
Thus $Q(H)=0$ is equivalent to admissibility. We seek a
correction $H$ such that both $X+H$ and $X-H$ are
admissible. This requires $Q(H)=-Q(X)$ and the vanishing
of the mixed term, which imposes only linear conditions
on $H$. We therefore prove that $Q$ takes every value in
$\R^d$ even under any finite list of homogeneous linear
conditions on $H$. If $d=0$ the claim is immediate.

\step{Localising the wall traces}
For each unit $a\in\R^d$, $a\cdot\mathbf b$ is nonzero
by linear independence. Its integral vanishes by the
divergence theorem applied to the corresponding rigid
motion, so it is negative somewhere. By compactness of the
unit sphere we may choose finitely many wall points $s_i$
and $\delta>0$ with $\min_i a\cdot\mathbf b(s_i)<-2\delta$
for every unit $a$. If $g_{H_i}$ had unit norm and were
concentrated near $s_i$, then $Q(H_i)$ would be close to
$\mathbf b(s_i)$. To combine such fields without introducing
mixed terms, we choose them successively so as to satisfy
the prescribed homogeneous conditions and
\[
 |Q(H_i)-\mathbf b(s_i)|<\delta,\quad
 \intb\mathbf b\,g_{H_i}g_{H_j}\dd s=0\quad(j<i).
\]

At step~$i$ let~$W$ be the common kernel in~$K\cD(D)$ of the
prescribed functionals and the orthogonality conditions with~$j<i$.
The closure of its traces has finite codimension in~$L^2(\oo)$.
Indeed, adjoining the traces of a finite-dimensional complement
of~$W$ gives a closed space containing all traces from~$K\cD(D)$,
whose closure has finite codimension by the density argument above.
This works even for discontinuous linear functionals.

On an arc where~$|\mathbf b-\mathbf b(s_i)|<\delta/2$ the space
of~$L^2$ functions supported there is infinite dimensional. It thus
contains a unit vector~$g$ in the closure of the traces of~$W$.
Since~$g^2$ has mass one, its integral against~$\mathbf b$ lies
within~$\delta/2$ of~$\mathbf b(s_i)$. Approximate~$g$ by~$g_{H_i}$
with~$H_i\in W$. Squaring is continuous from~$L^2$ to~$L^1$, so a
sufficiently close approximation gives both requirements.

Every open half-space through zero therefore contains some
$Q(H_i)$. By separation, zero lies in the interior of their
convex hull, so every vector is $\sum_i t_i Q(H_i)$ with
$t_i\ge0$. The orthogonality above makes this sum equal to
$Q(\sum_i\sqrt{t_i}H_i)$, as required.

\step{Cancelling the moments with both signs}
Require the prescribed linear functionals to vanish on $H$
and impose $\intb\mathbf b\,g_Xg_H\dd s=0$. Under these
linear conditions choose $Q(H)=-Q(X)$. Then
$Q(X\pm H)=Q(X)+Q(H)=0$. Both fields are admissible, their
average is $X$, and each has the prescribed functional
values. To impose point values we first choose $X$ by
the interpolation argument above and include the components
of the evaluations among the linear functionals.
\end{proof}

\figref{wallcone} shows how positive combinations give the required
correction to the wall moments.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,inner sep=2pt,line join=round]
 \node[font=\small\bfseries] at (0,2.53) {Wall moments surround zero};
 \node[font=\small\bfseries] at (7.65,2.53) {A positive combination};
 \coordinate (A) at (2.16,-.30);
 \coordinate (B) at (-.68,1.73);
 \coordinate (C) at (-1.52,-1.69);
 \filldraw[fill=ink!6,draw=ink!55] (A)--(B)--(C)--cycle;
 \draw[sea,thick,->] (0,0)--(A) node[right] {$Q(H_1)$};
 \draw[rust,thick,->] (0,0)--(B) node[above] {$Q(H_2)$};
 \draw[ink,thick,->] (0,0)--(C) node[below] {$Q(H_3)$};
 \fill[ink] (0,0) circle(1.6pt) node[above right] {$0$};
 \draw[ink!28] (3.84,-2)--(3.84,2.05);
 \begin{scope}[shift={(6.55,-.78)}]
  \coordinate (P) at (3.24,-.45);
  \coordinate (Q) at (-.85,2.1625);
  \coordinate (R) at (2.39,1.7125);
  \fill[sea!6] (0,0)--(P)--(R)--(Q)--cycle;
  \draw[ink!60,dashed] (P)--(R)--(Q);
  \draw[sea,very thick,->] (0,0)--(P) node[midway,below=4pt] {$t_1 Q(H_1)$};
  \draw[rust,very thick,->] (0,0)--(Q) node[midway,left] {$t_2 Q(H_2)$};
  \draw[ink,very thick,->] (0,0)--(R) node[above right] {$-Q(X)$};
  \fill[ink] (0,0) circle(1.6pt) node[below left] {$0$};
 \end{scope}
\end{tikzpicture}
\figcap{wallcone}{An illustration in the moment plane ($d=2$).
Since the convex hull contains a neighbourhood of zero, a positive
multiple of it contains $-Q(X)$. Here two vectors suffice.
Vanishing mixed moments let us lift the sum to
$H=\sqrt{t_1}H_1+\sqrt{t_2}H_2$. Then $Q(X+H)=Q(X-H)=0$.}
\end{figure}

For each of the two fields $X_\pm$, both the velocity and its
convection belong to $E$ by Lemma~\ref{lem:mom}. Hence
$L_{X_\pm}X\in E$ by \eqref{eq:mix}. Averaging in the first
argument gives $2B(X)\in E$, proving \eqref{d:allfields}.

We can now see a restriction imposed by the shape of the
boundary on the four local moments. Let $p\in\cM^\perp$ and
write $p_D\in\cQ$ for the polynomial agreeing with $p$ on
$D$ by Lemma~\ref{lem:mom}. We need no information on $p$
outside $D$, since $\curl B(X)$ is supported in $D$ and
belongs to $\cM$ by~\eqref{d:allfields}. Thus
$(p_D,\curl B(X))=(p,\curl B(X))=0$ for every such $X$.
Writing $(J\nabla p_D)\cdot n=a\cdot\mathbf b$ and
applying~\eqref{wall} gives $a\cdot Q(X)=0$ for every $X$.
By surjectivity of $Q$, $a=0$. Consequently $p_D$ has
zero tangential derivative on the wall and is constant
on the connected boundary.

\subsection{Transport of the quotient}\label{sec:quotient}

We know that the classes represented by vorticities supported
in $D$ span a space $F_D$ of dimension at most four. To show
that these classes exhaust $L^2/\cM$ we shall carry tests
from $D$ to other parts of the domain. Two evolutions enter
the argument. The particle flow transports the support of
a test, whereas it is the \emph{linearised Euler equation}
that preserves the space of admissible velocity increments.
The two evolutions differ by a source confined to $D$.

Consider the closed space
\begin{equation*}
 \mathcal N=\pi^{-1}(F_D)=\cM+\co(D)\,.
\end{equation*}
Closedness follows from finite dimensionality of~$F_D$.
For~$X=K\zeta$ with~$\zeta\in\cD(D)$, denote the particle flow
by~$\Phi_X^t$ and the linearised vorticity group by~$V_X(t)$, fixing
constants on the torus. By~\eqref{d:allfields} and~\eqref{eq:mix},
the linearised velocity group preserves~$E$.
Since~$KV_X(t)w=U_X(t,0)Kw$ by~\S\,\ref{app:linear}, we
have~$V_X(t)\cM=\cM$.

To prove invariance of~$\mathcal N$ it suffices to follow finitely
many functions~$f_i\in\co(D)$ whose classes span~$F_D$. The equation
for~$w=V_X(t)f_i$ reads
\begin{equation*}
 (\partial_t+X\cdot\nabla)w=-(Kw)\cdot\nabla\zeta\,.
\end{equation*}
Both the initial support and the support of the source lie in a
fixed compact subset of~$D$. For sufficiently small~$|t|$ all their
images up to time~$t$ remain in~$D$, simultaneously for every~$i$.
Hence~$V_X(t)f_i\in\co(D)$ by~\eqref{r:evolution}. This
proves~$V_X(t)\mathcal N\subset\mathcal N$ for small times of both
signs, and iteration gives equality for all times.

Now transport a smooth test~$f\in\mathcal N$ passively, as in
\figref{move}. For~$f_t=f\circ\Phi_X^{-t}$ the same source appears
with the opposite sign in the linearised equation,
\begin{equation*}
 (\partial_t+\cL_X)f_t=(Kf_t)\cdot\nabla\zeta\in\co(D)\subset\mathcal N\,.
\end{equation*}
Duhamel's formula and closedness give~$f_t\in\mathcal N$, or
equivalently~$\pi f_t\in F_D$, even after the support has left~$D$.

It remains to see how far such flows can carry a test.
At each interior point $x$ we can choose two fields $X_1,X_2$
with independent values. The derivative at zero of
$(s,t)\mapsto\Phi_{X_2}^t\Phi_{X_1}^s(x)$ has columns
$X_1(x),X_2(x)$. By the inverse function theorem the points
reachable from $x$ by finite compositions of these flows
contain a neighbourhood of $x$. Since each flow is invertible,
all orbits are open, and connectedness gives a single orbit.

Consequently the images of $D$ under finite compositions of
these flows cover the domain. A partition of unity splits
any compactly supported smooth test $f$ into finitely many
pieces supported in such images. Pull each piece back to $D$
and apply the preceding argument successively along the
forward flows. Its class stays in $F_D$ at each step, hence
$\pi f\in F_D$. By density and finite dimensionality,
\[
                     r:=\dim(L^2/\cM)=\dim F_D\le4 .
\]

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line cap=round,line join=round]
\node[font=\small\bfseries] at (0,2.33) {Linearised flow, short step};
\node[font=\small\bfseries] at (7.81,2.33) {Passive transport, later time};
\draw[ink!25] (2.89,-1.94)--(2.89,2.53);
\begin{scope}[xshift=7.81cm]
  \filldraw[ink!64,fill=ink!2]
    (-4.26,0) .. controls (-4.24,2.83) and (-1.86,1.94) .. (.22,1.64)
    .. controls (2.03,1.39) and (4.24,1.92) .. (4.32,.15)
    .. controls (4.41,-1.68) and (2.38,-1.62) .. (.13,-1.68)
    .. controls (-1.78,-1.73) and (-4.25,-2.70) .. cycle;
  \node at (3.62,-.65) {$\Omega$};
\end{scope}
\foreach \dx in {0,5.72}{
  \begin{scope}[xshift=\dx cm]
    \filldraw[ink!80,densely dashed,fill=white] (0,0) circle(1.78);
    \node at (-1.06,.93) {$D$};
    \filldraw[draw=rust,fill=rust!19] (-.46,-.63) ellipse (.50 and .31);
    \node[rust] at (-.46,-1.19) {$\supp\zeta$};
  \end{scope}}
\draw[sea!80,dashed] (.65,.73) ellipse (.47 and .30);
\filldraw[draw=sea,fill=sea!15] (-.34,.47) ellipse (.47 and .30);
\node[sea] at (-.34,1.12) {$f_i$};
\draw[sea,thick,->] (-.34,.47) to[bend left=10] (.65,.73);
\draw[rust,dashed] (.60,-.40) ellipse (.50 and .31);
\draw[rust,thick,->] (-.46,-.63) to[bend right=8] (.60,-.40);
\filldraw[draw=sea,fill=sea!15] (5.66,.47) ellipse (.52 and .36);
\node[sea] at (5.66,1.14) {$f$};
\begin{scope}[shift={(10.39,.35)},xslant=-.48]
  \filldraw[draw=sea,fill=sea!15] (0,0) ellipse (.52 and .36);
\end{scope}
\node[sea] at (10.39,1.10) {$f_t$};
\draw[sea,thick,->] (5.66,.47) .. controls (7.01,.93) and (8.48,1.02) .. (10.39,.35);
\node[sea] at (8.01,1.12) {$\Phi_X^t$};
\node at (8.88,-.57) {$\pi f_t\in F_D$};
\node at (0,-2.36) {$\displaystyle(\partial_t+X\cdot\nabla)w=
   \textcolor{rust}{-(Kw)\cdot\nabla\zeta}$};
\node at (7.81,-2.36) {$\displaystyle(\partial_t+\cL_X)f_t=
   \textcolor{rust}{+(Kf_t)\cdot\nabla\zeta}$};
\end{tikzpicture}
\figcap{move}{Schematic supports. Left, the short-time images of
$\supp f_i$ and $\supp\zeta$ (dashed) stay inside $D$. This gives
invariance of $\mathcal N$ under $V_X$ by iteration. Right, the
passive test can leave $D$. Its source in the linearised equation
stays in $D$, so Duhamel's formula keeps $f_t$ in $\mathcal N$.}
\end{figure}

\step{Local saturation outside a finite set}
The dimension bound alone does not yet tell us which
functionals can annihilate $\cM$. To identify them with
polynomials, we shall first recover the local stress
condition near all but at most $2r$ points.

Call a disk locally saturating if all the interactions
in~\eqref{eq:local} on that disk belong to $E$. Suppose
$2r+1$ distinct points have no locally saturating neighbourhood.
Choose mutually disjoint chart disks centred there.
In each such disk $B(p,4\rho)$ use a nonzero radial stream
function supported in $B(0,\rho/2)$ for both factors in
Lemma~\ref{lem:mixed-translates}. Some pair of translates
must give steady fields $u_i,v_i$ with $L_{u_i}v_i\notin E$,
or the lemma would give saturation on $B(p,\rho/2)$.

Put~$N=2r+1$. Choose a linear functional~$\ell$ on~$H_j/E$ nonzero
on all~$[L_{u_i}v_i]$ by avoiding finitely many proper hyperplanes
in the dual of their span and extending. Changing the signs of
the~$v_i$ if necessary, arrange that~$d_i=\ell([L_{u_i}v_i])>0$
for every~$i$. To make the diagonal products squares, we use
the same coefficients in both sums. We seek~$a\in\R^N\setminus\{0\}$
such that
\begin{equation*}
 u(a)=\sum_i a_i u_i\in E,\qquad v(a)=\sum_i a_i v_i\in E\,.
\end{equation*}
Since~$u(a)=K\curl u(a)$ and likewise for~$v(a)$, both classes
in~$H_j/E$ lie in the image of~$L^2/\cM$ under~$[w]\mapsto[Kw]$.
Each membership condition therefore imposes at most~$r$ homogeneous
linear constraints. With~$2r+1$ coefficients we have a nonzero
common solution (\figref{diagonal}). The disks are disjoint,
so~$u(a)$ is steady and~$L_{u_i}v_j=0$ for~$i\ne j$.
Applying~\eqref{eq:mix} gives the contradiction
\begin{equation*}
 0=\ell([L_{u(a)}v(a)])=\sum_{i=1}^N d_i a_i^2>0\,.
\end{equation*}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line join=round]
\node[font=\small\bfseries] at (0,1.94) {Disjoint disks};
\node[font=\small\bfseries] at (4.87,1.94) {Pairings};
\node[font=\small\bfseries] at (10.24,1.94) {Common coefficients};
\foreach \xx/\yy/\i in {-1.02/.61/1,1.02/.61/2,0/-1.02/3}{
 \begin{scope}[shift={(\xx,\yy)}]
  \draw[ink!55,densely dashed] (0,0) circle(.85);
  \filldraw[fill=sea!13,draw=sea] (-.26,0) circle(.47);
  \filldraw[fill=rust!12,draw=rust] (.26,0) circle(.47);
  \begin{scope}
   \clip (-.26,0) circle(.47);
   \fill[ink!75] (.26,0) circle(.47);
  \end{scope}
  \draw[sea] (-.26,0) circle(.47);
  \node[sea] at (-.44,0) {$u_{\i}$};
  \node[rust] at (.44,0) {$v_{\i}$};
 \end{scope}}
\draw[ink!60,->] (2.03,0)--(2.8,0);
\begin{scope}[shift={(5.12,-.25)},x=.81cm,y=-.81cm]
 \foreach \i in {1,2,3}{
   \node[rust] at (\i-2,-1.94) {$v_{\i}$};
   \node[sea] at (-1.97,\i-2) {$u_{\i}$};
   \foreach \j in {1,2,3}{
    \ifnum\i=\j
     \fill[ink] (\j-2.47,\i-2.47) rectangle (\j-1.53,\i-1.53);
     \node[white] at (\j-2,\i-2) {$d_{\i}$};
    \else
     \fill[ink!5] (\j-2.47,\i-2.47) rectangle (\j-1.53,\i-1.53);
     \node[ink!65] at (\j-2,\i-2) {$0$};
    \fi}}
\end{scope}
\draw[ink!60,->] (6.65,0)--(7.46,0);
\begin{scope}[shift={(10.24,-.08)}]
 \coordinate (W) at (1.26,.17);
 \coordinate (P) at (.87,-.62);
 \coordinate (Q) at (.12,1.31);
 \filldraw[fill=rust!12,draw=rust,thick]
   ($-1*(W)-(Q)$)--($(W)-(Q)$)--($(W)+(Q)$)--($(Q)-(W)$)--cycle;
 \filldraw[fill=sea!20,fill opacity=.68,draw=sea,thick]
   ($-1*(W)-(P)$)--($(W)-(P)$)--($(W)+(P)$)--($(P)-(W)$)--cycle;
 \draw[rust,thick] ($(Q)-(W)$)--($-1*(W)$) (W)--($(W)+(Q)$);
 \draw[rust] (-.88,.86)--(-1.42,1.19) node[left,inner sep=2pt] {$v(a)\in E$};
 \draw[sea] (1.50,-.39)--(1.87,-.95) node[below,inner sep=2pt] {$u(a)\in E$};
 \draw[ink,line width=1.3pt] ($-1*(W)$)--(W);
 \fill[ink] (0,0) circle(1.65pt) node[below,inner sep=3.5pt] {$0$};
 \fill[ink] ($.46*(W)$) circle(2pt) node[above,inner sep=4pt] {$a$};
\end{scope}
\end{tikzpicture}
\figcap{diagonal}{Schematic case $r=1$, $N=3$ with two independent
constraints. Only supports in the same disk overlap, so the matrix
of $\ell([L_{u_i}v_j])$ is diagonal with $d_i>0$ after the sign
choices. The two kernel planes meet along a line of common solutions,
from which we choose $a\ne0$.}
\end{figure}

Thus at most $2r$ points lack a locally saturating
neighbourhood. By Lemma~\ref{lem:mom} every $p\in\cM^\perp$
is locally a member of $\cQ$ off these points. Polynomials
agreeing almost everywhere on an overlap coincide. A connected
planar domain stays connected after finitely many points are
removed, hence $p$ agrees almost everywhere with one polynomial.
On the torus, argue on the plane with the discrete set of all
period copies of the exceptional points removed. The polynomial
is then periodic, hence constant, and vanishes by orthogonality
to the constants in $\cM$. It follows that $\cM=L^2$.
Reconstruction then gives $H_1\subset E$, hence $E=H_j$
by density in the corresponding topology.

\step{The remaining directions in a bounded domain}
In the bounded case, the global polynomial coincides on
the original disk with $p_D$ and so coincides everywhere
with its polynomial extension. By the wall argument above it
is therefore constant on $\oo$. Write $\cP$ for the space
of polynomials in $\cQ$ which are constant on $\oo$.
A nonconstant affine polynomial cannot have a closed curve
as a level set. Completing the square in a polynomial with
nonzero quadratic coefficient shows that its only level
curves are circles. Thus $\cP$ consists of constants except
on a disk, where $\cP=\spn\{1,q\}$ with $q$ as
in~\eqref{d:moment}.

We have proved $\cM^\perp\subset\cP$, hence
$K(\cP^\perp)\subset E$. In $H_1$ the space $K(\cP^\perp)$
is $\ker C$, with the additional constraint $m=0$ on a disk.
For the energy topology its orthogonal complement in $H$ is
\[
          J\nabla\big(H^1_0(\Omega)\cap\cP\big),
\]
since $H=J\nabla H^1_0(\Omega)$ and
$(J\nabla h,Kw)=-(h,w)$. Thus orthogonality to all
$Kw$ with $w\perp\cP$ amounts to $h\in\cP$. A constant
in $H^1_0(\Omega)$ must vanish, so the complement is
trivial except on a disk. There $h$ is a multiple of
$q$, and $J\nabla q=2J(x-x_0)$ spans the complement.
In either topology a profile of nonzero angular momentum
supplies the missing direction.

For the matching upper bounds, circulation in $H_1$ is preserved
by every linearised Euler evolution by integration of the curl
equation. On a disk angular momentum is also preserved, by
testing $L_Y z$ against $J(x-x_0)$ and using tangency and
skew symmetry against $Y\otimes z+z\otimes Y$. This extends
by continuity to energy. The kernels listed in the theorem
which contain the initial profiles thus have the return
property. Minimality now supplies the reverse inclusions
and gives the equality asserted in Theorem~\ref{th:control}.

\subsection{The missing moment on a disk}\label{sec:disk-moment}
If any of the four return spaces satisfies~\eqref{eq:local},
then so does~$\cS_0$ by the inclusions after Definition~\ref{def:local}.
The energy column of Theorem~\ref{th:control} gives~$\cS_0=H_0$
unless the domain is a disk and every profile has zero angular
momentum, in which case~$\cS_0=\ker m$. By Proposition~\ref{prop:return},
$\cS_0\subset\cA_0$. Thus~$\cA_0=H_0$ in the first case, while
on the exceptional disk we have so far only~$\ker m\subset\cA_0$.

\step{Changing angular momentum by viscous diffusion}
On the exceptional disk the available increments can change
the shape of the velocity field while leaving its moment
fixed. We use this freedom to arrange that the viscous term
changes the moment at a prescribed rate. For this we need
a field $U$ with $m(U)=0$ but $m(\Delta U)=1$. A circular
field is particularly useful since its convection is a
gradient, however large its amplitude.

Choose $f\in\co(\Omega)$ radial about $x_0$ with
$\int_\Omega f\dd x=1$. To obtain unit moment for
$\Delta U$, the curl $\zeta$ of $U$ should have integral
$1/4$, since $\Delta q=4$. We can then impose $m(U)=0$
by adding a multiple of $\Delta f$ to $\zeta$ without
changing this integral.
For $q(x)=|x-x_0|^2-R_0^2$ put
\[
 b_f=\int_\Omega qf\dd x,\quad
 \zeta=\frac14 f-\frac{b_f}{16}\Delta f .
\]
Since $\int_\Omega\Delta f\dd x=0$ and
$\int_\Omega q\Delta f\dd x=\int_\Omega f\Delta q\dd x=4$,
we have $\int_\Omega\zeta\dd x=1/4$ and
$\int_\Omega q\zeta\dd x=0$.
Thus, for $U=K\zeta$ and $V_1=\Delta U=J\nabla\zeta$,
the moment formula after~\eqref{d:moment} gives
\[
 m(U)=0,\quad m(V_1)=\int_\Omega q\Delta\zeta\dd x
       =4\int_\Omega\zeta\dd x=1 .
\]
By radial symmetry of the Dirichlet problem both fields are
circular, so every linear combination is tangent to the
level circles of its vorticity.

Take $\nu\in[\nu_-,\nu_+]$ and $\|F\|_{L^2_{t,x}}\le R_*$
as in Subsection~\ref{sec:passages}. On $I=[a,b]$ of
length $h$, let the incoming velocity $v_0$ and desired
final velocity $v_*$ vary over compact energy sets. Since
we can supply any increment in $\ker m$ at either endpoint,
the intervening evolution need only bring the moment from
$m(v_0)$ to $m(v_*)$. Let $\ell$ interpolate linearly
between these two values and take the comparison path
\[
          Y(t)=\nu^{-1}\ell' U+\ell(t)V_1 .
\]
Its moment is $\ell(t)$ and its convection projects to zero.
The coefficient of the first field is chosen so that
$\nu\Delta(\nu^{-1}\ell' U)=\ell' V_1$ cancels the time
derivative of the second. Thus
$\partial_tY-\nu\Delta Y=-\nu\ell\Delta V_1$.

This choice of $Y$ separates the part of the motion that must
be produced by viscosity from the two velocity increments that
leave the moment unchanged (\figref{diskmoment}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,inner sep=2pt,line join=round]
 \node[font=\small\bfseries] at (3.31,3.89) {Jumps in $\ker m$};
 \node[font=\small\bfseries] at (11.45,3.89) {Moment on $[a,b]$};
 \foreach \y/\val in {.38/0,2.88/*}{
  \draw[ink!42,dashed] (-.15,\y)--(7.3,\y);
  \node[ink,left] at (-.15,\y) {$m(v_{\val})$};}
 \draw[sea,line width=1.12pt,->] (.26,.38)--(2.66,.38);
 \draw[rust,line width=1.12pt,->] (2.66,.38)--(4.26,2.88)
    node[midway,left=5pt] {$Y(t)$};
 \draw[sea,line width=1.12pt,->] (4.26,2.88)--(6.96,2.88);
 \fill[ink] (.26,.38) circle(1.65pt) node[below=2pt] {$v_0$};
 \fill[ink] (2.66,.38) circle(1.65pt) node[below=2pt] {$Y(a)$};
 \fill[ink] (4.26,2.88) circle(1.65pt) node[above=2pt] {$Y(b)$};
 \fill[ink] (6.96,2.88) circle(1.65pt) node[above=4pt] {$v_*$};
 \draw[rust,thick,->] (4.68,.80)--(5.448,2) node[midway,right=6pt] {$V_1$};
 \draw[ink!28] (8.02,0)--(8.02,3.64);
 \draw[ink,->] (8.92,.05)--(8.92,3.18) node[above] {$m$};
 \draw[ink,->] (8.92,.05)--(13.88,.05) node[right] {$t$};
 \draw[ink!42,dashed] (8.92,2.88)--(13.56,2.88)--(13.56,.05)
 (8.92,.38)--(9.42,.38)--(9.42,.05);
 \draw[rust,line width=1.12pt] (9.42,.38)--(13.56,2.88) node[midway,above left=2pt] {$\ell(t)$};
 \foreach \x/\y/\l in {9.42/.38/a,13.56/2.88/b}{
    \fill[ink] (\x,\y) circle(1.65pt);
    \node[below] at (\x,.03) {$\l$};}
\end{tikzpicture}
\figcap{diskmoment}{A schematic projection of the comparison path
with moment as vertical coordinate, drawn for $\ell'>0$. Both jumps
are horizontal. On the intervening segment the coefficient of $U$
is constant, and $\nu\Delta(\nu^{-1}\ell' U)=\ell' V_1$ supplies
the entire derivative of $Y$. Since $m(V_1)=1$, the moment has
slope $\ell'$.}
\end{figure}

The ideal increments $Y(a)-v_0$ and $v_*-Y(b)$ belong to
$\ker m$. If we let the fluid evolve freely between them,
the final error is exactly $S_{b,a}Y(a)-Y(b)$. Although
the first coefficient in $Y$ can be of order $h^{-1}$, it
does not enter the residual. Indeed, in~\eqref{energy}
we have
\[
 \begin{aligned}
 \int_I\|\nabla Y\|_\infty\dd t
 &\le C(h|\ell'|+h\|\ell\|_\infty),\\
 \int_I\|PF+\nu\ell\Delta V_1\|_2\dd t
 &\le R_*\sqrt h+\nu_+h\|\ell\|_\infty\|\Delta V_1\|_2 .
 \end{aligned}
\]
Since $h|\ell'|=|m(v_*)-m(v_0)|$ and $\|\ell\|_\infty$
are uniformly bounded, the first integral stays bounded
and the second tends to zero. We choose $h$ small enough
to control the free evolution error. With $h$ now fixed,
both increments range over compact subsets of $\ker m$,
so we can realise them to arbitrary accuracy, continuously
in $v_0,v_*,\nu$ and independently of $F$. Only the
coefficient of $U$ in the comparison path uses the viscosity.

\begin{proof}[Completion of the interior theorems]
We verify the hypothesis of Proposition~\ref{prop:write} by
steering the velocity at a time $b<T$ to within $\gamma$
of $M(b)+Kw$, uniformly over the compact family of test
vorticities $w\in\mathcal K$. Here $M$ is zero in the
bounded case and the prescribed mean on the torus.
Fix the data with $\nu\in[\nu_-,\nu_+]$ and
$\|F\|_{L^2_{t,x}}\le R_*$. For $b/2\le a\le b$ let
$v_a=S_{a,0}u_0$. By continuity these velocities range
over a compact set in energy. Outside the exceptional
disk case consider the increments
\[
                Kw-(v_a-M(a)),\quad w\in\mathcal K .
\]
Since $v_a-M(a)$ has zero mean on the torus, the increments
range in either geometry over a compact subset of
$H_0=\cA_0$. Hence, for $a<b$ sufficiently close to $b$,
the controls of Subsection~\ref{sec:passages} approximate
$Kw+M(a)$ to within $\gamma/2$ at $b$, continuously in
$w$. Choosing $a$ also so that $\|M(a)-M(b)\|_2<\gamma/2$
gives the required accuracy. In the exceptional disk case
we instead use the two velocity increments above with
$v_0=v_a$ and $v_*=Kw$, first choosing $b-a$ small and then
realising the increments.

In both cases, the controls have common compact support in
$(a,b)$ and give~\eqref{eq:strongH}. Proposition~\ref{prop:write}
therefore gives the control conclusions. This finishes
Theorem~\ref{th:control} and, by Section~\ref{sec:examples},
Theorems~\ref{cor:one} and~\ref{th:periodic}.
\end{proof}

\begin{example}[No applied torque]\label{ex:zero-moment}
On a disk, $m(Z_z[k])=-4\pi\int_0^\infty r^3 k(r)\dd r$
for a circular vortex supported inside the disk. In polar
coordinates the term involving $z-x_0$ integrates to zero.
Write $A,M_c,C_*$ for the three vortices of \eqref{eq:explicit}.
All three moments are negative. Thus
\[
                   W_0=A+M_c-\frac{m(A)+m(M_c)}{m(C_*)}C_*
\]
has zero moment and all three weights are nonzero.
This profile is locally saturating by Theorem~\ref{cor:disks}
and Remark~\ref{rem:weights}. By Theorem~\ref{th:control}
the return space in $H_1$ is $\ker C\cap\ker m$. The preceding
construction shows how viscosity supplies the missing moment.
Testing \eqref{eq:weak} by $J(x-x_0)$ gives
$\frac{\dd}{\dd t}m(u(t))=-2(F,J(x-x_0))+4\nu\int_\Omega\curl u$, explaining
the role of the nonzero circulation of $U$.
More precisely, let $E_j$ be either return space generated
by $W_0$ in $H_j$. Since $m(V_1)=1$ and
$C(V_1)=\int_\Omega\Delta\zeta=0$, we have
\[
 H_0=E_0\oplus\R V_1,\quad
 \ker(C:H_1\to\R)=E_1\oplus\R V_1 .
\]
Indeed, subtracting $m(Z)V_1$ puts each $Z$ on the left
in the corresponding return space. At fixed viscosity the
intervening free evolution thus supplies exactly the one
direction missing in energy.
\end{example}

\subsection{Fourier controls on the torus}\label{sec:fourier}
The return criterion can also be applied when the force
is specified by its frequencies. In that setting each
individual mode is steady. The interaction of two modes
can produce their sum frequency, but the coefficient of
that sum may vanish. Keeping track of precisely when this
occurs recovers the lattice condition of Agrachev and
Sarychev~\cite[Theorem~4.8, revised
version]{AS}.
For a finite symmetric set $\mathcal Z\subset\Z^2\setminus\{0\}$
we allow the two real phases of each frequency to be
controlled independently,
\[
  \cH(\mathcal Z)=\spn_\R\{Jk\cos(k\cdot x),\,Jk\sin(k\cdot x)
                                  : k\in\mathcal Z\}.
\]
\Needspace{10\baselineskip}
\begin{cor}[Fourier controls]\label{th:tor}
The following assertions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] The integer linear combinations of $\mathcal Z$
fill $\Z^2$, and two elements of $\mathcal Z$ have different lengths.
\item[\textup{(ii)}] $\cH(\mathcal Z)$ is locally saturating, that
is, $\cS_1^{\,c}(\cH(\mathcal Z))$ satisfies~\eqref{eq:local}.
\item[\textup{(iii)}] For all data and families $G$ of functionals as in
Theorem~\ref{th:periodic}, there exists a force in $\cH(\mathcal Z)$
with coefficients in $\co(0,T)$ such that the solution has $u(T)$
in the domain of $G$ and satisfies~\eqref{eq:torusgoal}.
\end{enumerate}
\end{cor}

\begin{proof}
Put $u_k=Jk\,e^{ik\cdot x}$ and $k\wedge\ell=Jk\cdot\ell$.
Each real phase is steady, since $Jk$ is perpendicular to
the direction $k$ in which the phase varies. For
$k+\ell\ne0$ the two cross terms
$(u_k\cdot\nabla)u_\ell$ and $(u_\ell\cdot\nabla)u_k$ sum to
$i(k\wedge\ell)J(\ell-k)e^{i(k+\ell)\cdot x}$. Projecting
onto $J(k+\ell)$ and using
$J(\ell-k)\cdot J(k+\ell)=|\ell|^2-|k|^2$ gives
\be\label{eq:fouriercross}
 L_{u_k}u_\ell=i(k\wedge\ell)
       \frac{|\ell|^2-|k|^2}{|k+\ell|^2}\,u_{k+\ell}.
\ee
Here $L$ is the bilinear interaction in~\eqref{int:linearised},
extended by complex bilinearity. For $u_k=a+ib$ and $u_\ell=d+ie$,
the real and imaginary parts are $L_a d-L_b e$ and
$L_a e+L_b d$. Thus, the real interaction rule gives both phases
at $k+\ell$ whenever $k,\ell$ are nonparallel and of unequal length.

Assume \textup{(i)} and let $\mathcal Z_\infty$ be the
smallest symmetric set containing $\mathcal Z$ and closed
under these additions. The rule excludes some pairs, so we
must still prove that $\mathcal Z_\infty\cup\{0\}$ is a group,
cf.~\cite[Proposition~4.4 and Corollary~4.5]{HM}. Choose
nonparallel $k,\ell$ of unequal length, changing a sign so
that $k\cdot\ell\ge0$. Such a pair exists since a vector off
the line of two parallel vectors of unequal lengths differs
in length from at least one. Starting with $k+\ell$ we obtain
$nk+m\ell$ for $n,m\ge1$ by adding either vector successively.
Each intermediate sum is longer than both and parallel to neither.

Now take generated frequencies $u,v$ with $u+v\ne0$.
If the pair fails one of the tests for addition, we can
still form the same sum by replacing it with
$(u+p)+(v-p)$. We need a generated frequency $p$ for
which all three additions are allowed. The preceding
construction supplies $p=nk+n^2\ell$ for every $n\ge1$.
For large $n$ we have $|p|>\max(|u|,|v|)$, so for the
first two additions it suffices to avoid $\R u,\R v$.
The last addition excludes two further lines,
\[
 (u+p)\wedge(u+v)=0,\quad 2p\cdot(u+v)=|v|^2-|u|^2 .
\]
The last two lines correspond to parallelism and equality of
lengths in the final addition. Each line meets the parabola
at most twice by independence of $k,\ell$. Thus we have
a group, which by \textup{(i)} contains every nonzero frequency.
Fourier approximation in $H^1$ gives $\cS_1^{\,c}=V^1_0$,
hence \textup{(ii)}, and Theorem~\ref{th:control} gives \textup{(iii)}. \figref{detour} illustrates the choice of~$p$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,inner sep=2pt]
 \node[font=\small\bfseries] at (1.55,3.68) {Four excluded lines for $p$};
 \node[font=\small\bfseries] at (9.17,3.68) {The same sum by a detour};
 \begin{scope}[scale=.48]
  \clip (-2.75,-2.04) rectangle (7.8,6.14);
  \draw[ink!16,step=1] (-3,-3) grid (8,7);
  \draw[ink!45,->] (-3,0)--(7.75,0);
  \draw[ink,semithick] (-3,-3)--(7,7) (-3,3)--(4,-4);
  \draw[rust,dashed,thick] (-3,1)--(8,1) (0,-3)--(0,7);
  \draw[sea,very thick,domain=0:2.25,samples=65,variable=\t]
       plot({\t+\t*\t},{\t*\t});
 \end{scope}
 \begin{scope}[scale=.48]
  \filldraw[draw=rust,thick,fill=white] (2,1) circle(4.8pt);
  \node[fill=white,inner sep=1pt] at (3.8,.43) {$n=1$};
  \fill[sea] (6,4) circle(4.3pt) node[below right=3pt,fill=white,inner sep=1pt] {$n=2$};
  \node[above] at (0,6.16) {$p_2$};
  \node[right] at (7.8,0) {$p_1$};
 \end{scope}
 \draw[ink!28] (5.07,-1)--(5.07,3.12);
 \begin{scope}[shift={(6.23,.65)},scale=.81]
  \draw[ink!17] (0,-1) grid (7,3);
  \draw[ink!80,->] (0,0)--(1,-1) node[midway,below left] {$u$};
  \draw[ink!80,->] (1,-1)--(2,0) node[midway,below right] {$v$};
  \draw[sea,very thick,->] (0,0)--(7,3) node[midway,above left=3pt,fill=white,inner sep=1pt] {$u+p$};
  \draw[rust,very thick,->] (7,3)--(2,0) node[pos=.46,below right=3pt,fill=white,inner sep=1pt] {$v-p$};
  \draw[ink,densely dashed] (0,0)--(2,0);
  \fill[ink] (0,0) circle(1.5pt) node[left=3pt] {$0$};
  \fill[ink] (7,3) circle(1.5pt) node[right=2pt] {$(7,3)$};
  \fill[ink] (2,0) circle(1.6pt) node[below right=3pt,fill=white,inner sep=1pt] {$u+v$};
 \end{scope}
\end{tikzpicture}
\figcap{detour}{Take $k=(1,0)$, $\ell=(1,1)$, $u=(1,-1)$ and
$v=(1,1)$. Equal lengths prevent direct addition of $u,v$.
For $p=nk+n^2\ell$, the solid diagonals mark parallel pairs in the
first two additions. On the dashed lines the final pair is parallel
or has equal lengths. At $n=1$ the last pair is parallel. At $n=2$,
$p=(6,4)$ gives the admissible sum $(7,3)+(-5,-3)=(2,0)$.}
\end{figure}

Conversely, suppose one of the two conditions fails and take
$u_0=F=0$. If the generated subgroup is proper, the solution
has Fourier support in that subgroup for every control. Indeed, the
quadratic term only adds frequencies, and the Laplacian and
$P$ act separately on each frequency. This proves invariance
first for the Fourier approximations of \S\,\ref{app:periodic}
and then for their limit.

If all lengths agree,~\eqref{eq:fouriercross} gives zero for
$k+\ell\ne0$. When $\ell=-k$, the two cross terms vanish even
before projection since $k\wedge(-k)=0$. Thus, the solution
stays in $\cH(\mathcal Z)$ and solves the forced heat equation
there.
In either case choose an omitted real mode $v\ne0$ as
the target and take the linear functional
$G(z)=(z,v)_{L^2}$. Since $v\in V^r_0$ and $DG(v)v=\|v\|_2^2>0$,
the derivative maps $V^r_0$ onto $\R$. Yet $G(u(T))=0<G(v)$,
contradicting \textup{(iii)}.
\end{proof}

For $\mathcal Z=\{\pm k,\pm\ell\}$, the two conditions are
$|k\wedge\ell|=1$ and $|k|\ne|\ell|$. The choice $(1,0),(1,1)$
gives the four real modes of~\cite[Corollaries~4.9 and~4.10, revised version]{AS}.
Four is minimal for spaces $\cH(\mathcal Z)$ since $\{\pm k\}$
cannot generate $\Z^2$. Two integer columns generate it exactly
when their matrix has integer inverse, hence determinant $\pm1$.

\step{One fixed Fourier profile}
The four real modes for~$(1,0),(1,1)$ work with independent
coefficients. No fixed combination suffices. For independent~$k,\ell$,
a real solenoidal profile with Fourier support in~$\{\pm k,\pm\ell\}$
has coefficients perpendicular to their frequencies. Thus
\begin{equation*}
 W(x)=aJk\sin(k\cdot x+\theta)+bJ\ell\sin(\ell\cdot x+\gamma)\,.
\end{equation*}
A single translation cancels both phases. Solve~$k\cdot x_0=-\theta$,
$\ell\cdot x_0=-\gamma$. Then~$W(2x_0-x)=-W(x)$. For~$u_0=F=0$
and any scalar control, $-u(t,2x_0-x)$ solves the same system
with pressure~$p(t,2x_0-x)$. By uniqueness all endpoints are odd
about~$x_0$, hence orthogonal to the even mean-zero target
$Jk\cos(k\cdot(x-x_0))$. Collinear frequencies stay in a proper
subgroup as above. Thus a single mean-zero trigonometric profile
with the control property of Theorem~\ref{th:periodic} needs at least three frequency pairs.
Whether three suffice is a separate question.

\addtocontents{toc}{\protect\addvspace{7pt}}
\part{One boundary profile}\label{part:single}

\section{The reflection criterion}\label{sec:start}
We now allow the normal velocity and the vorticity prescribed at
the inlet to have different spatial profiles. Recall from
Subsection~\ref{sec:onewall} that $f$ and $g$ are smooth
nonnegative densities of integral one, positive precisely on
the disjoint arcs $I$ and $O$, respectively. Thus for positive
amplitude the fluid enters through $I$ and leaves through $O$.
Let $\varphi$ be any smooth real function supported on
$\overline I$. We still have only one scalar control $\alpha$,
which multiplies the fixed pair $P=(q,\varphi)$ with $q=g-f$,
\be\label{wave:ns}
  (b_{\mathrm{nor}},b_{\mathrm{curl}})=(u\cdot n,\curl u)|_{\oo}=\alpha(t)(q,\varphi).
\ee
The velocity solves~\eqref{eq:ns} with $\eta=0$ in the sense
of Subsection~\ref{sec:free}. As before we use the $L^2$ norm
on $H$ and the $H^1$ norm on $V$.

The question is whether, by varying $\alpha$ rapidly, we can
approximate in $V$ the terminal velocity we would obtain by
prescribing
additional vorticity on part of the inlet independently of
the normal velocity. This leads to the following definition.
We call a finite list of smooth functions $p_j$ on $\oo$
\emph{available} if we can approximate in $V$ the terminal
velocity corresponding to the boundary data
\begin{equation}\label{avail}
 (b_{\mathrm{nor}},b_{\mathrm{curl}})=(a q,\,a\varphi+\textstyle\sum_j b_jp_j),
\end{equation}
using~\eqref{wave:ns} with $\int\alpha=\int a$ and with
the primitive of $\alpha-a$ uniformly as small as desired.
For each $\nu,T>0$ the approximation must be uniform on
compact families of data $u_0,F$ as in Theorem~\ref{th:single}
and of coefficients $a,b_j\in C_c^\infty(0,T)$ with common
compact support. The approximating controls must depend
continuously on the coefficients alone in the smooth topology
and have common compact support in $(0,T)$.

We call $P$ \emph{locally saturating} if there is a nonempty
open subarc $A\Subset I$ with $f'\ne0$ on which every finite
list in $C_c^\infty(A)$ is available. Here and below $f'$
denotes differentiation in arclength. One might expect that
this property could be decided by examining the wall data on
$I$ alone. In fact, even the position of the outlet can be
decisive. The obstruction is a symmetry of the whole flow,
which can already be detected by starting from rest with
$F=0$ and testing the final velocity against the solenoidal
tangent field $K1$ of constant curl one.

\begin{theorem}[Reflection criterion]\label{main}
Fix $P=(g-f,\varphi)$ as above and suppose that in arclength
\begin{equation}\label{pc:overlap}
                         \varphi f'\not\equiv0 .
\end{equation}
The following four assertions are equivalent.
\begin{enumerate}
\item[\textup{(i)}] There is no reflection $S$ in a straight line such that
\begin{equation}\label{pc:sym}
 S\Omega=\Omega,\quad q\circ S=q,\quad
                         \varphi\circ S=-\varphi .
\end{equation}
\item[\textup{(ii)}] The profile $P$ is locally saturating.
\item[\textup{(iii)}] For all $\nu,T,\varepsilon,\zeta>0$ and $0\le a<T$
the following two conclusions hold. For every $R>0$ and all nonempty compact sets
$\mathcal V\subset V$, $\mathcal B\subset L^2((0,T)\times\Omega;\R^2)$,
there is a continuous map $v\mapsto\alpha_v$ from $\mathcal V$ into
$C_c^\infty(a,T)$ in the smooth topology. The controls have common
compact support in $(a,T)$, satisfy~\eqref{eq:smallprimitive} and
give for~\eqref{eq:ns}, \eqref{wave:ns} with $\eta=0$
\begin{equation}\label{families}
       \sup_{\|u_0\|_H\le R,\ F\in\mathcal B,\ v\in\mathcal V}
                 \|u_{(u_0,F),\alpha_v}(T)-v\|_V<\varepsilon .
\end{equation}
For each fixed $u_0\in H$, $F\in L^2((0,T)\times\Omega;\R^2)$,
$v\in V$ and family $G$ of functionals as in Theorem~\ref{th:single},
there is an $\alpha\in C_c^\infty(a,T)$ satisfying~\eqref{eq:smallprimitive}
with $u(T)$ in the domain of $G$ and
\begin{equation}\label{pos:control}
             \|u(T)-v\|_{H^1}<\varepsilon,\quad G(u(T))=G(v) .
\end{equation}
This includes $Lu(T)=Lv$ for every continuous linear map
$L\colon V\to\R^k$, by taking its range as codomain when
nonzero. For $L=0$ equality is automatic.
\item[\textup{(iv)}] Starting from rest with $F=0$, one can
obtain $(u(T),K1)\ne0$ for some $\nu,T>0$ and some
$\alpha\in\co(0,T)$ of integral zero.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof that \textup{(iii)} implies \textup{(iv)} and \textup{(iv)} implies \textup{(i)}]
From rest with zero force choose $z=K1$ as target and impose
the single linear constraint given by $v\mapsto(v,z)$. Since
$\curl z=1$, assertion \textup{(iii)} gives
$(u(T),z)=\|z\|_2^2>0$ for any $\nu,T>0$, even
with~\eqref{eq:smallprimitive} and support in any prescribed
terminal interval.

Conversely suppose~\eqref{pc:sym} holds. The orthogonal
involution~$Rv=(DS)^{-1}v\circ S$ preserves the problem from rest at
zero force. Indeed, the normal trace transforms by composition
with~$S$, while the curl picks up the additional sign~$\det DS=-1$.
Thus~$Ru=u$ by uniqueness. Since~$Rz$ is tangent and solenoidal with
curl~$-1$, Lemma~\ref{lem:reconstruction} gives~$Rz=-z$. The two
eigenspaces of~$R$ are orthogonal, so~$(u(T),z)=0$ for every
control. In particular~$\inf_\alpha\|u(T)-z\|_2=\|z\|_2$, attained
at~$\alpha=0$.
\end{proof}

If $f$ is constant on no subinterval of $I$, as is the case
for the standard bump $b_I$, every nonzero smooth inlet trace
satisfies~\eqref{pc:overlap}. Indeed, an open interval on which
$\varphi$ does not vanish must contain a point where $f'\ne0$.
For $\varphi\equiv0$ the curl stays zero from rest at zero force.

\subsection{Choosing the inlet and outlet}\label{sec:moment}
The signs of $q$ distinguish the inlet from the outlet.
A reflection satisfying~\eqref{pc:sym} must therefore preserve
each arc separately. Since it reverses arclength, its axis
must pass through the two midpoints. This leaves just one
reflection to test. Under~\eqref{pc:overlap}, if it preserves
$\Omega$ and $f$ and reverses $\varphi$, exactly the outlet
densities $g$ even about the outlet midpoint obstruct control.
Otherwise every admissible $g$ gives control.

In particular an asymmetric outlet density works for every
$f,\varphi$ satisfying~\eqref{pc:overlap}. Such densities form
a relatively open dense set in the smooth topology. Indeed, a
small perturbation on just one half of the arc breaks evenness,
which cannot be restored by normalising the integral.

For control in \emph{all} domains and placements under
\eqref{pc:overlap}, the sole exceptional case is that $f$ and $g$
are even about their respective midpoints and $\varphi$ is odd
about the inlet midpoint. Indeed, antipodal placement on a sufficiently
large circle then gives the reflection.

For a test using only the inlet, measure arclength $s$
from its midpoint and put
\be\label{eq:inletmoment}
               \mathcal M(f,\varphi)=\int_I s f'(s)\varphi(s)\,ds .
\ee
Reversing the orientation leaves this integral unchanged.

\begin{corollary}[An integral criterion]\label{cor:moment}
If $\mathcal M(f,\varphi)\ne0$, the profile $(g-f,\varphi)$
satisfies the equivalent conditions of Theorem~\ref{main}
for every choice of outlet, domain and
placement. This sufficient condition is open and dense in the
relative smooth topology, also with either $f$ or a nonzero
$\varphi$ fixed.
\end{corollary}
\begin{proof}
If~$\mathcal M(f,\varphi)\ne0$ then~\eqref{pc:overlap} holds. A
reflection as in~\eqref{pc:sym} would make~$f$ even and~$\varphi$
odd, hence the integrand odd. Theorem~\ref{main} gives the
assertion.

Openness follows by continuity. For fixed~$f$ the exceptional traces
for this test form a proper hyperplane, since integration by parts
gives
\begin{equation*}
 \mathcal M(f,f)=-\tfrac12\int_I f^2\dd s<0\,.
\end{equation*}
For fixed~$\varphi\ne0$, the derivative~$(s\varphi)'$ cannot vanish
identically, since~$s\varphi$ vanishes at the midpoint.
Choose~$B\in\co(I)$ with~$\int_I B(s\varphi)'\dd s\ne0$. For
small~$t$, $f+tB$ is still positive on~$I$ because~$f$ has a
positive minimum on~$\supp B$. Its moment vanishes for at most
one~$t$, and normalisation preserves nonvanishing.
\end{proof}

It is important that the integral test is only sufficient.
For $f=b_I$ and any odd nonzero $\varphi$ the moment vanishes,
yet every asymmetric outlet density gives control. Even with
symmetric densities on both arcs, moving the outlet alone
can restore control, as in \figref{outlets}. This change is
invisible in the first variation at rest
(Proposition~\ref{prop:linear-functionals}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.25,x=1cm,y=1cm,font=\small,>=Stealth]
\foreach \x/\ang/\textlabel in {0/0/{Reflection symmetry},7.25/42/{Control holds}}{
\begin{scope}[shift={(\x,0)}]
\draw[ink,fill=ink!3,line width=.7pt] (0,0) circle(1.38);
\draw[ink!58,densely dashed] (-1.85,0)--(1.85,0);
\draw[sea,line width=3pt,line cap=round] (156:1.38) arc(156:204:1.38);
\draw[rust,line width=3pt,line cap=round] ({\ang-19}:1.38) arc({\ang-19}:{\ang+19}:1.38);
\node[sea] at (-2.06,0) {$I$};
\node[rust] at (\ang:2.09) {$O$};
\node[sea] at (-.89,.29) {$-$};
\node[sea] at (-.89,-.29) {$+$};
\fill[ink] (0,0) circle(1.3pt);
\foreach \u in {-13,13}{
 \draw[->,sea,semithick] ({180+\u}:1.85)--({180+\u}:1.15);
 \draw[->,rust,semithick] ({\ang+\u}:1.08)--({\ang+\u}:1.81);}
\node[ink] at (0,-1.81) {\textlabel};
\end{scope}}
\draw[ink!68,->] (2.45,0)--(4.80,0) node[midway,above,font=\small] {Move $O$};
\end{tikzpicture}
\figcap{outlets}{Standard bumps on a disk (Subsection~\ref{sec:onewall}).
Here $\varphi(s)=s f(s)$, with signed arclength $s$ measured
counterclockwise from the midpoint of $I$.
On the left the horizontal diameter gives the obstruction.
On the right only the outlet has moved. No reflection can
preserve both arcs.}
\end{figure}

\step{Choosing the inlet before the vorticity trace}
When $\varphi=f$, Theorem~\ref{th:single} allows any inlet and
outlet functions, including symmetric ones and those with
plateaux. To use the same $f$ for \emph{every} outlet and every
nonzero smooth inlet trace, it suffices that $f$ be asymmetric
and constant on no subinterval of $I$. Indeed,~\eqref{pc:overlap}
then holds and~\eqref{pc:sym} cannot.
The amplitude may depend on the trace. An example in normalised
arclength $0<y<1$ is
\[
 h(y)=C(1+y)e^{-1/y-1/(1-y)},\quad \int_I h\dd s=1,
\]
extended by zero. It is analytic and nonconstant inside $I$.

These two requirements on $f$ hold on a dense $G_\delta$
in the relative smooth topology. Indeed, asymmetry is open,
as is nonconstancy on each fixed subinterval with rational
endpoints. To see that their countable intersection is dense,
consider $f_t=(1-t)f+th$, $0<t\le1$. Evenness at two distinct
parameters would imply evenness of $h$, and constancy on a
given interval at two parameters would make $h$ constant there.
Discarding the countably many exceptional parameters still
leaves arbitrarily small $t>0$.

\begin{remark}[Strictly monotone inlet ratio]\label{cor:oneexception}
Fix a nonzero trace $\varphi$. Of two inlet functions with
strictly monotone ratio, at least one gives local saturation
and control for every outlet.

Write $F,G$ for the two functions and $U=\{\varphi\ne0\}$ in
normalised arclength. If $\varphi$ is not odd, choose a
point of $U$ where $(F/G)'\ne0$. At least one of $F,G$
has nonzero derivative there, so Theorem~\ref{main} applies.

If $\varphi$ is odd, then $U=1-U$. Put $D_F(y)=F(y)/F(1-y)$
and define $D_G$ likewise. Since $F/G$ is positive and
strictly monotone, so is $D_F/D_G$. Hence at some $y\in U$
one of $D_F',D_G'$ is nonzero, say $D_F'(y)\ne0$. Then $F$
is asymmetric and $F'$ is nonzero at $y$ or $1-y$, both
in $U$. Again Theorem~\ref{main} applies for every outlet.

Thus among the normalised positive inlet functions $f+aB$ at most
one fails if $B$ is smooth, zero off $\overline I$ and $B/f$
strictly monotone on $I$. Take for instance $B=(y-\int_I yf\,ds)f$.
\end{remark}

\begin{corollary}[A fixed linear combination]\label{cor:pair}
Let $P_0=(q_0,0)=(g-f,0)$ and $P_1=(q_1,\varphi_1)$ be
smooth, with $q_1$ of integral zero and vanishing off $I\cup O$,
and $\varphi_1$ vanishing off $I$. Suppose $R=q_1/q_0$ is
bounded on $I\cup O$ and strictly monotone on $I$.
Consider the real parameters $t$ for which $t+R$ is strictly
positive throughout $I\cup O$ or strictly negative throughout
$I\cup O$.

For each fixed $\varphi_1\not\equiv0$, the single profile
$P_1+tP_0$ gives \textup{(iii)} of Theorem~\ref{main} for all
but at most one admissible $t$. Moreover, there is a countable
set of parameters, independent of $\varphi_1$, outside which
each admissible $t$ works for every nonzero trace $\varphi_1$.
\end{corollary}
\begin{proof}
Since $q_1+tq_0=(t+R)(g-f)$ has integral zero, we have
\[
       m_t:=\int_I(t+R)f\dd s=\int_O(t+R)g\dd s\ne0,
\]
where the last inequality follows from the sign condition.
Dividing $P_1+tP_0$ by $m_t$ gives positive densities of
integral one on their respective arcs. For distinct admissible
$t,s$, the ratio of the two normalised inlet densities is
$(m_s/m_t)(t+R)/(s+R)$. It is strictly monotone, since
$z\mapsto(t+z)/(s+z)$ has derivative $(s-t)/(s+z)^2$ on the
range of $R$. We may apply Remark~\ref{cor:oneexception} to
the fixed trace $\varphi_1$, since division by $m_t$ affects
neither~\eqref{pc:overlap} nor oddness.
The ratio also precludes two even inlets or two constant
on the same interval. Excluding at most one parameter for
evenness and one per interval with rational endpoints thus
suffices for all nonzero traces. To undo the normalisation divide the
amplitude by $m_t$, tightening the primitive bound if necessary.
\end{proof}

In particular, independent coefficients of $P_0,P_1$ give
control for all data of Theorem~\ref{th:single} if and only
if $\varphi_1\not\equiv0$. Indeed, large $t$ are admissible,
whereas with zero trace the curl stays zero from rest at zero force.

\subsection{Vorticity during outflow}\label{sec:momentpulse}
We turn to the implication \textup{(i)}$\Rightarrow$\textup{(ii)}.
The first difficulty appears as soon as we reverse the direction
of the flow through $I$. The sign of the imposed vorticity
then reverses too (see \figref{traces} for $\varphi=f$).
We shall need to let fluid leave through
$I$ while prescribing zero vorticity there, so that we do
not introduce a new contribution by diffusion during outflow.

Recall that $q=g-f$ and put $d(x)=\operatorname{dist}(x,\partial\Omega)$.
At viscosity one we can simulate the auxiliary boundary data
\[
    (b_{\mathrm{nor}},b_{\mathrm{curl}})=(\alpha q,\,\alpha\varphi+\varphi C(t,f)),
                  \quad C(t,r)\ge0
\]
with $C$ measurable and the traces smooth with common compact
time support. More precisely, using the single profile we can
approximate the corresponding terminal velocity in $V$, preserving
the integral of $\alpha$ and changing its primitive arbitrarily
little. The approximation is uniform on compact families, with
pulse shapes independent of the individual datum and force.

The mechanism is diffusion during a short pulse of zero time
integral. Although the net volume transported through the inlet
is zero, some of the vorticity supplied at the wall remains in
the fluid. The calculation in Subsection~\ref{sec:cell} gives
the range of the resulting corrections. Since $q=-f$ on
$\{\varphi\ne0\}$, their closed cone in $L^2$ consists exactly
of the functions $\varphi H(f)$ with $H\ge0$ measurable
(Corollary~\ref{pos:exactcone}). Lemma~\ref{imp:lemma} justifies
the passage from successive pulses to boundary inputs described
after that corollary. In particular, during outflow through $I$
we have $\alpha\le0$ and may take $C=-\alpha$, cancelling the
entire vorticity trace.

There is a spatial restriction on this construction. At any
two points of $I$ with the same value of $f$, the inward
normal velocities $\alpha f$ coincide, and we must apply
the same multiplier $C(t,f)$ to $\varphi$. To gain independent
control on one subarc we shall move the vorticity already
present in the fluid.

Write the velocity as $\alpha Y+K\vartheta$, where $Y=X(g-f)$
is the harmonic gradient with normal component $g-f$ and
$K=J\nabla\Delta_D^{-1}$ as before. Set $X=-Y$. If we admit
a small volume of fluid through $I$ and then withdraw the
same volume, the flow of $\alpha Y$ alone returns particles
to their starting points wherever they stay inside. During
inflow, however, the vorticity supplied at the wall occupies
a thin strip adjacent to $I$. Its contribution to $K\vartheta$
moves fluid even far from this strip. By cancelling the
vorticity trace during outflow and shortening the return
passage sufficiently, we can retain this displacement. Its
leading term is cubic in the volume admitted, so many such
cycles are needed (Section~\ref{sec:genpulse}).

To see how this helps, take the symmetric density $f=b_I$
and $\varphi=f$. Each value strictly between zero and the
maximum of $f$ occurs at two points, one on either side of
the midpoint. We shall concentrate vorticity near both points
and move the fluid carrying it farther into the domain on
one side only. A final outward passage along $X$, called a
\emph{cut}, then expels the vorticity still close to the wall
while retaining the part moved inwards. Section~\ref{gen:jets}
treats general profiles using at most two cuts. We prove in
Section~\ref{pc:rigid} that failure to isolate a subarc forces
a reflection, completing \textup{(i)}$\Rightarrow$\textup{(ii)}.
To deduce \textup{(iii)} from \textup{(ii)}, we rearrange the
old vorticity and supply new vorticity using one trace at
different times (Sections~\ref{sec:mixsigned} and~\ref{sec:mixclose}).
All controls realising these approximations have the
form~\eqref{wave:ns}.

\section{Reversing the boundary flow}\label{sec:genpulse}

The velocity produced by the incoming vorticity is easiest
to describe away from the inlet. There the Green function
in the reconstruction of velocity is smooth in the source
variable and vanishes on the wall. To leading order, each
element of vorticity therefore contributes in proportion to
its distance from the wall. For the part of the imposed vorticity
proportional to $\varphi c(f)$ during inflow, the strip occupied by
the incoming fluid has thickness proportional to $f$.
Integration across the strip with this distance factor
accounts for the factor $f^2$ in the following fields.

Let $\mathcal P$ denote harmonic extension from the wall and
put $Z_\psi=-J\nabla\mathcal P\psi$. By successively reversing
the normal flow as described in Section~\ref{sec:start}, we
shall approximate transport by
\begin{equation}\label{gp:fields}
      Z_{f^2\varphi c(f)},\quad 0\le c\in C_c^\infty(0,\infty).
\end{equation}
Here $c$ selects values of the inlet density. The transport
argument requires no regularity of its level sets.

This description gives no uniform control of the vorticity
close to the inlet itself. We therefore end the motion with
a cut of length $L$, that is, an outward passage through $I$
along the field $X=-Y$ for flow time $L$. We need the earlier
transport estimate only for the fluid retained by this cut.
Write $\Phi^X_l$ for the flow of a smooth extension of $X$ and put
\begin{align*}
 C_L&=\{x\in\overline\Omega:\Phi^X_l(x)\in\overline\Omega
                                  \text{ for }0\le l\le L\},\\
 E_L&=\{x\in\Omega:\Phi^X_l(x)\in\Omega
                                  \text{ for }0\le l\le L\},
                  \quad D_L=\Phi^X_L(E_L).
\end{align*}
Thus $E_L$ consists of the starting points of fluid particles
that stay inside throughout the cut, and $D_L$ is the region
they occupy afterwards (\figref{cut}). For uniform estimates
we include trajectories touching the wall, which gives the
compact set $C_L$. We claim that for $L>0$ this larger set
still misses $\overline I$.

On the open inlet the normal velocity points strictly outwards.
To treat the endpoints, write $X=J\nabla\Psi$ with $\Psi$
harmonic. Since $X\cdot n=f-g$, the derivative of $\Psi$
along $Jn$ is $g-f$, so its extrema lie on the two closed
arcs complementary to $I\cup O$. The boundary point lemma
gives opposite nonzero tangential velocities there, both
directed towards $I$. At either endpoint of $I$ the wall
projection of the trajectory therefore enters $I$ at once.
Suppose the trajectory $x(l)$ stayed in the closed domain.
In a boundary strip let $\pi x$ be the nearest boundary
point. Since $\nabla d(x)=-n(\pi x)$ in the interior of the
boundary strip, smoothness of $X$ gives
\[
 \frac{\mathrm d}{\mathrm d l}d(x(l))\le -f(\pi x(l))+C d(x(l)).
\]
Multiplying by $e^{-Cl}$ and integrating from zero would give
a negative distance for small positive $l$, a contradiction.

In particular, the distance along the wall from either end
to $C_L\cap\partial\Omega$ is at least $c_*L$ for small $L$.
Indeed, the tangential speed is bounded away from zero on
the adjacent solid arc near the endpoint, so a point within
this distance reaches the endpoint before time $L$.
Along an interior trajectory $\Psi$ is constant, with value
strictly between its boundary extrema by the strong maximum
principle. Any contact with the wall must thus occur on $I$
or $O$, where $X\cdot n\ne0$. A trajectory starting inside
and remaining in the closed domain can therefore first meet
the wall only at time $L$. In particular
\[
 C_L\setminus E_L\subset\partial\Omega\cup\Phi^X_{-L}(\partial\Omega)
\]
has area zero.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.22,font=\small,text=ink,>=Stealth]
\def\coast{(0,0) ellipse (2.35 and 1.30)}
\def\cutedge{(60:2.35 and 1.30) .. controls (1.58,.48) and (1.58,-.48)
        .. (-60:2.35 and 1.30)}
\foreach \p/\s/\col in {0/1/rust,6.72/-1/ink}{
 \begin{scope}[xshift=\p cm]
  \fill[sea!9] \coast;
  \begin{scope}[xscale=\s]
    \fill[\col!15] \cutedge arc(-60:60:2.35 and 1.30)--cycle;
    \draw[densely dashed,\col] \cutedge;
  \end{scope}
  \draw[ink!85] \coast;
  \draw[rust,line width=1.65pt] (140:2.35 and 1.30) arc(140:220:2.35 and 1.30);
  \draw[sea,line width=1.65pt] (-40:2.35 and 1.30) arc(-40:40:2.35 and 1.30);
  \foreach \y in {-1,1}{
    \draw[ink!37] ({180-24*\y}:2.35 and 1.30) .. controls (-.86,.91*\y)
        and (.86,.91*\y) .. (24*\y:2.35 and 1.30);}
  \draw[ink!47] (-2.35,0)--(2.35,0);
  \draw[ink!68,->] (.78,.77)--(1.13,.72);
  \draw[ink!68,->] (-1.18,-.71)--(-.84,-.76);
  \node[rust] at (-2.47,.39) {$O$};
  \node[sea] at (2.47,.39) {$I$};
 \end{scope}}
\fill[ink] (-.54,0) circle(1.6pt) node[above] {$y$};
\fill[ink] (7.26,0) circle(1.6pt) node[above] {$\Phi_L^X(y)$};
\node[sea] at (-.54,-.43) {$E_L$};
\node[sea] at (7.26,-.43) {$D_L$};
\draw[rust,thick,->] (1.74,0)--(2.73,0);
\draw[ink,thick,->] (3.99,0)--(4.94,0);
\node[ink] at (4.82,-.26) {$\vartheta{=}0$};
\node[ink] at (3.36,.54) {$\Phi_L^X$};
\draw[ink,->,thick] (2.78,.21)--(3.94,.21);
\node at (0,-1.62) {Before the cut};
\node at (6.72,-1.62) {After the cut};
\end{tikzpicture}
\figcap{cut}{The limiting cut, schematically. Since $X=-Y$,
fluid leaves through $I$. The retained region $E_L$ is carried
onto $D_L$. The strip at $I$ leaves, and the limiting vorticity
is zero on the strip entering through $O$.}
\end{figure}

To find the final vorticity at a point of $D_L$, we first
undo the cut and then follow the preceding motions backwards.
These earlier paths must avoid the inlet, where new vorticity
is being supplied. We impose this requirement on the whole
of $C_L$ so that compactness gives a common positive distance
from $\overline I$. Outside $D_L$ the fluid has entered
through $O$ during the cut and the limiting vorticity is zero.

\begin{theorem}\label{clear:strong}
Fix $\nu,T,L>0$. Let $\Phi_{s,r}$ be the motion from $r$ to $s$
of a finite sequence of fields~\eqref{gp:fields} for nonnegative
durations of sum $S$. A piece of zero duration acts as the identity.
Suppose
\begin{equation}\label{clear:safe}
 \{\Phi_{s,S}(x):x\in C_L,\ 0\le s\le S\}
                          \cap\overline I=\varnothing .
\end{equation}
Use any fixed Lipschitz extensions of the elementary fields.
These trajectories stay in the closed domain, and interior ones
stay inside, by tangency off $\overline I$.
Let $u_0\in H$, $F\in L^2((0,T)\times\Omega;\R^2)$ and
$\alpha\in\co(0,T)$. Write $\vartheta_\alpha$ for the vorticity
under the control~\eqref{wave:ns}. Suppose $\alpha$ vanishes
on $(a_*,T)$ with $0\le a_*<T$. Put $h=\vartheta_\alpha(T)$ and
\begin{equation}\label{clear:formula}
 \mathcal T_Lh(x)=
 \begin{cases}
 h(\Phi_{0,S}(\Phi^X_{-L}(x))),& x\in D_L,\\
 0,& x\notin D_L .
 \end{cases}
\end{equation}
For any $\e,\eta>0$ there exists $\beta_*\in\co(a_*,T)$ such that
\begin{gather*}
 \|\vartheta_{\alpha+\beta_*}(T)-\mathcal T_Lh\|_{L^2(\Omega)}<\e,\quad
 \int_{a_*}^T\beta_*(t)\dd t=-L,\\
 -L-\eta\le\int_{a_*}^t\beta_*(s)\dd s\le\eta
 \quad(a_*\le t\le T).
\end{gather*}
Before the final cut, $\beta_*$ consists of complete cycles.
For some $0<\sigma<\eta/2$, the two passages of each cycle
have integrals $\sigma$ and $-\sigma$, respectively. Thus each
cycle has integral zero, with primitive of magnitude below $\eta$.

The same appended controls work uniformly on compact families of
the data and preceding smooth controls with common free interval.
For fixed $L$ and a fixed number of pieces they can be chosen
continuously for compact continuous families of the fields and
durations satisfying \eqref{clear:safe}, using the smooth topology
for the coefficients $c$ extended by zero.
\end{theorem}

\begin{proof}
Fix $\nu,T,L>0$ and take compact families of data $(u_0,F)$.
We call $\sigma$ the length of an inflow passage if the time
integral of its amplitude is $\sigma$, so that a volume
$\sigma$ enters through $I$. We first compute the displacement
caused by the incoming vorticity at distances bounded away
from $I$. Its order will be $\sigma^3$. To accumulate a
displacement of order one we shall use a number of cycles
of order $\sigma^{-3}$, each consisting of an inflow passage
and its reverse. Accordingly, the
error per pair must be $o(\sigma^3)$, uniformly in the
number of pairs already performed. We obtain this accuracy
by choosing the physical duration of each passage separately
and estimating the vorticity only along the paths required
for the final cut.

First choose a finite net of smooth approximants to the
terminal vorticities~$h$. A large amplification factor~$M$
reduces the contribution of the original profile to order~$1/M$.
With~$M$ fixed, take~$n$ cycles per piece with
$c_b\sigma^3=1/(Mn)$ and~$\sigma<\eta/2$, where~$c_b>0$
depends only on the passage shape. By~\eqref{strong:cycle},
as~$n$ grows, the excursions shrink and the comparison flow
time per piece stays at~$n c_b\sigma^3=1/M$. Finally set the
tolerances for each passage and the cut.

\step{The vorticity supplied during one inflow passage}
By Corollary~\ref{pos:exactcone} and the realisation following
it we can use the effective traces
$(a(g-f),aF_0)$ for $a\ge0$, $F_0=\varphi(1+\Lambda c(f))$ with
$\Lambda\ge0$, and $(a(g-f),0)$ for $a\le0$.
Indeed the additional multiplier on negative levels $r$ of
$g-f$ is respectively $a\Lambda c(-r)$ or $-a$, and zero elsewhere.
Both are bounded at fixed parameters and have the required sign.
The approximation at the endpoint is in $V$, hence in $L^2$
vorticity, uniformly on compact families. The correcting pulses
have zero integral and arbitrarily small primitive.
Indeed, the change of viscosity $u(t)=\nu U(\nu t)$ multiplies
the boundary amplitude by $\nu$ and divides the duration by
$\nu$, leaving its integral and the range of its primitive
unchanged.

Take $b$ smooth, positive on $(1/4,3/4)$, zero elsewhere
and of integral one, and put $B(s)=\int_0^s b$. On a free
final interval of duration $\mu$ write $t=T-\mu+\mu s$,
$0\le s\le1$, and set $a=\sigma b(s)/\mu$. This fixes the
admitted volume as $\mu$ decreases. For the solution with
these effective traces decompose the vorticity as
$(\sigma/\mu)U+R$. Here $U$ represents, after rescaling,
the vorticity supplied at the inlet during the passage, and
$R$ accounts for the incoming state and the body force.
Both are transported by the \emph{same} velocity, that of
the full solution. In rescaled time this gives the drift
$D$ and the operator $\mathcal L$ defined by
\[
 D=\sigma(bY+KU)+\mu KR,\quad
 \mathcal L=\partial_s+D\cdot\nabla-\mu\nu\Delta .
\]
With $D$ fixed the two equations are linear. The newly
supplied vorticity satisfies $\mathcal L U=0$ with zero
initial value and trace $bF_0$, while $\mathcal L R=\mu\curl F(t)$
with zero trace and initial value the incoming vorticity.
Testing the latter equation by $R$ removes the transport
term, since $D$ is solenoidal and $R$ has zero trace. Thus
\[
 \frac12\frac{\mathrm d}{\mathrm ds}\|R\|_2^2+
      \mu\nu\|\nabla R\|_2^2
 \le \mu\|F(t)\|_2\|\nabla R\|_2
 \le \frac{\mu\nu}2\|\nabla R\|_2^2+
       \frac{\mu}{2\nu}\|F(t)\|_2^2 .
\]
After integration, planar interpolation and the bound
$K:L^4\to L^\infty$ give
\begin{equation}\label{gp:old}
 \sup_s\|R\|_2+\sqrt\mu\|\nabla R\|_{L^2_{s,x}}\le C_{in},
 \quad \mu\int_0^1\|KR\|_\infty\dd s\le C_{in}\mu^{3/4}.
\end{equation}
Here $C_{in}$ depends on bounds for the incoming vorticity
and the force. Indeed, for the second estimate use
$\|KR\|_\infty\le C\|R\|_2^{1/2}\|\nabla R\|_2^{1/2}$
and H\"older's inequality in $s$. The factor $\mu^{-1/4}$
from the gradient bound leaves $\mu^{3/4}$ after multiplication
by $\mu$. With the same drift and zero initial value the
energy bound gives a terminal $L^2$ norm at most
$C_\nu\|F\|_{L^2((T-\mu,T)\times\Omega)}=o(1)$ for the part
due to the force alone.

In contrast, the maximum principle gives $|U|\le C$
independently of $C_{in}$.
The comparisons below follow by testing the positive part of
the difference, since the drift is solenoidal in
$L^2_sL^\infty_x$ and this positive part has zero trace.

The incoming vorticity may become large after many passages.
For a compact family of $F_0$ we first fix $\sigma$ small
and then take $\mu$ so short that, by~\eqref{gp:old},
\[
         \sqrt\mu+\mu\int_0^1\|KR\|_\infty\dd s\le\sigma^4 .
\]
The following estimates then hold independently of $C_{in}$.
They localise the new vorticity to a strip of width $O(\sigma)$
along the inlet. For a fixed sufficiently large $A_0>\|f\|_\infty$,
\begin{equation}\label{gp:leak}
 |U(s,x)|\le C e^{-\sigma/\sqrt\mu}
 \quad\text{if }\operatorname{dist}(x,\overline I)\ge A_0\sigma,
 \quad \|KU(s)\|_\infty\le C\sigma .
\end{equation}
Indeed, the integrated speed is at most $C\sigma$ by the
global bound on $U$. We first localise the layer by applying
\eqref{pass:barrier} with $\rho=\sqrt{\mu\nu}$ and
$C_0=C\sigma/\rho$. The exponent is at most
$1-(A_0/2-C)\sigma/\rho$, so we choose $A_0/2>C+\sqrt\nu$.
For the velocity we then apply the strip estimate
\eqref{theory:strip} to the layer and bound the tail separately.

\step{The first moment of the vorticity in the inward normal direction}
At a point $y$ of the inlet, the leading inward velocity in
rescaled time is $\sigma b(s)f(y)$. We therefore measure
depth in units of $\sigma$ and use the accumulated inflow
$B(s)$ as a time variable. Let $\beta(B(r))=b(r)$ and
extend $\beta$ continuously by zero outside $[0,1]$. For
$x=y-\sigma z n(y)$, $y\in\partial\Omega$, $z\ge0$ in the
boundary strip, define the approximate profile
\[
 W(s,y,z)=F_0(y)\beta\big(B(s)-z/f(y)\big)
\]
where $f>0$, and zero elsewhere, including beyond the boundary strip.
Indeed, in the model with $y$ fixed, a particle entering at
time $r$ has scaled depth $z=f(y)(B(s)-B(r))$ at time $s$.
It carries the boundary value $F_0(y)b(r)$, which gives the
formula above. Points with $z>f(y)B(s)$ have yet to receive
any vorticity in this model. We claim that $U=W+o(1)$ uniformly
as $\sigma\downarrow0$, including near the ends of $I$.

Approximate $\beta$ uniformly within $\epsilon$ by a smooth
function compactly supported in $(0,1)$. To avoid division
by small values of $f$, cut $F_0$ off to a compact subarc
of $I$ with uniform error below $\epsilon$, using compactness
of the family and the vanishing of $F_0$ off $I$.
The resulting $W_\epsilon$ has zero initial value, trace error
$O(\epsilon)$ and solves
$(\partial_s+b f\partial_z)W_\epsilon=0$.
On its support $Y\cdot\nabla d=f(y)+O(\sigma)$ for inward
distance $d$. Tangential derivatives are bounded at fixed
$\epsilon$, and normal derivatives of order $j$ cost
$C_\epsilon\sigma^{-j}$. Thus \eqref{gp:leak} gives
\[
 \int_0^1\|\mathcal L W_\epsilon\|_\infty\dd s
 \le C_\epsilon\left(\sigma+\mu/\sigma^2+
                  (\mu/\sigma)\int_0^1\|KR\|_\infty\dd s\right).
\]
To compare $U$ with $W_\epsilon$, add to the trace error
the time integral of this residual and use the maximum
principle for both signs of the difference. The last two
terms in parentheses are at most $\sigma^6$ and $\sigma^3$,
respectively, by the choice of $\mu$. First let
$\sigma\downarrow0$ at fixed smoothing and then let
$\epsilon\downarrow0$. This proves the claim without any
bound on $\varphi/f$.

It remains to compute the first normal moment of $W$. In
the substitution $z=f(y)(B(s)-B(r))$, the factor $z$ and
the Jacobian $f(y)b(r)$ each contribute one factor of $f(y)$.
The value carried from the wall contributes a second factor
of $b(r)$. Hence
\begin{equation}\label{gp:entry}
 \int_0^\infty z W(s,y,z)\dd z=f(y)^2F_0(y) k(s),\quad
 k(s)=\int_0^s b(r)^2(B(s)-B(r))\dd r .
\end{equation}
The two geometric factors in~\eqref{gp:entry} are visible in
\figref{entry}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round]
\foreach \shiftx/\speed/\thickness in {0/1/{1/4},7.55/2/{1/2}}{
 \begin{scope}[shift={(\shiftx,0)},x=5.16cm,y=1.4cm]
  \node[font=\small\bfseries] at (.5,2.42) {Inlet density $f(y)=\speed$};
  \foreach \z/\tick in {.5/{1/2},1/1,1.5/{3/2},2/2}{
    \draw[ink!17] (0,\z)--(1,\z);
    \draw[ink!80] (-.012,\z)--(0,\z);
    \node[left=2pt] at (0,\z) {$\tick$};
  }
  \fill[sea!15] (.25,0)--(1,{.75*\speed})--(1,{.5*\speed})--(.5,0)--cycle;
  \draw[ink!65,densely dashed] (0,0)--(1,\speed);
  \draw[ink!55,densely dashed] (.75,0)--(1,{.25*\speed});
  \foreach \v in {.25,.5}{
   \draw[sea,thick] (\v,0)--(1,{(1-\v)*\speed});
   \draw[sea,thick,->] (\v,0)--({\v+.28},{.28*\speed});
  }
  \draw[ink!70] (1,0)--(1,2.08);
  \draw[ink,->] (0,0)--(0,2.20) node[above left=-1pt] {$z$};
  \draw[ink,->] (0,0)--(1.09,0);
  \foreach \v/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
    \draw[ink] (\v,0)--(\v,-.045) node[below=1pt] {$\lab$};
  }
  \draw[rust,line width=1.6pt] (.25,0)--(.5,0);
  \draw[rust,line width=1.6pt] (1,{.5*\speed})--(1,{.75*\speed});
  \foreach \v in {.5,.75}
    \draw[rust] (1,{\v*\speed})--(1.034,{\v*\speed});
  \node[right=1pt,rust] at (1.03,{.625*\speed}) {$\thickness$};
  \node at (.5,-.56) {Accumulated inflow $B$};
 \end{scope}}
\end{tikzpicture}
\figcap{entry}{Characteristics in the model for $W$, with two
illustrative values of $f(y)$. The same arrivals, $1/4\le B(r)\le1/2$,
fill the marked depth interval at $B(s)=1$. Doubling $f(y)$ doubles
both the depth of each arrival and the thickness of the layer.
Together these give the factor $f(y)^2$ in~\eqref{gp:entry}.}
\end{figure}
For $x\in\overline\Omega$ at a fixed positive distance from
$\overline I$, this moment determines the leading velocity
induced by $U$. Uniformly in $s$,
\[
 KU(s,x)=\sigma^2 k(s) Z(x)+o(\sigma^2),\quad Z=Z_{f^2F_0}.
\]
Indeed, \eqref{gp:leak} makes the tail negligible. On the
remaining strip the Dirichlet Green kernel for $\Delta^{-1}_D$
vanishes at the wall, so its expansion at the source
$y-\sigma z n(y)$ begins with
$-\sigma z\,\partial_{n_y}G_\Delta(x,y)+O(\sigma^2)$,
also after one $x$ derivative by smoothness off the diagonal.
The outward derivative is the Poisson kernel, and the area
element $\sigma(1+O(\sigma))\dd z\dd S_y$ supplies the second
factor of the width. Applying $J\nabla_x$ gives the asserted
field, with the minus sign due to the inward displacement.
In particular the uniform $o(1)$ error costs $o(\sigma^2)$.

\step{Cancelling the potential motion}
The induced velocity just computed enters $D$ with the
additional factor $\sigma$. To retain its effect after
reversal we compare the fluid motion with a composition in
which the last factor to act on the forward passage is
precisely the flow undone on the return.

Use fixed bounded extensions of $Y=-X$ and the $Z$ fields to
the plane, linear in the fields with uniform derivative bounds
on compact families. An extension across the wall of class $C^3$ suffices.
Tangency ensures that the prescribed paths in~\eqref{clear:safe}
do not depend on the extensions. Write $k_1(s)=\int_0^s k$
and $c_b=k_1(1)>0$. The forward and reverse comparison maps,
each starting at the identity, are
\begin{equation}\label{strong:cycle}
 P_s^+=\Phi^Y_{\sigma B(s)}\circ\Phi^Z_{\sigma^3 k_1(s)},
 \quad P_s^-=\Phi^Y_{-\sigma B(s)},\quad
 P_1^-\circ P_1^+=\Phi^Z_{c_b\sigma^3}.
\end{equation}
As shown in \figref{cycle}, one pair of passages thus gives
an exact increment $c_b\sigma^3$ in the flow time of $Z$ in
the comparison. No commutation of the two fields is required.

For the actual reverse passage we take $a=-\sigma b/\mu$
and zero vorticity trace, so that the new contribution $U$
vanishes. The layer formed on entry is now part of the
incoming state for $R$. We may therefore suppress its further
effect on transport by choosing a fresh duration $\mu$
subject to the earlier smallness condition. For either sign,
on any fixed closed part $K_0$ of $\overline\Omega$ separated
from $\overline I$, the drift $\bar D$ of the comparison maps
satisfies
\[
   \int_0^1 \|D-\bar D\|_{L^\infty(K_0)}\dd s
                                     \le \sigma^3 e(\sigma),
   \quad e(\sigma)\longrightarrow0 .
\]
Indeed, differentiation of the composition gives
$\bar D=\sigma bY+\sigma^3 k(s)(\Phi^Y_{\sigma B(s)})_* Z$
on the forward passage. The pushforward differs from $Z$ by
$O(\sigma)$ since the flow and its differential are
$O(\sigma)$ from the identity. Together with the expansion
of $KU$ and the bound $\mu\int_0^1\|KR\|_\infty\dd s\le\sigma^4$,
this gives the estimate. For the reverse passage only
$\mu KR$ remains in the difference.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.11,x=2.64cm,y=1cm,>=Stealth,font=\small,text=ink]
\foreach \j in {0,2}{
  \fill[ink!4] (\j+1,-.10) rectangle (\j+2,2.42);
  \node at (\j+.5,2.69) {Forward};
  \node at (\j+1.5,2.69) {Reverse};
  \draw[ink!50,densely dashed] (\j+1,-.1)--(\j+1,2.42);
}
\draw[ink!60] (2,-.1)--(2,2.91);
\foreach \y/\lab in {0/0,.58/\delta,1.16/{2\delta},1.58/0,2.32/\sigma}{
  \draw[ink!33,thin] (0,\y) node[left,ink] {$\lab$} -- (4,\y);
}
\node[sea,anchor=east] at (-.32,1.95) {$Y$-time $u$};
\node[rust,anchor=east] at (-.32,.58) {$Z$-time $v$};
\foreach \j/\k in {0/0,2/.58}{
  \begin{scope}[shift={(\j,1.58)},y=.74cm]
  \foreach \x/\y/\sign in {0/0/1,1/1/-1}{
    \begin{scope}[shift={(\x,\y)},yscale=\sign]
    \draw[sea,line width=1.05pt] (0,0)--(.25,0)
      ..controls (.29,0) and (.30,.00455)..(.3125,.016)
      ..controls (.375,.0733) and (.4375,.2929)..(.5,.5)
      ..controls (.5625,.7071) and (.625,.9267)..(.6875,.984)
      ..controls (.70,.99545) and (.71,1)..(.75,1)--(1,1);
    \end{scope}
  }
  \end{scope}
  \begin{scope}[shift={(\j,\k)},y=.58cm]
  \draw[rust,line width=1.05pt] (0,0)--(.25,0)
    ..controls (.34,0) and (.36,.00003)..(.375,.00029)
    ..controls (.427,.00118) and (.458,.0026)..(.5,.0233)
    ..controls (.5417,.044) and (.5833,.087)..(.625,.1597)
    ..controls (.6667,.2324) and (.7083,.3321)..(.75,.42755)
    -- (1,1)--(2,1);
  \end{scope}
}
\foreach \x/\y in {0/0,2/.58,4/1.16}{
  \fill[sea] (\x,1.58) circle(1.55pt);
  \fill[rust] (\x,\y) circle(1.55pt);
}
\end{tikzpicture}
\figcap{cycle}{Schematic flow times in the comparison map
$\Phi^Y_u\circ\Phi^Z_v$ of~\eqref{strong:cycle}, with separate scales
and $0\le s\le1$ per passage. Reversal resets $u$ to zero
and keeps the gain $\delta=c_b\sigma^3$ in $v$.}
\end{figure}

The contribution $Z_{f^2\varphi}$ of the original profile
is still present in $Z$. We make it small relative to the
desired field by amplifying only the term containing $c$.
For a prescribed motion of duration $t_*$ under
$Z_{f^2\varphi c(f)}$ take
\[
 F_0=\varphi(1+M t_* c(f)),\quad c_b\sigma^3=\frac1{Mn}.
\]
The $n$ comparison cycles amount to flow under $Z$ for
time $1/M$. By linearity in $F_0$, this is the unit-time
flow of
\[
           t_* Z_{f^2\varphi c(f)}+M^{-1}Z_{f^2\varphi}.
\]
The formula also covers $t_*=0$, allowing a common number
of passages for a family of durations. Choose $M$ large and
then $n$ large.
By \eqref{clear:safe} the backward comparison paths from a
fixed compact neighbourhood of $C_L$ in the plane then
stay uniformly away from $\overline I$. Indeed, the error
from the prescribed motion is $O(1/M)$ at cycle endpoints
and the excursions within each cycle are $O_M(\sigma)$ by
compactness. For fixed $M$ the partial products and inverses
have uniformly bounded first and second derivatives. Indeed,
\eqref{strong:cycle} replaces all completed cycles of each
piece by one flow for a bounded time, leaving at most one
incomplete cycle. Take $K_0$ to contain the part of these
paths in $\overline\Omega$, still a positive distance from
$\overline I$.

\step{Controlling the error on the fluid retained by the cut}
We have estimated the difference of the drifts only on
$K_0$. A global comparison of the vorticities would also
include the large vorticity just injected at the inlet.
Instead we transport a test function backwards from the
set where the error will matter.

Choose $h_*\in C_c^\infty(\Omega)$ approximating $h$ in
$L^2$ and extend it by zero, using a finite net of smooth
approximants for a compact family. Transport $h_*$ forwards
by the comparison maps to obtain $v$. At the end of all
cycles, just before the cut, prescribe a smooth function
between zero and one, equal to one near $C_L$ and supported
in the chosen compact neighbourhood of $C_L$. Write $\rho$
for its backward transport by the same maps. Thus $v$ and
$\rho$ both satisfy the transport equation for $\bar D$,
with data prescribed at opposite ends of the sequence.
Their spatial $C^2$ norms are bounded independently of $n$.

On the wall wherever $\rho>0$ we have $v=0$ for large $n$.
Indeed, undoing the current partial cycle takes a wall point
to within $O_M(\sigma)$ of the wall. The earlier complete
cycles can be replaced by flow segments of the displayed
unit-time fields. Their paths stay away from $\overline I$,
so the fields are tangent on the relevant part of the wall.
In a fixed boundary strip on either side the signed distance thus
satisfies $|d'|\le C|d|$ and stays $O_M(\sigma)$ by Gronwall.
The initial point therefore misses the support of $h_*$.

We choose the weights at the ends of the passages in advance.
Let~$N$ be the total number of passages before the cut, let~$\rho_i$
denote the comparison value of~$\rho$ after passage~$i$, and
take~$C_M\ge\sup|\nabla\rho|$. With a smooth nondecreasing
function~$\chi$ equal to zero below~$1/4$ and one above~$1/2$, put
\begin{equation*}
 \delta=C_M\sigma^3 e(\sigma),\qquad
 w_i=\chi(\rho_i-i\delta)^2,\qquad 0\le i\le N\,.
\end{equation*}
Here~$N=O(n)$, so~$N\delta=o(1)$ and~$w_N=1$ on~$C_L$ for large~$n$.

Within passage~$i$ we need a weight that cannot increase along the
actual drift. In local time~$s$ put
\begin{equation*}
 a_0(s)=(i-1)\delta+C_M\int_0^s\|D-\bar D\|_{L^\infty(K_0)}\dd t,
 \qquad A=\chi(\rho-a_0),\qquad w=A^2\,.
\end{equation*}
Where~$\chi$ varies, the material derivative of~$\rho$ is~$(D-\bar
D)\cdot\nabla\rho\le a_0'$. Thus~$(\partial_s+D\cdot\nabla)w\le0$,
and the spatial derivatives through order two are uniformly bounded.
The integrated drift estimate gives~$a_0(1)\le i\delta$,
so~$w(0)=w_{i-1}$ and~$w(1)\ge w_i$. We may therefore pass to the
prescribed weight at the next junction without increasing the error.

During each passage let $R^0$ be the solution for $R$ in
the same drift with the forcing term omitted. Temporarily
write $q=R^0-v$ for the vorticity error. It satisfies
$\mathcal Lq=(\bar D-D)\cdot\nabla v+\mu\nu\Delta v$.
With $E=\int_\Omega w q^2$, testing by $wq$ yields
\[
 E'+2\mu\nu\int_\Omega w|\nabla q|^2
 =\int_\Omega q^2(\partial_s+D\cdot\nabla)w
       +\mu\nu\int_\Omega q^2\Delta w
 +2\int_\Omega wq
      \big((\bar D-D)\cdot\nabla v+\mu\nu\Delta v\big).
\]
The first term on the right is nonpositive. In the last
term we may restrict the difference of drifts to $K_0$.
Since $\int_\Omega w|q|\le|\Omega|^{1/2}\sqrt E$, we obtain
\[
 E'\le C_M\mu\|q\|_2^2+
     C_{M,*}\sqrt E\big(\mu+\|D-\bar D\|_{L^\infty(K_0)}\big).
\]
Here the term involving $\Delta w$ comes from integrating
$-2\mu\nu q\nabla w\cdot\nabla q$ by parts. The boundary
terms vanish by the zero trace of $q$ wherever the weight
or its derivatives are supported. To justify the test,
observe that $A_s\in L^2_sL^\infty_x$ at fixed parameters, and
multiplication by $A$ is bounded on $H^1_0$. Hence
$Aq\in L^2_sH^1_0$ with $(Aq)_s=Aq_s+A_s q\in L^2_sH^{-1}$.
The energy identity for $Aq$ gives
$E'=2\langle q_s,wq\rangle+\int_\Omega w_s q^2$.

Writing $m=\sup_s\sqrt{E(s)}$, we obtain
\[
 m^2\le E(0)+C_M\mu\sup_s\|q\|_2^2
       +C_{M,*}m\big(\mu+\sigma^3 e(\sigma)\big).
\]
For nonnegative quantities, $m^2\le a^2+b^2+cm$ implies
$m\le a+b+c$. Thus $\sqrt{E(0)}$ enters with coefficient
one, so errors in successive passages simply add.
By \eqref{gp:old} we can make $C_M\sqrt\mu\sup_s\|q\|_2$
arbitrarily small once the incoming states are fixed.

\step{Inserting successive passages at the same terminal time}
The comparison maps act in succession, but the control
used to realise one more map is always inserted just before
$T$. Indeed, each preceding control vanishes on some final
interval, a part of which is available for the next passage.
Let $h_i$ be the actual vorticity at $T$ after $i$ insertions,
with~$h_0=h$, and let~$v_i$ be the transported comparison value
after passage~$i$, with~$v_0=h_*$. For any~$\epsilon_i>0$ we can
arrange
\begin{equation}\label{pass:marks}
 \|\sqrt{w_i}(h_i-v_i)\|_2
 \le \|\sqrt{w_{i-1}}(h_{i-1}-v_{i-1})\|_2
               +C_{M,*}\sigma^3 e(\sigma)+\epsilon_i .
\end{equation}
To see this, fix all the controls already chosen. The
incoming vorticity at $T-\mu$ tends to $h_{i-1}$ by free
continuity as $\mu\downarrow0$. In the preceding estimate
for $m$, we may thus replace the initial weighted error by
$\|\sqrt{w_{i-1}}(h_{i-1}-v_{i-1})\|_2$ up to an error tending
to zero. The bounds for the incoming states need only be
finite at this stage, since we can take $\mu$ smaller at
each insertion. The contribution from the force tends to
zero, and by~\eqref{gp:leak} the new layer on the support
of $w_i$ contributes at most $C(\sigma/\mu)e^{-\sigma/\sqrt\mu}$,
which also tends to zero at fixed~$\sigma$. Now realise the
effective traces on~$(T-\mu,T)$ alone, starting from the actual
state at~$T-\mu$. This leaves the preceding controls intact and a
common free interval before~$T$ for the next insertion.
Since~$w(1)\ge w_i$ and~$0\le w_i\le1$, the estimate for~$m$ and the
full~$L^2$ accuracy of this last approximation
give~\eqref{pass:marks}.

\step{The vorticity left after the last cut}
It remains to justify the part of the construction that
discards the fluid close to $I$. Take $a=-L b/\mu$ with
zero vorticity trace. We show that as $\mu\downarrow0$ the
terminal vorticity converges in $L^2$ to
\[
        U_L h'=\mathbf1_{D_L}\,h'\circ\Phi^X_{-L},
\]
where $h'$ is the terminal vorticity before insertion of the
cut. At $T-\mu$ the incoming vorticity tends to $h'$ by free
continuity, and the drift differs from $L b X$ by
$\mu KR=o(1)$ in $L^1_sL^\infty_x$. Keeping this drift
fixed, remove the force as above. For smooth data compactly
supported in $E_L$, transport by $\Phi^X_{LB(s)}$ stays
inside and has residual $o(1)$ in $L^1_sL^\infty_x$,
which gives convergence by comparison.

For a particle starting in $\Omega\setminus C_L$ we need
only one time at which its trajectory lies strictly outside
$\overline\Omega$. By continuity this holds at that same
time for a whole neighbourhood of the initial point. For
smooth data compactly supported in the neighbourhood, choose
a smooth nonnegative majorant of their absolute value with
support there. Transport this majorant in the plane by
$\Phi^X_{LB(s)}$. Its restriction to $\Omega$ has the same
$o(1)$ residual bound and nonnegative boundary values.
At the chosen time the transported majorant vanishes throughout
$\Omega$. Comparison therefore bounds the solution in absolute
value by $o(1)$ at that time, and the maximum principle gives
the same bound thereafter. This argument needs no assumption
on the subsequent position of the extended trajectory.

The two kinds of tests span a dense subspace by a partition
of unity and $|C_L\setminus E_L|=0$. Contraction in $L^2$
for the fixed drift and area preservation on $E_L$ extend
the limit to general data, uniformly on compact families
by finite nets. After fixing $\mu$ realise the cut by
scalar controls as before.

We can now sum~\eqref{pass:marks}. Indeed, the identity
$\|U_L h'\|_2=\|\mathbf1_{E_L}h'\|_2$ shows why it suffices
that the final weight be one on $C_L$. For fixed $M$, the
sum of the drift errors is $O_{M,*}(n\sigma^3 e(\sigma))=o(1)$,
since the number of prescribed pieces is fixed. On $C_L$ the
comparison endpoint differs from $h_*\circ\Phi_{0,S}$ by
$O_*(1/M)$. Restoring $h$ in this last expression costs at
most $\|h-h_*\|_2$ by area preservation of the backward
transport on $E_L$. Together with the error at the start of
the comparison this gives a total bound
\[
 2\|h-h_*\|_2+O_*(1/M)+o_{n\to\infty}(1)+\sum_i\epsilon_i,
\]
where we include the accuracy of the cut in the sum. Choosing
the net, $M$, $n$ and the tolerances~$\epsilon_i$ in this
order makes each of the four terms smaller than~$\e/4$.

At each fixed stage the prior controls and data form a compact
family by continuity. Both free continuity and smallness of
the force on shrinking intervals are uniform there. We may
therefore choose common durations and pulse meshes, with
coefficients continuous in the traces alone. Since $\sigma<\eta/2$,
we may allow a further $\eta/2$ in the primitive for the pulse
corrections, which have integral zero.
The two passages of each cycle have integrals $\sigma$
and $-\sigma$, so that the primitive returns to its starting
value before the next cycle. The final cut has nonpositive
background amplitude of integral $-L$.
\end{proof}

\step{Transport in either direction using an available vorticity trace}
The fields~\eqref{gp:fields} were obtained with the restriction
$c\ge0$. If a trace $p\in C_c^\infty(I)$ is already available,
its coefficient in~\eqref{avail} can have either sign. Thus
in Theorem~\ref{clear:strong} we may intersperse motions from
a fixed finite list of fields $\pm Z_{f^2p}$ with individually
available $p$, counting the absolute values of signed durations in $S$.
Indeed, for a motion of signed duration $t_*$ use
$F_0=\varphi+Mt_*p$ on each forward passage and zero trace
on the reverse. Only smoothness and support of $F_0$ on
$\overline I$ enter the estimates. With $c_b\sigma^3=1/(Mn)$
the $n$ comparison cycles give the generator
$t_*Z_{f^2p}+M^{-1}Z_{f^2\varphi}$. Apply~\eqref{avail} on the
forward interval alone and the cone construction of
Section~\ref{sec:start} on the reverse interval. Thus individual
availability suffices, even when successive motions use different
traces.

If the signed fields vary in a compact family in the smooth
topology, approximate each extended field $Z$ in $C^1$ by
$\sum_i\chi_i(Z)Z_i$ using a finite net in the family and a
subordinate continuous partition of unity. For a leg of
duration $t$, repeat $N$ times the flows of the $Z_i$ in
fixed order for times $t\chi_i(Z)/N$. Keeping even the legs
of zero duration gives a fixed list with continuously varying
durations. For a fixed net, the error per step relative to
the flow of the sum is $O(N^{-2})$ with excursions $O(N^{-1})$,
also backwards. By Gronwall's inequality a fine net followed
by large $N$ preserves the common clearance. Uniform
approximation of inverse maps suffices for smooth vorticities,
hence by contraction and finite nets for compact $L^2$ families.

In particular, once we have the flows of two fields $U,V$
for both signs of time, we can also follow their Lie bracket.
With the convention $[U,V]=DV\,U-DU\,V$, applying $U,V,-U,-V$
for time $s$ each, in this order, gives
$\mathrm{Id}+s^2[U,V]+O(s^3)$ with excursions $O(s)$.
Over $O(s^{-2})$ repetitions the accumulated error is $O(s)$
by Gronwall's inequality, and interchanging $U$ and $V$ gives
the opposite bracket. Using smooth extensions, the strict
clearance in~\eqref{clear:safe} persists for sufficiently
small $s$.

\section{Separating vorticity near the inlet}\label{gen:jets}

A multiplier~$c(f)$ concentrated near a regular height~$t$ selects
every point of~$I$ with~$f=t$. A short pulse can therefore leave a
concentration of vorticity, or \emph{packet}, near each such point
where~$\varphi$ is nonzero. To retain just one of these packets we
exploit a distinction between where vorticity enters and where it
moves. The value of~$f$ determines which points receive the same
multiplier. The derivative of~$f$ enters the velocity induced by an
oscillating multiplier.

We first separate branches on which these velocities differ to
leading order. Where they agree, we test the response to other
available motions. An outward passage then removes the packets left
near the wall. Finally we compute the first normal moment of what
remains, since this is what determines the effective boundary trace.

\subsection{Points of equal inlet density}
Take a positive regular value of $f$ attained on $I$. Its
preimage is finite by compactness and local invertibility.
On a sufficiently small open interval $B\Subset(0,\infty)$
of regular values about it, write $a_j(t)$, $1\le j\le k$,
for the inverse branches, so $f(a_j(t))=t$. We refer to
$t$ as the height and to $B$ as a band of heights. Here
$t$ is a value of the inlet density, independent of time.

We compare how the fluid near the different points $a_j(t)$
responds to the same velocity field. For this purpose a
\emph{probe} is any one of the following fields $V_i$ whose
motions we obtained in the preceding section,
\[
 Z_{f^2\varphi c(f)}\quad(c\ge0,\ c\in C_c^\infty(0,\infty)),
 \quad Z_{f^2p},\quad [Z_{f^2p},Z_{f^2\tilde p}],
\]
where $p,\tilde p$ are individually available and compactly
supported in $I$. Orient arclength $s$ by the unit tangent
$\tau=Jn$ and denote the tangential and inward components
of $V$ by $V_\tau=V\cdot\tau$ and $V_d=V\cdot(-n)$ at the wall.

An interval of heights of width $\lambda$ cuts out an arc
of length asymptotic to $\lambda/|f'|$ near each regular
preimage as $\lambda\downarrow0$. To compare motions on
these different arcs we use $f$ as tangential coordinate
and measure inward distance on the same local length scale.
At $a_j(t)$ put
\[
 w_j=\varphi f'|f'|,\quad
                B_j(V)=(f' V_\tau,\,|f'| V_d).
\]
Thus $B_j(V)$ gives the rates of change of $f(s)$ and
$|f'(s)|d$ for a particle initially at $a_j(t)$. The factor
$\varphi$ in $w_j$ records the vorticity profile, and the
factor $f'|f'|$ is the signed Jacobian of these two coordinates
at the wall. We shall see that $w_j$ is precisely the scalar
multiplying a common velocity field when we use rapidly
oscillating functions of $f$. We call $w_j$ the \emph{weight}
of branch $j$. Branches of equal weight then move alike to
leading order, but a probe may still distinguish them. The
cut itself provides an additional test, since
$B_j(X)=(-f'Y_\tau,-t|f'|)$.

Group two branches together if they have the same weight and
the same responses to the cut and to each of the chosen probes.
The next lemma explains the significance of this grouping.
It allows us to prescribe a trace on one class of branches
without affecting the others in the limit. In particular,
a class consisting of a single branch of nonzero weight gives
local saturation.

\begin{lemma}[Packet separation]\label{pc:packet}
Fix a finite list of probes. Suppose on $B$ the coincidences
between the tuples
\begin{equation}\label{pc:tuple}
            \big(w_j,B_j(X),B_j(V_1),\ldots,B_j(V_l)\big)
\end{equation}
persist identically or are absent, and likewise for the weights
alone. Let $C$ be the class containing branch one, with
$w_1\ne0$ throughout. After shrinking $B$ about any interior
level, every finite list of the following traces is jointly
available. For each $\psi\in C_c^\infty(a_1(B))$ take the
trace with values $\epsilon_j\psi$ on the members of $C$ and
zero elsewhere, identifying points by equal height and setting
$\epsilon_j=\operatorname{sgn}(f'(a_j)/f'(a_1))$.
\end{lemma}

The signs in this statement are forced by the definition
of the class $C$. Indeed, $t>0$, so equality of the last
components of $B_j(X)$ gives equality of $|f'|$ on corresponding
points. In arclength coordinates $a_j'(t)=1/f'(a_j(t))$.
Consequently $a_j'=\epsilon_j a_1'$ and the inverse branches
agree up to translation and reversal of arclength. Equality of
the weights then gives $\varphi(a_j)=\epsilon_j\varphi(a_1)$.

\step{A sufficient condition involving only the inlet}
Before proving the lemma, consider the case where the weights
alone distinguish one branch. After relabelling, suppose
that at some positive regular height
\begin{equation}\label{weights}
        w_1\ne0,\quad w_1\ne w_j\quad(2\le j\le k).
\end{equation}
These inequalities persist on a band. Take the empty list
of probes and shrink the band to avoid the boundaries of the
finitely many closed coincidence sets for the weights and for
the pairs $(w_j,B_j(X))$. This is possible since each such
boundary is nowhere dense. Now $C=\{1\}$, so
Lemma~\ref{pc:packet} gives joint availability of every finite
list of traces supported compactly in a sufficiently small
arc of the first branch.

If there are exactly two preimages $a,a^*$, the slopes have
opposite signs, since $f$ vanishes at both ends of $I$.
Up to relabelling, condition~\eqref{weights} becomes
\begin{equation}\label{gen:noncancel}
             \varphi(a)|f'(a)|^2+
                      \varphi(a^*)|f'(a^*)|^2\ne0 .
\end{equation}
For the standard bump $f=b_I$ of Subsection~\ref{sec:onewall},
each intermediate height has two preimages $a^*=-a$ in
centred arclength, and $|f'(a^*)|=|f'(a)|$. Thus
\eqref{gen:noncancel} holds at some height precisely when
the even part of $\varphi$ is nonzero. In particular for
$\varphi=f$ the two weights are nonzero and opposite. This
is the configuration in \figref{onecut}.

\step{Genericity of the height test}
Regular preimages persist under small smooth perturbations,
and on the compact complement of their neighbourhoods $f$
stays a positive distance from the selected height. Hence
\eqref{weights} is open. For fixed $f$, perturb $\varphi$
near a single preimage of a positive regular height. Since
$f'|f'|\ne0$ there, this weight can avoid zero and all the
other weights under an arbitrarily small perturbation.

Conversely, fix $\varphi\not\equiv0$. If necessary perturb
$f$ inside $\{\varphi\ne0\}$ so that its slope is nonzero
at some point of this set. The image of a neighbourhood of
the point contains an interval, in which we can choose a
regular value by Sard's theorem. At its preimage in this
neighbourhood, a perturbation of $f$ vanishing at the point
but with nonzero derivative varies the slope. Support this
perturbation in a small interval about the point on which
$|f'|$ is bounded away from zero. A sufficiently small $C^1$
perturbation then preserves strict monotonicity there and
keeps all preimages of the chosen value fixed. Only one weight
changes, and it can again avoid the finitely many forbidden
values. Restoring unit integral scales the height and multiplies all weights by the same
positive factor. This proves density in both cases.

\step{When the integral and height tests both fail}
Take any admissible $f$ and an open interval $U$ whose
closure consists of regular values in $(0,\max f)$.
For $b\in\co(U)$ put
\[
 \varphi_b=\frac{b(f)}{f'|f'|}\quad\text{on }f^{-1}(U),
      \quad \varphi_b=0\quad\text{elsewhere}.
\]
Since $b$ has compact support in $U$, the trace is smooth.
At every height $t\in U$ at least two branches occur since
$f$ vanishes at both ends, and all have weight $b(t)$.
Elsewhere all weights vanish, so~\eqref{weights} fails.
As $b\mapsto\varphi_b$ is injective, imposing
$\mathcal M(f,\varphi_b)=0$ and finitely many further homogeneous
linear conditions still leaves an infinite-dimensional space
of such traces.

For $b\ne0$ we have~\eqref{pc:overlap}. Any reflection of
the domain preserving $q$ preserves $f$ and reverses arclength
on $I$, hence reverses $f'$ and $\varphi_b$. Such a reflection
is therefore the precise obstruction for every nonzero $b$.
For the inlet function $h$ of Subsection~\ref{sec:moment} or any other
asymmetric inlet function, even one with plateaux, all these
nonzero traces work for every outlet.

This example also explains why the proof of
Lemma~\ref{pc:packet} must go beyond the weights. We first
construct a motion common to all branches of one weight.
If the desired class is smaller, we use a cut and the probes
to bring the different classes to distinct positions in the
same local coordinates. A common motion can then move the
selected class alone. Finally we determine how much vorticity
to supply near the wall to obtain a prescribed trace in
the limit.

Fix the probes and, after shrinking the band, the finite list
of traces. In Subsection~\ref{sec:calibration} we choose~$A_0$
large enough to bound the pulse coefficients, then~$\theta$
small enough to control the accumulated errors and finally a
fine time mesh~$h$. The fast phase repeats every~$2\pi\lambda$
in the level variable~$f$, where~$\lambda=A_0h$. The diffusion
length of a pulse is~$r=\theta^6\lambda$. We first let~$h\to0$
at fixed~$A_0,\theta$ and then estimate the errors as~$\theta\to0$.
At fixed mesh we assign tolerances backwards and realise the
controls in chronological order.

\subsection{Motion on branches of equal weight}
In the boundary strip let $s$ be the oriented arclength of the
nearest point on the wall. A multiplier periodic in $f/\lambda$
oscillates on the length scale $\lambda/|f'|$ near a regular
point. We therefore introduce the phase $x$ and scaled depth $D$,
\[
         x=f(s)/\lambda\pmod {2\pi},\quad D=|f'(s)|d/\lambda .
\]
Our aim is to approximate, on the branches with $w_j=w_1$,
the flow of any common smooth Hamiltonian periodic in $x$
and supported in $0<D<D_*$ for some fixed $D_*>0$. On the
other branches the desired motion is the identity. We work
with a smooth cutoff in height supported in the band and equal
to one on a compact subband. In comparing paths in either
direction we keep a positive distance from $D=0$ and lift
$x$ to the real line so as to keep track of the number of
periods traversed.

\step{Velocity induced by an oscillating boundary value}
Let $e_n(x,D)=\exp(inx-|n|D)$ for $n\in\mathbb Z\setminus\{0\}$
and $X_H=(-H_D,H_x)$. The factor $e^{-|n|D}$ describes the
decay of the harmonic extension of $e^{inx}$ into a flat
half-plane. To recover this field near the actual wall we
first allow signed multipliers
\[
 c(t)=-\lambda^2 a(t)e^{int/\lambda}/t^2,
        \quad a\in C_c^\infty(\text{band}),
\]
using the real and imaginary parts separately. We shall
restore the required sign below. In $(x,D)$ the field
$Z_{f^2\varphi c(f)}$ of \eqref{gp:fields} becomes
\begin{equation}\label{band:wave}
                 w_j(f(s)) a(f(s))X_{e_n}+O(\lambda)
\end{equation}
uniformly in the boundary strips. Indeed, the minus sign in the stream
function $-\mathcal P(f^2\varphi c(f))$ cancels that in
the multiplier. Approximate this function by
$\lambda^2\varphi(s)a(f(s))e_n(x,D)$ with a fixed smooth
depth cutoff equal to one near the wall and extend by zero.
The trace is exact. For the Laplacian, the two leading
second derivatives give
\[
 \varphi(s)a(f(s))|f'(s)|^2
       (\partial_x^2+\partial_D^2)e_n=0 .
\]
The metric error is $O(d)$, while a derivative falling on
a smooth coefficient loses one factor $\lambda^{-1}$ relative
to a derivative of the phase. In particular
$\partial_s D=(\partial_s|f'|)d/\lambda$, so that the additional
terms are absorbed by the exponential decay after reducing
its exponent. The resulting Laplacian is bounded by
$C\lambda e^{-cd/\lambda}$. On the strip
$j\lambda\le d<(j+1)\lambda$ its bound is $C\lambda e^{-cj}$.
Applying~\eqref{theory:strip} with width $(j+1)\lambda$ and
summing gives a bound $C\lambda^2\sum_{j\ge0}(j+1)e^{-cj}$
for the gradient of the zero-Dirichlet correction, with the
exponentially small tail treated by the global elliptic bound.

Passing to the scaled velocity costs one factor $\lambda^{-1}$.
For the leading Hamiltonian field the change of coordinates
introduces the oriented Jacobian $f'|f'|\lambda^{-2}(1+O(d))$.
This cancels the prefactor $\lambda^2$ and gives exactly
the weight $w_j$ in~\eqref{band:wave}. Away from the patches
the physical fields are $O(\lambda^2)$, in particular on
each fixed compact subset of the interior.

To meet the sign restriction on each real multiplier, add
$\lambda^2$ times a fixed smooth nonnegative majorant of the
oscillatory coefficient, supported in the band. Its harmonic
extension has no rapid oscillations. The change is therefore
$O(\lambda^2)$ in physical velocity and only $O(\lambda)$
in the scaled field, already within the error in~\eqref{band:wave}.

We call a finite ordered composition of these elementary
flows a word. For a fixed word the physical displacement is
$O(\lambda)$, so the height changes by $O(\lambda)$ but
the phase may change by order one. We freeze the height
$t=f(s)$ only in $w_j(t)a(t)$, retaining the full dependence
on $x,D$. Uniform Lipschitz bounds for the resulting fields
and Gronwall's inequality give an $O(\lambda)$ error in
scaled position, also backwards up to exit, using
slightly larger boundary strips.

\step{Separating different weights by Lie brackets}
At a fixed height each elementary field is proportional to
the weight $w$ of the branch. Its bracket with another such
field is therefore proportional to $w^2$, and each further
bracket with an elementary field increases the power by one.
To interpolate between different weights we must produce
the \emph{same} spatial field with several such powers.
With $\{H,G\}=H_xG_D-H_DG_x$ one has
$[X_H,X_G]=X_{\{H,G\}}$ and
\[
 \{e_n,e_m\}=i(m|n|-n|m|)e^{i(n+m)x-(|n|+|m|)D}.
\]
To separate the $N\le k$ distinct weight functions, omitting
the identically zero one, we need the same mode at several
bracket lengths. For each $j=2,\ldots,N+1$ and integer $n$,
bracket the mode $-p$ successively with $j-1$ positive modes
of sum $p+n$, with $p$ sufficiently large.
The result is a nonzero multiple of
$X_{\exp(inx-(2p+n)D)}$ times $w^j$ and the product of the
slow coefficients. Indeed, if the positive modes used so far
sum to $a$, the current exponential is $e^{i(a-p)x-(a+p)D}$.
The next mode $b$ contributes the factor
$ib((a+p)-(a-p))=2ipb$ in the Poisson bracket, irrespective
of the sign of the current frequency. This includes $n=0$.
The use of complex exponentials is only a convenience, since
multilinearity expresses real and imaginary parts of every
bracket in terms of real elementary fields.

For fixed $n$, linear combinations of the depth factors
approximate any smooth function compactly supported in $D>0$
in the $C^2[0,\infty)$ norm. Indeed, choose a common least
$p$ for all lengths and divide by the corresponding depth
exponential. The quotient, expressed in $z=e^{-2D}$, extends
smoothly by zero near $z=0$. Approximate its second derivative
uniformly on $[0,1]$ by polynomials and integrate twice, matching
the value and first derivative at zero. Since
$\partial_D=-2z\partial_z$, the resulting approximation also
holds through two derivatives in $D$. Multiplying back by
the initial exponential gives exactly the allowed depth
factors. Apply this construction to each mode of a truncated
smooth Fourier series.

We can now prescribe the dependence on the branch without changing
the spatial Hamiltonian. Since the bracket lengths used above start
at two, we interpolate with a double zero at the origin.
At~$z=w_j(t)$ evaluate
\[
       \chi(t)(z/w_1)^2
       \prod_{i\in\mathcal I}\frac{z-w_i}{w_1-w_i}.
\]
Here $\chi$ is the height cutoff and $\mathcal I$ contains
one representative of each of the other $N-1$ distinct
nonzero weight functions. On the chosen band all denominators
are nonzero. The polynomial takes the value $\chi(t)$ on
$w_1$, vanishes on all other weights including zero, and
uses just the powers $2,\ldots,N+1$. To realise the term
of degree $l$, put its smooth coefficient into one of the
$l$ elementary fields making up the bracket and take cutoffs
equal to one on its support in the others.

The cancellation for two branches is illustrated in
\figref{powers}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,inner sep=2pt]
 \node[font=\small\bfseries] at (3.68,3.31) {One mode at two bracket lengths};
 \node[font=\small\bfseries] at (11.88,3.31) {Branch coefficients};
 \foreach \y/\j in {2.33/2,1.02/3}{
  \node at (.70,\y) {$(-3,3)$};
  \node[sea] at (6.77,\y) {$(1,7)$};}
 \draw[ink,->,thick] (1.41,2.33)--(6.20,2.33) node[midway,above] {$+4$};
 \draw[ink,->,thick] (1.41,1.02)--(3.06,1.02) node[midway,above] {$+1$};
 \node at (3.8,1.02) {$(-2,4)$};
 \draw[ink,->,thick] (4.5,1.02)--(6.20,1.02) node[midway,above] {$+3$};
 \node at (3.76,.04) {$(\text{frequency},\text{decay exponent})$};
 \draw[ink!28] (8.08,-.20)--(8.08,3.44);
 \node at (11.9,2.91) {$w$};
 \node at (13.73,2.91) {$-w$};
 \node[anchor=east] at (10.76,2.33) {Length two};
 \node[anchor=east] at (10.76,1.02) {Length three};
 \node[anchor=east] at (10.76,.04) {Average};
 \foreach \x in {11.9,13.73}{
  \node[sea] at (\x,2.33) {$+1$};
  \draw[ink!48] (\x-.69,.57)--(\x+.69,.57);}
 \node[sea] at (11.90,1.02) {$+1$};
 \node[rust] at (13.73,1.02) {$-1$};
 \node[sea] at (11.90,.04) {$1$};
 \node[rust] at (13.73,.04) {$0$};
\end{tikzpicture}
\figcap{powers}{Two ways to obtain the spatial factor $e^{ix-7D}$,
with $p=3$ and $n=1$. Each arrow brackets with the indicated
positive mode, adding its index to both entries. After normalising
each field to coefficient one at weight $w\ne0$, the two lengths
give opposite signs at $-w$. Averaging removes that branch alone.}
\end{figure}

For the opposite weights $w,-w$ associated with Figure~\ref{fig:onecut} when $\varphi=f$,
the polynomial on the working band reduces to
$\frac12((z/w)^2+(z/w)^3)$. The quadratic contributions agree
on the two branches and the cubic ones have opposite signs.
Their sum therefore cancels on just one branch. More generally,
interpolation after division by $z^2$ allows arbitrary values
at distinct nonzero weights, with equal weights necessarily
receiving the same value.

\step{Following the interpolated field}
It remains to pass from approximation of fields to approximation
of motions over a fixed time, including partial paths forwards
and backwards. We assume the model paths stay a positive distance
from $D=0$. For a bracket field $B$ of length $l$ the corresponding
commutator word has the expansion
$\mathrm{Id}+s^l B+O(s^{l+1})$ with excursions $O(s)$. This follows
by Taylor expansion,
commuting the previous word with an elementary flow of time $s$,
and reversing the order for the opposite sign. Use $s=\delta^{1/l}$
in each bracket and compose the resulting words once per step
$\delta$. Smooth bounded extensions across $D=0$ may be used
in the model. For a field accuracy $\epsilon$ the error in one
step from the same point is bounded by
\[
 \delta\epsilon+C_\epsilon\delta^{1+1/(N+1)},
 \quad\text{with partial excursions at most }
 C_\epsilon\delta^{1/(N+1)} .
\]
Periodicity and uniform smooth bounds give the same estimates
for inverse words, uniformly in the frozen level. Since
the target step has Lipschitz constant at most $e^{C\delta}$,
the accumulated error over $O(1/\delta)$ steps is bounded by
$C\epsilon+C_\epsilon\delta^{1/(N+1)}$. We first choose the
field accuracy and then the step size. This fixes the entire
word before we take $\lambda$ small in the $O(\lambda)$
comparison with the physical motion. Stopping the comparison
if the depth falls to half the prescribed clearance excludes
exit for
small errors. For inverse legs we negate the model source
before adding its majorant, using only positive times
of~\eqref{gp:fields}. For time-dependent smooth fields,
freezing time on short intervals gives convergence by uniform
continuity and the uniform Lipschitz bound.

\subsection{Selecting packets by outflow}
We now apply these motions to the packets of vorticity.
Let $W=\{j:w_j=w_1\}$, and recall that $C\subset W$ is the
class of branch one for the full tuple~\eqref{pc:tuple}.
We can prescribe a common inward displacement on $W$. If
$W=C$, this already allows us to retain exactly the desired
packets. If $C$ is smaller, we first let the cut and the probes
act on the packets in $W$. The resulting relative displacements
must be large enough to separate the classes in the scaled
coordinates, yet small enough that the accumulated drift of the
fluid away from the inlet can be made arbitrarily small.

On a closed smaller band let $m_*>0$ be a lower bound for
$t|f'|$ on every branch. Let $a\ge0$ and $b_i\ge0$ determine
the durations of the first cut and the probes, respectively.
We choose these coefficients first, then $0<\theta\ll1$ and
finally $\lambda$ small. Set
\[
        r=\theta^6\lambda,\quad
        L_1=a\theta\lambda,\quad L_2=\theta\lambda .
\]
Here $L_1,L_2$ are the lengths of the two cuts, the first
of which may be absent. The time available for diffusion
during the pulse preparing each packet will be $r^2$, so
that the packet is concentrated at depths of order $r$.
We track the principal part of its vorticity in the rectangle
in each period of $x$ given by
\begin{equation}\label{pc:box}
       |x|\le c_0,\quad \theta r\le d\le r/\theta
\end{equation}
with $c_0>0$ small and fixed. We shall verify below that
the omitted part contributes a negligible error in the
first moment. The choice $r=\theta^6\lambda$ separates the
three depths relevant here. The packet initially lies within
$O(\theta^5\lambda)$ of the wall, the last cut removes fluid
to a depth of order $\theta\lambda$, and we shall bring the
selected packets to depths of order $\lambda$.

\step{One cut when the weight selects a single class}
If $W=C$ we retain all packets of weight $w_1$, possibly on
several branches. Set $a=L_1=0$ and all probe coefficients
$b_i=0$. The rectangles in~\eqref{pc:box} have scaled depths
in $[c\theta^7,C_0\theta^5]$. In the scaled coordinates we
want to move them one unit inwards. The Hamiltonian $H=x$
gives precisely the field $X_H=(0,1)$. We cut $H$ off
smoothly around the region swept out in unit time inside
$|x|<2c_0$, $0<D<2$, extend it periodically and use a
height cutoff equal to one on the working band. The
interpolation polynomial selects $W$, leaving the other rectangles
fixed in the model.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.17,>=Stealth,font=\small,text=ink,
 parcel/.style={draw=sea,fill=sea!28,rounded corners=.5pt,line width=.7pt}]
\foreach \i/\a/\lab in {0/0/{Equal values of $f$},1/4.45/{Selective motion},2/8.90/{Outward passage}}{
 \begin{scope}[xshift=\a cm]
 \fill[ink!3] (0,0) rectangle (3.38,1.98);
 \draw[ink!60,thin,->] (0,0)--(0,2.18) node[above,ink] {$D$};
 \draw[ink,line width=.7pt] (0,0)--(3.38,0);
 \draw[densely dashed,ink!45] (0,1.53) node[left,ink] {$1$}--(3.38,1.53);
 \node[below] at (.92,0) {$a$};
 \node[below] at (2.53,0) {$a^*$};
 \node at (1.69,-.73) {\lab};
 \end{scope}}
\begin{scope}
 \foreach \c in {.92,2.53}
   \draw[parcel] (\c-.43,.12) rectangle (\c+.43,.25);
 \node[sea] at (1.69,.89) {$D=O(\theta^5)$};
\end{scope}
\begin{scope}[xshift=4.45cm]
 \draw[parcel] (2.10,.12) rectangle (2.96,.25);
 \draw[densely dashed,sea!60] (.49,.12) rectangle (1.35,.25);
 \draw[->,sea,thick] (.92,.33)--(.92,1.56);
 \draw[parcel] (.49,1.65) rectangle (1.35,1.78);
\end{scope}
\begin{scope}[xshift=8.90cm]
 \fill[rust!10] (0,.016) rectangle (3.38,.5);
 \draw[thin,rust,densely dashed] (0,.50)--(3.38,.50);
 \draw[parcel] (.49,1.21) rectangle (1.35,1.34);
 \draw[->,rust,thick] (1.54,1.72)--(1.54,1.27);
 \draw[->,rust,thick] (2.90,.39)--(2.90,-.36);
 \node[rust] at (2.52,.86) {$O(\theta)$};
\end{scope}
\end{tikzpicture}
\figcap{onecut}{One cut for opposite weights.
The shaded strip of thickness $O(\theta)$ is expelled together
with the vorticity near $a^*$. The vorticity moved inwards
near $a$ remains at depth $1+O(\theta)$.
Depth $D$ increases inwards and is schematic.}
\end{figure}

Choose the errors of the approximating words below $\theta^8$,
then take $\lambda$ small. Since $X_d=-t$ on the wall,
the cut of length $L_2$ decreases the scaled depth along
a trajectory by $\theta t|f'|+O_\theta(\lambda)$ as long as
the particle stays inside. This decrease is at least
$\theta m_*/2$. No point starting in a rectangle outside
$W$ at depth $O(\theta^5)$ can therefore stay inside for
the full cut. Those in $C$ finish at $D=1+O(\theta)$, as
in \figref{onecut}. In physical coordinates their final
depth is $\lambda(1/|f'|+O(\theta))$, as in~\eqref{pc:height}.

Here we use Theorem~\ref{clear:strong} only once. The check
of~\eqref{clear:safe} below applies without probes, since
at fixed $\theta$ the model motion and its inverse fix a
strip of positive scaled depth at the wall. The estimates
on the rest of the fluid in~\eqref{pc:move} and the subsequent
calibration apply to both constructions.

\step{Two cuts when the weight selects several classes}
If $W\setminus C\ne\varnothing$, the same motion on all
branches in $W$ would retain too many packets. We use a
first, shorter cut and the probes to place distinct classes
in disjoint discs in the common coordinates. Choose
$0<d_*<m_*/10$ and small positive $a,b_i$ so that the vectors
\[
 v_j=a B_j(X)+\sum_i b_i B_j(V_i)
\]
separate the distinct tuples within $W$ at the chosen level.
Each pair rules out only a proper linear subspace of
coefficients. Since there are finitely many pairs, we
can choose $a$ so that $a\max t|f'|<d_*/8$ and the $b_i$ arbitrarily
small compared with $a$. The further upper bounds below
are independent of the resulting separations. Shrink the
band so that distinct tuples give vectors in disjoint small
discs about their values at the chosen level, with second
components of modulus less than $d_*/4$.
\figref{compress} shows why the packets can be separated at scale~$\theta$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round,
  parcel/.style={draw=sea,fill=sea!30,line width=.72pt}]
\foreach \u/\titletext in {0/{Initial packet},5.05/{Area-preserving squeeze},10.10/{Inward translation}}{
 \begin{scope}[xshift=\u cm]
   \node[font=\small\bfseries] at (0,2.94) {\titletext};
   \draw[ink!42,densely dashed] (0,0)--(0,2.43);
   \draw[ink,thin] (-2.12,0)--(2.12,0);
 \end{scope}}
\draw[ink,->] (-2.12,0)--(-2.12,2.22) node[above] {$D$};
\draw[parcel] (-1.70,.036) rectangle (1.70,.126);
\draw[ink!60] (-1.70,.27)--(-1.70,1.78) (1.70,.27)--(1.70,1.78);
\draw[ink,<->] (-1.70,1.58)--(1.70,1.58) node[midway,above=2pt,fill=white,inner sep=1pt] {$2c_0$};
\node[sea,fill=white] at (0,.85) {$D=O(\theta^5)$};
\begin{scope}[shift={(5.05,0)}]
 \draw[parcel] (-.425,.144) rectangle (.425,.504);
 \draw[ink!60] (-.425,.65)--(-.425,1.78) (.425,.65)--(.425,1.78);
 \draw[ink,<->] (-.425,1.58)--(.425,1.58) node[midway,above=2pt,fill=white,inner sep=1pt] {$2c_0\theta^2$};
 \draw[sea,thin] (.425,.504)--(.64,.84)--(.67,.84);
 \node[sea,right,inner sep=1pt] at (.67,.84) {$D=O(\theta^3)$};
\end{scope}
\begin{scope}[shift={(10.10,0)}]
 \draw[ink!65,densely dashed] (-.425,.144) rectangle (.425,.504);
 \draw[rust,thick,->] (0,.58)--(0,1.51);
 \draw[sea,thick,dashed] (0,1.68) circle(.70);
 \draw[parcel] (-.425,1.824) rectangle (.425,2.184);
 \fill[ink] (0,1.68) circle(1.55pt);
 \draw[ink,thin] (0,1.68)--(.82,1.68);
 \node[anchor=west,inner sep=1pt] at (.82,1.68) {$(0,d_*\theta)$};
 \draw[sea,thin] (-.525,2.143)--(-.92,2.39)--(-1.13,2.39);
 \node[sea,left,inner sep=1pt] at (-1.13,2.39) {$o(\theta)$};
\end{scope}
\end{tikzpicture}
\figcap{compress}{Preparing a packet for the probes, schematically.
The squeeze $(x,D)\mapsto(\theta^2x,\theta^{-2}D)$ preserves area.
The translated rectangle fits in a disc of radius $O(\theta^2)$ about
$(0,d_*\theta)$, small compared with the separation of order $\theta$
produced by the first cut and the probes.}
\end{figure}

\begin{enumerate}
\item First concentrate each rectangle in $W$ near the same
point $(0,d_*\theta)$ in the scaled coordinates. The original
width in $x$ is fixed, whereas the separation due to the
probes will be of order $\theta$. To reduce this width while
preserving area, use the map
$(x,D)\mapsto(\theta^2x,\theta^{-2}D)$. Its image has width
$O(\theta^2)$ and maximum depth $O(\theta^3)$, since the
original depths lie in $[c\theta^7,C_0\theta^5]$. Translating
inwards by $d_*\theta$ therefore places the image in a disc
of radius $o(\theta)$ about the desired point. The first map
is the flow of $xD$ for time $2\log(1/\theta)$, since its
field is $(-x,D)$, and the translation is generated by $x$.
Cut the Hamiltonians off smoothly around the compact swept
sets inside $|x|<2c_0$,
$0<D<2d_*\theta$, with a level cutoff equal to one on
the working band and supported on a slightly larger one.
Apply the first cut along $X$ of length $L_1$.
\item Apply the probes successively for times $b_i\theta\lambda$.
To leading order a motion of flow time $\theta\lambda$
changes $x$ by $\theta f' V_\tau$ and $D$ by
$\theta|f'| V_d$. The variation of $|f'|$ in the expression
for $D$ contributes only $O_\theta(\lambda)$ because
$d=O_\theta(\lambda)$ here. Thus the cut and the probes
together translate each disc by $\theta v_j+O_\theta(\lambda)$.
Different classes now occupy separate discs at depths between
$d_*\theta/2$ and $2d_*\theta$, even if the separation is
purely tangential
(\figref{probe}). Require $\sum_i b_i\sup_j |B_j(V_i)|<d_*/8$
on the band as well, so these discs stay interior throughout
all probe legs and the first cut.
\item A common Hamiltonian motion on $W$ can now take the
disc for $C$ to a disc of radius $O(\theta)$ about $(0,1)$
while fixing the others. Indeed, in coordinates divided by
$\theta$, take disjoint closed discs with margins, as small
as desired by the earlier shrinking. Join the selected
centre to the region above them by a smooth path avoiding
the others. Returning to $(x,D)$, continue to the destination.
Multiply a linear Hamiltonian giving the path velocity by
a moving cutoff equal to one around the travelling disc.
Its support can be kept in $D>d_*\theta/4$, $D<2$,
$|x|<2c_0$ by taking $\theta$ small, having first made the
radii and the variation over the band smaller than any fixed
fraction of the minimum separation. Use a common level
cutoff as before and apply the second cut of length $L_2$.
\end{enumerate}
The common motion in the last step leaves the other discs
near the wall precisely because they now occupy different
positions in the same coordinates. Since the chosen disc
reaches $D=1+O(\theta)$ and the final cut changes $D$ by
only $O(\theta)$, the final physical depth on the rectangles
in $C$ is
\begin{equation}\label{pc:height}
                   \lambda\big(1/|f'|+O(\theta)\big).
\end{equation}
To see that no other rectangle survives, trace a surviving
point backwards. The losses in $D$ at the two cuts are
$a\theta t|f'|+O_\theta(\lambda)$ and
$\theta t|f'|+O_\theta(\lambda)$, respectively. Outside $W$
the depth before the first cut is at most
$C\theta^5+O(\theta^8)<a\theta m_*/2$, and on $W\setminus C$
the depth before the second is at most
$2d_*\theta+O(\theta^8)<\theta m_*/2$. Each loss exceeds
the available depth, whereas the selected class starts
the last cut at $D=1+O(\theta)$. Here we choose the word
errors smaller than $\theta^8$ and the required clearance
and separation margins, then take $\lambda$ small at fixed
$\theta$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.22,font=\small,text=ink,>=Stealth,
 selected/.style={draw=sea,fill=sea!24,line width=.75pt},
 other/.style={draw=rust,fill=rust!16,line width=.75pt}]
\begin{scope}
 \node at (0,2.69) {\strut First cut and probe};
 \draw[->,ink,thick] (-.65,2.06)--(-.02,.61)
    node[pos=.42,right] {$a\theta B_1(X)$};
 \fill[ink] (-.65,2.06) circle (1.55pt) node[right] {$(0,d_*\theta)$};
 \draw[->,sea,thick] (0,.55)--(-1.62,.55);
 \draw[->,rust,thick] (0,.55)--(1.62,.55);
 \fill[ink] (0,.55) circle (1.55pt);
 \node[sea] at (-1.42,.93) {$b_1\theta B_1(V_1)$};
 \node[rust] at (1.42,.93) {$b_1\theta B_j(V_1)$};
 \draw[selected] (-1.8,.55) circle (.14) node[below=4pt,text=sea] {$C$};
 \draw[other] (1.8,.55) circle (.14) node[below=4pt,text=rust] {$W\setminus C$};
\end{scope}
\begin{scope}[shift={(6.55,0)}]
 \node at (0,2.69) {\strut Common lift before the second cut};
 \fill[rust!8] (-2.75,0) rectangle (2.75,1.06);
 \draw[ink,line width=.7pt] (-2.75,0)--(2.75,0);
 \draw[rust!70,densely dashed] (-2.75,1.06)--(2.75,1.06);
 \node[rust,above] at (1.54,1.06) {$D=\theta m_*/2$};
 \draw[sea!15,line width=13pt,line cap=round] (-1.80,.55)
   .. controls (-1.80,1.51) and (-1.20,1.90) .. (-.65,2.06);
 \draw[sea,thick,->,shorten >=5pt] (-1.80,.55)
   .. controls (-1.80,1.51) and (-1.20,1.90) .. (-.65,2.06);
 \draw[sea,fill=white,densely dashed] (-1.8,.55) circle (.14) node[right=5pt] {$C$};
 \draw[selected] (-.65,2.06) circle (.14) node[right=4pt] {$(0,1)$};
 \draw[other] (1.8,.55) circle (.14) node[left=5pt,text=rust] {$W\setminus C$};
\end{scope}
\end{tikzpicture}
\figcap{probe}{Two classes in $W$ in the coordinates $(x,D)$,
with displacements enlarged. Here $B_1(X)=B_j(X)$, so the first
cut shifts both discs alike to leading order. A probe separates
them at equal depth. The same motion on both branches then
lifts only $C$. The second cut removes the entire shaded layer.}
\end{figure}

\step{Keeping the backward paths away from the inlet}
So far we have followed the chosen rectangles. To apply
Theorem~\ref{clear:strong}, we must check~\eqref{clear:safe}
for \emph{all} particles retained at each cut. For two cuts,
the first application comprises the compression, translation
and first cut. The second comprises the probes, the motion
of the selected disc and the last cut. Trace the particles
backwards from $C_{L_j}$ before each cut. On any fixed compact
subarc of $I$ the outward normal component of $X$ has a
positive lower bound. In a sufficiently small boundary strip the
inward distance therefore decreases at a rate bounded below
in modulus during the cut. A point of $C_{L_j}$ in this
boundary strip must start at depth at least $cL_j$ for small $L_j$.

The first model motion is the identity below a positive
scaled depth depending on $\theta$, so its inverse preserves
a positive lower bound at fixed $\theta$. In the second
motion the lift is the identity below $d_*\theta/4$ in $D$.
Following it backwards thus leaves depth at least
$c'\theta\lambda$ on a fixed compact neighbourhood of the
branch patches and the wall supports of the normal components
of all probes. In choosing $c'$ we need only the smaller of
the initial bound and the depth below which the lift is
the identity, allowing a factor two for approximation. This
is independent of the disc radii and separations. Outside
the patches the periodic words move points by
$O_\theta(\lambda^2)$. To control the earlier displacement
by the probes it therefore suffices to require
$\sum b_i\|V_i\|_\infty<c'/4$.

Near the ends of $I$ the probes are tangent since the
boundary stream functions are constant there and brackets
preserve tangency. The same holds for the periodic words
with local $C^1$ size $O_\theta(\lambda^2)$ by smoothness
of the kernel off the support. The signed-distance inequality
prevents interior points from reaching the wall there.
For wall points of $C_{L_j}$ we use instead the arclength
separation $c_*L_j$ from the ends proved in
Section~\ref{sec:genpulse} and require
$\sum b_i\|V_i\|_\infty<c_*/4$. Tangency on the rest of
the wall completes the clearance check.

Consequently we can fix the neighbourhoods of the supports
and the constant $c'$ first, choose the small $b_i$ giving
separation, and only then shrink the working band. At each
fixed $\lambda$ replace bracket probes by finite signed
words with arbitrarily small excursions and position errors
$o(\lambda)$. For instance, take errors below $\lambda^2$
and half every relevant clearance, decreasing them further
to allow for the Lipschitz constants of the remaining fixed
motions.

\step{Displacement of the fluid present before the pulse}
The preceding motions act also on the old vorticity. We
need both a uniform bound on the distance it travels and
the leading term of this displacement away from the wall,
since we shall repeat the procedure many times.
Let $E$ consist of starting points staying in $\Omega$
throughout the motions and cuts. The final map
$\mathcal F:E\to\Omega$ preserves area, so its transport
$\mathcal T$, extended by zero outside the image, is an
$L^2$ contraction. There is a constant $C$ independent of small
$\theta$ such that for $0<\lambda<\lambda_0(\theta)$
\begin{equation}\label{pc:move}
 |\mathcal F z-z|\le C\lambda,\quad
             \Omega\setminus E\subset\{d\le C\lambda\}.
\end{equation}
Indeed, the model Hamiltonians vanish near the ends of each
period on the real lift of $x$ and for $D\ge2$. For fixed
$\theta$, make the errors along each whole motion, including
partial paths, smaller than one and the clearance margins.
Since the model paths stay in one period, the changes in
$x,D$ are then bounded independently of $\theta$. In the larger regular boundary strips
$|f'|$ is bounded away from zero, so $x=f(s)/\lambda$ gives
$|\Delta s|\le C\lambda$ and $d=\lambda D/|f'|$ gives
$|\Delta d|\le C\lambda+Cd|\Delta s|$. Off the patches the
words move points by at most $C_\theta\lambda^2\le\lambda$
for small $\lambda$ at fixed $\theta$. The cuts and probes
contribute $O(\theta\lambda)$. Backward comparison gives the
first bound for survivors, while forward comparison from
$d>C\lambda$ excludes exit.

For a smooth Dirichlet test $\xi$ the adjoint is
$\mathcal T^*\xi=\mathbf1_E\,\xi\circ\mathcal F$, with the
same convention on extension by zero. We claim
\begin{equation}\label{pc:drift}
 \mathcal T^*\xi-\xi
 =\theta\lambda\left((1+a)X+\sum b_i V_i\right)\cdot\nabla\xi
                       +o_\theta(\lambda)\quad\text{in }L^2 .
\end{equation}
Here $\lambda\to0$ at fixed $\theta$. At any fixed interior
point the oscillatory motions contribute $O_\theta(\lambda^2)$.
The ordinary first-order expansion of the flows of the two
cuts and probes gives the displayed leading term. To pass
from pointwise convergence to $L^2$, observe that
\[
 |\mathcal T^*\xi(z)-\xi(z)|
 \le C_\xi\begin{cases}
        |\mathcal F z-z|,&z\in E,\\
        d(z),&z\notin E .
       \end{cases}
\]
In the second case we used the vanishing of $\xi$ on the
wall. By~\eqref{pc:move} both bounds are $O(\lambda)$, so
dominated convergence applies after division by $\lambda$.

\subsection{Scaling the retained vorticity}\label{sec:calibration}
To finish the proof of Lemma~\ref{pc:packet} we must turn
the vorticity retained at a small distance from the inlet
into a prescribed boundary trace. A smooth Dirichlet test
vanishes at the wall and to first order is the inward
distance times its inward normal derivative. Thus the
quantity to prescribe in each time interval is the first
normal moment of the retained vorticity. We first compute
the mass placed near the wall by a single pulse and then
use the depth reached after the cuts to determine its
coefficient.

Work at viscosity one by the rescaling of Subsection~\ref{sec:cell}.
Write $a_{\rm bg}$ for the prescribed coefficient of $P$ in
\eqref{avail}. Inside the control interval take a closed
interval $J_*$ containing all prescribed supports in its
interior, leaving room for a free delay and a compensating
bump before $J_*$ and a free delay afterwards.

Divide $J_*$ into time intervals, called cells, of length $h$,
with midpoints $t_j$. In each cell reserve a slot of duration
$r^2$ ending at $t_j$ for the pulse that prepares the packets.
Recall that $\lambda=A_0 h$ and $r=\theta^6\lambda$.
For $0\le b_0\in C_c^\infty(0,1)$, $b_0\not\equiv0$,
use in the slot the boundary data
\begin{equation}\label{pc:prep}
 (-bq,\ b\beta(t_j)\varphi B_*(f)),\quad
 b=r^{-1} b_0((t-t_j+r^2)/r^2),
\end{equation}
and at its end apply $\mathcal T$ to the full vorticity.
Here $\beta$ is the time coefficient of the signed copies
of $\psi$ in Lemma~\ref{pc:packet}. The choice of sign in
$-bq$ allows the required vorticity to have either sign.
Indeed, the original profile with amplitude $-b$ prescribes
$-b\varphi$. If the spatial multiplier $B_*$ satisfies
$|\beta B_*|\le1$, the additional term $b\varphi(1+\beta B_*)$
has nonnegative multiplier and is permitted by
Corollary~\ref{pos:exactcone}. Thus in~\eqref{pc:prep} diffusion supplies the
packets even though the flow at $I$ is directed outwards.

On the first arc take centres $p_i$ at the levels
$t_i^*=2\pi\lambda k_i$ with $k_i\in\mathbb Z$. The spatial
cell $I_i$ extends half a period in level on either side of
its centre. We use only the cells meeting $\supp\psi$, well
inside the working band. Let
$0\le\chi\in C_c^\infty(-c_0/2,c_0/2)$ be nonzero,
$\chi_i(s)=\chi((f(s)-t_i^*)/\lambda)$ on the first branch
and similarly on the other branches. Write
$B_*(t)=\sum_i c_i\chi((t-t_i^*)/\lambda)$.

\step{Mass of vorticity in each rectangle before transport}
The pulse estimate in Lemma~\ref{imp:lemma} separates the
transport of the old vorticity from the contribution of the
new packet. For the latter it suffices to solve a passive
equation with drift $-bY$. Consider a single spatial window
with coefficient one and omit the time factor $\beta$.
Write $j'$ for the branch index, reserving $j$ for the time
cell. Let $P_{ij'}$ solve the passive advection--diffusion
equation with viscosity one, zero initial data, drift $-bY$
and trace $b\varphi\chi_i$ on branch $j'$ alone. The
exponential estimate~\eqref{pass:barrier} gives
\[
 |P_{ij'}|\le Cr^{-1}
       \exp(-c\,\operatorname{dist}(\,\cdot\,,\supp\chi_i)/r),
\]
with the support restricted to that branch. The part outside
\eqref{pc:box} at slot end has absolute mass $O(\theta\lambda)$
and absolute first depth moment $O(\theta\lambda^2)$.
Indeed the portion at depth below $\theta r$ has area
$O(\lambda\theta r)$ within the window, and the amplitude
is $O(r^{-1})$. Above $r/\theta$ the tail is exponentially
small in $1/\theta$. The tangential margin between the
support of the window and the sides of the rectangle is
at least a constant times $\lambda$, so the corresponding
tail is exponentially small in $\lambda/r$. By~\eqref{pc:move},
transport can add at most $C\lambda$ times the omitted
absolute mass to its first moment.

For a window centred at height $t_*>0$ the natural variables
are time divided by $r^2$ and depth divided by $r$. We freeze
the outward velocity at that height and take the bounded
solution $P=P(\sigma,z;t_*)$ of the half-line problem
\[
 P_\sigma-P_{zz}-b_0(\sigma)t_* P_z=0,\quad
 P(\sigma,0)=b_0(\sigma),\quad P(0,z)=0,\quad z>0.
\]
Put $M_0(t_*)=\int_0^\infty P(1,z;t_*)\,dz$. Comparison,
strict positivity and continuous dependence bound it above
and below by positive constants on the compact band.
Uniform exponential bounds for $P,P_z$ and continuity in
$t_*$ follow from the first part of the proof of
Lemma~\ref{cell:sign} with $b=b_0$, $r=t_*$. These estimates
require no condition on the integral of the pulse.

At the end of the slot the signed mass in the first rectangle is
\begin{equation}\label{pc:mass}
       M_0(t_i^*)\varphi(p_i)\int_{I_i}\chi_i\,ds
                      +O(\theta\lambda).
\end{equation}
Indeed, freeze the normal speed at the central height of
the window. In time $\sigma=(t-t_j+r^2)/r^2$ compare $rP_{i1}$
with $\varphi(s)\chi_i(s)P(\sigma,d/r;t_i^*)$ cut off in a
fixed boundary strip. In the scaled equation the residual is bounded
by $C(\lambda+r+r/\lambda+r^2/\lambda^2)$. The normal drift
varies by $O(\lambda+d)$ on the window, the curvature term
costs $O(r)$ and each tangential differentiation costs
$r/\lambda$ after scaling. The maximum principle gives
the same error up to $\sigma=1$. When we return from $rP_{i1}$
to $P_{i1}$ and integrate over the rectangle, whose area is
$O(\lambda r/\theta)$, the total error is bounded by
\[
 C\frac{\lambda}{\theta}
       (\lambda+r+\theta^6+\theta^{12})=O(\theta\lambda)
\]
for sufficiently small $\lambda$ at fixed $\theta$. The
missing tails and the replacement of $\varphi$ by its
central value obey the same bound. Since the arclength
windows agree on $C$, the
masses there are \eqref{pc:mass} times $\epsilon_{j'}$
to this accuracy.

At viscosity one, a boundary vorticity $\psi$ acting for a
time $h$ contributes $-h\int_{\oo}\psi\,\partial_n\xi\dd s$
to the weak equation tested against a fixed smooth Dirichlet
function $\xi$. To reproduce this term we use the fact that
$\xi$ vanishes at the wall and grows to first order with
the inward distance (\figref{depthmoment}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,inner sep=2pt]
 \node[font=\small\bfseries] at (3.08,3.86) {Depth after transport};
 \node[font=\small\bfseries] at (10.99,3.86) {Equal first moments};
 \draw[ink,thick] (0,0)--(6.26,0) node[below left] {wall};
 \draw[ink!50,dashed] (0,1.40)--(6.15,1.4) (0,2.80)--(6.15,2.80);
 \foreach \x/\y/\s/\k/\col in {1.48/2.8/1/1/sea,4.62/1.40/2/2/rust}{
   \draw[\col,thick,<->] (\x,0)--(\x,\y);
   \filldraw[draw=\col,fill=\col!20] (\x,\y) ellipse(.52 and .095);
   \node[above=4pt] at (\x,\y) {$|f'|=\s$};
   \node[below=2pt] at (\x,0) {$p_{\k}$};}
 \node[sea,right] at (1.48,1.93) {$\lambda$};
 \node[rust,right] at (4.62,.74) {$\lambda/2$};
 \draw[ink!28] (7.00,-.32)--(7.00,3.41);
 \draw[ink,->] (8.03,0)--(8.03,3.19) node[above] {depth};
 \draw[ink!55,densely dashed] (8.03,1.4)--(13.8,1.4) (8.03,2.8)--(9.22,2.8);
 \node[left] at (8.03,2.80) {$\lambda$};
 \node[left] at (8.03,1.40) {$\lambda/2$};
 \filldraw[fill=sea!16,draw=sea,thick] (9.22,0) rectangle (10.49,2.8);
 \filldraw[fill=rust!16,draw=rust,thick] (11.46,0) rectangle (14,1.4);
 \draw[ink] (8.03,0)--(14.35,0);
 \node[sea] at (9.855,-.34) {mass $1$};
 \node[rust] at (12.73,-.34) {mass $2$};
\end{tikzpicture}
\figcap{depthmoment}{Two illustrative windows with the same positive
target moment. The leading depth is $\lambda/|f'(p_i)|$, so halving it
requires twice the mass. On the right, widths give masses in common
units and areas give leading first moments. This is the quantity
paired with $-\partial_n\xi$ in the wall expansion.}
\end{figure}

\step{Matching the first moment after transport}
The first moment required in window $i$ is $h\int_{I_i}\psi\dd s$
before multiplication by $\beta(t_j)$. By~\eqref{pc:height}
the leading depth of the retained vorticity is
$\lambda/|f'(p_i)|$. Equating this depth times the leading
mass in~\eqref{pc:mass}, multiplied by $c_i$, to the required
moment gives
\[
       c_i=\frac{h |f'(p_i)|\int_{I_i}\psi\,ds}
        {\lambda M_0(t_i^*)\varphi(p_i)\int_{I_i}\chi_i\,ds}.
\]
On the first branch over the closed band, $|f'|$ and $|\varphi|$
are bounded away from zero and the window integral is comparable to its
width. The denominator thus has modulus at least $c\lambda^2$,
so $|c_i|\le C/A_0$ and one $A_0$ suffices for bounded $\beta$.
Write $\Psi$ for the signed copies of $\psi$ and $p$ for
the sum over all branches and windows of the transported
packets with coefficients $c_i$, omitting $\beta$. For a
smooth Dirichlet test $\xi$ we have
\begin{equation}\label{pc:mom}
        (p,\xi)=-h\int_{\partial\Omega}
                (\Psi+e_h)\partial_n\xi\,ds+O_{\theta,\xi}(h^2),
                 \quad \|e_h\|_\infty\le C\theta .
\end{equation}
Indeed, at each window \eqref{pc:height} and \eqref{pc:mass}
give the moment $h\int_{I_i}\psi$ with its orientation sign,
or zero on discarded branches, up to $O(|c_i|\theta\lambda^2)$.
Divide this exact discrepancy by $h$ and spread it uniformly
over the corresponding arclength cell of length comparable
with $\lambda$. Its density is $O(\theta)$ since
$|c_i|\le C/A_0$ and $\lambda=A_0h$. This defines $e_h$
independently of the test.

For the Taylor error, let~$y_i$ be the wall centre of the window on
the branch in question. At a final point~$x$,
\begin{equation*}
 |\xi(x)+d(x)\partial_n\xi(y_i)|\le C_\xi |x-y_i|^2\,.
\end{equation*}
Indeed, the tangential derivative is zero and the signed distance is
smooth near the wall. Away from~$y_i$ enlarge the constant.
By~\eqref{pc:move}, on the image of the initial region at distance
between~$kr$ and~$(k+1)r$ from the window, we have~$|x-y_i|\le
C(\lambda+(k+1)r)$. The region has area at
most~$C(\lambda+(k+1)r)(k+1)r$ and the initial amplitude is bounded
by~$Cr^{-1}e^{-ck}$. Summing over~$k\ge0$ and using~$r\le\lambda$
bounds the error by~$C_\xi|c_i|\lambda^3$ per window, including the
tails. The~$O(\lambda^{-1})$ windows thus
cost~$O_\xi(\lambda^2/A_0)=O_\xi(h\lambda)$. Varying the normal
derivative across each arclength cell costs
another~$O_\xi(h\lambda)$ in total. This proves~\eqref{pc:mom} at
fixed~$A_0$.

\begin{proof}[Conclusion of Lemma~\ref{pc:packet}]
We apply Lemma~\ref{imp:lemma} after the initial free delay,
which puts the incoming vorticities in a compact subset
of $L^2(\Omega)$ by~\eqref{well:delay}.
Now \eqref{pc:move} and $r\asymp h$ give the required
bounds at fixed $A_0,\theta$, while \eqref{pc:drift} gives
the adjoint expansion with
$W_i=A_0\theta((1+a)X+\sum_j b_jV_j)$ in each slot.

We must also preserve the prescribed total flux. To make
room for each pulse and the subsequent motions, multiply
$a_{\rm bg}$ by a smooth cutoff vanishing within $2r^2$ of
the slot ends $t_j$ and equal to one outside their
$3r^2$-neighbourhoods, with bounded variation per cell.
In each cell the two cuts contribute $-(L_1+L_2)$ to the
integral of the amplitude, and the slot contributes
$-r\int_0^1 b_0$. Choose a fixed smooth bump $\rho$ of unit
integral supported between the initial free delay and $J_*$.
Add to the truncated background the bump~$\rho$ multiplied by
the sum of the integral lost to the cutoff and the contributions
$L_1+L_2+r\int_0^1 b_0$ from all cells. This correction acts
on both components of~$(q,\varphi)$.

At fixed $A_0,\theta$ the cutoffs affect a total time
$O(r^2/h)=O(h)$. Since there are $|J_*|/h$ cells, the
modified background coefficient converges strongly in $L^2$
to $a_{\rm bg}+c_\theta\rho$, where
\[
 c_\theta=|J_*| A_0\left((1+a)\theta+
                          \theta^6\int_0^1 b_0(s)\dd s\right).
\]
Along a subsequence of any sequence~$h\to0$ we have
$e_h\rightharpoonup e_\theta$ in~$L^2(\oo)$ with
$\|e_\theta\|_\infty\le C\theta$. By~\eqref{pc:mom} the packet
$\beta(t_j)p$ gives~$D_h(J)=\beta(t_j)(\Psi+e_h)$ in~\eqref{imp:mom}.
The step functions~$\beta_h|_J=\beta(t_j)$ converge uniformly to~$\beta$, so
$D_h\rightharpoonup\beta(\Psi+e_\theta)$ in~$L^2(J_*\times\oo)$.

The first line of~\eqref{imp:mom} adds~$-rY\int_0^1 b_0$ to
the displacement in~\eqref{pc:drift} before division by~$h$.
Lemma~\ref{imp:lemma} gives convergence in~$V$ along this subsequence
to the endpoint of~\eqref{diag:energy}. Relative to~$a_{\rm bg}Y$
and~$a_{\rm bg}\varphi+\beta\Psi$, the drift and trace errors are
\[
\begin{aligned}
 \delta Z &=c_\theta\rho Y
 +\mathbf1_{J_*}A_0\left[
 \theta\Big((1+a)X+\sum_i b_i V_i\Big)
 -\theta^6 Y\int_0^1 b_0(s)\dd s\right],\\
 \delta b_{\mathrm{curl}} &=c_\theta\rho\varphi+\mathbf1_{J_*}\beta e_\theta .
\end{aligned}
\]
The pulse and cuts change the time integral of the amplitude
by a multiple of~$h$ in each of~$|J_*|/h$ cells.
Thus~$c_\theta\rho$ can persist as~$h\to0$. At fixed~$A_0\ge1$,
$\delta Z$ in~$L^2_tL^\infty_x$ and~$\delta b_{\mathrm{curl}}$
in~$L^2_tH^{-1/2}(\oo)$ are~$O(A_0\theta)$. By~\eqref{diag:estimate}
the tangent velocities differ by~$O(A_0\theta)$ in~$C_tH\cap L^2_tV$.
The~$H$ bound at the start of the common final free interval
gives the same bound in~$V$ at~$T$ by~\eqref{well:delay}.

Choose $\theta$ so that this last bound is less than half
the prescribed endpoint tolerance, allowing also for the
primitive bound below. Failure of uniform accuracy on
arbitrarily fine meshes would give, by compactness, a
convergent subsequence of data and coefficients. Extracting a
further subsequence for the weak limit of the errors gives the
same bound on the limiting endpoint error, a contradiction.

For a finite list $\Psi_\ell$ take the union of the cells
meeting their supports on the first branch and calibrate
$c_{i\ell}$ separately for each $\psi_\ell$. Use
$\sum_\ell\beta_\ell(t_j)c_{i\ell}$ in the slot in place of
$\beta(t_j)c_i$. Choose $A_0$ from the outset large enough
to keep the combined multiplier at most one in absolute value.
Linearity of the passive equation and of the fixed transport
makes the input in~\eqref{pc:mom} equal to
$\sum_\ell\beta_\ell(t_j)(\Psi_\ell+e_{h,\ell})$.
Take a common subsequence for the finite list. Uniform
convergence of the step coefficients along convergent
sequences of prescribed coefficients gives the same limit
argument.

Fix the mesh. Around each slot choose a time interval ending
at~$t_j$ and starting in the region where the background has been
switched off, before the slot begins. Apply the construction
following Corollary~\ref{pos:exactcone} on this interval, with the
actual incoming state. Its common compact support leaves a free
interval before~$t_j$. Insert each cut by Theorem~\ref{clear:strong}
with this same terminal time, using the smaller free interval left
by the first cut if there are two. Each ideal transport is an~$L^2$
contraction, so the preparation and cut errors add. The force acts
throughout.

The choice of accuracies is made backwards, although the
controls are applied in chronological order. Indeed, at a
fixed mesh the ideal intermediate states form compact families
by continuous dependence. For each such family, continuity
of the remaining evolution gives a common tolerance on the
incoming state at that stage. We may then realise the stages
successively, using at each one the compact family of states
actually reached. The controls depend continuously on the
prescribed coefficients alone. The integrals of the slots
and cuts are exactly those compensated above, while the total
primitive change is $O(A_0\theta)+o_{h\to0}(1)$ plus an
arbitrarily small implementation tolerance.
Rescaling to the original viscosity proves the lemma.
\end{proof}

\section{Rigidity and reflection}\label{pc:rigid}

Assume that $\varphi$ and the arclength derivative of $f$
are nonzero at a common point. We shall prove that if no
subarc admits arbitrary independent vorticity traces in the
sense of local saturation, the domain has a reflection
preserving $g-f$ and reversing $\varphi$. This is the
contrapositive of the following implication.
\begin{prop}[Local saturation]\label{one:marker}
Under~\eqref{pc:overlap}, assertion \textup{(i)} of
Theorem~\ref{main} implies \textup{(ii)}.
\end{prop}

\subsection{Isometries between inlet arcs}\label{rig:ties}
Suppose local saturation fails. By Lemma~\ref{pc:packet}
no finite set of probes can isolate a branch of nonzero
weight on a band of regular values. Indeed, isolating such
a branch would make every finite list of traces compactly
supported on a smaller arc available there. Since
$\varphi f'\ne0$ on some interval, its image under $f$
contains an interval of positive heights. Sard's theorem
and compactness give a band of regular values with finitely
many branches, one of nonzero weight. Given
any finite list of probes, shrink the band to avoid the
nowhere dense boundaries of the finitely many closed
coincidence sets in Lemma~\ref{pc:packet}. Each coincidence
then holds everywhere or nowhere.

We call the branches of a single class of~\eqref{pc:tuple}
\emph{tied} for the chosen probes. Among all such bands and
finite probe lists choose a class of nonzero weight of least
size $m$. By Lemma~\ref{pc:packet}, $m\ge2$. Minimality
allows us to pass from a finite list to \emph{every} further
probe $V$. Indeed, any inequality between the responses
$B_j(V)$ would persist on an interval. Adjoining $V$ and
shrinking once more to avoid the boundaries of the coincidence
sets would then split off a smaller class of nonzero weight.

By equality of the responses to $X$, corresponding subarcs
have equal lengths. Parametrise the tied arcs $\gamma_j(s)$
by arclength $s\in J_0$ on the reduced first arc with
orientations $\epsilon_j$, $\epsilon_1=1$, so that
$f(\gamma_j(s))$ is independent of $j$.

For $\eta\in C_c^\infty(J_0)$ let $U_\eta$ extend the copies
$\epsilon_j\eta$ harmonically, with zero data elsewhere.
To use $-J\nabla U_\eta$ as a probe we need the traces
$\epsilon_j\eta/f^2$ to be available. This follows from
Lemma~\ref{pc:packet}, since $f^2$ is positive on their
support and agrees at corresponding points. The tangential
component of this probe is $-\partial_n U_\eta$. Comparing
the first components of its response and, separately, those
of $X=-Y$, we obtain
\[
  f(\gamma_j),\quad \epsilon_j Y_\tau(\gamma_j),\quad
            \epsilon_j\partial_n U_\eta(\gamma_j)
               \quad\text{are independent of }j.
\]

\step{Recovering the curvature from a bracket}
The preceding identities compare first derivatives of
harmonic functions. To recover the curvature of the wall,
we need a second derivative. We obtain it by testing the
bracket of two such probes, with harmonic functions $U,V$.

In the following calculation the subscript $s$ denotes
differentiation in positively oriented arclength on each
individual arc. Differentiation in the common parameter
along $\gamma_j$ thus multiplies this derivative by
$\epsilon_j$. Put $h=1-\kappa d$, where $\partial_s n=\kappa\tau$.
The bracket of $-J\nabla U$ and $-J\nabla V$ is $J\nabla H_0$
with $H_0=h^{-1}(U_sV_d-U_dV_s)$. Differentiating at $d=0$
gives
\[
 (H_0)_d=2\kappa H_0+U_{sd}V_d-U_dV_{sd}
                              +U_{ss}V_s-U_sV_{ss},
\]
since harmonicity at the wall gives
$U_{dd}=\kappa U_d-U_{ss}$ and likewise for $V$. One factor
$\kappa H_0$ comes from differentiating $h^{-1}$ and the
other from these second normal derivatives.

Since $\tau=Jn$ and $d$ increases inwards, the tangential
component of $J\nabla H_0$ at the wall is
$\partial_n H_0=-(H_0)_d$, so the bracket test gives equality of
$\epsilon_j(H_0)_d$. The traces of $U_s,U_{sd}$ agree
across arcs, while $U_d,U_{ss}$ agree after multiplication
by $\epsilon_j$, and the same holds for $V$. After multiplying
the displayed identity by $\epsilon_j$, all four derivative
terms and the coefficient $2\epsilon_j H_0$ of $\kappa$
are therefore independent of~$j$.

Suppose two curvatures differ. By continuity they differ on an open
interval, so~$H_0$ must vanish there for every pair of probes.
Choose the trace of~$U$ on the first arc so that~$U_s=1$ on a
smaller interval. Give~$V$ a nontrivial trace supported elsewhere on
the first arc. For both functions take the prescribed signed copies
on the other arcs. On the smaller interval~$V=V_s=0$, so~$0=H_0=V_d$
on the first arc. Extending~$V$ by zero across this smaller interval
gives a weakly harmonic function by integration by parts. Unique
continuation forces~$V$ to vanish throughout~$\Omega$, contrary to
its boundary data. Thus the curvatures agree.

\subsection{The global reflection}\label{rig:global}
Equal curvature determines each of these arcs up to a rigid
motion. The issue is whether a rigid motion so obtained
preserves the rest of the domain. The normal derivatives
of the harmonic extensions, known for every choice of
boundary data on the first arc, provide precisely the
additional information needed for this conclusion.
\begin{lemma}[Rigidity of a tied family]\label{rigidity:arcs}
Let $\gamma_j:J_0\to I$, $1\le j\le m$, $m\ge2$, parametrise
disjoint arcs at unit speed on an open interval $J_0$, with
orientations $\epsilon_j\in\{1,-1\}$, $\epsilon_1=1$. Write
$\tau=Jn$ for the positive unit tangent. Suppose that on
these arcs
\[
   f(\gamma_j),\quad \epsilon_j Y_\tau(\gamma_j),\quad
   \kappa(\gamma_j)
\]
are independent of $j$, where $\kappa$ is signed curvature in
the positive orientation. For every $\eta\in C_c^\infty(J_0)$
let $U_\eta$ be the harmonic extension of the trace
$\epsilon_j\eta$ on arc $j$ and zero elsewhere. Suppose
$\epsilon_j\partial_n U_\eta(\gamma_j)$ is independent of $j$
for every such $\eta$. Then $m=2$ and a Euclidean reflection
of $\Omega$ interchanges the two arcs with the indicated
parametrisations and preserves $f,g$.
\end{lemma}

\begin{proof}
By the Frenet equations there are Euclidean isometries $S_j$
taking $\gamma_1(s)$ to $\gamma_j(s)$ and inward normals to
inward normals, with $\det DS_j=\epsilon_j$ and
$S_1=\mathrm{Id}$. We know so far only the correspondence
of the arcs. On a small connected interior patch at the
first arc we have
\[
        Y(S_jx)=DS_jY(x),\quad
        U_\eta(S_jx)=\epsilon_j U_\eta(x).
\]
Indeed the velocity components correspond on the arc, and
in the second identity both Dirichlet and normal data agree.
A harmonic function with zero Cauchy data extends harmonically
by zero through the arc by integration by parts. The same
uniqueness argument applies to the velocity potentials after
subtracting a constant, since their tangential and normal
derivatives agree.

Recall the stream function $\Psi$ of $X=J\nabla\Psi$ from
Section~\ref{sec:genpulse}, where $X=-Y$. On this patch
\[
              \Psi(S_jx)=\epsilon_j\Psi(x)+c_j .
\]
For equal signs the constants are distinct. Indeed, the
values $\Psi(\gamma_j(s))$ at corresponding points are
distinct because $\partial_\tau\Psi=-f<0$ on $I$.
By unique continuation all three identities hold throughout
the component of $\Omega\cap S_j^{-1}\Omega$ containing the
patch. We have to exclude the possibility that continuation
stops because a point still inside $\Omega$ has an image on
the wall.

\step{The case of equal orientations}
If all $\epsilon_j=1$, take $j\ne1$. At an interior frontier
point $x$ of this component we would have $S_jx\in\oo$.
Choose a nonzero $\eta\ge0$ whose copies miss $S_jx$.
The maximum principle gives $U_\eta>0$ in $\Omega$, yet
$U_\eta(x)=U_\eta(S_jx)=0$. Thus $S_j$ maps $\Omega$ into
itself, impossible since iteration would add $c_j\ne0$
at every step to the bounded stream function $\Psi$.

This already settles local saturation for the profile of
Theorem~\ref{th:single}. Indeed, when $\varphi$ has one sign,
equal nonzero weights $\varphi f'|f'|$ force equal slope signs.
The case just excluded is then the only possible one in the
proof of Proposition~\ref{one:marker}. For such traces the
control argument resumes in Section~\ref{sec:mixsigned}.

\step{Continuing the local isometries up to the common zero set}
With both signs present we lose positivity on the whole
domain. We shall continue the identities first up to the
common zeros of the harmonic extensions. Put
\[
       A_j=\gamma_j(J_0),\quad
       Z=\{x\in\Omega\mid U_\eta(x)=0
                   \text{ for every }\eta\in C_c^\infty(J_0)\}.
\]
A single component $D_j$ of $\Omega\setminus Z$ adjoins
$A_j$, since near each point of $A_j$ some $U_\eta$
stays nonzero and the adjoining component is locally constant
along the arc. Every component arises in this way, for
otherwise every $U_\eta$ would vanish on its boundary
and hence inside it.

We claim that $S_jD_1=D_j$. Continue the identities on
the component of $D_1\cap S_j^{-1}\Omega$ at the first arc.
A frontier point $x$ in $D_1$ would again have $S_jx\in\oo$
and $U_\eta(x)=\epsilon_j U_\eta(S_jx)$ for every $\eta$.
As a functional of $\eta$, the right side is either zero
or a signed point evaluation on $J_0$. The left side has a
smooth density on $J_0$ given by the Poisson kernel at the
interior point $x$. A smooth density supported at one point
must vanish, contrary to $x\notin Z$. This gives $S_jD_1\subset D_j$
by the identities for $U_\eta$. Applying the argument to $S_j^{-1}$
starting at $A_j$ gives the reverse inclusion.

We next show that the components adjoining different arcs
are distinct. If $D_j=D_k$ for $j\ne k$, the isometry
$S_kS_j^{-1}$ preserves this bounded component. Equal signs are impossible
since iteration would translate $\Psi$ by $c_k-c_j\ne0$
at every step. For opposite signs the isometry is a
reflection, since it reverses orientation and fixes the
centroid. Its axis meets the component by connectedness,
as a point and its image both lie there. Every $U_\eta$
is odd under this reflection, so the axis would meet the
component in $Z$, a contradiction.

Now a single $U=U_{\eta_0}$ with $0\ne\eta_0\ge0$ determines
$Z$. Indeed, the interior boundary of $D_j$ lies in $Z$,
and only $D_j$ adjoins $A_j$, even in closure, since some
$U_\eta$ stays nonzero near each point of $A_j$. Hence only
$A_j$ carries nonzero data on $\partial D_j$. The maximum
principle gives $\epsilon_j U>0$ in $D_j$, so $Z$ is exactly
the interior zero set of $U$.

\step{Identifying corresponding points on a regular interface}
Let $z$ be a regular zero of $U$. Locally the zero set is
a smooth arc separating two components $D_j,D_k$ of opposite
sign. We have two ways of mapping this interface back to
$\partial D_1$. We claim that they give the same point,
\[
                  x=S_j^{-1}z=S_k^{-1}z=y .
\]
Initially write $x=S_j^{-1}z$ and $y=S_k^{-1}z$ separately.
Both are smooth boundary points of $D_1$ outside $A_1$,
since every $U_\eta$ vanishes there. Pulling back the normal
derivatives to $D_1$ cancels the opposite signs
$\epsilon_j,\epsilon_k$
against the opposite normals at $z$. With $n_1$ the outward
normal to $D_1$ this gives
\[
       \partial_{n_1}U_\eta(x)=\partial_{n_1}U_\eta(y)
                    \quad\text{for every }\eta\in C_c^\infty(J_0).
\]

If $x\ne y$ somewhere, choose a smaller interface arc whose
inverse images $B,B'$ have disjoint closures away from
$\overline A_1$, avoiding the finitely many points that map
to an endpoint of $A_1$. To see why equality of the normal
derivatives is impossible, prescribe opposite data on these
two arcs, paired by $T=S_k^{-1}S_j$. Their contributions
to Green's identity would then cancel for every test
$U_\eta$. More precisely, for $0\ne\psi\in C_c^\infty(B)$
let $v$ be harmonic in $D_1$ with
data $\psi$ on $B$, $-\psi\circ T^{-1}$ on $B'$ and zero
elsewhere. Green's identity gives
\[
 \int_{A_1}\eta\,\partial_{n_1}v\,ds
   =\int_{D_1}\nabla U_\eta\cdot\nabla v\,dx
 =\int_B\psi(x)\big(\partial_{n_1}U_\eta(x)
                     -\partial_{n_1}U_\eta(Tx)\big)\,ds_x=0 .
\]
Hence $v$ has zero Cauchy data on $A_1$ and vanishes in $D_1$,
contrary to its trace on $B$. The cancellation is shown in \figref{pullbacks}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line join=round]
 \node[font=\small\bfseries] at (0,1.74) {One interface};
 \node[font=\small\bfseries] at (8.06,1.74) {Suppose the inverse images are disjoint};
 \def\interface{(-1.86,.45) .. controls (-.62,-.15) and (.62,-.15) .. (1.86,.45)}
 \fill[sea!11] \interface -- (1.86,1.32)--(-1.86,1.32)--cycle;
 \fill[rust!10] \interface -- (1.86,-1.32)--(-1.86,-1.32)--cycle;
 \draw[ink,thick] \interface;
 \node[sea] at (-1.2,.87) {$D_j$};
 \node[sea] at (1,.87) {$\epsilon_j=1$};
 \node[rust] at (-1.2,-.85) {$D_k$};
 \node[rust] at (1,-.85) {$\epsilon_k=-1$};
 \draw[sea,thick,->] (0,0)--(0,-.87);
 \draw[rust,thick,->] (0,0)--(0,.87);
 \fill[ink] (0,0) circle(1.7pt) node[below left] {$z$};
 \node at (0,-1.77) {Opposite outward normals};
 \draw[ink!30] (2.68,-1.88)--(2.68,1.8);
 \begin{scope}[shift={(5.46,0)}]
  \fill[ink!6] \interface -- (1.86,1.32)--(-1.86,1.32)--cycle;
  \draw[sea,line width=1.15pt] \interface;
  \node at (-1.4,.91) {$D_1$};
  \node[sea] at (-1.52,-.06) {$B$};
  \node[sea] at (.43,.71) {$v|_B=\psi$};
  \draw[ink,thick,->] (0,0)--(0,-.87) node[right] {$n_1$};
  \fill[ink] (0,0) circle(1.7pt) node[below left] {$x$};
  \node at (0,-1.77) {$x=S_j^{-1}z$};
 \end{scope}
 \begin{scope}[shift={(10.66,0)}]
  \begin{scope}[yscale=-1]
    \fill[ink!6] \interface -- (1.86,-1.32)--(-1.86,-1.32)--cycle;
    \draw[rust,line width=1.15pt] \interface;
  \end{scope}
  \node at (-1.4,.91) {$D_1$};
  \node[rust] at (1.52,-.71) {$B'$};
  \node[rust] at (.43,.71) {$v|_{B'}=-\psi\circ T^{-1}$};
  \draw[ink,thick,->] (0,0)--(0,-.87) node[right] {$n_1$};
  \fill[ink] (0,0) circle(1.7pt) node[below left] {$y$};
  \node at (0,-1.77) {$y=S_k^{-1}z$};
 \end{scope}
 \draw[ink,semithick,->] (6.05,-1.22) to[bend right=9]
   node[midway,above] {$T=S_k^{-1}S_j$} (10.07,-1.22);
\end{tikzpicture}
\figcap{pullbacks}{A regular zero $z$ of $U$, schematically.
The opposite normals and opposite signs cancel on pulling back
to $D_1$, so the two normal derivatives of $U_\eta$ agree.
On disjoint arcs $B,B'$ the opposite traces of $v$ would then
cancel in Green's identity, forcing zero Cauchy data on $A_1$.}
\end{figure}

This use of Green's identity requires smoothness only near
the three arcs. Take smooth local lifts and solve for the
correction to the lift of $v$ in $H^1_0(D_1)$ by the Dirichlet
principle. The difference $w\in H^1(D_1)$ of $U_\eta$ and
its lift vanishes continuously on the boundary. Hence
$(w-\delta)_+-(-w-\delta)_+$ has compact support in $D_1$
and converges to $w$ in $H^1$, giving $w\in H^1_0(D_1)$.
Weak harmonicity leaves only the lifts to integrate by parts.

Hence $x=y$ on the interface. The orientation-reversing
isometry $S_kS_j^{-1}$ fixes it pointwise and so is reflection
in a line containing it. The stream function identities
there give $2\Psi(z)=c_j+c_k$.

\step{Extending a straight segment}
Extend the segment through a regular zero to a maximal open
chord in $\Omega$ (\figref{chords}). By real analyticity
along the line, $U=0$ and $2\Psi=c_j+c_k$ on the whole chord.
The strong maximum principle puts this stream value strictly
between the extrema of $\Psi$. Since $\partial_\tau\Psi=g-f$,
it occurs just once on $I$ and once on $O$, fixing both
endpoints.

Thus each of the finitely many values $(c_j+c_k)/2$
determines at most one chord. Chords with different values
cannot meet even at the wall. Their union is relatively
closed in $\Omega$ and contains every regular zero. It
exhausts $Z$ because the critical points of the nonconstant
harmonic function $U$ are isolated, while none of its zeros
is isolated by the strong maximum principle.

Each chord meets the wall transversely since $\partial_\tau\Psi$
is nonzero at its ends, and splits the domain by the Jordan
curve theorem. Disjoint chords occur in reverse orders along
$I$ and $O$. With two or more, an outer component would have
two corners and one between consecutive chords four, contrary
to congruence. Hence there is one chord and $m=2$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.13,font=\small,text=ink,>=Stealth,
 wall/.style={draw=ink,line width=.7pt},
 chord/.style={draw=ink,line width=1pt}]
\begin{scope}
 \fill[ink!3] (0,0) ellipse (1.84 and .93);
 \draw[wall] (0,0) ellipse (1.84 and .93);
 \draw[sea,line width=2.1pt,line cap=round] ({1.84*cos(55)},{.93*sin(55)})
     arc(55:125:1.84 and .93);
 \draw[rust,line width=2.1pt,line cap=round] ({1.84*cos(232)},{.93*sin(232)})
     arc(232:308:1.84 and .93);
 \draw[ink,thick,densely dashed] (0,-.93)--(0,.93);
 \draw[ink,line width=1.7pt] (0,-.26)--(0,.26);
 \foreach \y in {-.93,.93}{\fill[ink] (0,\y) circle (1.55pt);}
 \node[sea] at (-.84,1.12) {$I$};
 \node[rust] at (-1.06,-1.02) {$O$};
 \node at (.87,.05) {$\Psi=a$};
 \node at (-.76,0) {$D_j$};
\end{scope}
\begin{scope}[xshift=4.45cm]
 \fill[sea!10] (0,0) ellipse(1.87 and .93);
 \begin{scope}
  \clip (0,0) ellipse(1.87 and .93);
  \fill[rust!11] (-.66,-1) rectangle (.66,1);
 \end{scope}
 \draw[wall] (0,0) ellipse(1.87 and .93);
 \pgfmathsetmacro{\yend}{.93*sqrt(1-(.66/1.87)^2)}
 \foreach \x in {-.66,.66}{
   \draw[chord] (\x,-\yend)--(\x,\yend);
   \foreach \s in {-1,1}
     \fill[ink] (\x,\s*\yend) circle(1.75pt);}
 \node[sea] at (-1.21,0) {$2$};
 \node[rust] at (0,0) {$4$};
 \node[sea] at (1.21,0) {$2$};
\end{scope}
\begin{scope}[xshift=8.90cm]
 \fill[sea!10] (0,.93) arc(90:270:1.87 and .93)--cycle;
 \fill[rust!11] (0,.93) arc(90:-90:1.87 and .93)--cycle;
 \draw[wall] (0,0) ellipse(1.87 and .93);
 \draw[chord] (0,-.93)--(0,.93);
 \foreach \sgn/\idx/\col in {-1/1/sea,1/2/rust}{
   \begin{scope}[xscale=\sgn]
    \draw[\col,line width=2.4pt,line cap=round]
      ({1.87*cos(79)},{.93*sin(79)}) arc(79:53:1.87 and .93);
    \node[\col] at (.83,1.18) {$A_{\idx}$};
    \node[\col] at (.93,.11) {$D_{\idx}$};
   \end{scope}}
 \draw[ink,<->,semithick] (-.83,-.35)--(.83,-.35);
 \node[right,inner sep=2pt] at (0,.53) {$Z$};
\end{scope}
\node at (0,-1.39) {One stream value};
\node at (4.45,-1.39) {Corners per component};
\node at (8.90,-1.39) {The reflection $S_2$};
\end{tikzpicture}
\figcap{chords}{The segment extends to the chord with
$\Psi=a$, where $a=(c_j+c_k)/2$. The hypothetical pair of chords in the middle meets the wall
transversely. The three components have $2,4,2$ corners, so they
cannot be congruent. Reflection
in the line of the single chord exchanges $A_1$ and $A_2$.}
\end{figure}

Since $S_1=\mathrm{Id}$, the reflection in this line is
$S_2$ itself. It interchanges the two components and fixes
the intervening chord, hence preserves $\Omega$. By harmonicity
the identity $Y(S_2x)=DS_2Y(x)$ holds throughout $\Omega$.
Taking normal components on the boundary gives invariance
of $g-f$, and taking its positive and negative parts gives
invariance of $g$ and $f$ separately.
\end{proof}

\begin{proof}[Conclusion of Proposition~\ref{one:marker}]
By Lemma~\ref{rigidity:arcs} the reflection $S$ preserves
the normal profile everywhere, whereas we know oddness of
$\varphi$ only on the tied arcs. For each nonnegative
$c\in C_c^\infty(0,\infty)$ return to the probe $Z_\rho$ with
$\rho=f^2\varphi c(f)$. On the first arc, $\rho+\rho\circ S=0$
by equality of weights, and
$\partial_n(\mathcal P\rho+(\mathcal P\rho)\circ S)=0$
by equality of probe responses and the opposite slopes of $f$.
Harmonic Cauchy uniqueness gives $\rho+\rho\circ S=0$ on
the whole wall. At each point of $I$ choose $c$ with $c(f)>0$.
Since $f\circ S=f>0$ there, $\varphi+\varphi\circ S=0$
on $I$ and hence everywhere on the wall by continuity and
support. This is the excluded reflection.
\end{proof}

\section{Interior rearrangements}\label{sec:mixsigned}

We now assume \textup{(ii)} of Theorem~\ref{main}. Thus on
some open arc $A\Subset I$ we can reproduce the effect of
arbitrary smooth vorticity traces compactly supported in $A$,
in the sense of~\eqref{avail}. We use this freedom twice.
First we rearrange the vorticity already present in the
interior. Later, in Section~\ref{sec:mixclose}, we supply
new vorticity using a single fixed $0\le\psi\in C_c^\infty(A)$
of positive integral.

The difficulty in rearranging the fluid is that we can
prescribe a trace only at the wall, whereas we would like
to move fluid in a small interior region and leave the
rest in place. We show that we can approximate transport
by any finite succession of such motions. Here a Hamiltonian
$\mathcal H$ generates the velocity field $J\nabla\mathcal H$,
and $h$
denotes the vorticity that would be present at the end of
the free interval in the absence of the added control.

\begin{lemma}[Interior rearrangements]\label{hamlemma}
Let $\Pi$ be a finite composition of flows of smooth compactly
supported Hamiltonians in $\Omega$. At the end of any free
interval we may approximate the instantaneous update
\[
                h\longmapsto h\circ\Pi^{-1}
\]
in $L^2$ vorticity by appending a scalar control inside the
interval, uniformly on compact families of data and prior
controls with a common free interval. The appended coefficient is common to the family,
has integral zero and has arbitrarily small primitive.
\end{lemma}

\begin{proof}
For $\eta\in C_c^\infty(A)$ take $p=\eta/f^2$ on $A$ and
extend by zero. This is legitimate since $f>0$ on $A$
and $\eta$ has compact support there. The construction of
signed motions in Section~\ref{sec:genpulse} therefore allows
us to use $Z_\eta=-J\nabla\mathcal P\eta$ for either sign of
time in Theorem~\ref{clear:strong}. Here $\mathcal P\eta$ is
the harmonic extension of $\eta$. A nonzero harmonic function
cannot have compact support in $\Omega$. We shall obtain
localised motions by composing the flows of several such fields.

\step{The region on which to approximate the flows}
Fix a small length $L>0$ for the final outward passage through
$I$. By~\eqref{clear:formula}, to determine the vorticity
retained after that passage we need only follow the preceding
motions backwards from the compact set $C_L$ of points which
stay in the closed domain throughout the passage. This set
misses $\overline I$. Since the prescribed Hamiltonians are
compactly supported in the interior, their flows fix a common
boundary strip. Consequently the union of the backward
paths from $C_L$ is compact and stays a positive distance
from $\overline I$.

\step{Harmonic functions generated from the arc}
Choose a conformal coordinate~$z$ mapping~$\Omega$ onto the upper
half-plane with pole at a point of~$A$
(Subsection~\ref{sec:theory}). On a slightly larger compact
neighbourhood of the paths, still disjoint from~$\overline I$, $z$
and its derivatives are bounded. Use~$-1/z$ as coordinate near the
pole, which then corresponds to zero. For boundary data given in its
real coordinate~$u$, the Poisson kernel relative to~$\dd u$ is
\begin{equation*}
 \frac1\pi\Im\frac{1}{u+1/z}=\frac1\pi\Im\frac{z}{1+uz}\,.
\end{equation*}
The last expression is smooth also at~$z=0$. For~$u$ close to zero
it is smooth jointly in~$u$ and the spatial variable throughout the
chosen neighbourhood. Integrating against the~$(j-1)$st derivative
of a smooth approximate identity at zero and integrating by parts
gives, in every fixed~$C^k$ norm there,
\begin{equation*}
 \frac{(-1)^{j-1}}{\pi}\Im\left.\partial_u^{j-1}\frac{z}{1+uz}\right|_{u=0}
   =\frac{(j-1)!}{\pi}\Im z^j,\qquad j\ge1\,.
\end{equation*}
The approximating boundary data pull back to smooth functions
supported inside~$A$. Thus we can approximate every~$\Im z^j$ by
harmonic extensions from this arc.

\step{Localisation by Lie brackets}
The reason for using powers of the conformal coordinate is
that their Poisson brackets produce polynomials in both
$z$ and $\bar z$. Indeed, by the Cauchy--Riemann equations,
the Poisson bracket of $\Im z^i$ and $\Im z^j$ in physical
coordinates is
\[
        i j\,|z'|^2\Im(z^{i-1}\bar z^{j-1}).
\]
The factor $|z'|^2$ is the Jacobian of the change of
coordinates. Divide the desired Hamiltonian by this positive
factor and, in the $z$ coordinate, extend the quotient oddly
across the real axis. This gives a smooth compactly supported
function since the original Hamiltonian vanishes near the
wall. On a disk containing the image of the compact
neighbourhood and its reflection, approximate the extension
with two derivatives by real polynomials. For instance,
convolve with a narrow Gaussian and truncate the Taylor
expansion of the resulting entire function of two variables.
Taking the odd parts preserves the approximation.

Reflection interchanges the exponents in $z^p\bar z^q$, so
the real odd polynomials are spanned by $\Im(z^p\bar z^q)$.
After multiplication by $|z'|^2$ we therefore obtain the
desired approximation by sums of the displayed brackets.
\figref{odd} shows how a sum of brackets can produce an interior
extremum in the conformal coordinate.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round]
\foreach \xx/\power/\titletext/\formula in
 {0/0/{One term}/{\Im z},
  5/1/{Two terms}/{(1-|z|^2)\Im z},
  10/2/{Three terms}/{(1-|z|^2)^2\Im z}}{
 \begin{scope}[xshift=\xx cm,x=1.91cm,y=1.91cm]
  \node[font=\small\bfseries] at (0,1.23) {\titletext};
  \foreach \sgn/\tone/\sty in {1/sea/solid,-1/rust/densely dashed}{
   \begin{scope}[yscale=\sgn,contour/.style={draw=\tone,\sty,line width=.46pt}]
    \ifcase\power
     \begin{scope}
      \clip (0,0) circle[radius=1.91cm];
      \foreach \v/\shadeval in {.2/12,.4/24,.6/39,.8/60}{
       \fill[\tone!\shadeval] (-1,\v) rectangle (1,1);
       \draw[contour] (-1,\v)--(1,\v);}
     \end{scope}
    \or
    \path[contour,fill=\tone!12] plot[smooth cycle,tension=.56] coordinates {
      (0.730297,0.57735)(0.670233,0.658731)(0.605165,0.72651)(0.538909,0.781731)
      (0.473806,0.826023)(0.411145,0.861143)(0.351478,0.888733)(0.294882,0.910203)
      (0.241142,0.926705)(0.18988,0.939136)(0.140635,0.948174)(0.092911,0.954307)
      (0.046202,0.957862)(-0,0.959026)(-0.046202,0.957862)(-0.092911,0.954307)
      (-0.140635,0.948174)(-0.18988,0.939136)(-0.241142,0.926705)(-0.294882,0.910203)
      (-0.351478,0.888733)(-0.411145,0.861143)(-0.473806,0.826023)(-0.538909,0.781731)
      (-0.605165,0.72651)(-0.670233,0.658731)(-0.730297,0.57735)(-0.779433,0.48271)
      (-0.808357,0.378108)(-0.802214,0.273111)(-0.743836,0.186955)(-0.641069,0.134853)
      (-0.529021,0.108679)(-0.427135,0.095215)(-0.338002,0.08767)(-0.259377,0.083149)
      (-0.188486,0.080354)(-0.122917,0.078655)(-0.060664,0.077736)(-0,0.077445)
      (0.060664,0.077736)(0.122917,0.078655)(0.188486,0.080354)(0.259377,0.083149)
      (0.338002,0.08767)(0.427135,0.095215)(0.529021,0.108679)(0.641069,0.134853)
      (0.743836,0.186955)(0.802214,0.273111)(0.808357,0.378108)(0.779433,0.48271)};
    \path[contour,fill=\tone!24] plot[smooth cycle,tension=.56] coordinates {
      (0.632456,0.57735)(0.58494,0.648375)(0.530297,0.708057)(0.473119,0.756781)
      (0.416219,0.795799)(0.361148,0.826633)(0.308614,0.850758)(0.258784,0.869457)
      (0.211509,0.883774)(0.166466,0.894525)(0.123245,0.902321)(0.0814,0.907601)
      (0.040471,0.910658)(-0,0.911658)(-0.040471,0.910658)(-0.0814,0.907601)
      (-0.123245,0.902321)(-0.166466,0.894525)(-0.211509,0.883774)(-0.258784,0.869457)
      (-0.308614,0.850758)(-0.361148,0.826633)(-0.416219,0.795799)(-0.473119,0.756781)
      (-0.530297,0.708057)(-0.58494,0.648375)(-0.632456,0.57735)(-0.665881,0.496498)
      (-0.675622,0.410825)(-0.651692,0.330196)(-0.592509,0.266378)(-0.512073,0.223892)
      (-0.428164,0.19803)(-0.349936,0.182354)(-0.279399,0.172571)(-0.215736,0.166299)
      (-0.157426,0.162253)(-0.102935,0.159728)(-0.050877,0.15834)(-0,0.157897)
      (0.050877,0.15834)(0.102935,0.159728)(0.157426,0.162253)(0.215736,0.166299)
      (0.279399,0.172571)(0.349936,0.182354)(0.428164,0.19803)(0.512073,0.223892)
      (0.592509,0.266378)(0.651692,0.330196)(0.675622,0.410825)(0.665881,0.496498)};
    \path[contour,fill=\tone!39] plot[smooth cycle,tension=.56] coordinates {
      (0.516398,0.57735)(0.482147,0.635893)(0.439391,0.68565)(0.392978,0.726387)
      (0.345996,0.758943)(0.30019,0.784556)(0.256386,0.804488)(0.214839,0.819853)
      (0.175468,0.83156)(0.138014,0.840313)(0.102128,0.846639)(0.067427,0.850912)
      (0.033516,0.853381)(-0,0.854189)(-0.033516,0.853381)(-0.067427,0.850912)
      (-0.102128,0.846639)(-0.138014,0.840313)(-0.175468,0.83156)(-0.214839,0.819853)
      (-0.256386,0.804488)(-0.30019,0.784556)(-0.345996,0.758943)(-0.392978,0.726387)
      (-0.439391,0.68565)(-0.482147,0.635893)(-0.516398,0.57735)(-0.535494,0.51233)
      (-0.532281,0.446155)(-0.503123,0.386541)(-0.45264,0.339787)(-0.391718,0.306967)
      (-0.329831,0.285145)(-0.27161,0.270766)(-0.218223,0.261199)(-0.169297,0.254781)
      (-0.123954,0.25051)(-0.08123,0.247789)(-0.0402,0.246275)(-0,0.245789)
      (0.0402,0.246275)(0.08123,0.247789)(0.123954,0.25051)(0.169297,0.254781)
      (0.218223,0.261199)(0.27161,0.270766)(0.329831,0.285145)(0.391718,0.306967)
      (0.45264,0.339787)(0.503123,0.386541)(0.532281,0.446155)(0.535494,0.51233)};
    \path[contour,fill=\tone!60] plot[smooth cycle,tension=.56] coordinates {
      (0.365148,0.57735)(0.345352,0.619284)(0.317118,0.655513)(0.284667,0.68531)
      (0.250943,0.709055)(0.21769,0.727611)(0.185774,0.741932)(0.155506,0.75288)
      (0.126873,0.761158)(0.099697,0.767308)(0.073718,0.771729)(0.048643,0.774703)
      (0.024171,0.776418)(-0,0.776978)(-0.024171,0.776418)(-0.048643,0.774703)
      (-0.073718,0.771729)(-0.099697,0.767308)(-0.126873,0.761158)(-0.155506,0.75288)
      (-0.185774,0.741932)(-0.21769,0.727611)(-0.250943,0.709055)(-0.284667,0.68531)
      (-0.317118,0.655513)(-0.345352,0.619284)(-0.365148,0.57735)(-0.371731,0.532214)
      (-0.361835,0.488166)(-0.336318,0.449802)(-0.300339,0.41972)(-0.260149,0.397783)
      (-0.220125,0.382337)(-0.182306,0.37157)(-0.14722,0.364065)(-0.114678,0.35885)
      (-0.084217,0.355288)(-0.055303,0.352979)(-0.027401,0.351679)(-0,0.35126)
      (0.027401,0.351679)(0.055303,0.352979)(0.084217,0.355288)(0.114678,0.35885)
      (0.14722,0.364065)(0.182306,0.37157)(0.220125,0.382337)(0.260149,0.397783)
      (0.300339,0.41972)(0.336318,0.449802)(0.361835,0.488166)(0.371731,0.532214)};
    \or
    \path[contour,fill=\tone!12] plot[smooth cycle,tension=.56] coordinates {
      (0.665003,0.447214)(0.628677,0.523549)(0.582778,0.590856)(0.531192,0.648668)
      (0.476628,0.697367)(0.420916,0.737751)(0.365223,0.770773)(0.310226,0.797387)
      (0.256251,0.818457)(0.203381,0.834723)(0.151535,0.846779)(0.100529,0.855077)
      (0.050113,0.859932)(-0,0.861529)(-0.050113,0.859932)(-0.100529,0.855077)
      (-0.151535,0.846779)(-0.203381,0.834723)(-0.256251,0.818457)(-0.310226,0.797387)
      (-0.365223,0.770773)(-0.420916,0.737751)(-0.476628,0.697367)(-0.531192,0.648668)
      (-0.582778,0.590856)(-0.628677,0.523549)(-0.665003,0.447214)(-0.686267,0.363886)
      (-0.68487,0.278408)(-0.65191,0.199977)(-0.584595,0.140395)(-0.497244,0.103991)
      (-0.409853,0.084115)(-0.33142,0.073117)(-0.262665,0.066677)(-0.201798,0.06272)
      (-0.146761,0.060237)(-0.095756,0.058716)(-0.047273,0.057888)(-0,0.057625)
      (0.047273,0.057888)(0.095756,0.058716)(0.146761,0.060237)(0.201798,0.06272)
      (0.262665,0.066677)(0.33142,0.073117)(0.409853,0.084115)(0.497244,0.103991)
      (0.584595,0.140395)(0.65191,0.199977)(0.68487,0.278408)(0.686267,0.363886)};
    \path[contour,fill=\tone!24] plot[smooth cycle,tension=.56] coordinates {
      (0.54225,0.447214)(0.515928,0.509859)(0.479865,0.56549)(0.43795,0.613306)
      (0.392966,0.653458)(0.346783,0.68658)(0.300575,0.7135)(0.255011,0.735062)
      (0.210403,0.752035)(0.166825,0.765071)(0.124197,0.774693)(0.082344,0.781295)
      (0.041033,0.785149)(-0,0.786416)(-0.041033,0.785149)(-0.082344,0.781295)
      (-0.124197,0.774693)(-0.166825,0.765071)(-0.210403,0.752035)(-0.255011,0.735062)
      (-0.300575,0.7135)(-0.346783,0.68658)(-0.392966,0.653458)(-0.43795,0.613306)
      (-0.479865,0.56549)(-0.515928,0.509859)(-0.54225,0.447214)(-0.553815,0.379968)
      (-0.545149,0.312846)(-0.512885,0.252702)(-0.460104,0.205732)(-0.396695,0.173395)
      (-0.332536,0.152612)(-0.272688,0.139412)(-0.218333,0.130903)(-0.168936,0.125333)
      (-0.123455,0.12169)(-0.080799,0.119398)(-0.039958,0.118132)(-0,0.117727)
      (0.039958,0.118132)(0.080799,0.119398)(0.123455,0.12169)(0.168936,0.125333)
      (0.218333,0.130903)(0.272688,0.139412)(0.332536,0.152612)(0.396695,0.173395)
      (0.460104,0.205732)(0.512885,0.252702)(0.545149,0.312846)(0.553815,0.379968)};
    \path[contour,fill=\tone!39] plot[smooth cycle,tension=.56] coordinates {
      (0.424644,0.447214)(0.406616,0.496586)(0.379531,0.54076)(0.346864,0.578762)
      (0.311237,0.610563)(0.274438,0.636645)(0.237587,0.657697)(0.201306,0.674442)
      (0.165883,0.687537)(0.13138,0.697538)(0.097722,0.704885)(0.064748,0.709908)
      (0.032252,0.712834)(-0,0.713795)(-0.032252,0.712834)(-0.064748,0.709908)
      (-0.097722,0.704885)(-0.13138,0.697538)(-0.165883,0.687537)(-0.201306,0.674442)
      (-0.237587,0.657697)(-0.274438,0.636645)(-0.311237,0.610563)(-0.346864,0.578762)
      (-0.379531,0.54076)(-0.406616,0.496586)(-0.424644,0.447214)(-0.429667,0.395043)
      (-0.418491,0.344065)(-0.390818,0.298996)(-0.350644,0.263181)(-0.304447,0.237069)
      (-0.257681,0.218928)(-0.213232,0.206524)(-0.171989,0.198044)(-0.133817,0.192247)
      (-0.098178,0.188339)(-0.064426,0.185829)(-0.031908,0.184425)(-0,0.183973)
      (0.031908,0.184425)(0.064426,0.185829)(0.098178,0.188339)(0.133817,0.192247)
      (0.171989,0.198044)(0.213232,0.206524)(0.257681,0.218928)(0.304447,0.237069)
      (0.350644,0.263181)(0.390818,0.298996)(0.418491,0.344065)(0.429667,0.395043)};
    \path[contour,fill=\tone!60] plot[smooth cycle,tension=.56] coordinates {
      (0.290617,0.447214)(0.280395,0.48126)(0.262891,0.51201)(0.240705,0.538501)
      (0.215983,0.56057)(0.190239,0.578526)(0.164428,0.592884)(0.139073,0.604194)
      (0.114407,0.612961)(0.090478,0.619604)(0.067218,0.624454)(0.044499,0.627753)
      (0.022154,0.629669)(-0,0.630297)(-0.022154,0.629669)(-0.044499,0.627753)
      (-0.067218,0.624454)(-0.090478,0.619604)(-0.114407,0.612961)(-0.139073,0.604194)
      (-0.164428,0.592884)(-0.190239,0.578526)(-0.215983,0.56057)(-0.240705,0.538501)
      (-0.262891,0.51201)(-0.280395,0.48126)(-0.290617,0.447214)(-0.291121,0.411865)
      (-0.280751,0.378015)(-0.260613,0.348376)(-0.233837,0.324486)(-0.20404,0.306375)
      (-0.173931,0.293124)(-0.144961,0.283587)(-0.117645,0.276775)(-0.091983,0.271955)
      (-0.067731,0.268622)(-0.044556,0.266443)(-0.022099,0.26521)(-0,0.264811)
      (0.022099,0.26521)(0.044556,0.266443)(0.067731,0.268622)(0.091983,0.271955)
      (0.117645,0.276775)(0.144961,0.283587)(0.173931,0.293124)(0.20404,0.306375)
      (0.233837,0.324486)(0.260613,0.348376)(0.280751,0.378015)(0.291121,0.411865)};
    \fi
   \end{scope}}
  \draw[ink!65] (-1,0)--(1,0);
  \draw[ink,semithick] (0,0) circle[radius=1.91cm];
  \foreach \sgn in {1,-1}
   \filldraw[fill=ink,draw=white,line width=.6pt]
    (0,{\sgn/sqrt(2*\power+1)}) circle(2pt);
  \node at (0,-1.29) {$\formula$};
 \end{scope}}
\end{tikzpicture}
\figcap{odd}{How brackets produce an interior maximum.
After division by $|z'|^2$, the pairs of powers $(i,j)=(2,1)$,
$(3,2)$ and $(4,3)$ give multiples of $\Im z$, $|z|^2\Im z$ and
$|z|^4\Im z$. The examples show their successive combinations
on the unit disk in the $z$ coordinate. Dots mark the extrema.
Contours are spaced at fifths of each maximum, solid above
the real axis and dashed in the odd extension below.}
\end{figure}

Thus brackets of length two suffice. Approximate each~$\Im z^j$
in~$C^3$ by a single~$\mathcal P\eta$. Indeed, a finite sum of
harmonic extensions from~$A$ is the extension of the sum of the
traces, and division by~$f^2$ on their compact support still gives
an available trace. The Poisson bracket maps~$C^3\times C^3$
continuously into~$C^2$, so the resulting sums of velocity brackets
approximate the desired fields in~$C^1$.

For a fixed such sum use the four flows at the end of
Section~\ref{sec:genpulse} for each bracket, with leg
length~$\sqrt{\Delta t}$. Over one step the errors are~$O((\Delta
t)^{3/2})$ for the commutators and~$O((\Delta t)^2)$ for composing
the terms of the sum. Gronwall's inequality gives an accumulated
error~$O(\sqrt{\Delta t})$ over bounded times, also backwards. The
excursions within a step have this same order. Taking the field
error small and then~$\Delta t$ small keeps the backward paths in
our neighbourhood and preserves~\eqref{clear:safe}. Tangency off the
sources keeps the paths in the closed domain.

\step{Removing the final outward passage}
For the incoming vorticity $h$ and fixed $L$,
Theorem~\ref{clear:strong} now allows us to approximate
\[
       \mathbf1_{D_L}\,h\circ\Pi^{-1}\circ\Phi^X_{-L},
\]
understood as zero outside $D_L$, the region occupied by
the retained fluid. Indeed, for smooth $h$ this follows by
uniform approximation of the inverse maps. For a compact
family in $L^2$ take a finite net of smooth functions and
use that each transport followed by restriction is an
$L^2$ contraction. As $L\downarrow0$ the inverse passage
tends to the identity and every compact subset of $\Omega$
eventually lies in $D_L$. Dominated convergence for smooth
$h$ and the same finite net argument give convergence to
$h\circ\Pi^{-1}$ in $L^2$ uniformly on the family.

The outward passage contributes $-L$ to the integral of
the coefficient. To compensate, insert $L$ times a fixed
nonnegative smooth bump of unit integral early in the free
interval. Its effect on the vorticity at the end of that
interval tends uniformly to zero by continuous dependence
on the compact family. Choose $L$ first, allowing for both
errors, and only then approximate the motions and realise
them in the remaining free interval. With the parameter
$\eta$ of Theorem~\ref{clear:strong}, the resulting primitive
lies between $-\eta$ and $L+\eta$ and ends at zero.
\end{proof}

\section{Averaging and steering}\label{sec:mixclose}

\subsection{Removing the incoming vorticity}
Assume local saturation as in Section~\ref{sec:mixsigned}.
Rearranging the vorticity $h$ preserves its $L^2$ norm.
Yet by interspersing small regions of fluid with different
vorticities we can make the resulting vorticity converge
weakly to an average. This suffices for the velocity, since
$K\colon L^2\to H$ is compact.

Averaging, like rearrangement, preserves the spatial integral
of the vorticity. In particular it cannot remove a nonzero
constant. We shall alternate replacement by the spatial mean
with free evolution. Each replacement leaves the vorticity
constant throughout the domain, but on the ensuing free interval
the vorticity has zero trace at the wall. We shall quantify
the resulting dissipation. For introducing the target later
we need a more general average, with weights that may vary
from point to point.

\begin{lemma}[Averaging]\label{averaging}
Let $M$ be the operator with a nonnegative bounded kernel
$k(x,y)$ on $\Omega^2$ with both marginal integrals one.
An instantaneous update $h\mapsto Mh$ can be approximated
in velocity in $H$ under the same conventions as
Lemma~\ref{hamlemma}. After any fixed positive free delay
this gives approximation in $V$.
\end{lemma}

\begin{proof}
For $Mh(x)=\int_\Omega k(x,y)h(y)\,dy$, Jensen's inequality
and the two marginal conditions give
\[
 \|Mh\|_2^2\le\int_{\Omega^2} k(x,y)|h(y)|^2\,dx\,dy=\|h\|_2^2 .
\]
Let~$R_\Pi h=h\circ\Pi^{-1}$. For a compact family~$\mathcal
C\subset L^2$, the exact error to control is
\begin{equation*}
 \sup_{h\in\mathcal C}\|K(M-R_\Pi)h\|_H
 =\sup_{h\in\mathcal C,\,\|v\|_H\le1}
       |((M-R_\Pi)h,K^*v)|\,.
\end{equation*}
The adjoint~$K^*:H\to L^2$ is compact since~$K:L^2\to H$ is compact.
Both sets of arguments on the right thus admit arbitrarily fine
finite nets of continuous functions. Since~$\|M-R_\Pi\|\le2$, it
suffices to choose one rearrangement for finitely many pairs~$h,g\in
C(\overline\Omega)$ so that
\begin{equation*}
 \left|(Mh,g)-\int_\Omega h(y)g(\Pi y)\dd y\right|<\epsilon\,.
\end{equation*}

\step{How much fluid to send between two squares}
Where $h$ and $g$ are nearly constant on each of a collection
of small squares, the integral on the right depends to leading
order only on the area sent from each square to each of the
others. Cover all but arbitrarily little of $\Omega$ by an
edge-connected array of equal squares $Q_i$ of area $v$
with closures in $\Omega$. For this, remove a thin smooth
boundary strip and take the squares of a fine grid meeting the
connected core, adding neighbours where paths cross corners.
If $y$ is in square $j$ and $x$ in square $i$, the kernel
assigns to this pair of squares a mass $v b_{ij}$, where
\[
            b_{ij}=v^{-1}\int_{Q_i\times Q_j} k(x,y)\,dx\,dy .
\]
We would like to send the fraction $b_{ij}$ of square $j$
to square $i$. The uncovered set $U=\Omega\setminus\bigcup_i Q_i$
may leave deficits $r_i=1-\sum_j b_{ij}$ and
$s_j=1-\sum_i b_{ij}$, both nonnegative. Their totals agree,
say $\sum_i r_i=\sum_j s_j=D$. If $D>0$, add $r_i s_j/D$
to entry $ij$. The matrix is now doubly stochastic and the
total area reassigned satisfies
\[
 vD=\int_{(\Omega\setminus U)\times U}k(x,y)\,dx\,dy\le |U|.
\]

Still writing $b_{ij}$ for the completed entries, divide each
square into $N^2$ equal subsquares. Allocate $\lfloor N^2
b_{ij}\rfloor$ subsquares of $Q_j$ to $Q_i$ and pair the
unassigned sources and destinations arbitrarily. This gives
a permutation. Each row lacks fewer subsquares than there
are coarse squares, so for the fixed grid the actual fractions
tend entrywise to $b_{ij}$ as $N\to\infty$.

\step{Exchanging two adjacent subsquares}
The adjacency graph is connected. Any two vertices can
therefore be interchanged by successive adjacent exchanges
along a path and then in reverse order with the last edge
omitted. This restores the intermediate vertices. It suffices to realise one such adjacent exchange
up to a set of small area (\figref{average}). In the open
rectangle formed by the two subsquares, with centred
coordinates and half-widths $a,b$, take
\[
          H_m=\big((x_1/a)^{2m}+(x_2/b)^{2m}\big)^{1/m}.
\]
Each positive level is a simple closed curve. Levels below
one lie in the rectangle. Since $H_m$ is homogeneous of
degree two, the field $J\nabla H_m$ scales linearly with
position and all positive levels have the same period.
Central symmetry makes the two halves of an orbit between
opposite points take equal times. The half-period map is
therefore $x\mapsto-x$, which exchanges the two subsquares.

To make the Hamiltonian smooth and compactly supported in the
rectangle, compose $H_m$ with a smooth function constant near
zero, zero near and above one, and of derivative one on
$[\delta,1-\delta]$. These levels still give the exchange.
Their complement in the rectangle has arbitrarily small
area for $m$ large and then $\delta$ small, since the
sublevels $H_m<1$ exhaust the rectangle as $m\to\infty$.
By area preservation, the set of initial points meeting an
exceptional set at some step has area at most the sum of the
individual exceptional areas.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.21,font=\small,text=ink,>=Stealth]
\foreach \a/\k in {0/0,8.65/1}{
 \begin{scope}[xshift=\a cm,x=.615cm,y=.615cm]
  \foreach \x in {0,...,5}{\foreach \y in {0,1,2}{
    \pgfmathtruncatemacro{\swap}{(\x<3 ? 1:0)+\k*(mod(\x+\y,3)==1 ? 1:0)}
    \ifnum\swap=1 \def\pig{sea}\else\def\pig{rust}\fi
    \fill[\pig!19] (\x,\y) rectangle ++(1,1);
    \node[\pig] at (\x+.5,\y+.5) {\ifnum\swap=1 $+$\else $-$\fi};}}
  \foreach \x in {1,2,4,5}{\draw[white] (\x,0)--(\x,3);}
  \foreach \y in {1,2}{\draw[white] (0,\y)--(6,\y);}
  \draw[ink] (0,0) rectangle (6,3) (3,0)--(3,3);
  \node[sea] at (1.5,-.54) {\ifnum\k=0 $1$\else $1/3$\fi};
  \node[rust] at (4.5,-.54) {\ifnum\k=0 $-1$\else $-1/3$\fi};
  \ifnum\k=0 \draw[ink,line width=1pt] (2,1) rectangle (4,2);\fi
 \end{scope}}
\draw[densely dotted,ink!64] (2.46,1.23)--(4.53,1.78)
 (2.46,.615)--(4.53,.07);
\begin{scope}[shift={(6.20,.923)}]
 \fill[sea!15] (-1.67,-.85) rectangle (0,.85);
 \fill[rust!15] (0,-.85) rectangle (1.67,.85);
 \draw[ink] (-1.67,-.85) rectangle (1.67,.85);
 \draw[ink!55,dashed] (0,-.85)--(0,.85);
 \foreach \d in {.4,.67,.9}{
  \draw[ink!55,line width=.45pt] plot[domain=0:360,samples=121,variable=\a]
   ({1.67*\d*cos(\a)/((cos(\a)^8+sin(\a)^8)^.125)},
    {.85*\d*sin(\a)/((cos(\a)^8+sin(\a)^8)^.125)})--cycle;}
 \draw[thick,->,ink] (.42,.57)--(-.34,.57);
 \draw[thick,->,ink] (-.42,-.57)--(.34,-.57);
 \fill[sea] (-1.12,0) circle(2.1pt);
 \fill[rust] (1.12,0) circle(2.1pt);
 \node at (0,-1.25) {One adjacent swap};
\end{scope}
\end{tikzpicture}
\figcap{average}{Two squares with initial values $1,-1$.
A half-period on the rounded rectangles interchanges adjacent
subsquares up to a small error. On the right a sequence of
swaps has exchanged one third of each square. The numbers below
are averages.}
\end{figure}

To check the pairing, let $h_j,g_i$ be sample values on the
coarse squares. Replacing $h$ and $g$ by those constants
costs at most their respective moduli of continuity at the
mesh diameter times a constant depending on $|\Omega|$ and
the sup norms. The original kernel gives
$v\sum_{i,j} b_{ij}h_jg_i$ before completion, up to the
contribution of pairs with at least one coordinate in $U$.
The marginal conditions bound that contribution by
$2|U|\|h\|_\infty\|g\|_\infty$. Completion and the integral
of the rearranged functions on $U$ cost at most another
$2|U|\|h\|_\infty\|g\|_\infty$. For the fixed coarse grid
let $N$ grow to reduce the rounding error, then make the
total exceptional area of this finite sequence of exchanges
arbitrarily small. Its contribution to the error is bounded
by twice that area times $\|h\|_\infty\|g\|_\infty$.

This gives the required estimate on both finite nets, hence uniform
approximation in~$H$ on~$\mathcal C$. Realise the rearrangement by
Lemma~\ref{hamlemma}. Free evolution
over any fixed positive delay converts the resulting accuracy
in $H$ to accuracy in $V$, hence in $L^2$ vorticity. For a
finite sequence of updates separated by free intervals, choose
the tolerances backwards. Continuity across each fixed free interval
on the compact family of ideal states and forces determines
how small the preceding velocity error must be. Realise the
updates forwards, applying the one-step construction to
the compact family actually reached at each stage. The
contraction bound for $M$ controls the error in its input.
Keep the times and forces fixed and reserve a free interval
before each update.
\end{proof}

\begin{lemma}[Removing the incoming vorticity]\label{reset}
On any interval of positive length we can bring the terminal
vorticity arbitrarily close to zero in $L^2$, uniformly for
compact families of incoming velocities in $H$ and body forces
in $L^2$, with a single common coefficient satisfying
\eqref{eq:smallprimitive}.
\end{lemma}

\begin{proof}
Reserve an initial free interval of fixed positive length.
At its end the vorticities are uniformly bounded in $L^2$.
Relabel the remaining interval $[0,b]$ and divide it into
$N$ equal intervals of length $\tau=b/N$. At each interior
mesh point replace the vorticity by its spatial mean, using
the kernel $1/|\Omega|$ of Lemma~\ref{averaging}. We first
estimate the effect of these ideal instantaneous replacements.

The loss at the wall is easiest to see on an interval that
starts with constant vorticity (\figref{wallaverage}). We need
an estimate that remains useful when $\tau$ tends to zero.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.07,x=1cm,y=1cm,>=Stealth,font=\small,text=ink,
  head/.style={font=\small\bfseries,text=ink}, guide/.style={densely dashed,ink!60},
  axis/.style={draw=ink!80,-{Stealth[length=1.6mm]}},
  forcearr/.style={line width=1pt,-{Stealth[length=2mm]}}]
\foreach \x/\name in {0/{After averaging},4.7/{Free evolution},9.4/{Next average}}{
 \begin{scope}[xshift=\x cm]
 \node[head] at (1.91,3.82) {\name};
 \draw[axis] (-.15,0)--(3.97,0) node[below] {$d$};
 \draw[axis] (0,-.09)--(0,3.26) node[left] {$\vartheta$};
 \draw[guide] (0,2.68)--(3.57,2.68);
 \node[below left,inner sep=2pt] at (.09,0) {wall};
 \end{scope}}
\fill[sea!14] (.03,.03) rectangle (3.58,2.68);
\draw[sea,very thick] (0,2.68)--(3.58,2.68);
\node[sea] at (1.8,2.94) {$m$};
\begin{scope}[xshift=4.7cm]
\fill[rust!14] (0,0) ..controls (.79,1.99) and (1.29,2.66).. (3.57,2.68)--(0,2.68)--cycle;
\draw[sea!65,densely dashed,thick] (0,0)..controls (.33,2.38) and (1.03,2.68).. (3.57,2.68);
\draw[sea,very thick] (0,0)..controls (.79,1.99) and (1.29,2.66).. (3.57,2.68);
\fill[ink,opacity=.09] (.71,0) rectangle (1.42,2.68);
\foreach \a/\l in {.71/\ell,1.42/{2\ell}}{
  \draw[ink,densely dotted] (\a,0)--(\a,2.68);
  \node[below,inner sep=2pt] at (\a,0) {$\l$};}
\draw[rust,->] (2.49,1.11) to[bend right=20] (.57,2.11);
\node[rust] at (2.55,.84) {wall loss};
\end{scope}
\fill[sea!14] (9.43,.03) rectangle (12.97,2);
\draw[sea,very thick] (9.40,2)--(12.97,2);
\node[sea] at (11.22,2.27) {new mean};
\draw[ink,->] (13.10,2.68)--(13.10,2.01);
\end{tikzpicture}
\figcap{wallaverage}{A schematic normal section for positive initial mean
and zero body force. The horizontal variable $d$ is distance
from the wall. In the middle the dashed profile precedes the solid one.
The test $\psi_\ell$ is supported in the marked strip $\ell<d<2\ell$. Replacing the vorticity by its new spatial
mean brings the remaining vorticity back into contact with the wall.}
\end{figure}

\step{Energy between replacements}
On each mesh interval write $E_-,E_+$ for the squared $L^2$
norms of vorticity at the left and right ends, taken from
within the interval, and put
\[
 D=\int\|\nabla\vartheta\|_2^2\dd t,\quad B=\int\|F\|_2^2\dd t .
\]
Testing~\eqref{eq:vort} by $\vartheta$ eliminates the transport
term by incompressibility and the zero trace. The forcing
term is bounded by $\|F\|_2\|\nabla\vartheta\|_2$, so Young's
inequality gives $E_++\nu D\le E_-+B/\nu$. The same bound
holds up to every intermediate time. As averaging is
contractive, summing gives $\sup_t\|\vartheta(t)\|_2^2+\sum D\le C$
independently of $N$.

We also need a bound on how far $\vartheta$ can move from its
initial value in one interval. By $K\colon L^2\to L^4$ and
the embedding $H^1_0\hookrightarrow L^4$,
\[
 \|(K\vartheta)\vartheta\|_2\le
 C\|\vartheta\|_2\|\nabla\vartheta\|_2\le C\|\nabla\vartheta\|_2 .
\]
Testing the divergence form of the equation against~$H^1_0$ functions now gives
\begin{equation*}
 \int\|\vartheta_t\|_{H^{-1}}^2\dd t\le C(D+B)
\end{equation*}
on each open interval, excluding the jumps due to averaging.

\step{Dissipation near the wall}
Each interval after the first starts with a spatial constant
$m$. During free evolution the vorticity has zero trace,
so a large $|m|$ requires either a large spatial gradient
near the wall or a rapid change in time. We quantify this
alternative by testing in a strip at distance $\ell$ from
the wall. Take $\psi_\ell$ of integral one proportional to
$\rho(d/\ell)$, where $d$ is distance to the wall and
$0\ne\rho\ge0$ lies in $\co(1,2)$. The normalising factor
is of order $\ell^{-1}$ since the strip has area of order
$\ell$. Thus
$\|\psi_\ell\|_2\le C\ell^{-1/2}$ and
$\|\psi_\ell\|_{H^1}\le C\ell^{-3/2}$.

Integration along inward normals from the wall gives
$\|\vartheta(t)\|_{L^2(d<2\ell)}\le C\ell\|\nabla\vartheta(t)\|_2$.
Integration in time from the left endpoint gives
$\|m-\vartheta(t)\|_{H^{-1}}\le C\sqrt{\tau(D+B)}$ by
Cauchy--Schwarz. Pairing the first bound in $L^2$ and the
second by duality with $H^1_0$ yields for almost every $t$
\[
 |m|\le |(\vartheta(t),\psi_\ell)|+
       |(m-\vartheta(t),\psi_\ell)|
 \le C\big(\ell^{1/2}\|\nabla\vartheta(t)\|_2+
                \ell^{-3/2}\sqrt{\tau(D+B)}\big).
\]
Squaring and averaging in time bounds $m^2$ by
$C(\ell D/\tau+\ell^{-3}\tau(D+B))$. The choice
$\ell=\sqrt\tau$ balances the two coefficients. We can now
bound $D$ from below in the energy inequality to obtain,
for sufficiently small $\tau$,
\[
 E_-=|\Omega|m^2\le C\tau^{-1/2}(D+B),\quad
 E_+\le(1-c\sqrt\tau)E_-+CB .
\]
The first inequality also quantifies the effect over the
whole interval. Indeed $\sum D+\sum B\le C$, and the first
mesh interval has bounded initial energy. Hence
\[
 \int_0^b\|\vartheta\|_2^2\dd t
 \le\tau\sum(E_-+B/\nu)
 \le C\tau+C\sqrt\tau\sum(D+B)=O(\sqrt\tau).
\]

\step{The vorticity at the final time}
For the terminal norm we use the second inequality. At each
replacement the next $E_-$ is at most the preceding $E_+$.
Writing $B_j$ for $B$ on interval $j$, we iterate from the
end of the first interval and use
$1-c\sqrt\tau\le e^{-c\sqrt\tau}$ to obtain
\[
 \|\vartheta(b)\|_2^2\le C e^{-cb/\sqrt\tau}
    +C\sum_{j=2}^N e^{-c(N-j)\sqrt\tau}B_j .
\]
For fixed $0<d_0<b/2$, terms from intervals ending before
$b-d_0$ have the common factor $e^{-c d_0/\sqrt\tau}$ as
an upper bound on their weights. For $\tau<d_0$ the other
intervals lie in $[b-2d_0,b]$. The integral of $\|F\|_2^2$
there tends uniformly to zero as $d_0\downarrow0$, by
absolute continuity on a finite net of the compact force
family. Thus we first choose $d_0$ and then $\tau$ to
make the terminal norm uniformly small. For these ideal
averages the norm is $O(e^{-c'/\sqrt\tau})$ if $F=0$.
For bounded $L^\infty_tL^2_x$ forces, $B_j\le C\tau$ and
the geometric sum is at most $(1-e^{-c\sqrt\tau})^{-1}$,
giving $O(\tau^{1/4})$ for the norm.

Fix such a mesh before realising the averages. The free
interval of length $\tau$ after the last one allows us to
apply Lemma~\ref{averaging} with any prescribed final
vorticity accuracy. Each appended control has integral
zero, so the primitive returns to zero after each average
and we can impose~\eqref{eq:smallprimitive} on the full
interval.
\end{proof}

\subsection{Introducing the target vorticity}\label{sec:target-vorticity}
We now want the average to produce a prescribed function
$w$, rather than a constant. We shall send vorticity through
the same subarc at several different times. Diffusion
spreads the earlier inputs farther into the fluid. By
averaging with weights that depend on distance to the wall,
we can therefore recover the separate contributions and
use each to prescribe one coordinate of $w$. The same
averaging operator will work for a whole finite-dimensional
family of targets. Write $D=(u_0,F)$ for the initial velocity
and force, and $u_{D,\alpha}$ for the corresponding velocity
under the boundary control $\alpha P$.
\begin{proposition}[Simultaneous approximation]\label{open:full}
Assume that the boundary profile $P$ is locally saturating in the sense of
Section~\ref{sec:start}. Fix $\nu,T>0$, $0\le a<T$ and a compact
set $\mathcal D\subset H\times L^2((0,T)\times\Omega;\R^2)$.
Let $\mathcal W$ be a compact subset of a finite-dimensional
space of smooth vorticities on $\overline\Omega$. For any
$\gamma,\zeta>0$ there are controls $\alpha_w\in\co(a,T)$,
continuous in $w\in\mathcal W$ in the smooth topology, with
common compact support in $(a,T)$, satisfying~\eqref{eq:smallprimitive}~and
\[
       \sup_{D\in\mathcal D,\ w\in\mathcal W}
                \|u_{D,\alpha_w}(T)-Kw\|_V<\gamma .
\]
\end{proposition}

\begin{proof}
As in Subsection~\ref{sec:cell}, we reduce to viscosity one
by dividing the target and tolerance by $\nu$ and using
time $\nu t$. This leaves both restrictions
in~\eqref{eq:smallprimitive} unchanged. Evolve freely to
the start of the prescribed interval, retaining compactness
of the data.

First choose a free delay $\tau_*>0$ at the end of the
interval. Put $t_*=T-\tau_*>a$ and choose $\tau_*$ so
small that free evolution from $Kw$ at $t_*$ gives an error
less than $\gamma/3$ in $V$ at $T$, uniformly in $w$ and
the force. Indeed the targets form a compact set in $V$
and translations of the zero-extended forces through a
compact range of times form a compact set in $L^2$.
Continuity of free evolution at zero delay is uniform on
these sets. With the delay fixed, regularisation from $H$
to $V$ gives a common tolerance in $H$ at $t_*$ guaranteeing
an additional terminal error below $\gamma/3$. We now work
towards this tolerance.

\step{One spatial profile at different times}
Adjoin the constants to the target space if necessary and
choose a basis $1,w_1,\ldots,w_m$ with $\int_\Omega w_k=0$
for $1\le k\le m$. Recall that $0\le\psi\in C_c^\infty(A)$
has positive integral. We use this one spatial profile for
all $m+1$ coordinates. On $[t_*-r^2,t_*]$ with $r>0$ small,
we prescribe for the moment zero normal velocity and the
following vorticity on the wall,
\[
             r^{-1}\psi(y)\sum_{j=0}^m c_j b_j((t_*-t)/r^2).
\]
Here~$s=(t_*-t)/r^2$ is the age of the pulse at~$t_*$ in units
of~$r^2$. Choose nonnegative~$b_j\in\co(0,1)$ of integral one
supported in pairwise disjoint intervals about
distinct~$s_j\in(0,1)$. Only the amplitudes~$c_j$ will depend
on~$w$.
First ignore transport and the force. Let $P_j$ solve
the heat equation from zero at $t_*-r^2$ for the $j$th
pulse alone with unit amplitude. By~\eqref{pass:barrier},
$|P_j|\le Cr^{-1}e^{-cd/r}$, where $d$ is distance to the
boundary. At time $t_*$ and depth $rz$ below $y\in\oo$ we
have, uniformly for bounded $z\ge0$,
\[
 r P_j(t_*,y-rzn(y))\longrightarrow
   \psi(y)\int_0^1 b_j(s)\frac{z}{\sqrt{4\pi}s^{3/2}}
                                     e^{-z^2/(4s)}\,ds .
\]
For an impulse of age $s$, the kernel in this formula
attains its maximum at $z=\sqrt{2s}$ (\figref{ages}).
To justify the limit, use the bounded half-line Dirichlet heat
solution in scaled time and depth, multiply by
$r^{-1}\psi(y)$ and cut it off in a fixed boundary strip, as in the
proof of Theorem~\ref{sparse:main}.
The time derivative cancels the second normal derivative.
The first normal derivative multiplied by the bounded
curvature coefficient is $O(r^{-2})$, and tangential
derivatives acting on the profile are $O(r^{-1})$.
Derivatives of the cut-off occur at a fixed positive
depth where the half-line solution decays exponentially.
The comparison has the correct trace and initial value.
The maximum principle therefore bounds the error over
time $r^2$ by $O(1)$, which tends to zero after multiplication
by $r$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=1.17,>=Stealth,font=\small,text=ink]
\begin{scope}
 \draw[ink,->] (-.1,0)--(5.12,0) node[right] {$t$};
 \draw[ink!50,densely dashed] (4.6,0)--(4.6,2.12);
 \node[below] at (4.6,0) {$t_*$};
 \foreach \a/\j/\col in {1.0/3/ink,3.0/2/rust,4.2/1/sea}{
  \draw[\col,very thick,-{Stealth[length=2mm]}] (\a,0)--(\a,1.64);
  \node[above,\col] at (\a,1.62) {$s_{\j}$};}
 \node at (2.38,-.77) {Times of application};
\end{scope}
\begin{scope}[shift={(6.48,0)},x=1.74cm,y=1.9cm]
 \draw[ink,->] (-.04,0)--(3.26,0) node[right] {$z$};
 \draw[ink,->] (0,0)--(0,1.22);
 \foreach \p/\j/\col/\sty in {.4/1/sea/solid,.8/2/rust/dashed,1.2/3/ink/densely dotted}{
  \draw[\col!60,densely dashed] (\p,0)--(\p,1);
  \draw[\col,very thick,\sty] plot[domain=0:3.12,samples=90,variable=\v]
       (\v,{(\v/\p)*exp(.5*(1-(\v/\p)^2))});
  \fill[\col] (\p,1) circle(1.6pt);
  \node[above,\col] at (\p,1.015) {$s_{\j}$};}
 \foreach \p in {1,2,3} \draw[ink!70] (\p,0)--(\p,-.038) node[below,ink] {$\p$};
 \node at (1.62,-.405) {Depth profiles at $t_*$};
\end{scope}
\end{tikzpicture}
\figcap{ages}{The same boundary shape applied at $t_*-r^2s_j$,
here with $s_j=2j^2/25$ for $j=1,2,3$. The half-line kernel
of age $s$ peaks at $z=\sqrt{2s}$. The curves are scaled to
unit height for comparison.}
\end{figure}

\step{Separating the pulses}
We want bounded weights that distinguish the ages and can also enter
an averaging kernel. Use~$H_k(z)=e^{-kz^2/4}$ for~$0\le k\le m$, so
that~$H_0=1$. In normal coordinates the area element
is~$r(1+O(rz))\dd z\dd s_y$. The bound on~$rP_j$ is integrable
in~$z$, and the contribution away from the wall is exponentially
small. Integrating the half-line kernel against~$H_k$ therefore
gives
\begin{equation*}
 \int_\Omega H_k(d/r)P_j(t_*)\dd x
 \longrightarrow \left(\intb\psi\dd s_y\right)
       \int_0^1\frac{b_j(s)}{\sqrt{\pi s}\,(1+ks)}\dd s\,.
\end{equation*}
Indeed, the depth integral of~$z\exp(-(1/s+k)z^2/4)$ is~$2s/(1+ks)$.

Any relation among the limiting rows would make~$\sum_{k=0}^m
a_k/(1+ks)$ vanish somewhere in each of the~$m+1$ disjoint
intervals, by positivity of the integration weights on the sets
where~$b_j>0$. Clearing denominators gives a polynomial of degree at
most~$m$, hence the zero polynomial. Evaluation at~$-1/k$ for~$k>0$
gives~$a_k=0$, and then~$a_0=0$. The matrices thus have uniformly
bounded inverses for small~$r$.

\step{An average that reproduces the target}
Keep the constant row. For~$k>0$ put
\begin{equation*}
 h_k=\delta\left(H_k(d/r)-|\Omega|^{-1}\int_\Omega H_k(d/r)\dd x\right)\,.
\end{equation*}
This subtracts a bounded multiple of the constant row and rescales
by a fixed~$\delta>0$, preserving uniform invertibility.
Since~$|h_k|\le\delta$, the kernel
\[
 k_r(x,y)=|\Omega|^{-1}\left(1+\sum_{k=1}^m w_k(x)h_k(y)\right)
\]
is nonnegative for $\delta$ sufficiently small, independently
of $r$, and the zero means of $w_k,h_k$ give both marginal
integrals one. Denote this averaging operator by $M$ and,
within the proof, write $P=\sum_j c_jP_j$ for the heat
solution. We choose the $c_j$ so that the pairings of
$P(t_*)$ with $1,h_1,\ldots,h_m$ equal $|\Omega|$ times the
respective coordinates of $w$. Indeed,
\[
 |\Omega|MP(t_*)=(P(t_*),1)+\sum_{k=1}^m w_k(P(t_*),h_k),
\]
so $MP(t_*)=w$. The uniformly bounded inverse of the
modified moment matrix gives amplitudes linear in $w$ and
bounded uniformly for $w\in\mathcal W$ and small $r$.

\step{The effect of transport and the force}
To compare the heat calculation with the Navier--Stokes
evolution, use Lemma~\ref{reset} up to $t_*-r^2$ to reduce
the $L^2$ norm of the incoming vorticity below $\eta$.
During the pulses the error $Z=\vartheta-P$ has zero trace.
Since the normal velocity is zero, $u=K(Z+P)$, and
subtracting the heat equation from~\eqref{eq:vort} gives
\[
  Z_t-\Delta Z+K(Z+P)\cdot\nabla Z
        =\curl F-\Div(K(Z+P)P).
\]

On the strip $nr\le d<(n+1)r$ the exponential bound
gives $|P|\le Cr^{-1}e^{-cn}$. Applying~\eqref{theory:strip}
to the restriction of $P$ to this strip and summing
$C(n+1)e^{-cn}$ yields $\|KP\|_{L^\infty_{t,x}}\le C$.
Also $\int_\Omega |P|^4\le Cr^{-4}\int_\Omega e^{-4cd/r}
\le Cr^{-3}$. The time interval has length $r^2$, so
$\|P\|_{L^2_tL^4_x}\le Cr^{1/4}$. In particular
\[
 \|K(Z+P)P\|_{L^2_{t,x}}
 \le \big(C\sup_t\|Z\|_2+C\big)\|P\|_{L^2_tL^4_x}
\]
by $K\colon L^2\to L^4$. Testing the equation with $Z$
eliminates its transport term. Integrating by parts on the
right and applying Young's inequality gives
\[
 \sup_t\|Z(t)\|_2^2\le
 C\big(\eta^2+\|F\|_{L^2_{t,x}}^2+
                 \|K(Z+P)P\|_{L^2_{t,x}}^2\big)
\]
on the pulse interval. Taking square roots, we obtain
\[
 \sup_t\|Z(t)\|_2\le C\big(\eta+
       \|F\|_{L^2((t_*-r^2,t_*)\times\Omega)}+r^{1/4}\big)
\]
after absorbing $Cr^{1/4}\sup_t\|Z(t)\|_2$ for small $r$.
Since $M$ is a contraction and $MP(t_*)=w$, the same bound
holds for $\|M\vartheta(t_*)-w\|_2$. The force norm on the
shrinking interval tends uniformly to zero by compactness.
Choose $r$ and $\eta$ so that after application of $K$ this
error uses less than a third of the fixed $H$ tolerance
at $t_*$. Only now do we choose the common control for
removing the incoming vorticity.

\step{Returning to one scalar control}
The resulting data for the pulses form a compact family.
Since $\psi$ is available, we can approximate the effect
of the prescribed pulses with zero normal velocity by a
scalar control, continuous in $w$ and with common compact
support in $(t_*-r^2,t_*)$. Availability gives accuracy
in $V$ at $t_*$, hence in $L^2$ vorticity. Choose this
accuracy so that applying $K M$ to the vorticity error
costs less than another third of the tolerance in $H$.

The common support leaves a free interval just before
$t_*$. Use it to append the control for $M$ given by
Lemma~\ref{averaging}, allowing the last third of the
tolerance for this step. The final free delay then gives
the desired accuracy in $V$. The controls for removal,
injection and averaging each have integral zero and
arbitrarily small primitive. Only the injection depends
on $w$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Assume \textup{(ii)}, local saturation. To prove
\textup{(iii)} we first approximate the targets uniformly for
compact families of initial velocities and forces. Choose a
finite net in $\curl\mathcal V$ and approximate its members
by functions in $C_c^\infty(\Omega)$. For the orthogonal
$L^2$ projection $P$ onto their span, reconstruction gives
\[
 \|KP\curl v-v\|_V\le
 \|K\|_{L^2\to V}\|(I-P)\curl v\|_2.
\]
By best approximation, choosing both the mesh of the net
and the errors on the net sufficiently small makes this
less than $\varepsilon/3$ uniformly in $v\in\mathcal V$.
Proposition~\ref{open:full}, applied to the compact set
$P\curl\mathcal V$ with $\gamma<\varepsilon/3$, gives the
required family by composition with $v\mapsto P\curl v$.
The controls are continuous in $v$ and independent of the
individual initial velocity and force.

We next obtain~\eqref{families} for the whole ball
$\|u_0\|_H\le R$. In fact it suffices that the forces be
bounded in $L^2$ and their restrictions to some terminal
interval of positive length be relatively compact. Choose
$0<s<T$ interior to both this interval and the allowed
control interval. Before $s$ use no control. The delayed
estimate~\eqref{well:delay}, applied against the unforced
zero solution, bounds $u(s)$ in $V$ uniformly, hence in a
relatively compact subset of $H$. Apply the compact case
on $[s,T]$ to the closure of the pairs $(u(s),F|_{(s,T)})$
and extend the coefficients by zero.

Now fix~$u_0,F,v$ and~$G$. As in Proposition~\ref{prop:write},
choose a linear right inverse~$A$ of~$DG(v)$ and a small closed
ball about zero in~$\R^k$. Apply~\eqref{families} to the targets
$v+Ay$ with the accuracy required for interpolation on this ball.
Let~$b<T$ bound the common support from above.
Lemma~\ref{lem:reduction}\textup{(iii)} gives continuity in~$y$
of~$u(b)$ in~$L^2$, and part~\textup{(i)} gives continuity
of~$u(T)$ in~$V$. Brouwer's theorem now gives~\eqref{pos:control}.
The selected control retains the common support
and satisfies~\eqref{eq:smallprimitive}.
For a family $L=(L_1,\ldots,L_k)$ of continuous linear
functionals, take $L(V)$ as codomain if $L\ne0$.
For $L=0$, \eqref{families} suffices.
\end{proof}

For $\varphi=f$, integration by parts in~\eqref{eq:inletmoment}
gives $\mathcal M(f,f)=-\frac12\int_I f^2\dd s<0$.
Corollary~\ref{cor:moment} thus gives Theorem~\ref{th:single}
for every admissible $f,g$, proving the boundary assertion of
the main theorem.

\subsection{Local control of functionals}\label{sec:local-functionals}
The preceding argument selects a control for a given set
of terminal values. We now ask how much freedom a small
perturbation of an existing control gives. For independent
linear functionals, the same finite list of perturbations
will suffice at an open dense set of controls.

\begin{corollary}[Local variation of the terminal values]\label{cor:adjust}
Fix $\nu,T,u_0,F$ as in Theorem~\ref{cor:one} and a continuous
linear surjection $L:V\to\R^m$. For $0<a<T$ put
$\mathcal A=\co(a,T)$ for the interior control of that theorem.
For a boundary profile satisfying \textup{(iii)} of
Theorem~\ref{main}, restrict $\mathcal A$ to coefficients of
integral zero. Write $E(\alpha)=Lu_\alpha(T)$.
There are fixed $h_1,\ldots,h_m\in\mathcal A$ such that
$DE(\alpha)h_1,\ldots,DE(\alpha)h_m$ form a basis for an open
dense set of $\alpha\in\mathcal A$ in the topology
induced by $C^\infty([a,T])$ after extension by zero.
\end{corollary}
\begin{proof}
The proof has two parts. We show first that $E$ is real
analytic. It will then suffice to find a single control at
which its differential is onto.

\step{Analytic dependence}
At time $a$ the vorticity is fixed in $L^2$. To obtain a
homogeneous boundary condition write $\vartheta=w+\alpha\Phi$,
where $\Phi=0$ for interior control and $\Phi$ is a smooth
extension of the boundary vorticity profile otherwise.
Work on $[a,T]$ with $w\in L^2_tH^1_0\cap H^1_tH^{-1}$
having this fixed initial value, and $\alpha\in C^1([a,T])$
vanishing at both ends. The space for $w$ embeds into
$C_tL^2\cap L^2_tL^4$. Reconstruction gives the velocity
$u$ as the sum of $K\vartheta$ and, in the boundary case,
the potential flow linear in $\alpha$. Thus $u$ belongs
to $L^\infty_tL^4$, and the product $u\vartheta$ belongs to
$L^2_{t,x}$. The residual of~\eqref{eq:vort} is consequently
a polynomial in $(w,\alpha)$ with values in $L^2_tH^{-1}$.
Its derivative in $w$ is
\[
 \xi\longmapsto \xi_t-\nu\Delta\xi+
                 \Div(u\xi+(K\xi)\vartheta).
\]
On increments with zero initial value this is an
isomorphism. Indeed, denote the right-hand side by
$b\in L^2_tH^{-1}$. In the energy estimate, transport by
$u$ cancels because $\xi$ has zero trace, even when $u$
has nonzero normal component. Since
$\|(K\xi)\vartheta\|_2\le C\|\xi\|_2\|\vartheta\|_4$, we obtain
\[
 \frac{\dd}{\dd t}\|\xi\|_2^2+\nu\|\nabla\xi\|_2^2
 \le C_\nu\big(\|b\|_{H^{-1}}^2+
                       \|\vartheta\|_4^2\|\xi\|_2^2\big).
\]
The coefficient $\|\vartheta\|_4^2$ is integrable in time.
Galerkin approximation and Gronwall's inequality as in
Subsection~\ref{sec:well} give existence and uniqueness in
$C_tL^2\cap L^2_tH^1_0$. The equation then bounds $\xi_t$
in $L^2_tH^{-1}$, since $u\xi$ and $(K\xi)\vartheta$ both
belong to $L^2_{t,x}$. The analytic implicit function theorem
now applies. At $T$ the lifting and the potential flow vanish,
so $E(\alpha)=LKw(T)$. Continuity of this evaluation in $w$
gives a local analytic extension of $E$ to the indicated
$C^1$ space.

\step{A point of full rank}
Take a linear right inverse~$A$ of~$L$. By
Proposition~\ref{prop:write} on~$[a,T]$ or~\eqref{families}, choose
controls~$\alpha_y$ continuously for~$y\in[-1,1]^m$ so that
approximation of~$Ay$ gives~$|E(\alpha_y)-y|_\infty<1/4$.

It suffices to work in the span~$S$ of finitely many of these
controls. Indeed, take a continuous partition of unity on the cube
subordinate to a fine finite cover and use its weights to
interpolate sample controls. The resulting~$p(y)\in S\subset\mathcal
A$ approximates~$\alpha_y$ uniformly in~$C^1$, so by compactness and
continuity we can ensure~$|E(p(y))-y|_\infty<1/2$.
For~$|z|_\infty\le1/2$, Brouwer's theorem applied to~$y\mapsto
y-E(p(y))+z$ on the cube gives~$z\in E(S)$.

Thus the image of the analytic map~$E|_S$ contains a cube of
positive measure. By Sard's theorem its differential is onto at
some~$\alpha_*\in S$. Choose~$h_i\in S$ mapping to the coordinate
vectors under~$DE(\alpha_*)$.

Keep these $h_i$ fixed. The determinant of the columns
$DE(\alpha)h_i$ is continuous and, on every segment from
$\alpha$ to $\alpha_*$, real analytic and nonzero at
$\alpha_*$. Its zeros on the segment are isolated. Thus
the set where the determinant is nonzero is dense and,
by continuity, open in the stated topology.
\end{proof}
At any such $\alpha$, the map
$(t_1,\ldots,t_m)\mapsto E(\alpha+\sum_i t_i h_i)$ has
invertible derivative at the origin. Hence every value near
$E(\alpha)$ can be attained by a small perturbation of
$\alpha$. Density allows us to choose the reference
control $\alpha$ itself arbitrarily small.

\step{Detecting the reflection}
In the boundary problem one particular functional reveals
the effect of symmetry. Fix $\nu>0$ and $0<a<T$. Starting
from rest with $F=0$, pair the terminal velocity with $K1$,
the tangent velocity of constant unit curl. Put
\[
 \mathcal A=\left\{\alpha\in\co(a,T):\int_a^T\alpha(t)\dd t=0\right\},
 \quad m(\alpha)=(u_\alpha(T),K1).
\]
Assume~\eqref{pc:overlap}, so the vorticity profile is
nonzero somewhere that $f'$ is nonzero. If a reflection
satisfies~\eqref{pc:sym}, then $m$ vanishes identically.
Otherwise Theorem~\ref{main}\textup{(iii)}, with target
$K1$, gives $m(\alpha_*)=\|K1\|_2^2$ for some
$\alpha_*\in\mathcal A$. By analyticity along segments
ending at $\alpha_*$, the set of $h\in\mathcal A$ with
$m(h)\ne0$ is again open and dense. For each such $h$,
the analytic function $s\mapsto m(sh)$ has an isolated zero
at $s=0$. Thus even arbitrarily small controls detect the
absence of the symmetry.

This argument need not yield both signs near zero. To see
when all sufficiently small values are attainable, we
consider the derivative at zero. At rest the transport
term is quadratic in the perturbation, and the normal
velocity vanishes at $T$. Only the vorticity trace therefore
enters the first variation.

\begin{proposition}[First variation at rest]\label{prop:linear-functionals}
Let $u_0=0$, $F=0$ and $P=(g-f,\varphi)$ with $f,g$ as in
Section~\ref{sec:start} and any smooth $\varphi$ supported
on $\overline I$.
Write $H_\varphi=\mathcal P\varphi$ for the harmonic extension
and $\Pi_\lambda$ for the orthogonal projection onto the
eigenspace of $A=-\Delta_D$ of eigenvalue $\lambda$.
For $L\in\mathcal L(V,\R^k)$ and $E(\alpha)=Lu_\alpha(T)$,
\[
 DE(0)\mathcal A
       =\spn\{LK\Pi_\lambda H_\varphi:\lambda\in\sigma(A)\}.
\]
If this span is $\R^k$, every $y\in\R^k$ sufficiently close
to zero is attained as $E(\alpha_y)$ with $\alpha_y\in\mathcal A$
and $\alpha_y\to0$ in the smooth topology as $y\to0$.
\end{proposition}
\begin{proof}
The analyticity argument in Corollary~\ref{cor:adjust} uses
only smoothness of the boundary profile. For $h\in\mathcal A$
the linearised vorticity $z$ solves the heat equation from
zero with trace $h\varphi$. Subtracting $hH_\varphi$ gives
zero trace and source $-h'H_\varphi$, since $H_\varphi$ is
harmonic. The function $h$ vanishes near both endpoints,
so the heat semigroup gives
\[
 z(T)=-\int_a^T h'(t)e^{-\nu(T-t)A}H_\varphi\,dt.
\]
As the terminal normal velocity vanishes, we apply $LK$
and integrate by parts to obtain
\[
 DE(0)h=\int_a^T h(t)G(T-t)\,dt,\quad
 G(s)=\nu LKAe^{-\nu sA}H_\varphi .
\]
A functional $\ell\in(\R^k)'$ annihilates the range precisely
when $\ell G$ is constant on $(0,T-a)$. Indeed, the tests
$h$ in the integral are all compactly supported smooth
functions of integral zero, hence include the derivatives
of arbitrary compactly supported smooth functions. Thus
the distributional derivative of $\ell G$ vanishes, and
the converse is immediate. By analyticity of the heat
semigroup the constant persists on $(0,\infty)$, where
decay at infinity forces it to be zero. In the expansion
\[
 G(s)=\nu\sum_\lambda \lambda e^{-\nu s\lambda}
                                  LK\Pi_\lambda H_\varphi
\]
apply $\ell$ and recover the coefficients in increasing
order of eigenvalue. After removing the earlier terms,
multiply by $e^{\nu s\lambda}$ and let $s\to\infty$.
Indeed, if $\lambda_+$ is the next distinct eigenvalue,
the $L^2$ norm of the tail before applying $\nu LK$ is
bounded by
\[
 \|H_\varphi\|_2\sup_{\mu\ge\lambda_+}
             \mu e^{-\nu s(\mu-\lambda)}\longrightarrow0 .
\]
Hence $\ell$ annihilates every $LK\Pi_\lambda H_\varphi$.
The converse follows by the same expansion. The two
subspaces of $\R^k$ therefore have the same annihilator
and are equal. If the range is all of $\R^k$, restrict
$E$ to the span of $k$ pulses whose images under $DE(0)$
form a basis. The inverse function theorem gives the claimed
controls, with convergence in every smooth norm since this
span is finite dimensional.
\end{proof}

If $\varphi\not\equiv0$, infinitely many $\Pi_\lambda H_\varphi$
are nonzero, since a finite sum of Dirichlet eigenfunctions
would have zero trace. Choose any $k$ such eigenvalues.
The values of the functionals
$L_iv=(\curl v,\Pi_{\lambda_i}H_\varphi)$ can be assigned
independently near zero, since
$L_iK\Pi_{\lambda_j}H_\varphi=\delta_{ij}\|\Pi_{\lambda_j}H_\varphi\|_2^2$.

For the scalar map $m$ above, integration by parts gives
$(K\Pi_\lambda H_\varphi,K1)=\lambda^{-1}(\Pi_\lambda H_\varphi,1)$.
If $\int_\Omega H_\varphi\,dx\ne0$, at least one projection has
nonzero integral, giving exact adjustment near zero. This holds
by the maximum principle for every nonzero trace of one sign,
including $\varphi=f$.

In the disk example in \figref{outlets} the harmonic
extension is odd about the diameter through the inlet
midpoint. So is each $\Pi_\lambda H_\varphi$, since the
reflection commutes with the Dirichlet Laplacian. Their
integrals vanish, and thus $Dm(0)=0$ for both outlets.
Yet only the outlet on the left preserves the reflection
symmetry and makes $m$ identically zero. On the right,
arbitrarily small pulses give $m\ne0$ through a nonlinear
effect.

\subsection{Uniformity in the force}\label{sec:force-family}
In~\eqref{families} the same control works throughout a
ball of initial velocities. Why do we impose compactness
on the family of forces? Viscosity has a fixed positive
time to smooth the initial data. A disturbance in the force,
however, may act after the control has ceased, arbitrarily
close to the terminal time. In fact uniform approximation
fails on every ball of forces of positive radius. Write
$u_{\alpha,F}$ for the solution with force $F$.

\begin{prop}[Forces near the terminal time]\label{prop:floor}
Fix $\nu,T,R>0$. There are forces $F_j$ of norm $R$ in
$L^2((0,T)\times\Omega;\R^2)$ such that for either control
of Theorems~\ref{cor:one} and~\ref{th:single}, every fixed
$u_0\in H$, $\alpha\in\co(0,T)$, force $F$ and $v\in V$,
\[
 \lim_j\|u_{\alpha,F+F_j}(T)-v\|_{H^1}^2
       =\|u_{\alpha,F}(T)-v\|_{H^1}^2+\frac{R^2}{2\nu}.
\]
The identity holds also for the norm $\|\curl(\cdot)\|_2$.
From rest, for either control,
\[
 \inf_{\alpha\in\co(0,T)}
 \ \sup_{\|F\|_{L^2_{t,x}}\le R}\|\curl u_{\alpha,F}(T)\|_2
                  =\frac{R}{\sqrt{2\nu}} .
\]
\end{prop}
\begin{proof}
We concentrate the force near $T$ while increasing its
spatial frequency. Take orthonormal Dirichlet eigenfunctions
$-\Delta e_j=\lambda_j e_j$, $\lambda_j\to\infty$, and set
$J_j=(T-\delta_j,T)$ with $\delta_j=\min(T/2,\lambda_j^{-1/2})$.
The intervals shrink, but $\lambda_j\delta_j\to\infty$,
so the heat response of mode $j$ has time to develop.
Forcing that mode with the time dependence of its terminal
heat kernel gives the following choice, with $\sigma_j>0$,
\[
 \sigma_j^2=\frac{1-e^{-2\nu\lambda_j\delta_j}}{2\nu},\quad
 F_j(t)=-\frac R{\sigma_j}\mathbf1_{J_j}(t)
                e^{-\nu\lambda_j(T-t)}J\nabla e_j .
\]
Indeed, $\|\nabla e_j\|_2^2=\lambda_j$ and
\[
 \lambda_j\int_{J_j} e^{-2\nu\lambda_j(T-t)}\,dt=\sigma_j^2,
\]
so $\|F_j\|_{L^2_{t,x}}=R$. Since
$\curl J\nabla e_j=-\lambda_j e_j$, the same integral
shows that the Dirichlet heat response to $\curl F_j$
at $T$ is $R\sigma_j e_j$.

To bound the effect of transport, fix $\alpha$. For large
$j$, $J_j$ lies in the second half of a fixed final interval
on which $\alpha$ vanishes. On the first half the two
solutions coincide. By~\eqref{well:delay} against zero,
their vorticities $\vartheta_j,\vartheta$ are bounded on the
second half in $L^\infty_tL^2\cap L^2_tH^1_0$, uniformly in
$j$ since the forces are bounded in $L^2$. Thus
$\vartheta_j,\vartheta$ are bounded in $L^4_{t,x}$
by~\eqref{well:planar}. As $K\colon L^2\to L^4$ is bounded,
the difference of the fluxes
$B_j=(K\vartheta_j)\vartheta_j-(K\vartheta)\vartheta$ is bounded in
$L^4_tL^2_x$.

At the start of $J_j$ the vorticities still agree.
Subtracting the heat response from $\vartheta_j-\vartheta$
leaves a heat equation with zero initial and boundary data
and source $-\Div B_j$. Testing by the remainder, integrating
by parts and applying H\"older's inequality gives
\[
 \|\vartheta_j(T)-\vartheta(T)-R\sigma_j e_j\|_2
 \le \nu^{-1/2}\|B_j\|_{L^2(J_j;L^2)}
 \le C\delta_j^{1/4}.
\]

Applying $K$ gives the corresponding velocity difference
$R\sigma_j Ke_j+o(1)$ in $V$. We have
$e_j\rightharpoonup0$ in $L^2$ by orthonormality, hence
$Ke_j\rightharpoonup0$ in $V$. By compactness of the
embedding and trace maps, $Ke_j$ tends strongly to zero
in $L^2$ both inside and on the wall. To identify the
limiting $H^1$ norm, take $w=Ke_j$. Since $\Div w=0$
and $w\cdot n=0$, integration by parts and differentiation
of the tangency condition along the wall give, with
$\partial_\tau n=\kappa\tau$,
\[
 \|\nabla w\|_2^2-\|\curl w\|_2^2
   =\intb ((w\cdot\nabla)w)\cdot n\dd s
   =-\intb\kappa |w|^2\dd s .
\]
The last integral tends to zero, while
$\|\curl Ke_j\|_2=\|e_j\|_2=1$. Hence $\|Ke_j\|_{H^1}\to1$.
In both squared norms the mixed terms with the fixed
terminal error vanish by weak convergence. Since
$\sigma_j^2\to1/(2\nu)$, the increase in the squared error
is $R^2/(2\nu)$ in the limit.

With $u_0=v=0$ and zero background force this gives the
lower bound for every fixed control, hence also for the
infimum. For the reverse inequality in the curl norm take
$\alpha=0$. Testing by the vorticity and completing the
square gives
\[
 \frac12\frac{\dd}{\dd t}\|\vartheta\|_2^2
 \le-\nu\|\nabla\vartheta\|_2^2+\|F\|_2\|\nabla\vartheta\|_2
 \le\|F\|_2^2/(4\nu).
\]
Integrating from rest gives
$\|\vartheta(T)\|_2^2\le R^2/(2\nu)$. For the $H^1$ norm
we obtain only the lower bound.
\end{proof}

\clearpage
\bookmarksetup{startatroot}
\addtocontents{toc}{\protect\setlength{\tocsectionindent}{0pt}\protect\addvspace{7pt}}
\appendix

\section{Evolution estimates and boundary pulses}\label{app:technical}
\subsection{The initial value problems}\label{sec:well}

The control arguments use the free evolution in two different
ways. During a fixed interval of positive length it converts
a small error in energy into a small error in a stronger
norm. When we shorten the interval, the relevant question
is instead how little the velocity changes in the norm of
the initial data. We prove these assertions of
Lemma~\ref{lem:reduction} for the data of Section~\ref{sec:intro},
together with the continuity needed when the controls act.

In a bounded domain the initial velocity may have only finite
energy. We then start with the weak velocity equation
\eqref{eq:weak}. A positive interval of free evolution makes
the vorticity square integrable, so we can subsequently
prescribe the normal velocity and vorticity at the wall.

\begin{lemma}[Free evolution]\label{lem:free}
Let $0\le s<T$.
\begin{enumerate}
\item[\textup{(i)}] In $\Omega$, each $u_s\in H$ gives a unique
free solution in $C([s,T];H)\cap L^2(s,T;V)$. On $[s',T]$,
$s<s'<T$, it belongs to $C([s',T];V)$ and its curl solves
\eqref{eq:vort} with zero controls and belongs to
$C([s',T];L^2)\cap L^2(s',T;H^1_0)$.
For fixed $t>s$, $S_{t,s}\colon H\to V$ is continuous.
For $u_s\in V$ the solution depends continuously on $u_s$
in $C([s,T];V)$.

\item[\textup{(ii)}] On $\T^2$, let $m=\max\{1,r\}$ as in
Theorem~\ref{th:periodic}. For $u_s\in V^0$ there is a unique
free solution in $C([s,T];V^0)\cap L^2(s,T;V^1)$. For
$1\le j\le m$ it belongs to $C([s',T];V^j)\cap L^2(s',T;V^{j+1})$
if $s<s'<T$, and also for $s'=s$ if $u_s\in V^j$. In these
norms, the solution depends continuously on the stated data.
In particular, $S_{t,s}\colon V^0\to V^j$ is continuous for fixed $t>s$.

\item[\textup{(iii)}] Let $Z=H$ or $V$ in $\Omega$ and $Z=V^j$,
$0\le j\le m$, on $\T^2$.
The map $(t,s,v)\mapsto S_{t,s}v$ is continuous in $Z$ for
$0\le s\le t\le T$, $v\in Z$. For every compact $\mathcal C\subset Z$,
\[
 \lim_{h\downarrow0}\ \sup_{0\le s\le T-h,\ v\in\mathcal C}
               \|S_{s+h,s}v-v\|_Z=0 .
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Controlled evolution]\label{lem:controlled}
Let $0\le s<T$. In $\Omega$, let $\eta,b_{\mathrm{nor}},b_{\mathrm{curl}}$ be smooth and
\mbox{$\intb b_{\mathrm{nor}}(t)\dd\sigma=0$} for all $t$. For any $w_s\in L^2(\Omega)$
there is a unique solution of~\eqref{eq:vort} with
$u=X(b_{\mathrm{nor}})+K\vartheta$, $\vartheta(s)=w_s$ and
\[
 \vartheta\in C([s,T];L^2)\cap L^2(s,T;H^1),\quad
 u\in C([s,T];H^1).
\]
The Dirichlet trace holds for almost every time.
In these spaces the solution depends continuously on $w_s$ in
$L^2$, the controls in $C^\infty$ and $F$ in $L^2(s,T;L^2)$.

On~$\T^2$, Lemma~\ref{lem:free}\textup{(ii)} applies with the total
force~$F+\eta\in L^2(s,T;H^{m-1})$, where~$m$ is as in
Theorem~\ref{th:periodic}. In particular, the solution depends
continuously on $u_s\in V^0$ and the total force in the stated
space, with values in $C([s,T];V^0)$.
\end{lemma}

All continuity assertions hold jointly in $\nu$ on compact
subintervals of $(0,\infty)$ and in $F$ in the indicated
force space. In particular, the short-time limit in
Lemma~\ref{lem:free}\textup{(iii)} is uniform also over
compact families of forces. For the controlled problem in
$\Omega$ the time derivative $\partial_t\vartheta$ depends
continuously on the data in $L^2(s,T;H^{-1})$ as well.

\subsubsection{Lions boundary conditions}\label{app:bounded}

We first treat the vorticity equation for square-integrable
initial vorticity, including nonzero boundary data. We then
derive estimates in terms of the initial velocity alone.
These estimates allow us to construct the free evolution
for arbitrary energy data and to justify the passage from
one formulation to the other at positive times.

Equip $H,V$ of Section~\ref{sec:intro} with the $L^2$ and
$H^1$ norms, respectively. Throughout Subsection~\ref{sec:well}
let $G=F+\eta\in L^2(a,T;L^2)$ denote the total force
in~\eqref{eq:ns}, where $0\le a<T$. Write
$L^p_tX=L^p(a,T;X)$, $C_tX=C([a,T];X)$ and
$L^p_{t,x}=L^p((a,T)\times\Omega)$, and similarly on the
torus. Constants may depend on $\Omega,T$ and a compact
viscosity interval in $(0,\infty)$. We use its lower
endpoint for dissipation and its upper one for sources.

We use the energy identity for a Hilbert triple (see~\cite{Te}, Chapter~III).
Let $X$ be a Hilbert space continuously and densely embedded in
a Hilbert space $Y$, and embed $Y$ in $X'$ by its scalar product.
If $v\in L^2_tX$ and $v_t\in L^2_tX'$, then $v$ has a representative
in $C_tY$. Its squared norm is absolutely continuous, with
\be\label{well:triple}
 \tfrac12\frac{\dd}{\dd t}\|v(t)\|_Y^2
      =\langle v_t(t),v(t)\rangle_{X',X}
          \quad\text{for almost every }t .
\ee
For completeness, reflect~$v$ at the two endpoints and mollify in
time. Reflection preserves~$H^1_tX'$ across the endpoints, so the
smooth approximants converge in~$L^2_tX\cap H^1_tX'$. For a
difference~$w$ of approximants, integrating the classical identity
and averaging the starting time gives
\begin{equation*}
 \sup_t\|w(t)\|_Y^2\le (T-a)^{-1}\|w\|_{L^2_tY}^2
       +2\|w_t\|_{L^2_tX'}\|w\|_{L^2_tX}\,.
\end{equation*}
They therefore converge in~$C_tY$, and passage to the limit in the
integrated identity proves~\eqref{well:triple}.

To control the quadratic flux $u\otimes u$ in $L^2_{t,x}$
using only velocity energy estimates, we use the planar
interpolation inequality
\be\label{well:planar}
 \|v\|_4^2\le C\|v\|_2\|v\|_{H^1},\quad v\in H^1(\Omega).
\ee
Indeed, apply $W^{1,1}\hookrightarrow L^2$~\cite[\S5.6.1]{Ev}
to $|v|^2$ and use
$\|\nabla |v|^2\|_1\le2\|v\|_2\|\nabla v\|_2$.
Squaring and integrating in time gives
\[
 \|v\|_{L^4_{t,x}}^4
 \le C\|v\|_{L^\infty_tL^2}^2\|v\|_{L^2_tH^1}^2 .
\]
These estimates hold for vector fields and on the torus as well.

\step{Compactness with or without jumps}\phantomsection\label{app:compact}
Suppose in addition that~$X\hookrightarrow Y$ is compact. A family
bounded in~$L^\infty_tY\cap L^2_tX$ with uniformly bounded variation
in~$X'$ is relatively compact in~$L^2_tY$. This version will also
apply to the instantaneous transports in
Subsection~\ref{sec:sparse}.

Indeed, replace each~$u$ by its averages~$u_\tau$ on a fixed
partition of mesh~$\tau$. At fixed mesh the averages are bounded
in~$X$, hence the step functions form a relatively compact set
in~$L^2_tY$. For~$w=u-u_\tau$ the oscillation on each interval is
bounded in~$X'$ by the variation there. Consequently
\begin{equation*}
 \|w\|_{L^1_tX'}\le\tau\operatorname{Var}_{X'}u,\qquad
 \|w\|_{L^2_tY}^2\le\|w\|_{L^2_tX}\|w\|_{L^2_tX'}\,.
\end{equation*}
The second estimate follows from~$\|w(t)\|_Y^2=\langle
w(t),w(t)\rangle$. The uniform~$L^\infty_tX'$ bound
makes~$\|w\|_{L^2_tX'}=O(\sqrt\tau)$, proving the claim. If~$u_t$ is
bounded in~$L^2_tX'$, the variation bound follows by
Cauchy--Schwarz. In this case each coefficient~$(u,e)_Y$ with~$e\in
X$ is also uniformly~$1/2$-H\"older in time, so along a subsequence
any countable list of these coefficients converges uniformly.

\Needspace{9\baselineskip}
\prooftopic{app:formulations}{Velocity and vorticity formulations}
\begin{proof}[Proof of Lemma~\ref{lem:reconstruction} in $\Omega$]
We reconstruct the two contributions to the velocity
separately. For prescribed curl $w$, let $\psi=\dD w$
solve $\Delta\psi=w$ with zero boundary values. Then
$Kw=J\nabla\psi$ has $\curl Kw=w$ and
$Kw\cdot n=-\partial_\tau\psi=0$. By the Dirichlet
estimates of~\cite[Theorems~8.13 and~9.15, Lemma~9.17]{GT}
we have the following bounds, with $K$ defined by the
same problem for $w\in L^p$,
\be\label{eq:Kp}
 \begin{aligned}
 \|Kw\|_{W^{1,p}}&\le C_p\|w\|_{L^p} &&(1<p<\infty),\\
 \|Kw\|_{H^{j+1}}&\le C_j\|w\|_{H^j} &&(j=0,1,\ldots).
 \end{aligned}
\ee

\step{Prescribing the normal velocity without changing the curl}
For the normal trace~$b_{\mathrm{nor}}$ of a solenoidal~$H^1$ field we have~$\intb b_{\mathrm{nor}}\dd s=0$. Define~$H_{b_{\mathrm{nor}}}$ by
\begin{equation*}
 (\nabla H_{b_{\mathrm{nor}}},\nabla p)=\intb b_{\mathrm{nor}}\,p\dd s\qquad(p\in H^1(\Omega)),\qquad
 \int_\Omega H_{b_{\mathrm{nor}}}\dd x=0\,.
\end{equation*}
The trace inequality, Poincar\'e's inequality and Lax--Milgram on
the mean-zero subspace give existence and uniqueness. The equation
holds also for constant tests by the flux condition.

For smooth~$b_{\mathrm{nor}}$ we need smooth dependence up to the wall. Integration along the
connected boundary gives a single-valued primitive $a_{b_{\mathrm{nor}}}$
of $-b_{\mathrm{nor}}$, which we normalise to vanish at a fixed point.
For its harmonic extension $\psi$, the field $J\nabla\psi$
is solenoidal and curl free and has normal trace $b_{\mathrm{nor}}$.
Simple connectivity therefore gives $J\nabla\psi=\nabla H_{b_{\mathrm{nor}}}$
with the normalisation in~\eqref{eq:harmonic}.

For continuity, extend $a_{b_{\mathrm{nor}}}$ along the normals to a smooth
function $A_{b_{\mathrm{nor}}}$ with a fixed cut-off in a boundary strip. Then
$\psi-A_{b_{\mathrm{nor}}}$ has zero boundary values and Laplacian
$-\Delta A_{b_{\mathrm{nor}}}$. The Dirichlet estimates
of~\cite[Theorem~8.13]{GT} and Sobolev embedding give
continuity of $b_{\mathrm{nor}}\mapsto X(b_{\mathrm{nor}})$ in $C^\infty$.

\step{Uniqueness of reconstruction and the Leray projection}
For a solenoidal $u\in H^1$ with $u\cdot n=b_{\mathrm{nor}}$, the field
$u-X(b_{\mathrm{nor}})-K\curl u$ belongs to $H$ and has zero curl. By the weak
Poincar\'e lemma~\cite[Corollary~4.5 and Theorem~5.1]{Voigt},
it is the gradient of an $H^1$ function and hence vanishes by
the definition of $H$. This proves~\eqref{eq:reconstruct} in
$\Omega$. In particular, $K$ maps $L^2$ isomorphically onto $V$
and $\|u\|_{H^1}\le C\|\curl u\|_2$ for $u\in V$. The description
of $\cV$ in~\eqref{eq:cV} follows from~\eqref{eq:Kp}, and its
density in $V$ from that of $\co(\Omega)$ in $L^2$.

For smooth $G$, the field $G-K\curl G$ is also curl free, hence
a gradient. This gives~\eqref{eq:Pcurl}, and continuity of $P$ in
$C^\infty$ follows from~\eqref{eq:Kp} and Sobolev embedding.
\end{proof}

\step{The curl of a square-integrable force}
The force in the momentum equation need not have a
square-integrable derivative. For a spatial field
$G\in L^2(\Omega;\R^2)$ we define $\curl G$ by duality
with $h\in H^1_0(\Omega)$, so that
\be\label{eq:curldual}
 \langle\curl G,h\rangle=-(G,J\nabla h),\quad
 |\langle\curl G,h\rangle|\le\|G\|_2\|\nabla h\|_2 .
\ee
Integration by parts and density of $\co(\Omega)$ in
$H^1_0(\Omega)$ show that this extends the classical curl.

The nonlinear term in~\eqref{eq:ns} satisfies
$\curl((u\cdot\nabla)u)=\Div(\vartheta u)=u\cdot\nabla\vartheta$
by~\eqref{eq:convective} and $\curl(Jv)=\Div v$. For $u\in H^1$
we interpret transport in divergence form. Local mollification
preserves $\Div u=0$, and $H^1_{\mathrm{loc}}$ convergence
gives $L^1_{\mathrm{loc}}$ convergence of the products
in~\eqref{eq:convective} by Cauchy--Schwarz.

Taking curls thus gives~\eqref{eq:vort}, with
$\curl G\in L^2_tH^{-1}$ by~\eqref{eq:curldual}.

\step{Recovery of the pressure}
Conversely, assume the reconstructed velocity and its curl
satisfy~\eqref{eq:vort}. To recover the pressure we need a
spatial potential for a field which may be only a distribution
in time. Set
\[
       R=G-\partial_tu+\nu\Delta u-\Div(u\ot u).
\]
For $u\in C_tL^2\cap L^2_tH^1$, \eqref{well:planar}
gives $u\ot u\in L^2_{t,x}$. Thus $R$ is an $H^{-1}$-valued
distribution in time with $\curl R=0$ by~\eqref{eq:vort}.
By the weak Poincar\'e lemma~\cite[Corollary~4.5 and Theorem~5.1]{Voigt},
the gradient maps mean-zero $L^2$ functions bijectively onto
the closed subspace of curl-free fields in $H^{-1}(\Omega;\R^2)$.
Its inverse is bounded by the open mapping theorem. Applied
to $\langle R,\chi\rangle$ for smooth compactly supported
time tests $\chi$, it therefore defines a pressure distribution
$p$ with $\nabla p=R$ in~\eqref{eq:ns}.

\step{Stream functions in the energy space}
The reconstruction also identifies the dense set of tests
needed for the energy identity. Even when the curl is only
in $H^{-1}$, we have $H=J\nabla H^1_0(\Omega)$. Indeed,
$J\nabla$ maps
$H^1_0(\Omega)$ into $H$ by density of $\co(\Omega)$,
with closed range by isometry for the gradient norm.
If $z\in H$ is orthogonal to the range, then $\curl z=0$
by~\eqref{eq:curldual}. The weak Poincar\'e lemma gives
$z=\nabla p$ with $p\in L^2$, hence $p\in H^1$ and
$z\in H\cap H^\perp=\{0\}$. Thus $J\nabla\co(\Omega)$
is dense in $H$.

\step{The weak velocity equation}
An initial velocity in $H$ has no prescribed vorticity trace.
When $b_{\mathrm{nor}}=b_{\mathrm{curl}}=0$ we can incorporate the wall conditions
in the weak formulation by a choice of test velocities and
of the viscous bilinear form. For initial data $u_a\in H$,
a weak solution is a field $u\in C([a,T];H)\cap L^2(a,T;V)$
with $u(a)=u_a$ satisfying
\be\label{eq:weak}
 \frac{\dd}{\dd t}(u,h)+\nu(\curl u,\curl h)
       -\int_\Omega(u\ot u):\nabla h\dd x=(F+\eta,h),
                   \quad h\in V ,
\ee
in the sense of distributions in time. On the torus, we use the
same definition with $\Omega,H,V$ replaced by $\T^2,V^0,V^1$.
For a smooth solution, $\Delta u=\nabla\Div u+J\nabla\vartheta
=J\nabla\vartheta$. Integration by parts gives
\[
 \begin{aligned}
 (-\Delta u,h)&=(\vartheta,\curl h)-\intb\vartheta\,h\cdot\tau\dd s,\\
 ((u\cdot\nabla)u,h)
    &=-\int_\Omega (u\ot u):\nabla h\dd x
                       +\intb(u\cdot n)(u\cdot h)\dd s .
 \end{aligned}
\]
Under~\eqref{eq:wall} with $b_{\mathrm{nor}}=b_{\mathrm{curl}}=0$, both boundary
terms vanish. Since $h\in H$ also eliminates the pressure,
we obtain~\eqref{eq:weak}.

For a smooth velocity tangent to the wall, the homogeneous
Lions conditions can also be written in Navier form. Set
$\tau=Jn$, $\partial_\tau n=\kappa\tau$ and
$D(u)=(\nabla u+(\nabla u)^\top)/2$. Differentiating~$u\cdot n=0$
along the wall gives~$(\partial_\tau u)\cdot n=-\kappa u\cdot\tau$.
Since~$\vartheta=(\partial_n u)\cdot\tau-(\partial_\tau u)\cdot n$,
\begin{equation*}
 2(D(u)n)\cdot\tau=\vartheta+2(\partial_\tau u)\cdot n
                    =\vartheta-2\kappa u\cdot\tau\,.
\end{equation*}
Thus~$\vartheta=0$ gives the Navier condition with coefficient~$2\kappa$
on the impermeable wall, as in~\cite[(4.6) and Corollary~4.3]{Kel}.
For~$u\cdot n=b_{\mathrm{nor}}$ the last expression acquires the additional
term~$2\partial_\tau b_{\mathrm{nor}}$.

\prooftopic{app:vorticity}{The vorticity equation}
\step{Removing the boundary value of the vorticity}
With a nonzero normal velocity the transport term can
contribute to the vorticity balance at the wall. We need
a scalar unknown whose square vanishes there. For smooth
boundary data in~\eqref{eq:wall} with $\intb b_{\mathrm{nor}}(t)\dd s=0$,
put $U=X(b_{\mathrm{nor}})$ as in~\eqref{eq:harmonic}, extend $b_{\mathrm{curl}}$
along normals with a fixed smooth cut-off to obtain
$g$, and set $z=\vartheta-g$. Both $g$ and $U$ depend
continuously on the traces in $C^\infty$ by the
\hyperref[app:formulations]{construction of the potential flow}
above. Using the operator $K$ in~\eqref{eq:Kp}, write $D$
for the reconstructed velocity. For initial vorticity
$w_a\in L^2(\Omega)$, the initial velocity is $U(a)+Kw_a$.
Substitution into~\eqref{eq:reconstruct} and~\eqref{eq:vort}
gives the following problem for $z$, with zero Dirichlet data,
\be\label{well:lift}
 \begin{aligned}
 z_t-\nu\Delta z+D\cdot\nabla z
     &=\curl G-g_t+\nu\Delta g-D\cdot\nabla g,\\
 D&=U+K(z+g),\quad z(a)=w_a-g(a).
 \end{aligned}
\ee
At $a$ we require convergence only in $L^2$, so $w_a$ need
not have a trace. In the analysis of boundary layers we
also use the linear equation obtained by prescribing the
solenoidal drift $D\in L^\infty_tH^1$ independently of
$z$. We treat both equations together. Constants may now
depend on bounds for $U,g$ in $C^\infty$ and, in the linear
case, for $D$ in $L^\infty_tH^1$.

\step{Galerkin estimates}
Let $e_j$ be an orthonormal basis of Dirichlet eigenfunctions
of $-\Delta$ in $L^2$, ordered by nondecreasing eigenvalue
$\lambda_j$~\cite[\S6.5.1]{Ev}. Write $\Pi_N$ for the $L^2$
projection onto the first $N$ modes.
Project~\eqref{well:lift} onto these modes with
$z_N(a)=\Pi_N(w_a-g(a))$ and $D_N=U+K(z_N+g)$, or $D_N=D$
in the linear case. The resulting finite system has a
right-hand side measurable in time and locally Lipschitz in
the coefficients, with integrable bounds on bounded sets.
On a sufficiently short interval the time integral of the
local Lipschitz bound is less than one, so the integral
equation gives local existence and uniqueness by contraction.

To continue up to $T$, test with $z_N$. The reason for
removing the prescribed boundary value is now apparent.
Since $\Div D_N=0$ and $z_N$ has zero trace,
\[
 (D_N\cdot\nabla z_N,z_N)=\tfrac12\intb z_N^2D_N\cdot n\dd s=0.
\]
Put $R_N=\curl G-g_t+\nu\Delta g-D_N\cdot\nabla g$.
By~\eqref{eq:Kp}, $\|D_N\|_{H^1}\le C(1+\|z_N\|_2)$,
so $\|D_N\cdot\nabla g\|_2\le C(1+\|z_N\|_2)$.
The curl pairing~\eqref{eq:curldual} controls the only
term in $R_N$ which may fail to be in $L^2$ in space.
Using Poincar\'e's inequality for $v\in H^1_0$ gives
\[
 |\langle R_N,v\rangle|
 \le C(1+\|G\|_2+\|z_N\|_2)\|\nabla v\|_2 .
\]
Testing the equation with $z_N$ and using
$2|\langle R_N,z_N\rangle|\le\nu\|\nabla z_N\|_2^2+
C_\nu(1+\|G\|_2^2+\|z_N\|_2^2)$, we obtain
\[
 (\|z_N\|_2^2)' +\nu\|\nabla z_N\|_2^2
       \le C(1+\|z_N\|_2^2+\|G\|_2^2).
\]
Since $\|z_N(a)\|_2\le\|w_a-g(a)\|_2$, Gronwall's inequality
extends the solution to $T$ and bounds $z_N$ in
$L^\infty_tL^2\cap L^2_tH^1_0$ uniformly in $N$.

The energy bound controls the spatial derivatives. To obtain
compactness in time we also need the time derivative in
$H^{-1}$. Writing the transport term as $\Div(D_Nz_N)$
allows us to estimate the product before differentiation.
Indeed, the bounds on $D_N\in L^\infty_tH^1$ and
$z_N\in L^2_tH^1_0$ give
\[
 \|D_Nz_N\|_{L^2_{t,x}}
 \le\|D_N\|_{L^\infty_tL^4}\|z_N\|_{L^2_tL^4}\le C .
\]
In testing $\partial_t z_N$ we can project $v\in H^1_0$
onto the Galerkin space without increasing the gradient norm,
since
\[
 \|\nabla\Pi_N v\|_2^2=\sum_{j\le N}\lambda_j|(v,e_j)|^2
       =(\nabla v,\nabla\Pi_Nv)\le\|\nabla v\|_2\|\nabla\Pi_Nv\|_2 .
\]
Testing the projected equation with $\Pi_Nv$ therefore gives
\[
 \|\partial_t z_N\|_{H^{-1}}
 \le \nu\|\nabla z_N\|_2+\|D_Nz_N\|_2+
                  C(1+\|G\|_2+\|z_N\|_2).
\]
The right-hand side is bounded in $L^2(a,T)$ uniformly in $N$.

\step{Compactness in space and time}
Apply the \hyperref[app:compact]{time averaging argument}
with~$X=H^1_0(\Omega)$ and~$Y=L^2(\Omega)$. Along a
subsequence~$z_N\to z$ strongly in~$L^2_{t,x}$ and each
coefficient~$(z_N,e_j)$ converges uniformly in time. The energy
bounds give the same limit weakly in~$L^2_tH^1_0$ and weakly-$*$
in~$L^\infty_tL^2$.

\step{Identifying the limiting flux and initial value}
By~\eqref{eq:Kp}, $D_N\to D$ in $L^2_tH^1$, whence
$D_N\cdot\nabla g\to D\cdot\nabla g$ in $L^2_{t,x}$.
For $D_Nz_N$ we have a uniform $L^2_{t,x}$ bound. To
identify its weak limit it suffices to prove strong
convergence in $L^1_{t,x}$, which follows from
\[
 \|D_Nz_N-Dz\|_{L^1_{t,x}}
 \le \|D_N-D\|_{L^2_{t,x}}\|z_N\|_{L^2_{t,x}}
       +\|D\|_{L^2_{t,x}}\|z_N-z\|_{L^2_{t,x}}\to0.
\]
Indeed, any weak $L^2_{t,x}$ limit must then agree with
$Dz$ on bounded tests, so $D_Nz_N\rightharpoonup Dz$ in
$L^2_{t,x}$. For $N\ge j$ we may test with $e_j$ times a
smooth time cut-off. The weak convergences of the flux
and the gradient give the limiting equation for that mode.
The modes span a dense subspace of $H^1_0$, since
$(\nabla v,\nabla e_j)=\lambda_j(v,e_j)=0$ for every $j$
implies $v=0$. Hence~\eqref{well:lift} holds in time
distributions with values in $H^{-1}$.

It remains to identify the solution at the initial time,
which is not determined by convergence in $L^2_{t,x}$
alone. Since $z_t\in L^2_tH^{-1}$, the Hilbert triple
identity~\eqref{well:triple} with $X=H^1_0$, $Y=L^2$
gives $z\in C_tL^2$. Each $(z,e_j)$ therefore agrees
everywhere with the uniform limit of $(z_N,e_j)$ and
equals $(w_a-g(a),e_j)$ at $a$. Completeness gives
$z(a)=w_a-g(a)$.

\step{The scalar energy identity}
More generally, if $z\in L^2_tH^1_0$ satisfies
$z_t-\nu\Delta z+D\cdot\nabla z=R\in L^2_tH^{-1}$ with
$\Div D=0$ and $D\in L^\infty_tH^1$, then
\be\label{well:scalar}
 \tfrac12(\|z\|_2^2)'+\nu\|\nabla z\|_2^2=\langle R,z\rangle .
\ee
Indeed, $Dz\in L^2_{t,x}$ gives $z_t\in L^2_tH^{-1}$, so
\eqref{well:triple} applies. The bound $|(D\cdot\nabla v,w)|\le
\|D\|_4\|\nabla v\|_2\|w\|_4$ extends the transport
cancellation from test functions to $v=w=z$ by density.
On the torus, the same argument uses periodic $H^1$ in place
of $H^1_0$.

\prooftopic{app:dependence}{Dependence on the data}
\step{How the drift changes with the vorticity}
For two solutions of~\eqref{well:lift} with $D_i=U_i+K\vartheta_i$,
write $d=z_1-z_2$ and denote other differences by a subscript
$*$, for instance $G_*=G_1-G_2$. We first use the same
viscosity in both equations. The drift difference
$D_*=U_*+K(d+g_*)$ contains the unknown $d$, but $K$ gives
one spatial derivative. To use this gain, separate the
transport of $d$ by $D_1$ from the change in drift,
\[
 D_1\vartheta_1-D_2\vartheta_2=D_1d+D_1g_*+D_*\vartheta_2 .
\]
When we test the difference equation with $d$, the flux
$D_1d$ cancels as in~\eqref{well:scalar}. Since $d$ has
zero trace, the remaining fluxes contribute
$(D_1g_*+D_*\vartheta_2,\nabla d)$. Using
$\|K(d+g_*)\|_4\le C(\|d\|_2+\|g_*\|_2)$ from
\eqref{eq:Kp} and $H^1\subset L^4$, their absolute
contribution is bounded by
\[
 \big[\|D_1\|_4\|g_*\|_4+
 (\|U_*\|_4+C\|d\|_2+C\|g_*\|_2)\|\vartheta_2\|_4\big]\|\nabla d\|_2 .
\]
The remaining source has $H^{-1}$ norm at most
$C(\|G_*\|_2+\|\partial_t g_*\|_2+\|g_*\|_{H^1})$.
Set $\sigma=\sup_{[a,T]}(\|U_*\|_4+\|g_*\|_{H^1})$.
Since $\|D_1\|_4\le C$ on bounded sets of data, Young's inequality
absorbs half the dissipation and gives
\[
 (\|d\|_2^2)' +\nu\|\nabla d\|_2^2
 \le C(1+\|\vartheta_2\|_4^2)(\|d\|_2^2+\sigma^2)
       +C(\|G_*\|_2^2+\|\partial_t g_*\|_2^2).
\]
The coefficient of $\|d\|_2^2$ has bounded integral since
$\int_a^T\|\vartheta_2\|_4^2\dd t\le C\|\vartheta_2\|_{L^2_tH^1}^2$.
Gronwall's inequality followed by integration therefore gives
\[
 \sup_t\|d(t)\|_2^2+\int_a^T\|\nabla d\|_2^2\dd t
 \le C\big(\|d(a)\|_2^2+\sigma^2+
          \|G_*\|_{L^2_{t,x}}^2+
          \|\partial_t g_*\|_{L^2_{t,x}}^2\big).
\]
Since $d(a)=w_{a,1}-w_{a,2}-g_*(a)$ and
$\vartheta_*=d+g_*$, this proves uniqueness and continuous
dependence in $C_tL^2\cap L^2_tH^1$ on the initial curl
in $L^2$, the traces in $C^\infty$ and $G$ in $L^2_{t,x}$.
For the velocity this gives continuity in $C_tH^1$
by~\eqref{eq:Kp} and~\eqref{eq:reconstruct}.

For different viscosities, put $\nu_1$ on the left. The
extra source $(\nu_1-\nu_2)\Delta\vartheta_2$ costs at most
$|\nu_1-\nu_2|\,\|\nabla\vartheta_2\|_{L^2_{t,x}}$ in
$L^2_tH^{-1}$, giving joint continuity in the viscosity.

The time derivative of the vorticity can now be recovered
from~\eqref{eq:vort}. Indeed, the flux difference satisfies
\[
 \|D_1\vartheta_1-D_2\vartheta_2\|_{L^2_{t,x}}
 \le \|D_1\|_{C_tL^4}\|\vartheta_*\|_{L^2_tL^4}
     +\|D_*\|_{C_tL^4}\|\vartheta_2\|_{L^2_tL^4}.
\]
Since each factor varies continuously with the data, taking
the divergence gives continuity of the transport term in
$L^2_tH^{-1}$. The same holds for the diffusion and forcing
terms, and hence for $\partial_t\vartheta$.

We record the special case of zero Dirichlet data
$g_1=g_2=0$ and common viscosity. We retain $U_*$ because
on the torus the mean velocity plays the role of $U$.
The estimate becomes
\be\label{well:curldiff}
 \sup_{a\le t\le T}\|d(t)\|_2^2+
       \int_a^T\|\nabla d\|_2^2\dd t
 \le C\left(\|d(a)\|_2^2+
       \int_a^T\|G_*\|_2^2\dd t+\sup_{a\le t\le T}\|U_*(t)\|_4^2\right)
\ee
on bounded sets of data. This proves Lemma~\ref{lem:controlled}
in $\Omega$.

For a common prescribed drift in the linear problem the
term with $D_*$ vanishes. In this case we also need a
comparison principle when the boundary values are ordered.
We include a second class of drifts for which one controls
the spatial supremum only in $L^2$ in time.

\begin{lemma}[Comparison for a given drift]\label{lem:drift}
Let $D$ be solenoidal and belong to $L^\infty(a,T;H^1)$
or $L^2(a,T;L^\infty)$. With $u=D$ and source
$\curl G$, equation~\eqref{eq:vort} has a unique solution in
$C_tL^2\cap L^2_tH^1$ for any $L^2$ initial value and smooth
Dirichlet trace. If $w\in C_tL^2\cap L^2_tH^1$ satisfies
\[
 w_t+D\cdot\nabla w-\nu\Delta w=b\in L^2_{t,x},\quad
 b\le0\quad\text{on }\{w>0\}
\]
and has nonpositive initial and boundary values, then $w\le0$.
\end{lemma}
\begin{proof}
For the first drift class use the linear case of~\eqref{well:lift}
and the difference estimate preceding~\eqref{well:curldiff}.
For $D\in L^2_tL^\infty_x$ the known term $D\cdot\nabla g$
belongs to $L^2_{t,x}$. To check transport cancellation at
almost every time, approximate $z\in H^1_0$ in $H^1$ by
functions in $\co(\Omega)$. The gradients of their squares
converge to $\nabla(z^2)$ in $L^1$ by the product rule and
Cauchy--Schwarz. Since $D$ is bounded in space at this time,
$\int D\cdot\nabla(z^2)=0$. This gives the same energy
estimate. The bound
$\|Dz_N\|_{L^2_{t,x}}\le\|D\|_{L^2_tL^\infty_x}
\|z_N\|_{L^\infty_tL^2}$
gives the time derivative bound and strong $L^2_{t,x}$
compactness as before. The flux converges in $L^1_{t,x}$
by Cauchy--Schwarz and cancellation gives uniqueness.
For this drift class \eqref{well:scalar} holds for
$z\in C_tL^2\cap L^2_tH^1_0$ since then $Dz\in L^2_{t,x}$.

\step{Testing with the positive part}
For the comparison assertion, the boundary value of $w$
can be strictly negative. Only its positive part $v=w^+$
is known to have zero trace, so we justify the time
derivative term by convexity and time differences.
Put $A(t)=\tfrac12\|v(t)\|_2^2$. By the boundary sign and
the Sobolev truncation formula~\cite[Lemma~7.6]{GT},
$v\in L^2_tH^1_0$ and $\nabla v=\mathbf1_{\{w>0\}}\nabla w$.
Also $A$ is continuous since truncation is Lipschitz in
$L^2$. In the first drift class, the embedding $H^1\subset L^4$
gives
\[
 \|wD\|_{L^2_{t,x}}\le
 \|w\|_{L^2_tL^4}\|D\|_{L^\infty_tL^4}<\infty .
\]
In the second drift class, we use
$\|wD\|_{L^2_{t,x}}\le\|w\|_{C_tL^2}\|D\|_{L^2_tL^\infty_x}$.
Thus $w_t=b-\Div(wD)+\nu\Delta w\in L^2_tH^{-1}$.
For $0<h<t-a$, convexity of $r\mapsto\tfrac12(r^+)^2$ gives
\[
 \frac1h\int_{a+h}^t\!\big(A(s)-A(s-h)\big)\dd s
 \le\int_{a+h}^t\!\left(\frac{w(s)-w(s-h)}h,v(s)\right)\dd s .
\]
The left-hand side is the difference of the averages of
$A$ on $[t-h,t]$ and $[a,a+h]$, and hence tends to
$A(t)-A(a)$. On the right the difference quotient, regarded
as an element of $H^{-1}$, is the average of $w_t$ over
$[s-h,s]$. After extension of $w_t$ by zero, continuity
under time translations gives convergence of these averages
to $w_t$ in $L^2_tH^{-1}$. Pairing with $v\in L^2_tH^1_0$
and letting $h\downarrow0$ yields
$A(t)-A(a)\le\int_a^t\langle w_t,v\rangle\dd s$.

\step{The sign of the source}
We have $A(a)=0$ and $(\nabla w,\nabla v)=\|\nabla v\|_2^2$.
Since $w\nabla v=v\nabla v$ almost everywhere, the transport
term $(wD,\nabla v)=(vD,\nabla v)$ vanishes as
in~\eqref{well:scalar}. Here we use the zero trace of $v$
and $\Div D=0$, so no condition on $D\cdot n$ is needed.
The equation therefore yields
\[
 A(t)+\nu\int_a^t\|\nabla v\|_2^2\dd s
     \le\int_a^t(b,v)\dd s\le0 ,
\]
because $b\le0$ wherever $v>0$. Thus, $v(t)=0$ for every $t$.
\end{proof}

\prooftopic{app:energy}{Initial velocities in the energy space}
The estimate for the vorticity difference depends on bounds
for the initial curls. To allow an arbitrary initial velocity
in $H$, we first derive an estimate that depends only on the
initial energy and the force. We can then approximate the
initial velocity by fields in $V$ even if their curls are
unbounded. For a related energy estimate with Navier conditions
and no external force see Kelliher~\cite[Theorem~6.1]{Kel}.

\step{From vorticity to velocity}
Take $b_{\mathrm{nor}}=b_{\mathrm{curl}}=0$ and suppose first that $u(a)\in V$.
Solve~\eqref{well:lift} with $w_a=\curl u(a)$ and set
$u=K\vartheta$. To derive the weak velocity equation we need
a scalar test for each vector test $h\in V$. By
Lemma~\ref{lem:reconstruction}, $h=J\nabla\psi$ with
$\psi=\dD\curl h\in H^2\cap H^1_0$. Testing~\eqref{eq:vort}
with $-\psi$ gives~\eqref{eq:weak} by the identities
\[
\begin{aligned}
 (\vartheta,-\psi)&=(u,h),&
 -(\nabla\vartheta,\nabla\psi)&=(\vartheta,\curl h),\\
 (\vartheta u,\nabla\psi)&=((u\cdot\nabla)u,h),&
 \langle\curl G,-\psi\rangle&=(G,h).
\end{aligned}
\]
The second identity uses the zero trace of $\vartheta$. For the third,
pair~\eqref{eq:convective} with $h=J\nabla\psi$. The gradient
term drops out by approximation of $u$ in $V$ by smooth fields
and the embedding $H^1\subset L^4$, while in the other term we
use $Ju\cdot J\nabla\psi=u\cdot\nabla\psi$. Since the normal
trace of $u$ vanishes, integration by parts puts the convection
term in the form used in~\eqref{eq:weak}.

\step{Energy identity}
By the \hyperref[app:formulations]{density argument above},
$V$ is dense in $H$ since it contains $J\nabla\co(\Omega)$.
If $u\in C_tH\cap L^2_tV$ solves~\eqref{eq:weak},
then~\eqref{well:planar} gives $u\in L^4_{t,x}$, hence
$u\ot u\in L^2_{t,x}$. Taking the supremum in
\eqref{eq:weak} over $\|h\|_{H^1}\le1$ gives
\[
 \|u_t\|_{V'}\le C\big(\nu\|\curl u\|_2+\|u\|_4^2+\|G\|_2\big)
 \quad\text{in } L^2(a,T).
\]
For smooth $u\in V$,
\[
 \int_\Omega (u\ot u):\nabla u\dd x
   =\tfrac12\int_\Omega u\cdot\nabla |u|^2\dd x
   =\tfrac12\intb |u|^2 u\cdot n\dd s=0 .
\]
The trilinear form $(v,w,h)\mapsto\int_\Omega(v\ot w):\nabla h\dd x$
is bounded by $\|v\|_4\|w\|_4\|\nabla h\|_2$. The cancellation
therefore extends to $V$ since $H^1\subset L^4$ and
$\cV=K\co(\Omega)$ is dense in $V$ by
Lemma~\ref{lem:reconstruction}. We can now test
\eqref{eq:weak} with $u$ and apply~\eqref{well:triple}
with $X=V$, $Y=H$ to get
\be\label{well:velocity}
 \tfrac12(\|u\|_2^2)'+\nu\|\curl u\|_2^2=(G,u).
\ee
By~\eqref{eq:Kp}, $\|u\|_{H^1}\le C\|\curl u\|_2$ and hence
$|(G,u)|\le\tfrac\nu2\|\curl u\|_2^2+C\|G\|_2^2$.
Integration gives
\be\label{well:energy}
 \sup_{a\le t\le T}\|u(t)\|_2^2+\int_a^T\|u\|_{H^1}^2\dd t
     \le C\left(\|u(a)\|_2^2+\int_a^T\|G\|_2^2\dd t\right).
\ee

\step{Stability in the energy space}
For two weak solutions $u_1,u_2$ with forces $G_1,G_2$
put $e=u_1-u_2$ and $G_*=G_1-G_2$. The convection
difference is $(u_1\cdot\nabla)e+(e\cdot\nabla)u_2$.
The first term vanishes when tested with $e$, since
$\int_\Omega u_1\cdot\nabla |e|^2\dd x=0$ by the same
density argument. For the second we use
$\|e\|_4^2\le C\|e\|_2\|\curl e\|_2$ from
\eqref{well:planar} and~\eqref{eq:Kp}, obtaining
\[
 |((e\cdot\nabla)u_2,e)|\le\|\nabla u_2\|_2\|e\|_4^2
 \le\tfrac\nu4\|\curl e\|_2^2+C\|\nabla u_2\|_2^2\|e\|_2^2.
\]
Bounding $(G_*,e)$ by $\tfrac\nu4\|\curl e\|_2^2+C\|G_*\|_2^2$
leaves
\[
 (\|e\|_2^2)'+\nu\|\curl e\|_2^2
 \le C\|\nabla u_2\|_2^2\|e\|_2^2+C\|G_*\|_2^2 .
\]
By~\eqref{well:energy}, $\int_a^T\|\nabla u_2\|_2^2\dd t$
is uniformly bounded for bounded data in $H\times L^2_{t,x}$.
Gronwall's inequality and~\eqref{eq:Kp} therefore give
\be\label{well:diff}
 \sup_{a\le t\le T}\|e(t)\|_2^2+\int_a^T\|e\|_{H^1}^2\dd t
     \le C\left(\|e(a)\|_2^2+\int_a^T\|G_*\|_2^2\dd t\right).
\ee
This proves uniqueness in $C_tH\cap L^2_tV$. For different
viscosities the additional pairing is bounded by
$|\nu_1-\nu_2|\,\|\curl u_2\|_2\|\curl e\|_2$.
Absorbing part of the dissipation and using \eqref{well:energy},
we need only add $|\nu_1-\nu_2|^2$ inside the parentheses
of \eqref{well:diff} on bounded data sets, and likewise in
\eqref{well:curldiff} by the scalar estimate. Include this
term in $\delta^2$ below when the viscosities vary.

\step{Existence from finite energy}
Given $u_a\in H$, take $v_n\in V$ converging to $u_a$ in $H$
and solve the vorticity equation with initial curl $\curl v_n$
and the same force $G$ for every $n$. The reconstructed
velocities $u_n$ solve the weak velocity equation. Thus
\eqref{well:diff} makes them Cauchy in $C_tH\cap L^2_tV$
even if $\|\curl v_n\|_2$ tends to infinity.

The limit $u$ satisfies $u(a)=u_a$. Applying~\eqref{well:planar}
to $u_n-u$ and integrating gives $u_n\to u$ in $L^4_{t,x}$.
Consequently
\[
 \|u_n\otimes u_n-u\otimes u\|_{L^2_{t,x}}
 \le(\|u_n\|_{L^4_{t,x}}+\|u\|_{L^4_{t,x}})
      \|u_n-u\|_{L^4_{t,x}}\longrightarrow0 .
\]
This is the convergence needed to pass to the limit in
the convection term of~\eqref{eq:weak}.

\prooftopic{app:smooth}{Regularisation at positive times}
\step{A common time for restarting two solutions}
The energy estimates control the curls only after integration
in time. To recover pointwise control from a prescribed time
$b>a$ onwards, we restart the vorticity equation at a suitable
earlier time $a'\in(a,b)$. For continuous dependence it is
important to use the same $a'$ for both solutions, with a
bound on the difference of their curls proportional to the
size of the data error.

More precisely, fix $a<b\le T$ and take bounded data in
$H\times L^2_{t,x}$. Write
$\delta^2=\|e(a)\|_2^2+\int_a^T\|G_*\|_2^2\dd t$.
By~\eqref{well:energy} and~\eqref{well:diff},
\[
 \int_a^b\!\left(\|u_1\|_{H^1}^2+\|u_2\|_{H^1}^2+
          \delta^{-2}\|e\|_{H^1}^2\right)\dd t\le C .
\]
The factor $\delta^{-2}$ allows us to control the difference
and both solutions at the same time. Omit the last term if
$\delta=0$, when $e=0$ by uniqueness. Since both velocities
belong to $V$ almost everywhere, choose $a'\in(a,b)$ where
this holds and the integrand does not exceed its average,
bounded by $C/(b-a)$. Thus
$\|\curl u_i(a')\|_2\le C_{b-a}$ and
$\|\curl e(a')\|_2\le C_{b-a}\delta$.

\step{Restarting the vorticity equation}
Restart~\eqref{well:lift} at $a'$ from these curls, with
$U=g=0$. The reconstructed velocities solve~\eqref{eq:weak}
and agree with $u_i$ at $a'$. Uniqueness in energy therefore
identifies them with $u_i$ on the entire remaining interval.
Applying~\eqref{well:curldiff} and~\eqref{eq:Kp} gives
\be\label{well:delay}
 \sup_{b\le t\le T}\|e(t)\|_{H^1}^2+
 \int_b^T\|\nabla\curl e\|_2^2\dd t
 \le C_{b-a}\delta^2 .
\ee
Although the restart time $a'$ may depend on the pair,
the constants are uniform since $T-a'\le T$ and the two
curls obey the common bound above. In particular,
$u_i\in C([b,T];V)$, $\curl u_i\in L^2(b,T;H^1_0)$, with
continuous dependence in these spaces on the energy data.

For compact force families a fixed positive delay maps
bounded balls of $H$ into relatively compact sets in $V$.
Indeed, at the midpoint of the delay, comparison with the
unforced zero solution in~\eqref{well:delay} bounds all
velocities in $V$. Their closure in $H$ is thus compact.
Over the second half of the delay,~\eqref{well:delay}
gives continuity into $V$ on the product of this compact
closure with the compact force family. Its image is compact
in $V$ and contains all the final velocities.

\step{Moving initial and final times}
For the free evolution of Lemma~\ref{lem:free}, we can
reduce variation of the starting time to variation of the
force. Extend $F$ by zero and solve on $[0,T]$ with force
$F(s+\cdot)$ and initial velocity $v$ at zero. Translations
are strongly continuous isometries on the line, so the
shifted force depends continuously on $(s,F)$ in $L^2_{t,x}$.
By~\eqref{well:diff} the solution depends continuously in
$C([0,T];H)$ on $s,F$ and $v\in H$. For $v\in V$ the
corresponding assertion in $C([0,T];V)$ follows from
\eqref{well:curldiff} and~\eqref{eq:Kp}. Evaluation at $t-s$
gives joint continuity of $S_{t,s}v$, uniform on
$\{0\le s\le t\le T\}\times K_1$ for compact $K_1$ in
either space. Comparing with $S_{s,s}v=v$ proves the
short-time assertion of Lemma~\ref{lem:free}.

\step{Starting the controlled evolution}
Fix $0<s<T$ such that the controls vanish on $[0,s]$. We can
start the controlled vorticity equation at $s$ with
$\curl S_{s,0}u_0\in L^2$. The result is independent of
the chosen starting time. Indeed, if $0<s'<s$, the free
vorticity solves~\eqref{eq:vort} on $[s',s]$ with zero
controls. By uniqueness and $b_{\mathrm{nor}}(s)=0$, starting at $s'$
gives the same velocity $S_{s,0}u_0$ at $s$, and thereafter
the two controlled solutions agree.

\subsubsection{Periodic solutions}\label{app:periodic}
\begin{proof}[Proof of Lemma~\ref{lem:reconstruction} on the torus]
Only the mean velocity is invisible to the vorticity.
Indeed, for each $k\in\Z^2\setminus\{0\}$ the Fourier
coefficients satisfy
\be\label{eq:Ktor}
 \widehat{Kw}(k)=-\frac{iJk}{|k|^2}\widehat w(k),\quad
 \widehat{\curl u}(k)=iJk\cdot\widehat u(k).
\ee
Since $k\cdot\widehat u(k)=0$ for a solenoidal field $u$, we
have $K\curl u=u-\bar u$. For $w\in L^2_0(\T^2)$, the same
formulas give $\curl Kw=w$ and, by Parseval's identity,
$\|\nabla Kw\|_2=\|w\|_2$. More generally, for any integer
$j\ge0$ and $k\ne0$, we have
\[
 (1+|k|^2)^{j+1}|\widehat{Kw}(k)|^2
      \le 2(1+|k|^2)^j|\widehat w(k)|^2.
\]
Since $\widehat{Kw}(0)=0$, summation gives
$\|Kw\|_{H^{j+1}}\le C_j\|w\|_{H^j}$.
\end{proof}

\begin{proof}[Proof of Lemmas~\ref{lem:free} and~\ref{lem:controlled} on the torus]
Write~$G=F+\eta$, with~$\eta=0$ during free evolution. In both
cases~$G\in L^2(s,T;H^{m-1}(\T^2;\R^2))$. We first estimate the mean
and the curl. The resulting bound on the time integral of the
squared~$H^2$ norm controls the nonlinear term at every higher
order.

\step{Mean and vorticity}
Integrating the velocity equation as in~\eqref{p:mean}
recovers the missing mode,
\[
 U(t):=\bar u(t)=\bar u(s)+\int_s^t\bar G(\sigma)\dd\sigma .
\]
Only the supremum norm of this vector enters the vorticity
estimates. We use the notation of~\eqref{well:lift} with
$g=0$, since there is no boundary, and with
$K=J\nabla\Delta^{-1}$ on mean-zero functions as in
Subsection~\ref{sec:reconstruct}.

For $V^1$ data project~\eqref{well:lift} onto the Fourier
modes $0<|k|\le N$, since transport and $\curl G$ have
zero mean. The field $u_N=U+Kz_N$ solves the velocity
Galerkin equations. Indeed, the means agree by construction,
and the curls agree by~\eqref{eq:convective} since truncation
commutes with curl and the solenoidal projection removes
only gradients. This determines the field by~\eqref{eq:Ktor}.
By \eqref{eq:Ktor} and Parseval,
$\|\nabla v\|_2=\|\curl v\|_2$ and
$\|\Delta v\|_2=\|\nabla\curl v\|_2$ for $v\in V^2$.
Testing with the projected vorticity $z_N$ gives the
cancellation in~\eqref{well:scalar} and hence
\[
 \tfrac12(\|z_N\|_2^2)'+\nu\|\nabla z_N\|_2^2
 =-(G,J\nabla z_N)
 \le\tfrac{\nu}{2}\|\nabla z_N\|_2^2+\tfrac{1}{2\nu}\|G\|_2^2 .
\]
Integration controls the nonconstant modes in
$L^\infty_tV^1\cap L^2_tV^2$ by the preceding Parseval
identities. The formula for $U$ therefore bounds $u_N$
in the same space uniformly in $N$.

For compactness, $\|u_Nz_N\|_{L^2_{t,x}}$ is bounded by
$\|u_N\|_{L^\infty_tL^4}\|z_N\|_{L^2_tL^4}$ and hence
$\partial_t z_N$ is bounded in~$L^2_tH^{-1}$. Apply the
\hyperref[app:compact]{time averaging argument}
to~$H^1(\T^2)\hookrightarrow L^2(\T^2)$. Along a subsequence the
Fourier coefficients converge uniformly in time and~$z_N\to z$
in~$L^2_{t,x}$. Reconstruction with the common mean gives~$u_N\to u$
in~$L^2_tV^1$.
Consequently $u_Nz_N$ and $u_N\otimes u_N$ converge in
$L^1_{t,x}$ to $uz$ and $u\otimes u$. Testing against
trigonometric polynomials now gives the vorticity equation
and, for solenoidal tests,~\eqref{eq:weak}. By
\eqref{well:triple}, $z=\curl u\in C_tL^2\cap L^2_tH^1$,
and convergence of each mode at $s$ identifies the initial value.
The pressure is recovered at every $k\ne0$ by projecting the
momentum equation onto the line spanned by $k$. The residual
at $k=0$ vanishes by the equation for $U$.

\step{Continuous dependence at order one}
For two solutions put $e=u_1-u_2$, $U_*=U_1-U_2$ and
$G_*=G_1-G_2$. The mean equation gives
$\sup_t|U_*(t)|\le
C(\|e(s)\|_2+\sqrt T\|G_*\|_{L^2_{t,x}})$.
The mean plays the role of the potential flow
in~\eqref{well:curldiff}, so this bound together with the
vorticity estimate and Parseval's identities gives
\[
 \sup_{s\le t\le T}\|e(t)\|_{H^1}^2+
 \int_s^T\|e\|_{H^2}^2\dd t
 \le C\left(\|e(s)\|_{H^1}^2+\|G_*\|_{L^2_{t,x}}^2\right)
\]
on bounded sets of $V^1$ data and $L^2_{t,x}$ forces.

\step{Energy estimates and finite-energy data}
At order zero, a constant velocity shows why we can no
longer bound $\|u\|_2$ by $\|\curl u\|_2$. Instead, in
\eqref{well:velocity} use $2|(G,u)|\le\|G\|_2^2+\|u\|_2^2$.
For the difference of two solutions,~\eqref{well:planar}
and $\|e\|_{H^1}\le\|e\|_2+\|\curl e\|_2$ give
$\|e\|_4^2\le C\|e\|_2(\|e\|_2+\|\curl e\|_2)$, whence
\[
 \|\nabla u_2\|_2\|e\|_4^2\le
 \tfrac\nu4\|\curl e\|_2^2+C(1+\|\nabla u_2\|_2^2)\|e\|_2^2 .
\]
Gronwall's inequality gives~\eqref{well:energy}
and~\eqref{well:diff} on the torus, hence uniqueness.
For a $V^0$ datum truncate only the initial Fourier series
and solve the full equation for each truncated datum.
The difference estimate makes the solutions Cauchy in
$C_tV^0\cap L^2_tV^1$, and $L^4_{t,x}$ convergence by
\eqref{well:planar} permits passage to the limit in the
quadratic term. To restart at order one, choose an
intermediate time as in the proof of~\eqref{well:delay},
with both $V^1$ norms bounded and the $V^1$ difference
bounded by a constant times the error in the energy data
and force. The estimate at order one then gives regularisation
and continuous dependence after any positive delay.

\prooftopic{app:derivatives}{Higher derivatives}
Fix $2\le j\le m$. We return to the Galerkin solution,
temporarily denoted by $u$, and set $E_i=\|u\|_{H^i}^2$ with
Fourier weight $\langle k\rangle^{2i}=(1+|k|^2)^i$. We claim that
\be\label{p:smooth}
 E_j'+\nu E_{j+1}
    \le C_j(1+E_2)E_j+C_j\|G\|_{H^{j-1}}^2 .
\ee
When $j=2$ the right-hand side contains $E_2^2$.
Nevertheless the order-one estimate gives a bound for
$\int_s^T(1+E_2)\dd t$ independent of the truncation on
bounded sets of $V^1$ data and $L^2_{t,x}$ forces. We can
therefore regard $1+E_2$ as an integrable coefficient of
$E_j$ in Gronwall's inequality, also at $j=2$.

\step{Distributing the derivatives in the product}
Put $a_i(k)=\langle k\rangle^i|\widehat u(k)|$ and
$b_i(k)=\langle k\rangle^i|\widehat v(k)|$. Since
$\langle k\rangle^j\le C_j(\langle\ell\rangle^j+
\langle k-\ell\rangle^j)$,
\[
 \langle k\rangle^j|\widehat{u\ot v}(k)|
 \le C_j(a_j*b_0+a_0*b_j)(k).
\]
To apply Young's convolution inequality, we take the factor
with weight $j$ in $\ell^2$ and the unweighted factor in
$\ell^1$. The latter costs only two derivatives, since
$\|a_0\|_{\ell^1}\le(\sum_k\langle k\rangle^{-4})^{1/2}
\|a_2\|_{\ell^2}$ by Cauchy--Schwarz and the sum converges in
two dimensions. Applying the same bound to $b_0$ gives
\be\label{p:product}
 \|u\ot v\|_{H^j}\le C_j\big(\|u\|_{H^j}\|v\|_{H^2}
                          +\|u\|_{H^2}\|v\|_{H^j}\big).
\ee

\step{The energy inequality}
Test in the Galerkin space with $(1-\Delta)^j u$.
Since $|k|^2\langle k\rangle^{2j}=\langle k\rangle^{2j+2}
-\langle k\rangle^{2j}$, the dissipation is $\nu(E_{j+1}-E_j)$.
For the forcing, split the weight as
$\langle k\rangle^{j-1}\langle k\rangle^{j+1}$ and apply
Cauchy--Schwarz. For the convection use the same splitting
and observe that
$\|\Div(u\otimes u)\|_{H^{j-1}}\le\|u\otimes u\|_{H^j}$
since $|k|\le\langle k\rangle$. The product
estimate~\eqref{p:product} now gives
\[
 \tfrac12 E_j'+\nu(E_{j+1}-E_j)
 \le\big(\|G\|_{H^{j-1}}+C_j E_2^{1/2}E_j^{1/2}\big)
       E_{j+1}^{1/2}.
\]
Young's inequality bounds the right-hand side by
$\nu E_{j+1}/2+C_j(\|G\|_{H^{j-1}}^2+E_2E_j)$.
Absorbing the first term and moving $\nu E_j$ to the
right gives~\eqref{p:smooth}.

\step{Passage to the limit and continuity in time}
For $V^j$ data truncation does not increase $E_j(s)$.
With the integral bound above, \eqref{p:smooth} and Gronwall
give a uniform bound on $\sup_t E_j+\int_s^T E_{j+1}\,dt$.
The weak-star limit in $L^\infty_tV^j$ and weak limit in
$L^2_tV^{j+1}$ agree with the strong $L^2_tV^1$ limit.
Contractivity of the projection at each frequency gives
\[
 \|u_t\|_{H^{j-1}}\le\nu\|u\|_{H^{j+1}}+\|G\|_{H^{j-1}}
                   +C_j\|u\|_{H^2}\|u\|_{H^j}.
\]
The right-hand side is square integrable in time, so
\eqref{well:triple} for $V^{j+1}\subset V^j\subset V^{j-1}$
with the $H^j$ pairing gives $u\in C([s,T];V^j)$ with the
initial value already attained in $V^1$.

\step{Stability at order $j$}
Write $e=u_1-u_2$ and $G_*=G_1-G_2$ as in~\eqref{well:diff}, and put
$Q=u_1\ot u_1-u_2\ot u_2=e\ot u_1+u_2\ot e$.
In the same triple,~\eqref{well:triple}
gives
\[
 \tfrac12(\|e\|_{H^j}^2)'
 +\nu(\|e\|_{H^{j+1}}^2-\|e\|_{H^j}^2)
 =\langle G_*-\Div Q,e\rangle_j ,
\]
where $\langle f,e\rangle_j$ extends the $H^j$ scalar product
to $H^{j-1}\times H^{j+1}$ by the Fourier weights above.
Since $j\ge2$, estimate~\eqref{p:product} yields
\[
 \|u_1\ot u_1-u_2\ot u_2\|_{H^j}
  \le C_j(\|u_1\|_{H^j}+\|u_2\|_{H^j})\|u_1-u_2\|_{H^j}.
\]
Bounding the right-hand side of the energy identity by
$(\|G_*\|_{H^{j-1}}+\|Q\|_{H^j})\|e\|_{H^{j+1}}$
and absorbing half the highest order term, we obtain
\[
 (\|e\|_{H^j}^2)'+\nu\|e\|_{H^{j+1}}^2
 \le C\|e\|_{H^j}^2+C\|G_*\|_{H^{j-1}}^2 .
\]
Here $C$ depends on the bounds for the two solutions in
$L^\infty_tV^j$. Integration and Gronwall's inequality give
\be\label{p:diff}
 \sup_{s\le t\le T}\|e(t)\|_{H^j}^2+
 \int_s^T\|e\|_{H^{j+1}}^2\dd t
 \le C\left(\|e(s)\|_{H^j}^2+\int_s^T\|G_*\|_{H^{j-1}}^2\dd t\right).
\ee

\prooftopic{app:gain}{Gain of derivatives from finite energy}
It remains to show that the higher-order estimates apply
after a positive delay even if the initial velocities are
only in $V^0$. The first half of the delay provides regularity
of order $j-1$. The integral estimate at that order then
supplies an initial time of regularity $j$ in the second half.

More precisely, argue by induction from order one. For
$2\le j\le m$, $s<b\le T$, set $c=(s+b)/2$ and
$\delta^2=\|e(s)\|_2^2+\|G_*\|_{L^2(s,T;H^{j-1})}^2$.
For bounded data in $V^0\times L^2_tH^{j-1}$ the induction
hypothesis at order $j-1$ with delay $c-s$ gives
\[
 \int_c^b\!\left(\|u_1\|_{H^j}^2+\|u_2\|_{H^j}^2+
                         \delta^{-2}\|e\|_{H^j}^2\right)\dd t
 \le C_{b-s,j}.
\]
Here the $L^2_tH^{j-2}$ norm of $G_*$ suffices at order
$j-1$. Omit the last term when $\delta=0$. At a common
time $r\in(c,b)$ where the integrand is at most its average,
$\|u_i(r)\|_{H^j}\le C_{b-s,j}$ and $\|e(r)\|_{H^j}\le C_{b-s,j}\delta$.

Restart both solutions at $r$ at order $j$. Uniqueness
at order zero identifies them with the original solutions.
Thus~\eqref{p:smooth} bounds both in
$C([b,T];V^j)\cap L^2(b,T;V^{j+1})$ and~\eqref{p:diff}
bounds their difference there by $C_{b-s,j}\delta$,
completing the induction.

\step{Joint continuity}
At order zero and one the additional terms for differing
viscosities are estimated exactly as in the bounded case.
At order $j\ge2$, with $\nu_1$ on the left, the additional
force in the difference equation satisfies
\[
 \|(\nu_1-\nu_2)\Delta u_2\|_{L^2_t H^{j-1}}
 \le|\nu_1-\nu_2|\,\|u_2\|_{L^2_t H^{j+1}} .
\]
For $V^j$ initial data the last norm is bounded by the
estimate following~\eqref{p:smooth}. In the delay induction
we use this bound only after the common restart time, where
both $V^j$ norms are already controlled. Thus~\eqref{p:diff}
and the induction hold with the extra term $|\nu_1-\nu_2|^2$
in the squared data error on bounded sets.

Extend $G$ from $[0,T]$ by zero. The translated force
$G(s+\cdot)$ then depends continuously on $s$ in
$L^2(0,T;H^{m-1})$. With this force and initial data in
$V^j$, $0\le j\le m$, the solution depends continuously
on both in $C([0,T];V^j)$. Evaluation at $t-s$ gives
joint continuity up to $t=s$, with uniform convergence
to the initial state on compact sets as $t-s\downarrow0$
by the argument in \S\,\ref{app:bounded}.
\end{proof}

\subsubsection{The linearised Euler equation}\label{app:linear}
Fix a smooth path $Y$ as in Subsection~\ref{sec:sat}.
Writing $w$ for the perturbation of the vorticity, we must
solve
\[
 w'+\cL_{Y(t)}w
 =w'+Y(t)\cdot\nabla w+(Kw)\cdot\nabla\curl Y(t)=g
\]
on $[0,S]$, in either time direction. The two transport
terms have quite different effects. We follow the flow
of $Y$ to remove the derivative of $w$. In the remaining
term the perturbation velocity $Kw$ advects a prescribed
smooth vorticity, so this term defines a bounded operator
on each $H^m$.
\step{Transport and the integral equation}
Write $\Phi(t,s;\cdot)$ for the flow of $Y$ from $s$ to $t$.
In $\Omega$, tangency makes the boundary invariant, so
uniqueness forwards and backwards ensures that interior
trajectories stay in the interior. Put
$T_Y(t,s)f=f\circ\Phi(s,t;\cdot)$. For smooth data, integration
along trajectories gives
\be\label{r:evolution}
 w(t)=T_Y(t,s)w(s)+\int_s^t T_Y(t,r)g(r)\dd r
 -\int_s^t T_Y(t,r)\big((Kw(r))\cdot\nabla\curl Y(r)\big)\dd r .
\ee
For $d(t)=\det D_x\Phi(t,s;x)$, differentiation along
the flow gives $d'(t)=(\Div Y)(t,\Phi(t,s;x))d(t)=0$
with $d(s)=1$.
Area preservation makes $T_Y(t,r)$ isometric in $L^2$.
For each integer $m\ge0$ the chain rule gives a uniform
$H^m$ bound, hence strong continuity in both times by
density of smooth data. Applying~\eqref{eq:Kp} in
$\Omega$ or~\eqref{eq:Ktor} on the torus, we obtain by
the product rule
\[
 \|(Kw)\cdot\nabla\curl Y(r)\|_{H^m}
 \le C_m\|Kw\|_{H^m}\|\curl Y(r)\|_{C^{m+1}}
 \le C_{m,Y}\|w\|_{H^m}.
\]

\step{Convergence of successive approximations}
Denote by $\mathcal B$ the last integral operator
in~\eqref{r:evolution}, including its minus sign. Each
iteration introduces one more integration variable between
the initial time and the preceding variable. Thus
$\mathcal B^n$ integrates over
$s\le r_n\le\cdots\le r_1\le t$ or the reverse inequalities
when $t<s$. The volume $|t-s|^n/n!$ of this simplex gives
$\|\mathcal B^n\|\le(C_{m,Y}S)^n/n!$ on $C([0,S];H^m)$.
Applying $\sum_{n\ge0}\mathcal B^n$ to the sum of the first
two terms in~\eqref{r:evolution}
gives the solution. For $s\le t$ the source integral on
$[s,t]$ has supremum norm in $H^m$ at most
$C_{m,Y,S}\int_s^t\|g(r)\|_{H^m}\dd r$, giving~\eqref{r:linear-bound}.
Two solutions with the same data agree since every iterate
fixes their difference and the norms tend to zero. Each
term is continuous in $s,t$ by strong continuity of transport
and dominated convergence, hence so is the sum by uniform
convergence.

For smooth data, differentiating~\eqref{r:evolution} in $t$
recovers the differential equation in $H^m$ since
$\partial_t T_Y(t,r)f=-Y(t)\cdot\nabla T_Y(t,r)f$ for
$f\in H^{m+1}$. The bounds above in $H^{m+1}$ justify
differentiation under the integral. Repeated time differentiation
and Sobolev embedding then give smoothness.
For $w(s)\in H^m$ and $g\in L^1(0,S;H^m)$, approximation in
these norms gives the equation in distributions. Conversely,
for a $C_tH^m$ solution, choose a smooth test at time $t$
and transport it backwards along $Y$ to each intermediate
time. The derivative of the pairing with $w$ then involves
only $g-(Kw)\cdot\nabla\curl Y$, since the two terms from
transport by $Y$ cancel by incompressibility. Integrating
from $s$ to $t$ and changing variables by the area-preserving
flow gives~\eqref{r:evolution}. In $\Omega$ compactly
supported final tests stay in the interior.

Moreover, the homogeneous equation preserves the integral of
$w$. Indeed, both transport terms are divergences, with zero
integral by tangency in $\Omega$ and by periodicity on $\T^2$.
This calculation for smooth data extends by density and
continuity. On the torus, the equation also fixes constants since
$K$ annihilates them.

\step{Evolution of the velocity and support of the vorticity}
We first recover velocities in $V$ in the bounded domain
and in $V^1_0$ on the torus. For initial velocity $v$ in
the corresponding space, solve the homogeneous scalar
equation with $w(s)=\curl v$ and put $Z=Kw$. The aim is to
identify $Z$ with $U_Y(t,s)v$. For smooth data,
\eqref{int:linearised} gives
\[
 \curl(Z'+L_{Y(t)}Z)=w'+\cL_{Y(t)}w=0.
\]
The field $Z'+L_{Y(t)}Z$ is solenoidal and has zero normal
component in $\Omega$, or zero mean on $\T^2$. Thus it
vanishes by Lemma~\ref{lem:reconstruction}. Since $K$
maps $L^2$ continuously into $H^1$ and the scalar evolution
is bounded in $L^2$, this identifies the velocity evolution
on the stated spaces by density. Uniqueness for the scalar
integral equation~\eqref{r:evolution} gives
$U_Y(t,r)U_Y(r,s)=U_Y(t,s)$, also for reversed times.

On the torus the mean $c$ of the initial velocity also
advects the prescribed vorticity. We therefore introduce
the scalar source $-c\cdot\nabla\curl Y$ and put $Z=c+Kw$.
This source has zero mean, so the same curl calculation
and constancy of the velocity mean give the assertion.
The energy bound of Subsection~\ref{sec:sat} extends the
propagators and their composition law by density to $H$
or $V^0$, including the constant mode.

For smooth initial velocity and smooth velocity source $G$ in
$\cV$, the solution of $v'+L_{Y(t)}v=G$ satisfies
\[
 v(t)=U_Y(t,s)v(s)+\int_s^t U_Y(t,r)G(r)\dd r .
\]
Indeed, differentiating in $t$ gives the equation, by the same
estimates in arbitrarily high Sobolev norms.

Finally, we need a single compact subset of $\Omega$
containing the support of the vorticity throughout the
linearised evolution. Suppose the initial curl, the scalar
source $g$ and all $\curl Y(r)$ are supported in a compact
set $Q\subset\Omega$. Even if $Kw$ reaches the wall, the
factor $\nabla\curl Y$ confines their product to $Q$.
By~\eqref{r:evolution}, $w(t)$ therefore vanishes outside
$\bigcup_{0\le r\le S}\Phi(t,r;Q)$.
The union over $t$ is compact in $\Omega$, being the image
of $[0,S]^2\times Q$ under the continuous map
$(t,r,x)\mapsto\Phi(t,r;x)$ which preserves the interior.

\subsection{Estimates for boundary inputs}\label{sec:theory}
A boundary pulse can create large vorticity very near the
wall. We shall need to control the velocity it induces in
the whole fluid and to estimate how far the vorticity itself
penetrates. We use $b_{\mathrm{nor}}$ for the normal velocity, $b_{\mathrm{curl}}$ for the
vorticity prescribed on the wall and $F$ for the body force.
With smooth traces satisfying $\intb b_{\mathrm{nor}}(t)\dd s=0$, the
vorticity $w$ solves
\begin{equation}\label{eq:one}
 w_t-\nu\Delta w+u\cdot\nabla w=\curl F,\quad
 u=X(b_{\mathrm{nor}})+Kw,\quad w|_{\partial\Omega}=b_{\mathrm{curl}} .
\end{equation}
Lemmas~\ref{lem:free} and~\ref{lem:controlled} give continuous
dependence of $w$ in $C_tL^2\cap L^2_tH^1$ from an $L^2$
initial curl, or after a positive free delay from a velocity
in $H$. On a fixed final free interval, \eqref{well:delay}
turns convergence of the initial velocities in $H$ and of
the forces in $L^2_{t,x}$ into terminal convergence in $V$.

We shall estimate vorticity errors in the norm corresponding
to kinetic energy. For $f\in H^{-1}$, $\|Kf\|_2=\|f\|_{H^{-1}}$
with the norm dual to the gradient norm on $H^1_0$. Indeed,
$Kf=J\nabla\dD f$ and
$(\nabla\dD f,\nabla h)=-\langle f,h\rangle$ for $h\in H^1_0$,
so equality follows by choosing $h=\dD f$ when $f\ne0$.
For the comparison of passive scalars, note also that
$Kw\in L^2_tH^2\subset L^2_tL^\infty$ by~\eqref{eq:Kp}.
Thus Lemma~\ref{lem:drift} applies to the full drift.

\step{Velocity induced by vorticity confined to a strip}
Let $D$ denote distance to the boundary in $\Omega$. For
$\ell>0$ and $v\in L^\infty(\Omega)$ we claim that
\begin{equation}\label{theory:strip}
 \supp v\subset\{D\le\ell\}
     \quad\Longrightarrow\quad \|Kv\|_\infty\le C\ell\|v\|_\infty .
\end{equation}
The linear dependence on $\ell$ is important. It gives a
uniform velocity bound even when the vorticity is of order
$\ell^{-1}$, and allows us to sum contributions from successive
strips. For $\ell\le1$ the estimate also follows from
Coron~\cite[Lemma~2.3, (2.90)]{Co}, since
$\mathbf1_{\{D\le\ell\}}\le\exp(1-D^2/\ell^2)$. We give a
direct proof which also bounds the stream function. By homogeneity
take~$\|v\|_\infty=1$. It suffices to consider small~$\ell$, since
the global~$W^{2,4}$ estimate for~$\dD v$ and Sobolev embedding
bound both~$\|\dD v\|_\infty$ and~$\|Kv\|_\infty$ by a constant.
Thus for~$\ell$ bounded below the respective bounds~$C\ell^2$
and~$C\ell$ follow as well.

Compare the stream function with
$\Psi_\ell=\ell^2-(\ell-D)_+^2$, which vanishes on $\oo$
and is constant beyond the strip. In the strip,
$-\Delta \Psi_\ell=2-2(\ell-D)\Delta D\ge1$ since $D$ is
smooth in a fixed boundary strip. As the first derivatives agree
at $D=\ell$, we have $-\Delta\Psi_\ell\ge|v|$ weakly in
$\Omega$. For $\psi=\dD v$ as in Subsection~\ref{sec:reconstruct},
this gives $-\Delta(\pm\psi-\Psi_\ell)\le 0$.
Testing with $(\pm\psi-\Psi_\ell)_+\in H^1_0(\Omega)$ yields
$\|\nabla(\pm\psi-\Psi_\ell)_+\|_2^2\le0$, whence
\[
             |\psi|\le\Psi_\ell\le\min(\ell^2,2\ell D).
\]
For $x_0\in\Omega$ take $r=\min(D(x_0),\ell)/2$.
On $B_r(x_0)$ we have $|\psi|\le6\ell r$, since either
$D(x_0)=2r$ and $D\le3r$ there, or $\ell=2r$.
For $\psi_*(y)=\psi(x_0+ry)$ on $B_1$, the interior
estimate~\cite[Theorem~9.11]{GT} and Sobolev
embedding~\cite[\S5.6.2]{Ev} give
\[
 r|\nabla\psi(x_0)|\le C\|\psi_*\|_{W^{2,4}(B_{1/2})}
 \le C\big(\|\psi_*\|_{L^4(B_1)}+\|\Delta\psi_*\|_{L^4(B_1)}\big)
 \le C(\ell r+r^2).
\]
In the last step, we used $\Delta\psi_*(y)=r^2v(x_0+ry)$.
Dividing by $r$ proves~\eqref{theory:strip}, since $Kv=J\nabla\psi$.

\step{Penetration of a boundary input during a short passage}
We next estimate a passive scalar $P$ supplied at the wall.
The natural length $\rho$ must bound both the distance of
diffusion and, up to a constant, the distance travelled with
the flow. In this estimate $D$ denotes the drift. Let
$P\in C_tL^2\cap L^2_tH^1$ vanish at $t_0$, have trace
bounded by $M$ and satisfy
$P_t+D\cdot\nabla P=\delta\Delta P$ with $\delta>0$ and
a solenoidal drift in $L^2_tL^\infty_x$. Assume $\rho>0$,
$\delta(t-t_0)\le\rho^2$ and
$\int_{t_0}^t\|D\|_\infty\le C_0\rho$. Fix $x\in\Omega$ and
$D_*>0$ such that the trace vanishes almost everywhere
on $[t_0,t]\times(\partial\Omega\cap B(x,D_*))$.
If $x$ is a Lebesgue point of $P(t,\cdot)$, then
\begin{equation}\label{pass:barrier}
           |P(t,x)|\le4M\exp(1+C_0-D_*/(2\rho)).
\end{equation}
To obtain exponential decay at $x$ while dominating the
trace outside the ball, it suffices to use the four coordinate
directions. For $e=\pm e_1,\pm e_2$ consider the functions
\[
 M\exp\left(\frac{(y-x)\cdot e-D_*/2}{\rho}
      +\frac{\delta(s-t_0)}{\rho^2}
      +\frac1{\rho}\int_{t_0}^s\|D\|_\infty\right).
\]
For each summand $B_e$, applying
$\partial_s+D\cdot\nabla-\delta\Delta$ gives
$B_e(\|D(s)\|_\infty+D\cdot e)/\rho\ge0$ in $L^2_{s,y}$.
Outside $B(x,D_*)$ some $(y-x)\cdot e\ge D_*/\sqrt2$,
so the sum dominates both signs of the trace almost
everywhere on the wall. Apply Lemma~\ref{lem:drift} to
$\pm P-\sum_e B_e$ with diffusivity $\delta$ and average
at time $t$ over balls shrinking to $x$. At $y=x$ each exponent
is at most $1+C_0-D_*/(2\rho)$, proving~\eqref{pass:barrier}.

\step{Conformal coordinates at the wall}
For the harmonic approximation in Section~\ref{sec:mixsigned} we
need a conformal coordinate smooth up to the wall away from its
pole. Let~$h$ map~$\Omega$ conformally onto
the unit disk. Compactness of the inverse images of closed
subdisks gives $|h|\to1$ at the wall. Near each boundary
point $-\log|h|$
is therefore positive harmonic with zero boundary values.
By boundary regularity and Hopf's lemma it extends smoothly
to the wall with nonzero normal derivative. A local harmonic
conjugate then gives a smooth extension of $h$ with nonzero
derivative. Two boundary points with the same image would
give overlapping local inverses in the disk. The boundary
map is onto by openness and compactness. For any prescribed~$y_0\in
A$, compose~$h$ with a fractional linear map from the disk onto the
upper half-plane having its pole at~$h(y_0)$.

\subsection{Rough vorticity traces}
\label{diag:section}

The limiting equations for the pulses involve two losses of
regularity. The vorticity supplied at the wall may be only
square integrable, and the normal velocity may jump in time.
The normal component of the velocity must reflect these
jumps. We therefore seek time continuity only for the tangent
field $v=u-Z$, where $Z=X(b_{\mathrm{nor}})$ carries the normal trace.
Write $\tau=Jn$ and $h_\tau=h\cdot\tau$ on the wall.

On $[0,b]$ fix $\nu>0$, $u_0\in H$ and $F\in L^2_{t,x}$.
For a physical boundary input, $Z$ is a smooth harmonic
gradient in space for almost every time. The pulse limit
may contribute an additional drift. We therefore allow any
$Z\in L^\infty_{t,x}$ vanishing near both endpoints in the
auxiliary equation~\eqref{diag:energy} for $v$. The trace $b_{\mathrm{curl}}$
will act on the tangential component of the velocity test
function.

\begin{lemma}\label{diag:continuity}
For~$b_{\mathrm{curl}}\in L^2_tH^{-1/2}(\partial\Omega)$,
equation~\eqref{diag:energy} below with~$v(0)=u_0$ has a unique
solution~$v\in C_tH\cap L^2_tV$. On bounded sets of the data
$u_0,F,Z,b_{\mathrm{curl}}$ in the spaces above, the solutions satisfy
the Lipschitz estimate~\eqref{diag:estimate} in~$C_tH\cap L^2_tV$,
with the drift difference measured in~$L^2_tL^\infty_x$.
\end{lemma}
\begin{proof}
For $h=J\nabla\psi\in V$, $\psi\in H^2\cap H^1_0$, one has
$h_\tau=\partial_n\psi$. For smooth inputs testing the
vorticity equation with $-\psi$ gives
\begin{equation}\label{diag:energy}
 \langle v_t,h\rangle+\nu(\curl v,\curl h)
 =(F,h)+\nu\langle b_{\mathrm{curl}},h_\tau\rangle
     +(v\otimes v,\nabla h)-((\curl v)Z,\nabla\psi).
\end{equation}
Indeed $-(\curl v,\psi)=(v,h)$, so differentiating this
pairing never requires a time derivative of $Z$.
The Dirichlet test $-\psi$ gives the diffusion term
$\nu(\curl v,\Delta\psi)-\nu\langle b_{\mathrm{curl}},\partial_n\psi\rangle$.
For the transport by $v$, use
$(v\cdot\nabla)v=(\curl v)Jv+\nabla(|v|^2/2)$. The gradient
pairs to zero with the solenoidal tangent test $h$, so that
\[
 ((\curl v)v,\nabla\psi)=((v\cdot\nabla)v,h)
                         =-(v\otimes v,\nabla h).
\]
The contribution of the remaining drift is
$((\curl v)Z,\nabla\psi)$.

For rough data \eqref{diag:energy} prescribes $b_{\mathrm{curl}}$ by duality,
without taking a trace of $\curl v$. For $v\in C_tH\cap L^2_tV$
planar interpolation gives $v\otimes v\in L^2_{t,x}$. By the
trace theorem and boundedness of $Z$, \eqref{diag:energy}
gives $v_t\in L^2_tV'$, so \eqref{well:triple} permits $h=v$.
The quadratic term vanishes, $\|\nabla\psi\|_2=\|v\|_2$
bounds the drift term by $\|Z\|_\infty\|\curl v\|_2\|v\|_2$,
and $\|v_\tau\|_{H^{1/2}}\le C\|v\|_V\le C'\|\curl v\|_2$.
Thus
\[
 (\|v\|_2^2)' +\nu\|\curl v\|_2^2
 \le C_\nu\big(\|F\|_2^2+\|b_{\mathrm{curl}}\|_{H^{-1/2}}^2
 +\|Z\|_\infty^2\|v\|_2^2\big).
\]
Gronwall's inequality now bounds $v$ in $C_tH\cap L^2_tV$
on bounded data sets.

For existence, take an orthonormal basis of Dirichlet
eigenfunctions $e_j$ of $-\Delta$ with eigenvalues $\lambda_j$
in nondecreasing order. Project the equation onto the first
modes of the basis $J\nabla e_j/\sqrt{\lambda_j}$ of $H$.
Integration by parts gives orthonormality in $H$, and the
curl of the $j$th field is $-\sqrt{\lambda_j}e_j$. Thus the
same fields are orthogonal in the curl norm. The projections
are uniformly bounded on $V$, so the Galerkin solutions
satisfy the derivative estimate as well as the energy bound.
The \hyperref[app:compact]{time averaging argument}
for~$V\hookrightarrow H$ gives strong compactness in~$L^2_tH$ and
uniform convergence of each coefficient along a subsequence. The
quadratic flux therefore converges strongly in~$L^1$, identifying
its weak~$L^2$ limit. Weak~$L^2_{t,x}$ convergence of the curls
suffices
in the term with $Z$. The Hilbert triple identity gives
continuity in $H$ and the limiting coefficients give the
initial value.

To obtain uniqueness and stability we compare solutions for
data $(u_{0,j},F_j,b_{\mathrm{curl},j},Z_j)$, allowing the drift to vary as
it does in the pulse approximation. Write $e=v_1-v_2$. In
the difference of the convective terms, transport of $e$
by $v_1$ vanishes when tested against $e$. It remains to
bound
\[
 |((e\cdot\nabla)v_2,e)|
 \le \|\nabla v_2\|_2\|e\|_4^2
 \le C\|v_2\|_V\|e\|_H\|e\|_V.
\]
For the additional drift, split
\[
 (\curl v_1)Z_1-(\curl v_2)Z_2
       =(\curl e)Z_1+(\curl v_2)(Z_1-Z_2).
\]
Pairing the first term with the stream function gradient
for $e$ costs at most $C\|Z_1\|_\infty\|e\|_V\|e\|_H$.
The second costs at most
$C\|Z_1-Z_2\|_\infty\|v_2\|_V\|e\|_H$, which we bound by
$C\|Z_1-Z_2\|_\infty^2+C\|v_2\|_V^2\|e\|_H^2$. Young's
inequality absorbs the remaining terms involving $\|e\|_V$
into the dissipation. The coefficient of $\|e\|_H^2$ is
then bounded by $C_\nu(1+\|Z_1\|_\infty^2+\|v_2\|_V^2)$,
which is integrable in time. Gronwall's inequality gives,
on bounded data sets,
\begin{equation}\label{diag:estimate}
 \|e\|_{C_tH}+\|e\|_{L^2_tV}
 \le C\big(\|e(0)\|_H+\|F_1-F_2\|_{L^2_{t,x}}
 +\|Z_1-Z_2\|_{L^2_tL^\infty_x}+
         \|b_{\mathrm{curl},1}-b_{\mathrm{curl},2}\|_{L^2_tH^{-1/2}}\big).
\end{equation}
In particular, this controls the endpoint~$v(b)$ in~$H$.

For smooth physical inputs supported away from the endpoints,
the tangent velocity so obtained agrees with that from
\eqref{eq:one}, by testing first on the initial free interval
and then in the strong vorticity class. On any interval
where $Z=b_{\mathrm{curl}}=0$, \eqref{diag:energy} reduces to \eqref{eq:weak}.
We may therefore restart the free evolution from the
continuous $H$ value of $v$. On a common final free interval
of positive length,~\eqref{well:delay} then gives stability of
the endpoint in~$V$.
\end{proof}

\subsection{Pulses with zero integral}\label{sec:cell}
Consider a smooth pair $(q,\varphi)$ supported in $\Gamma$
with $\int_{\partial\Omega}q=0$. In Theorem~\ref{main} we
use $q=g-f$. If a pulse of the scalar control has zero time
integral, the potential flow alone would return particles
to their initial positions wherever they stay inside.
Diffusion during the pulse can nevertheless leave vorticity
near the wall. To identify the limiting effect of many
such pulses, we first determine the sign of the first
normal moment left by a single pulse.

We first use units in which $\nu=1$. For general viscosity set
$u(t)=\nu U(\nu t)$, $\vartheta(t)=\nu W(\nu t)$ and
$\alpha(t)=\nu a(\nu t)$. The rescaled force is
$\nu^{-2}F(\cdot/\nu)$ on $[0,\nu T]$ and the initial velocity
is $u_0/\nu$. Since $\int_0^t\alpha=\int_0^{\nu t}a$, this change
preserves the integral and the supremum norm of the primitive.

For a pulse of duration $l^2$ use time $\sigma=t/l^2$
and inward distance $z=d/l$, with the origin of time at the
start of the pulse. We allow any shape $b\in C_c^\infty(0,1)$
for the moment. Freeze the normal profile at a boundary point
and let~$r\in\R$ denote the rescaled outward normal velocity
coefficient. We use the bounded solution~$H_r$ of the half-line problem
\begin{equation}\label{cell:pde}
 \begin{gathered}
 \partial_\sigma H_r=\partial_{zz} H_r+r b(\sigma)\partial_z H_r,
 \\ H_r(\sigma,0)=b(\sigma),\quad H_r(0,z)=0,
 \quad 0\le\sigma\le1,\ z>0 .
 \end{gathered}
\end{equation}
For arclength $s$ and amplitude parameter $A>0$, define
\begin{equation}\label{cell:def}
 M(r)=\int_0^\infty zH_r(1,z)\,dz,\quad
 D_A(s)=A\varphi(s)M(Aq(s)),\quad A>0 .
\end{equation}
When the shape varies we write~$H_r^b$ and~$M_b$. Substitution
in~\eqref{cell:pde} gives
\begin{equation*}
 H_r^{Ab}=A H_{Ar}^b,\qquad M_{Ab}(r)=A M_b(Ar)\,.
\end{equation*}
For $\int_0^1 b=0$ the pulse $(A/l)b(t/l^2)$ of duration
$l^2$ has integral zero. At depth $d=l z$ the leading
vorticity is $(A/l)\varphi(s)H_{Aq(s)}(t/l^2,z)$. Its
first normal moment at the end of the pulse is $lD_A(s)$,
since both the depth and the integration element supply
a factor $l$. We justify this calculation for the nonlinear
problem below.

\begin{lemma}\label{cell:sign}
The function $M$ is smooth. If $b$ is nonzero with integral
zero, then $M(0)=0$ and $rM(r)<0$ for $r\ne0$.
On every bounded parameter interval $H_r$, $\partial_z H_r$ and
all their parameter derivatives are bounded by $C e^{-z}$ for
$0\le\sigma\le1$, with constants depending on the derivative.
\end{lemma}

\begin{proof}
With $S(t)$ the Dirichlet heat semigroup on the half-line,
Duhamel's formula gives
\[
 \begin{gathered}
 H_r(\sigma)=H_0(\sigma)+r\int_0^\sigma
             S(\sigma-v)b(v)\partial_z H_r(v)\,dv,
\\ H_0(\sigma,z)=\int_0^\sigma b'(v)
  \operatorname{erfc}\!\left(\frac z{2\sqrt{\sigma-v}}\right)dv.
 \end{gathered}
\]
The formula for $H_0$ bounds it and its first spatial
derivative with weight $e^z$. Indeed, the derivative of
the complementary error function in the integrand is a
Gaussian times $-1/\sqrt{\pi(\sigma-v)}$, whose singularity
is integrable in time. The reflected Gaussian kernel gives,
for $0<t\le1$,
\[
 \|e^z S(t)f\|_\infty+\sqrt t\,\|e^z\partial_z S(t)f\|_\infty
      \le C\|e^z f\|_\infty
\]
by integration against $e^{|z-y|}$, using the Gaussian decay
also for the differentiated kernel. In the weighted norm for
the function and its first derivative, each iteration thus
costs a time convolution by $C|r|t^{-1/2}$. At time $\sigma$
the $j$-fold integral is bounded by
\[
 (C|r|)^j\frac{\Gamma(1/2)^j\,\sigma^{j/2}}{\Gamma(1+j/2)}
 \le \frac{(C\sqrt\pi|r|)^j}{\Gamma(1+j/2)}
\]
by successive beta integrals. The resulting power series
converges with all parameter derivatives on every bounded
interval of $r$. The exponential weight permits differentiation
of the moment under the integral. Heat regularity gives a classical
solution, with compatibility at zero since $b$ vanishes
there. Uniqueness among bounded solutions follows by applying
the maximum principle to either sign of the difference on
$0<z<R$ with the upper barrier
$\varepsilon\exp(z+(1+|r|\|b\|_\infty)\sigma)$, first taking~$R$
large and then letting~$\varepsilon\downarrow0$. So far the
shape need satisfy no integral condition.
In the following identities one may first cut off at large
$z$.

To determine the sign, we need to retain the effect of
diffusion even though the time integral of the boundary value
vanishes. Put $U(\sigma,z)=\int_z^\infty H_r(\sigma,y)\,dy$,
so that $\int_0^\infty U(1,z)\dd z=M(r)$. Integration of
\eqref{cell:pde} gives
$U_\sigma=U_{zz}+rb U_z$, $U_z(\sigma,0)=-b(\sigma)$.
Direct integration of this equation would leave an unknown
boundary term involving $U(\sigma,0)$. We exponentiate the
primitive so that the boundary terms from diffusion and
drift cancel this dependence. For $W=\exp(rU)$ we obtain
\[
 W_\sigma=W_{zz}+rb W_z-r^2 W H_r^2,\quad
 W_z(\sigma,0)=-rb(\sigma)W(\sigma,0).
\]
Integrating $W-1$ in $z$, the diffusion and drift together
give $-W_z(\sigma,0)+rb(\sigma)(1-W(\sigma,0))=rb(\sigma)$.
Integrating in time from $W(0,z)=1$ and separating the
linear term in $e^{rU(1,z)}-1$ therefore gives
\begin{align}
 rM(r)&=r\int_0^1 b
 -r^2\int_0^1\!\int_0^\infty W H_r^2\,dz\,d\sigma
 -\int_0^\infty\big(e^{rU(1,z)}-1-rU(1,z)\big)\,dz .
 \label{cell:entropy}
\end{align}
Suppose~$b\not\equiv0$ and~$r\ne0$. Since~$W>0$ and the trace of~$H_r$ is nontrivial, the middle term in~\eqref{cell:entropy} is strictly negative. Convexity makes the last term nonpositive. Hence
\begin{equation*}
 r\left(M_b(r)-\int_0^1 b(s)\dd s\right)<0\qquad(r\ne0)\,.
\end{equation*}
Thus~$M_b(r)$ lies below~$\int_0^1 b$ for~$r>0$ and above it for~$r<0$. Continuity gives~$M_b(0)=\int_0^1 b$. For~$b=0$ the solution vanishes identically.
\end{proof}

We shall vary the pulse shape by prescribing the motion of
the boundary in a coordinate system in which the drift has
been removed. Put $B(s)=-\int_0^s b(v)\,dv$, with $s$ now
the time variable. The derivative $rB'=-rb$ cancels the
drift in~\eqref{cell:pde}, giving
\begin{equation}\label{cell:moving}
 \begin{gathered}
 Z(s,x)=H_r(s,x+rB(s)),\quad x>-rB(s),\\
 Z_s=Z_{xx},\quad Z(s,-rB(s))=b(s).
 \end{gathered}
\end{equation}
The initial values are zero. If $\int_0^1 b=0$ the moving
endpoint returns to zero at time one.

\subsection{A common pulse estimate}\label{sec:sparse}

We now justify the use of the linear boundary calculation
for the nonlinear equation. There are two applications. In
one we apply short pulses directly, and in the other we
transport the vorticity at the end of each pulse to separate
packets coming from different parts of the inlet. In both
cases the newly supplied vorticity may have large
$L^2(\Omega)$ norm at individual times.
We subtract the passive contribution of the pulse for just
the duration of that pulse, and estimate the velocity
corresponding to the remainder.

The two effects that survive in the limit are the drift of
the old vorticity and the first normal moment of the new
packet. They give, respectively, a change of drift and a
change of boundary trace in~\eqref{diag:energy}.

At viscosity one fix a smooth normal profile $q$ of integral
zero and put $Y=X(q)$. Write $d$ for distance to the wall.
Take the end of the common free delay as the new time origin
and write~$[0,T]$ for the remaining interval. The vorticity~$w_0$
at this origin belongs to~$L^2(\Omega)$ by
Subsection~\ref{sec:theory}. Take $F\in L^2_{t,x}$ and smooth
background traces $(a q,b_{\mathrm{curl}})$ with smooth approximants
$(a_h q,b_{\mathrm{curl},h})$ converging in $L^2_t C^2$. The traces and their
approximants have common compact time support. Divide a
fixed interior interval into time cells of length $h$.
Require uniform $L^\infty_t C^2$ bounds for the approximants
and uniformly bounded variation in $C^2$ on each cell.

Reserve a fixed number of short time intervals, called slots,
in each cell. Their end times $t_i$ are separated from one
another and from the cell ends by at least $ch$. Each slot
has length $r_i^2$, $0<r_i\le Ch$. During
it add $(b_i q,B_i)$ to the background, with both coefficients
smooth, supported inside the slot and bounded by $C/r_i$.
Write $r=r_i$ when considering one slot. To isolate the
contribution of the pulse, let the passive packet $P_i$ solve
\[
 (\partial_t-\Delta+b_iY\cdot\nabla)P_i=0,\quad
 P_i|_{\partial\Omega}=B_i
\]
from zero in the slot. At $t_i$ transport the full vorticity
by the instantaneous linear operator $\mathcal T_i$ induced
by an area-preserving bijection
$\mathcal F_i:E_i\to\mathcal F_i(E_i)\subset\Omega$, extending
by zero outside the image. Thus $\mathcal T_i$ is an $L^2$
contraction with $\mathcal T_i^*\xi=\mathbf1_{E_i}\xi\circ\mathcal F_i$
under the same convention. Restart with this $L^2$ state.
For ordinary pulses the map is the identity.

Two quantities describe the action of a cell on a smooth
Dirichlet test $\xi$. Displacement of the fluid already present
changes the test by its directional derivative to first order.
The new packet is concentrated close to the wall, where the
first term of the Taylor expansion is $-d\,\partial_n\xi$.
This explains the two different limits in the next lemma.

\begin{lemma}[Pulse convergence]\label{imp:lemma}
For nonidentity motions assume $r_i\asymp h$. Suppose $|\mathcal F_i x-x|\le Ch$, $\Omega\setminus E_i
\subset\{d\le Ch\}$, and for each smooth Dirichlet test $\xi$
\begin{equation}\label{imp:shift}
 \mathcal T_i^*\xi-\xi=hW_i\cdot\nabla\xi+o(h)
                          \quad\text{in }L^2,
\end{equation}
uniformly in the slots, where the $W_i$ are bounded in a
fixed finite-dimensional space of smooth solenoidal fields.
Write $p_i=\mathcal T_iP_i(t_i)$. For every cell $J$ suppose
\begin{align}
 \sum_{t_i\in J}\left(hW_i+Y\textstyle\int b_i\right)
                              &=h\,\Gamma_h(J),\nonumber\\
 \sum_{t_i\in J}(p_i,\xi)&=-h\int_{\partial\Omega}
                D_h(J)\partial_n\xi\,ds+o(h),\label{imp:mom}
\end{align}
with uniform errors for fixed tests. Extend these step functions
by zero. Suppose $\Gamma_h$ converges strongly in time $L^2$
in the indicated finite-dimensional space enlarged by $Y$,
to $\Gamma_*$, and $D_h$ weakly in $L^2_{t,s}$ to $D$. Then the
terminal velocities converge in $V$ to~$v(T)$, where~$v$ solves
\eqref{diag:energy} with~$v(0)=Kw_0$, drift~$Z=aY+\Gamma_*$ and
vorticity trace~$b_{\mathrm{curl}}+D$.
Initial vorticities and forces may vary with the mesh if they
converge strongly to~$w_0$ in~$L^2(\Omega)$ and to~$F$
in~$L^2_{t,x}$, respectively. All traces vanish and no jumps occur
on a common final interval.
\end{lemma}

\begin{proof}
There are~$O(h^{-1})$ slots, so a term of order~$h$ per slot
can survive in the limit. We isolate the two contributions
in~\eqref{imp:mom} and show that the remaining errors sum
to~$o(1)$. Compactness and uniqueness then identify the limit.
The common final free interval gives convergence in~$V$.
\step{Bounds on the vorticity supplied by one pulse}
Set $z=\vartheta-P_i$ during the $i$th slot and $z=\vartheta$
outside the slots, taking right limits at the instants of
transport. At $t_i$ the subtraction ends, so the new value
includes the transported packet $p_i$. We estimate $v=Kz$.
During a slot the diffusive length is $r$, and the displacement
due to the drift $b_iY$ is bounded by $Cr$ since
$\int|b_i|\le Cr$. Thus~\eqref{pass:barrier} and
\eqref{theory:strip} give
\[
 |P_i|\le Cr^{-1}e^{-cd/r},\quad
 \|KP_i\|_\infty\le C,\quad \|P_i\|_{L^2_tL^4_x}\le Cr^{1/4}.
\]
Indeed, on $kr\le d<(k+1)r$ the amplitude is bounded by
$Cr^{-1}e^{-ck}$. The corresponding velocity is bounded by
$C(k+1)e^{-ck}$, which is summable. Spatial integration
gives $\|P_i\|_4\le Cr^{-3/4}$, and the square root of the
slot duration contributes the remaining factor $r$. The
same exponential estimate holds with distance to the
boundary source in place of $d$.

The bound $Cr^{1/4}$ alone is too large to sum over
$O(h^{-1})$ slots when $r$ is comparable to $h$. We shall
use it in the equation for the velocity, where passing from
$L^2$ to $L^1$ in time on a slot gains a further factor $r$.
The transported packet requires a separate estimate,
\begin{equation}\label{imp:packet}
 \|Kp_i\|_2^2\le Ch,\quad \|\Delta_D^{-1}p_i\|_2\le Ch .
\end{equation}
By area preservation $\|p_i\|_1\le C$, since the original
mass in the $k$th strip is at most $Ce^{-ck}$. Its surviving
part is carried to depth at most $(k+1)r+Ch$ for a nonidentity
motion and stays within depth $(k+1)r$ otherwise. In the
first case $r\asymp h$, so in either case the depth is at
most $C(k+1)r$. The stream function barrier of
Subsection~\ref{sec:theory} therefore gives
\[
 \|\Delta_D^{-1}p_i\|_\infty
 \le C\sum_{k\ge0}((k+1)r)^2 r^{-1}e^{-ck}\le Cr .
\]
This proves the potential bound and, by integration by parts,
$\|Kp_i\|_2^2=-(p_i,\Delta_D^{-1}p_i)\le Cr$.

\step{Controlling the vorticity during a slot by the preceding interval}
Put $A_i=1+\sup_{\text{slot}}\|z\|_2$, taking the left limit
at $t_i$. A space-time energy bound alone does not control
these suprema on slots of length $O(h^2)$. We therefore
estimate each one from the preceding interval, where the vorticity
is governed by the background equation for a time of order
$h$. Choose disjoint such intervals $J_i^-$ of length $c_1h$
ending at the slot beginnings in the same cell. We claim
\begin{equation}\label{imp:sample}
 h A_i^2\le C\left(h+\int_{J_i^-}\|z\|_2^2\right).
\end{equation}
Indeed, subtracting the passive equation removes the boundary
term $B_i$ and also the transport of $P_i$ by $b_iY$. On the
slot the remainder satisfies
\[
 z_t-\Delta z+
 ((a_h+b_i)Y+K(z+P_i))\cdot\nabla z
   =\curl F-\Div((a_hY+K(z+P_i))P_i).
\]
In the preceding interval put $b_i=P_i=0$. Extend $b_{\mathrm{curl},h}$ along
the normals with a fixed normal cut-off and denote the lift
by $g_h$. From any $s\in J_i^-$ to the left limit at $t_i$,
put $U=z-g_h$ and $S=\sup\|U\|_2$ on this interval. Testing
with $U$ cancels its transport by zero trace. The terms
$\partial_tg_h$ and $b_iY\cdot\nabla g_h$ are bounded in
$L^1_tL^2_x$ by the variation bound on the cell and
$\int|b_i|\le Cr$. The remaining terms involving $g_h$ are
bounded by $C(1+S)$ in $L^\infty_tL^2_x$. For the extra flux,
H\"older's inequality gives
\[
 \|(a_hY+K(z+P_i))P_i\|_{L^2_{t,x}}
 \le C(1+S)\|P_i\|_{L^2_tL^4_x}\le Cr^{1/4}(1+S),
\]
since $K:L^2\to L^4$ and $KP_i$ is uniformly bounded.
Pairing this flux and the force with derivatives of $U$
and absorbing the gradient terms into the dissipation gives
\[
 S^2\le C\big(1+\|z(s)\|_2^2+\|F\|_{L^2_{t,x}}^2
                   +S+(h+r^{1/2})(1+S^2)\big).
\]
Absorb the linear term by Young's inequality and then the small
quadratic term. Since $A_i\le C+S$, averaging over $s$ proves
\eqref{imp:sample}.

\step{Controlling the velocity across the transport times}
We now test the equation for the auxiliary velocity $v$.
Relative to~\eqref{diag:energy} with the background traces
there is, during the slot, an additional flux paired against
$-\nabla\xi$ for the velocity test $J\nabla\xi$. It is
\[
 b_i Y z+R_i,\quad
 R_i=(KP_i)z+(a_hY+K(z+P_i))P_i .
\]
The first product in $R_i$ costs $Cr^2 A_i$ in $L^1_tL^2_x$.
For the second, the preceding $L^2_{t,x}$ bound supplies a
further factor $r$ on passage to $L^1$ in time. Consequently
$\|R_i\|_{L^1_tL^2_x}\le Cr^{5/4}A_i$, whereas
$\|b_iYz\|_{L^1_tL^2_x}\le Cr A_i$.

At time $t_i$ put $z_i=z(t_i-)$. The old vorticity is
transported by $\mathcal T_i$ and the term we subtracted
during the slot is restored in its transported position.
Thus
\[
 v(t_i+)-v(t_i-)=K(\mathcal T_i z_i-z_i)+Kp_i .
\]

The first summand has norm at most $Ch A_i$. Indeed, for
$\xi\in H^1_0$ extended by zero, tile the plane by squares
of side $h$. Each square and the images of its survivors
lie in a fixed enlargement. By area preservation the integral
of $|\xi(\mathcal F_i x)-\xi(x)|^2$ over these survivors is
at most four times the integral of the squared deviation
from the mean on the enlargement. Apply Poincar\'e and sum
using bounded overlap. The discarded strip costs
$Ch\|\nabla\xi\|_2$ in $L^2$ by zero trace, giving
$\|\mathcal T_i^*\xi-\xi\|_2\le Ch\|\nabla\xi\|_2$. Pairing
with $z_i$ proves the bound by $\|Kf\|_2=\|f\|_{H^{-1}}$.

For the second summand the estimate
$\|Kp_i\|_2=O(\sqrt h)$ would be too large to sum over the
jumps. In the energy difference its square is summable, and
the cross term with the transported old velocity has the
better bound
\[
 |(K\mathcal T_i z_i,Kp_i)|
 =|(\mathcal T_i z_i,\Delta_D^{-1}p_i)|
 \le Ch A_i
\]
by~\eqref{imp:packet}. Expanding the squared norm now bounds
the increase in $\|v\|_2^2$ across the jump by
\[
 Ch A_i\|v(t_i-)\|_2+Ch^2 A_i^2+Ch A_i+Ch .
\]
To combine the continuous and instantaneous contributions,
put $\mathcal E(t)=\sup_{s\le t}\|v(s)\|_2^2+\int_0^t\|z\|_2^2$.
The kinetic energy test gives
\[
 \mathcal E(t)\le C\left(1+\int_0^t\mathcal E+
   \sum_i h\big(A_i M_i+A_i+1+h A_i^2\big)\right),
\]
where we sum over started slots and $M_i$ is the supremum
of $\|v\|_2$ on the slot up to $t$, including its left limit
at $t_i$ if reached. Indeed the background terms are bounded
as in Subsection~\ref{diag:section} and the rest by the flux
and jump estimates above.

The disjoint preceding intervals in~\eqref{imp:sample} give
$\sum h A_i^2\le C(1+\mathcal E(t))$. The velocity suprema
are controlled by the intervals \emph{after} the slots, since
$\mathcal E$ is nondecreasing. Integrating it over disjoint
intervals of length $c'h$ following the completed slots, with
a separate bound $Ch\mathcal E(t)$ for the last started
slot, gives
\[
 \sum h M_i^2\le C\left(\int_0^t\mathcal E(s)\dd s+h\mathcal E(t)\right).
\]
\figref{sampling} compares the intervals used for the two estimates.

\begin{plate}
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line cap=round,
  line join=round,inner sep=1pt]
  \draw[ink!70,thin] (0,1.70) -- (0,1.92) (14.75,1.70) -- (14.75,1.92);
  \draw[ink!70,<->,thin] (0,1.81) -- node[fill=white,inner xsep=5pt] {cell $J$ of length $h$} (14.75,1.81);
  \draw[ink,semithick] (0,-.13) -- (0,.13) (0,0) -- (11.80,0);
  \draw[ink!55,densely dashed] (12.50,0) -- (14.75,0);
  \draw[ink!55] (14.75,-.13) -- (14.75,.13);
  \foreach \xx/\ii in {0/i,7.8/{i+1}}{
    \begin{scope}[xshift=\xx cm]
      \filldraw[draw=sea,fill=sea!12] (.55,-.27) rectangle (3.30,.27);
      \node[sea] at (1.925,0) {$J_{\ii}^-$};
      \node[sea] (prior) at (1.65,1.01) {$h+\int_{J_{\ii}^-}\|z\|_2^2$};
      \node[sea] (sample) at (4.0,1.01) {$hA_{\ii}^2$};
      \draw[sea,semithick,->] ([xshift=2pt]prior.east) -- ([xshift=-2pt]sample.west);
    \end{scope}
  }
  \filldraw[draw=rust,fill=rust!12] (4.70,-.27) rectangle (7.45,.27);
  \node[rust] at (6.075,0) {$c'h$};
  \filldraw[draw=ink,fill=ink!15] (3.30,-.27) rectangle (4.70,.27);
  \node at (4,0) {$r_i^2$};
  \draw[ink,thick] (4.70,.37) -- (4.70,-.37) node[below=1pt] {$t_i$};
  \node[rust] (energy) at (6.15,-1.33) {$\int_{t_i}^{t_i+c'h}\mathcal E(s)\dd s$};
  \node[rust] (completed) at (4,-1.33) {$hM_i^2$};
  \draw[rust,semithick,->] ([xshift=-2pt]energy.west) -- ([xshift=2pt]completed.east);
  \filldraw[draw=ink,fill=ink!15] (11.10,-.27) rectangle (11.80,.27);
  \draw[ink!55,densely dashed] (11.80,.27) -- (12.50,.27) -- (12.50,-.27) -- (11.80,-.27);
  \draw[ink,thick] (11.80,.37) -- (11.80,-.37) node[below=1pt] {$t$};
  \fill[ink] (11.80,0) circle (1.55pt);
  \node[below=2pt,ink!75] at (12.50,-.32) {$t_{i+1}$};
  \node[rust] at (11.80,-1.33) {$hM_{i+1}^2\le h\mathcal E(t)$};
\end{tikzpicture}
\figcap{sampling}{One cell with enlarged slots. Arrows point towards the samples.
Averaging over $J_i^-$ of length $c_1h$ controls $A_i$, including the left
limit at $t_i$. Since $\mathcal E$ is nondecreasing, averaging over the following
interval controls $M_i$. For the unfinished slot we use $\mathcal E(t)$.}
\end{plate}
In the energy inequality use
$A_i(M_i+1)\le\epsilon A_i^2+C_\epsilon(M_i^2+1)$.
Choose $\epsilon$ small enough to absorb the resulting
multiple of $\mathcal E(t)$ from the first sum, then $h$
small enough to absorb the remaining terms proportional to
$h\mathcal E(t)$. Gronwall's inequality gives $\mathcal E(T)\le C$.

\step{Compactness of the auxiliary velocities}
The auxiliary velocities $v=Kz$ have uniformly bounded
variation in $V'$. Indeed, the background equation gives an
$L^2_t V'$ bound by planar interpolation, the additional
fluxes are summable since $\sum r_i A_i\le C$, and the
jumps of the auxiliary velocity cost $Ch(A_i+1)$ in $V'$
by \eqref{imp:packet}, since
$|(Kp_i,u)|\le\|\Delta_D^{-1}p_i\|_2\|\curl u\|_2$ for $u\in V$.

Apply the \hyperref[app:compact]{time averaging argument}
to~$V\hookrightarrow H$. This time the variation bound includes the
jumps. Along a subsequence the auxiliary velocities converge
strongly in~$L^2_tH$, weakly in~$L^2_tV$ and weakly-$*$
in~$L^\infty_tH$.
Write $v_h,z_h$ for the auxiliary fields along this subsequence,
with limits $v$ and $z=\curl v$. Thus $z_h\rightharpoonup z$
in $L^2_{t,x}$ and the quadratic tensors converge in $L^1_{t,x}$
by strong velocity convergence. Since $a_h q\to a q$ in
$L^2_t C^2$ and the harmonic lift is linear and continuous on
the span of $q$, $a_hY\to aY$ in $L^2_tL^\infty_x$ (also
for $q=0$, when $Y=0$). This suffices to pass to the limit
in the product with $z_h$.

\step{Recovering the drift and the boundary trace}
The remainders $R_i$ disappear since
$\sum r_i^{5/4}A_i\le(\max r_i)^{1/4}\sum r_iA_i=o(1)$.
For a smooth Dirichlet test $\xi$, the drift during the slots
and the instantaneous transport of the old vorticity together
contribute to the vorticity equation the expression
\[
 \sum_i\left(\int b_i(t)(z_h(t),Y\cdot\nabla\xi)\,dt
             +h(z_h(t_i-),W_i\cdot\nabla\xi)\right)+o(1).
\]
Indeed, the total error in~\eqref{imp:shift} is bounded by
$o(h)\sum_i A_i=o(1)$ by Cauchy--Schwarz and the bound for
$\sum hA_i^2$.

Weak convergence in space and time does not control values at
the individual transport times. We show that in both terms
$z_h$ can be replaced by its mean over the whole cell.
Expand $Y,W_i$ in a fixed basis with uniformly bounded
coefficients. First replace a basis field dotted with
$\nabla\xi$ by a smooth compactly supported spatial test $\eta$.
On each cell the oscillation of
$(z_h,\eta)=-(v_h,J\nabla\eta)$ is bounded by its variation
there. Since each cell contains a bounded number of slots of
weight $O(h)$, the total error for this test is at most $Ch$
times its total variation, hence tends to zero. For a general
$L^2$ test differing from $\eta$ by $\delta$ in norm, the
additional error is at most
\[
 C\delta\left(\sum_i h A_i+\int_0^T\|z_h(t)\|_2\dd t\right)
 \le C'\delta .
\]
Density thus gives the desired replacement.

Freeze a smooth time multiplier $\rho$ at the cell centres
and denote the result by $\rho_h$. This costs $O(h)$ even
for the packets since $|(p_i,\xi)|\le Ch$ by \eqref{imp:packet}.
The first line of \eqref{imp:mom} now gives
\[
 \int_0^T\rho_h(z_h,\Gamma_h\cdot\nabla\xi)\,dt
   \longrightarrow \int_0^T\rho(z,\Gamma_*\cdot\nabla\xi)\,dt
\]
by strong convergence of $\rho_h\Gamma_h$ in $L^2_tL^\infty_x$.
The drift and packet terms both change sign in the velocity
equation since
$(v_h,J\nabla\xi)=-(z_h,\xi)$. The drift contributes
$-\int_0^T\rho(z,\Gamma_*\cdot\nabla\xi)\,dt$, while for
the packets the second line of \eqref{imp:mom} and weak
convergence of $D_h$ give
$+\int_0^T\int_{\partial\Omega}\rho D\partial_n\xi\,ds\,dt$,
as in \eqref{diag:energy}.
The bounds on~$W_i$ and~$\int|b_i|\le Ch$ give~$\Gamma_*\in
L^\infty_{t,x}$. Taking Dirichlet eigenfunctions for~$\xi$
gives~\eqref{diag:energy} with~$Z=aY+\Gamma_*$ and trace~$b_{\mathrm{curl}}+D$ on a
dense span of velocity tests in~$V$. Since~$v\in L^\infty_tH\cap
L^2_tV$, planar interpolation gives~$v\otimes v\in L^2_{t,x}$. Thus
all terms on the right act in~$L^2_tV'$ as in
Subsection~\ref{diag:section}. By density~$v_t\in L^2_tV'$
and~\eqref{well:triple} gives~$v\in C_tH$. Tests with~$\rho(0)\ne0$
and~$\rho(T)=0$ now identify the initial value~$v(0)=Kw_0$. Uniqueness
identifies the limit.

To recover the terminal norm we use the common final interval
on which $v_h$ is the actual freely evolving velocity. Strong
space-time convergence gives a further subsequence converging
in $H$ at some interior time of this interval. Free
regularisation over the remaining positive time gives
convergence at $T$ in $V$. The argument applies to every
subsequence, proving convergence for the whole sequence.
It also gives uniformity on compact families whenever the
hypotheses hold along converging sequences of parameters.
\end{proof}

\step{Superposing scalar pulses of zero integral}
We first apply the lemma without moving the packets.
Since the time integral of each pulse is zero, the drift
of the old fluid has no additional term in the limit. To
prescribe the size of a new boundary contribution we vary
the duration of the pulse. Different slots may use different
vorticity profiles, and the smooth background $b_{\mathrm{curl}}$ can be
chosen independently of $a$. By the scaling of~\eqref{cell:pde},
we can absorb each amplitude~$A_j>0$ into its shape by putting
$\widetilde b_j=A_j b_j$. This leaves the pulse unchanged and gives
$\phi_j M_{\widetilde b_j}(q)=A_j\phi_j M_{b_j}(A_j q)$.

\begin{theorem}\label{sparse:main}
Use viscosity one, $u_0\in H$ and $F\in L^2_{t,x}$.
For a fixed smooth zero-mean normal profile $q$,
take finitely many smooth vorticity profiles~$\phi_j$ and
shapes~$\widetilde b_j\in C_c^\infty(0,1)$ of integral zero.
With~$M_{\widetilde b_j}$ from~\eqref{cell:def} put
$D_j=\phi_j M_{\widetilde b_j}(q)$. Given smooth backgrounds
$(a q,b_{\mathrm{curl}})$ and smooth functions $g_j\ge0$, all compactly supported
in time, the terminal velocity for
\begin{equation}\label{sparse:law}
                (a q,b_{\mathrm{curl}}+\sum_j g_j D_j)
\end{equation}
is a $V$ limit using the background with disjoint pulses along
$(q,\phi_j)$ added to it. Each pulse has integral zero and the
primitive of their scalar sum tends uniformly to zero. The
coefficients are continuous in the time functions, with common
compact time support. The conclusion is uniform on compact sets
of data and smooth inputs with common compact time support.
In particular if $b_{\mathrm{curl}}=a\varphi$ and all $\phi_j=\varphi$, only
the original scalar profile is used.
\end{theorem}
\begin{proof}
Choose a closed interval in $(0,T)$ containing the prescribed
supports in its interior and divide it into cells of length
$h$. For $m$ shapes place one slot per shape in each cell,
ending at fraction $j/(m+1)$ of the cell for shape $j$.
Recall that the first normal moment left by a pulse of duration
$r_i^2$ is to leading order $r_i D_j$. To produce the
contribution $h g_j(t_i)D_j$ set
\[
 r_i=h(g_j(t_i)+h),\quad
 b_i(t)=\frac{1}{r_i}\widetilde b_j
                \left(1+\frac{t-t_i}{r_i^2}\right),\quad
 B_i=b_i\phi_j .
\]
The added~$h$ keeps the widths positive even at zeros of the
coefficient, so the time rescaling depends continuously on
it at fixed mesh. Take $\mathcal T_i=\mathrm{Id}$. In the
boundary strip, with $s$ arclength and $\chi$ a fixed depth cutoff
equal to one near zero, compare $P_i$ with
\[
 \frac{1}{r}\chi(d)\phi_j(s)
 H_{q(s)}^{\widetilde b_j}\big(1+(t-t_i)/r^2,d/r\big),
\]
with~$H$ as in~\eqref{cell:pde}. This gives the correct
initial and boundary values. In
$\partial_t-\Delta+b_iY\cdot\nabla$ the terms of order
$r^{-3}$ cancel by the half-line equation, since the normal
drift satisfies $Y\cdot\nabla d=-q(s)+O(d)$. The remaining
normal drift error costs $Cr^{-3}d e^{-cd/r}$, which is
bounded by $Cr^{-2}e^{-c'd/r}$ for $0<c'<c$. The curvature
term has just one normal derivative, and tangential
differentiation acts on smooth coefficients and on the
parameter of $H$. Thus the weighted estimates of
Subsection~\ref{sec:cell} give the same bound for all
remaining terms, including derivatives of the cutoff.

Let~$\mathcal R_i$ be the difference between~$P_i$ and this
approximation. Comparison over time~$r^2$ gives~$|\mathcal R_i|\le
C$, while the passive estimate and the decay of~$H$ give~$|\mathcal
R_i|\le Cr^{-1}e^{-c'd/r}$. Taking the geometric mean yields
\begin{equation*}
 |\mathcal R_i|\le Cr^{-1/2}e^{-c'd/(2r)},\qquad
 \int_\Omega d\,|\mathcal R_i|\dd x\le Cr^{3/2}\,.
\end{equation*}
For a smooth Dirichlet test~$\xi$ the
expansion~$\xi=-d\,\partial_n\xi+O(d^2)$ and the area
factor~$1+O(d)$ give errors of order~$r^2$ against the approximate
profile. Hence, uniformly in the slots,
\begin{equation*}
 (p_i,\xi)=-r\intb D_j\,\partial_n\xi\dd s+O_\xi(r^{3/2})\,.
\end{equation*}
Take $W_i=0$. On each cell $J$ the choice
$D_h(J)=\sum_{t_i\in J}(r_i/h)D_{j(i)}$, where $j(i)$
denotes the shape of slot $i$, gives \eqref{imp:mom} with
$\Gamma_h=0$, since each pulse has integral zero. The step
functions converge uniformly to $\sum_j g_j D_j$. The
scalar primitive is $O(r_i)$ on each slot and zero elsewhere.
At fixed mesh the positive widths ensure continuous dependence
in the smooth topology. Apply Lemma~\ref{imp:lemma} after a
common free delay preceding the mesh and all background inputs.
Along convergent sequences of data and inputs, the curls
after this delay converge in $L^2$ by Subsection~\ref{sec:theory}
and the endpoints for~\eqref{sparse:law} converge in $V$.
This gives the asserted uniformity by compactness.
\end{proof}

\subsection{The cone of pulse directions}\label{sec:localizer}

Theorem~\ref{sparse:main} allows us to add nonnegative
multiples of the boundary corrections produced by individual
pulses. We now determine how much freedom remains when every
pulse uses the same pair $(q,\varphi)$. Write $M_b$ for the
first moment in~\eqref{cell:def} for shape $b$. In
$L^2(\partial\Omega)$ let $\mathcal C$ be the closure of
the finite nonnegative linear combinations of
\[
        \varphi M_b(q),\quad
        b\in C_c^\infty(0,1),\quad \int_0^1 b=0 .
\]
Each multiplier $H$ of $\varphi$ depends only on $q$.
For $b\ne0$, Lemma~\ref{cell:sign} gives $H(0)=0$ and
$rH(r)<0$ for $r\ne0$. For $b=0$ the multiplier vanishes.
We shall show that, up to closure, its size can be prescribed
independently on the two half-lines. In the following result
$F$ denotes a function of the normal profile.

\begin{theorem}\label{localizer:cone}
For either sign $\sigma$ and every continuous nonnegative function
$F$ compactly supported in $(0,\infty)$ and extended by zero,
\begin{equation}\label{localizer:ray}
                    -\sigma\varphi F(\sigma q)\in\mathcal C .
\end{equation}
There is no sign assumption on the smooth real profiles $q,\varphi$.
\end{theorem}

\begin{proof}
Consider first the half-line $q>0$. The direct construction
of a pulse selecting a narrow interval of values of $q$
would require close control of both transport and diffusion.
Instead we use the moving boundary in~\eqref{cell:moving} to
remove a prescribed fraction of a diffusing distribution
several times. A single change of the boundary position can
remove all mass to its left. If the distribution is Gaussian,
the fraction retained is then a Gaussian tail probability.

Write $\Phi$ for the standard normal distribution function
and $q_+=\max(q,0)$. With two standardised cut thresholds
we shall obtain in $\mathcal C$ the functions
\[
        -\varphi\, q_+\, \Phi(q)^k(1-\Phi(q))^{n-k},
                       \quad 0\le k\le n .
\]
To obtain a product of probabilities we have to allow for
the fact that each cut changes the subsequent distribution.
By choosing successive diffusion times with widely separated
scales we make the corresponding Gaussian variables
asymptotically independent. The products will then permit
Bernstein approximation with nonnegative coefficients.

\step{Preparing a concentration on one side of the wall}
In~\eqref{cell:moving} prescribe the primitive $B$, so
the heat equation holds on $x>-rB$ and $b=-B'$. For each
change of level rescale the smooth transition
$P(t)=\int_{-\infty}^t\psi$
to the corresponding time interval, with $\psi\in C^\infty(\R)$
positive on $(0,1)$, zero elsewhere and of integral one.
Starting at $s=1/2$, raise $B$ from zero to $d>0$ in time
$\delta$. Allow time $\sqrt\delta$ for each subsequent
change, returning $B$ to zero before time one. After the
normalisation below these slower transitions contribute
vanishing boundary values, while the first creates a strip
for positive drift parameter.

The two time scales play different roles. For
$V=-\delta Z/d^2$, extended by zero outside the moving
half-line, the boundary value during the first transition
is $\psi((s-1/2)/\delta)/d$. During any subsequent transition
the velocity of the wall is only $O(\delta^{-1/2})$, so
the boundary value of $V$ is $O(\sqrt\delta)$ for fixed
levels and $d$. For bounded $r$, comparison with $Ce^{s-x}$
gives a common bound and an exponential tail.

For $r>0$ the first change leaves, in the limit $\delta\to0$,
a strip of density
\[
       W(x)=d^{-1}\psi\big(P^{-1}(-x/(rd))\big)
                        \quad(-rd<x<0),
\]
extended continuously by zero. Indeed, as the wall moves
from $0$ to $-rd$, a point $x$ in this interval first enters
the half-line at the fraction $P^{-1}(-x/(rd))$ of the
transition time. The function $W$ therefore agrees with
the prescribed value at every point of the moving wall and
vanishes on the initial half-line. Its whole-line heat
evolution stays uniformly close to $W$ over this short
time by uniform continuity. Comparison gives the asserted
limit. Changing variables $x=-rdP(t)$ shows that the mass
is $c_0r$, where $c_0=\int_0^1\psi^2$.

For $r\le0$ the limit is zero. In this case the final
half-line $x>x_0=-rd$ is contained in every earlier one.
On this fixed half-line the initial value vanishes and
the boundary value is bounded. Compare with
$C\exp((s-1/2)/\delta-(x-x_0)/\sqrt\delta)$.
The tail bound gives both conclusions in $L^2(\R)$.
\figref{admission} shows why the two signs give different limits.

\begin{plate}
\begin{tikzpicture}[font=\small,>=Stealth,text=ink,line cap=round,
  line join=round,inner sep=2pt]
  \foreach \shiftx/\endx/\sign in {0/.65/>,7.65/4.65/<}{
    \begin{scope}[xshift=\shiftx cm]
      \def\wall{(2.65,0) .. controls (2.65,1.36) and (\endx,1.64) .. (\endx,3)}
      \fill[sea!9] \wall -- (6.28,3) -- (6.28,0) -- cycle;
      \ifdim\endx cm<2.65cm
        \fill[sea!32] \wall -- (2.65,3) -- cycle;
        \draw[sea,densely dashed] (2.65,0) -- (2.65,3);
        \draw[ink!65,thin] (2.65,3) -- (6.28,3);
        \draw[sea,very thick] (.65,3) -- (2.65,3);
        \node[sea,above=2pt] at (1.65,3) {new strip};
        \draw[ink!65,densely dotted,semithick] (0,1.50) -- (1.65,1.50) -- (1.65,0);
        \draw[ink,semithick] (1.65,1.50) -- (1.65,3);
        \node[below=2pt] at (1.65,0) {$x$};
        \node[above=1pt] at (.61,1.50) {entry};
        \node[sea] at (4.47,1.5) {$x>0$};
      \else
        \fill[ink!11] \wall -- (4.65,0) -- cycle;
        \draw[sea,densely dashed] (4.65,0) -- (4.65,3);
        \draw[sea,very thick] (4.65,3) -- (6.28,3);
        \node[sea,above=2pt] at (5.47,3) {final half-line};
        \node[sea] at (5.47,1.5) {$x>-rd$};
      \fi
      \draw[ink!65,thin] (0,3) -- (\endx,3);
      \draw[ink,->] (0,0) -- (6.55,0) node[right] {$x$};
      \draw[ink,->] (0,0) -- (0,3.5) node[left=1.5pt] {$t$};
      \draw[ink] (-.07,3) -- (0,3) node[left=2pt] {$1$};
      \node[left=2pt] at (0,0) {$0$};
      \draw[ink] (2.65,.06) -- (2.65,-.06) node[below] {$0$};
      \draw[ink] (\endx,.06) -- (\endx,-.06) node[below] {$-rd$};
      \draw[rust,line width=1.15pt] \wall;
      \node at (.89,.53) {$r\sign0$};
    \end{scope}
  }
  \filldraw[ink,draw=white,line width=.55pt] (1.65,1.5) circle (2pt);
\end{tikzpicture}
\figcap{admission}{First transition, with $t=(s-1/2)/\delta$ increasing upwards.
Shading marks $x>-rdP(t)$, with the wall drawn schematically. For $r>0$ a fixed
$x$ in the new strip enters at $t=P^{-1}(-x/(rd))$. For $r<0$ the final half-line
lies in every earlier one. At the end of this transition the mass of $V$
tends to $c_0\max(r,0)$ as $\delta\downarrow0$.}
\end{plate}

Each later transition acts in the limit by restriction to
the new half-line, with zero extension whenever the half-line
expands. Indeed, the boundary contribution tends to zero by
comparison and the tail bound. For zero boundary data the
$L^2$ energy estimate gives contraction, since the term due
to motion of the integration endpoint is proportional to
the squared boundary value. Thus it suffices to check the
claim on two classes of initial data.

For smooth data compactly supported inside both half-lines,
comparison with the stationary data costs at most
$\sqrt\delta$ times the supremum of the second derivative,
with convergence also in $L^2$ by the exponential tails.
For data supported in the removed region, the whole-line
heat evolution of their absolute value dominates the solution
in absolute value and tends to zero in $L^2$ on the surviving
region. Density and contraction extend the rule to converging
data. Between changes we use Dirichlet heat evolution, strongly
continuous also at time zero.

\step{Choosing the cut times to obtain independent Gaussian limits}
Fix $0<u_1<\cdots<u_n<1/2$, signs $\epsilon_i=\pm1$ and
$D>\max(1,d)$. Immediately after creating the strip,
raise $B$ to $D$. At each time $1/2+u_i$ move it to
$\epsilon_i\sqrt{2u_i}$ and back, and return it to zero
on $[1-2\sqrt\delta,1-\sqrt\delta]$. Take $\delta$ so small
that all changes are disjoint. This choice of $B$ gives a
smooth pulse $b$ of integral zero. With $r=q$,
its generator multiplied by $\delta/d^2$ is $-\varphi$ times
the final first moment of $V$, since $B(1)=0$.

For $r>0$ first let $\delta\to0$ to make the changes of level
instantaneous cuts. Then let $D\to\infty$, so that between
cuts the reflected kernel above $-rD$ increases to the free
heat kernel. Finally let $d\to0$ to concentrate the strip
into mass $c_0r$ at zero. The limiting first moment is
\[
 c_0r\,\mathbb E\left[(X_{1/2})_+
 \prod_i\mathbf1_{\{X_{u_i}/\sqrt{2u_i}>-\epsilon_i r\}}\right],
\]
where $X$ starts at zero and has independent centred Gaussian
increments of variance twice the elapsed time. Indeed, the
heat kernel over a time interval of length $u$ is the
density of a centred normal variable of variance $2u$.
At time $u_i$ a point survives precisely when
$X_{u_i}>-\epsilon_i r\sqrt{2u_i}$, and the final cut at
zero leaves the positive part in the first moment. Thus
the expectation writes the successive heat convolutions
and restrictions as a single integral.

Each cut has boundary of Gaussian measure zero. For convergence
of first moments we use the uniform exponential tail for
the first limit. Thereafter the uncut free heat evolution
of the strip dominates the surviving density. Since the strip
has mass $c_0r$ and is supported to the left of zero, its
positive first moment after time $1/2$ is at most
$c_0r\,\mathbb E[(X_{1/2})_+]$. This domination gives convergence
also in boundary $L^2$, since $q$ and $\varphi$ are bounded.

Set~$u_i=\eta^{n+1-i}/2$ for~$1\le i\le n+1$, so~$u_{n+1}=1/2$. By
independent increments the vector of standardised
positions~$X_{u_i}/\sqrt{2u_i}$ has the law of
\begin{equation*}
 Y_1=N_1,\qquad Y_i=\sqrt\eta\,Y_{i-1}+\sqrt{1-\eta}\,N_i
 \quad(2\le i\le n+1)\,,
\end{equation*}
where the~$N_i$ are independent standard normals.
As~$\eta\downarrow0$, each~$Y_i$ tends almost surely to~$N_i$. The
thresholds have zero Gaussian measure and~$|Y_{n+1}|\le\sum_i|N_i|$,
so dominated convergence makes the expectation factorise. With~$k$
positive signs the factors are~$\mathbb E[(X_{1/2})_+]$, $k$ copies
of~$\Phi(r)$ and~$n-k$ copies of~$1-\Phi(r)$
(see \figref{gauss} for $n=2$, $k=1$). Dividing
by~$c_0\mathbb E[(X_{1/2})_+]$ gives the required products, with
zero contribution for~$r\le0$.

\begin{plate}
\begin{tikzpicture}[font=\small,text=ink,>=Stealth,line join=round]
\foreach \dx/\rho/\headtext in {0/.8/{\eta=0.64},5.13/.2/{\eta=0.04},10.26/0/{\eta\downarrow0}}{
 \begin{scope}[xshift=\dx cm,x=.79cm,y=.79cm]
   \node at (0,3.02) {$\headtext$};
   \fill[sea!17] (-.6,.6) rectangle (2.52,2.52);
   \draw[ink!35,thin] (-2.52,2.52)--(2.52,2.52)--(2.52,-2.52);
   \draw[ink,->] (-2.52,-2.52)--(2.75,-2.52) node[below left=2pt,inner sep=1.6pt] {$Y_1$};
   \draw[ink,->] (-2.52,-2.52)--(-2.52,2.74) node[left=1.6pt,inner sep=1.5pt] {$Y_2$};
   \foreach \lev in {.76,1.48,2.20}{
     \draw[ink,line width=.55pt] plot[domain=0:360,samples=121,variable=\t]
       ({\lev*cos(\t)},{\lev*(\rho*cos(\t)+sqrt(1-\rho*\rho)*sin(\t))})--cycle;}
   \draw[rust,thick,densely dashed] (-.6,2.52)--(-.6,-2.52) node[below=1pt,inner sep=1.5pt] {$-r$};
   \draw[rust,thick,densely dashed] (2.52,.6)--(-2.52,.6) node[left=1pt,inner sep=1.5pt] {$r$};
   \draw[ink] (0,-2.52)--(0,-2.62) node[below,inner sep=1pt] {$0$};
   \draw[ink] (-2.52,0)--(-2.62,0) node[left,inner sep=1pt] {$0$};
   \fill[ink] (0,0) circle (1.25pt);
 \end{scope}}
\end{tikzpicture}
\figcap{gauss}{Two cuts with signs $+1,-1$, illustrated for $r=0.6$.
The shaded quadrant is the event $Y_1>-r$, $Y_2>r$.
The contours of the joint Gaussian density before restriction
become circles as the correlation $\sqrt\eta$ vanishes.
The probability of passing both cuts tends to $\Phi(r)(1-\Phi(r))$.}
\end{plate}

It remains to choose the coefficients of these products.
On $0\le r\le\|q\|_\infty$, the quotient $F(r)/r$, set to
zero near zero, is a continuous nonnegative function of
$\Phi(r)$ since $\Phi$ is strictly increasing. Extend this
function continuously and nonnegatively to $[0,1]$, calling
the extension $H$. The Bernstein sums
\[
 \sum_{k=0}^n H(k/n)\binom nk\,\Phi(r)^k(1-\Phi(r))^{n-k}
\]
converge uniformly to $H(\Phi(r))$. All coefficients are
nonnegative, so after multiplication by $-\varphi q_+$ and
evaluation at $r=q$ the sums belong to $\mathcal C$.
Closedness gives~\eqref{localizer:ray} for $\sigma=1$.
Finally, changing $b$ to $-b$ in~\eqref{cell:pde} gives
$M_{-b}(r)=-M_b(-r)$, which yields the other sign.
\end{proof}

\begin{corollary}[Exact cone of pulse directions]\label{pos:exactcone}
With $\mu=q_\#(|\varphi|^2 ds)$ the pushforward measure one has
\[
 \mathcal C=\{\varphi H(q):H\in L^2(\mu),\
 rH(r)\le0\ \mu\text{-a.e.},\
                    H=0\text{ on }\{0\}\ \mu\text{-a.e.}\}.
\]
\end{corollary}
\begin{proof}
By definition of the pushforward,
\[
 \|\varphi H(q)\|_{L^2(\partial\Omega)}^2
   =\int_{\R}|H(r)|^2\dd\mu(r).
\]
Thus $H\mapsto\varphi H(q)$ takes the indicated closed cone
in $L^2(\mu)$ isometrically to a closed set. Every generator
belongs to this set by~\eqref{cell:entropy} and $M_b(0)=0$.
The separate condition at zero matters if the set on which
$q=0$ has positive $|\varphi|^2\dd s$ measure.

Conversely, on each half-line truncate away from zero and
infinity. By regularity of $\mu$ approximate the absolute
value in $L^2(\mu)$ by nonnegative continuous functions
compactly supported there, taking positive parts if needed.
Theorem~\ref{localizer:cone} supplies the signs.
\end{proof}

\step{Realising a time-dependent vorticity correction}
We finally pass from the spatial cone to controls depending
smoothly on time. In viscosity-one variables take a smooth
time coefficient $a$ supported inside the interval. The
effective traces
\begin{equation}\label{pos:effective}
               (b_{\mathrm{nor}},b_{\mathrm{curl}})=(a q,a\varphi+D),\quad D(t)\in\mathcal C
\end{equation}
give terminal velocities approximable in $H$ by scalar
controls for $D\in L^2_{t,s}$ supported away from the endpoints.
Take compact families of smooth $a$ and $L^2$ inputs $D$
with common compact time support, keeping $a$ fixed in each
approximation.

For each $D$ in a finite net, its averages on short time
intervals belong to the closed convex cone $\mathcal C$ and
give step approximations in $L^2_{t,s}$. Approximate each
average by a finite positive sum of generators and mollify
in time with a nonnegative kernel. A continuous partition of
unity subordinate to balls about the net points combines
these approximations into one finite sum with smooth
nonnegative coefficients depending continuously on $D$
and supported in a common interior interval.

The resulting error in $L^2_{t,s}$ controls the terminal
error in $H$ by~\eqref{diag:estimate} in Lemma~\ref{diag:continuity},
since $L^2(\partial\Omega)$ embeds in $H^{-1/2}(\partial\Omega)$.
With this finite list of generators fixed, refine the pulse mesh of
Theorem~\ref{sparse:main}. The scalar controls depend
continuously on the parameters and have integral $\int a$.
The primitive of their difference from $a$ tends uniformly
to zero, since each pulse has integral zero and primitive
$O(r_i)$. For uniform convergence in $V$ on compact families
of data and forces, reserve a final free interval beyond
the common support and apply~\eqref{well:delay}.

\bookmarksetup{startatroot}
\phantomsection\addcontentsline{toc}{section}{References}\label{sec:refs}
\end{document}